\documentclass[a4paper,11pt,twoside]{article}
\usepackage[left=23mm,right=23mm,top=24mm,bottom=24mm,headheight=16pt,headsep=6mm,footskip=10mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{microtype}
\usepackage[unicode,hidelinks,bookmarksnumbered,bookmarksopen=false]{hyperref}
\usepackage{bookmark}
\bookmarksetup{depth=2}
\hypersetup{pdftitle={Global minimizers and vortex splitting for the planar magnetic Ginzburg--Landau energy},
 pdfauthor={Bin Deng, Jiahuan Li, Yilu Liu},
 pdfkeywords={Ginzburg--Landau energy, magnetic vortices, topological degree, minimizers, vortex splitting}}
\makeatletter
\def\@oddhead{\normalfont\small\itshape\rightmark\hfil\normalfont\small\thepage}
\def\@evenhead{\normalfont\small\thepage\hfil\textsc{Bin Deng, Jiahuan Li and Yilu Liu}}
\renewcommand{\@pnumwidth}{2.2em}
\renewcommand{\l@part}[2]{\addpenalty{-250}\vskip.55em\noindent{\bfseries #1}\hfill\makebox[2.2em][r]{\bfseries #2}\par\nobreak}
\renewcommand{\l@section}[2]{\vskip0.11em\@dottedtocline{1}{0pt}{2.4em}{#1}{#2}}
\makeatother
\allowdisplaybreaks[1]
\newcommand{\paperpart}[2]{\clearpage\phantomsection
 \addcontentsline{toc}{part}{\texorpdfstring{\makebox[2.4em][l]{#1}}{#1 }#2}\markright{#1.\enspace #2}
 {\centering\large\scshape Part #1\par}\nobreak\smallskip
 {\centering\LARGE\bfseries #2\par}\nobreak\medskip}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\RR}{\mathbb R}

\newcommand{\mathscr}{\mathcal}
\newcommand{\topic}[1]{\par\medskip\noindent\textbf{#1}\quad}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\curl}{\operatorname{curl}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\E}{E_\lambda}
\newcommand{\F}{\mathcal F}
\newcommand{\ii}{\mathrm i}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\gradp}{\nabla^\perp}
\newcommand{\av}[1]{\left\langle #1\right\rangle}

\begin{document}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\markright{Global minimizers and vortex splitting}
\thispagestyle{plain}
\vspace*{.095\textheight}
\begin{center}
{\LARGE\bfseries Global minimizers and vortex splitting for the\\[4pt]
planar magnetic Ginzburg--Landau energy\par}
\vspace{1.65em}
{\large\scshape Bin Deng \qquad Jiahuan Li \qquad Yilu Liu\par}
\end{center}

\vspace{1.8em}
\begin{abstract}
\normalsize
We study the magnetic Ginzburg--Landau energy on the plane. Let $I_d$ be its infimum among fields of degree $d$.
For $0<\lambda<1$, the radial vortex is the unique minimizer in each nonzero degree up to translations and gauge transformations.
At the critical coupling $\lambda=1$, the classical results of Bogomolny and Taubes characterize the minimizers by their zeros counted with multiplicity.
For $\lambda>1$, we prove that $I_d=|d|I_1$. If $|d|\ge2$, the infimum is not attained. Every minimizing sequence has a subsequence that splits into $|d|$ unit vortices of the same sign, with all pairwise distances tending to infinity. After translation and a choice of gauge at each center, the convergence is strong in $H^1_{\loc}$ and the limiting vortices account for all the energy.
\par\smallskip
The proofs for $|d|=1$ and for $\lambda\le1$ are analytic.
For $|d|\ge2$ and $\lambda>1$, we use computer-assisted estimates in a weighted integral comparison for bounded coupling and in a comparison on Voronoi cells for large coupling.
\end{abstract}

\bigskip
\begin{quotation}\small



\bigskip
\begingroup\small
\noindent\textit{Note on this preprint.}
Our work on this problem began in November 2026 with a review of the literature on the classification of magnetic vortices.
We have already made considerable efforts to simplify the proof and reduce its reliance on computer-assisted estimates. We are making the present version available on Hexagon while continuing this work. Our ultimate goal is to obtain a proof that can be read and verified entirely by hand. We will consider submitting the paper to a journal only after achieving this goal.\par
\endgroup

\end{quotation}

\clearpage
\markright{Contents}
\begingroup
\linespread{1.02}\fontsize{10.5pt}{12.8pt}\selectfont
\setlength{\parskip}{0pt}
\pdfbookmark[1]{Contents}{contents}
\tableofcontents
\endgroup

\clearpage
\markright{Global minimizers and vortex splitting}
\section{Introduction}\label{sec:intro}

Write $I_d$ for the infimum of the planar magnetic Ginzburg--Landau energy in degree $d$. Placing two unit vortices far apart gives $I_2\le 2I_1$. We prove that for $\lambda>1$ every field of degree two has energy strictly greater than $2I_1$. Thus $I_2=2I_1$ and the infimum is not attained.

In this regime the radial double vortex is unstable \cite{GS}, and the leading interaction energy of two well-separated vortices of degree one is positive \cite{GSdyn}. Neither result excludes a nonradial minimizer at finite separation. We rule out such minimizers for every $|d|\ge2$, without assumptions on the number or location of the zeros. Below critical coupling, we prove that every minimizer of nonzero degree is radially symmetric up to translation and gauge.

\subsection{Energy, degree and radial profiles}
For $u\in H^1_{\loc}(\R^2;\C)$ and $A\in H^1_{\loc}(\R^2;\R^2)$, write
$D_A=\nabla-\ii A$ and $h=\curl A=\partial_1 A_2-\partial_2 A_1$.
The planar magnetic Ginzburg--Landau energy at coupling $\lambda>0$ is
\[
 E_\lambda(u,A)=\frac12\int_{\R^2}
 \left(|D_Au|^2+h^2+\frac{\lambda}{4}(1-|u|^2)^2\right)\dd x.
\]
For fields of finite energy, set $j=\im(\bar uD_Au)$ and define
\[
 \deg(u,A)=\frac1{2\pi}\int_{\R^2}(\curl j+h)\dd x,\qquad
 I_d=I_d(\lambda)=\inf_{\deg(u,A)=d}E_\lambda(u,A).
\]
The degree is an integer (Section~\ref{sec:prelim}). Throughout the paper a minimizer is a global minimizer at fixed degree. Both the degree and the energy are invariant under translations and under the gauge transformations
\[
 (u,A)\longmapsto(e^{\ii\chi}u,A+\nabla\chi),\qquad
 \chi\in H^2_{\loc}(\R^2;\R).
\]
Indeed, $u,\nabla\chi\in L^4_{\loc}$, so a gauge transformation preserves local $H^1$ regularity and multiplies $D_Au$ by $e^{\ii\chi}$. We state explicitly when we identify gauge classes related by translation.

For $d\ge1$ we write a radial field in polar coordinates as
\begin{equation}\label{pair}
 u=f(r)e^{\ii d\theta},\qquad A=\frac{d-b(r)}r e_\theta,\qquad
 f(0)=b(\infty)=0,\quad b(0)=d,\quad f(\infty)=1 ,
\end{equation}
where $e_\theta=(-\sin\theta,\cos\theta)$. The magnetic flux through the disk of radius $r$ is $2\pi(d-b(r))$, so $b(r)$ measures the flux still outside the disk in units of $2\pi$. The energy divided by $\pi$ is
\[
 \mathcal R(f,b)=\int_0^\infty\left(rf'^2+\frac{f^2b^2+b'^2}r
          +\frac{\lambda r}4(1-f^2)^2\right)\dd r .
\]
To compare consecutive degrees, we allow the boundary value $b(0)$ in this one-dimensional problem to vary continuously. For $s>0$, a \emph{normalized profile of trace $s$} is a locally absolutely continuous pair $(f,b)$ on $(0,\infty)$ with the endpoint values in \eqref{pair} except that $b(0)=s$. We require $0\le f\le1$, $0\le b\le s$ and $\mathcal R(f,b)<\infty$. Let $M_s$ be the infimum of $\mathcal R$ over these profiles.

In Section~\ref{sec:radial} we prove that there is a unique minimizing profile $(f_s,b_s)$. For a positive integer $d$ we denote the resulting field in \eqref{pair} by $(u_d,A_d)$ and set $(u_{-d},A_{-d})=(\bar u_d,-A_d)$. The derivative of $M_s$ has a direct interpretation in terms of the magnetic field at the origin. With $k_s(r)=-b_s'(r)/r$, we obtain
\[
 \frac{\dd M_s}{\dd s}=2k_s(0)
 \qquad\text{and hence}\qquad
 M_{d+1}-M_d=2\int_d^{d+1} k_s(0)\dd s \quad (d\ge1).
\]
Below critical coupling we will prove $I_d=\pi M_d$ for $d\ge1$. An estimate on the field at the origin then controls the increment in the minimum energy.

\clearpage
\subsection{Main results}
For completeness, we include the classical critical case in the classification.

\begin{theorem}\label{theorem}
Let $\lambda>0$, $d\in\Z\setminus\{0\}$ and $n=|d|$.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item If $0<\lambda<1$, or if $\lambda>1$ and $n=1$, then $I_d=\pi M_n$. A field $(u,A)$ attains the infimum if and only if
\begin{equation}\label{orbit}
 u(x)=e^{\ii\chi(x)}u_d(x-a),\qquad
 A(x)=A_d(x-a)+\nabla\chi(x)
\end{equation}
for some $a\in\R^2$ and $\chi\in H^2_{\loc}(\R^2,\R)$. The center $a$ is the unique zero of the continuous representative of $u$, and $\chi$ is unique up to addition of an integer multiple of $2\pi$.
\item \textup{(Bogomolny \cite{Bo}, Taubes \cite{Ta}).} If $\lambda=1$, then $I_d=\pi M_n=\pi n$.
The zeros of $u$, counted with multiplicity, identify gauge classes of minimizers with unordered $n$-tuples of points in the plane, repetitions allowed.
For $n\ge2$ there are uncountably many classes even after taking the quotient by translations.
\item If $\lambda>1$ and $n\ge2$, then
\begin{equation}\label{strictgap}
 \pi n<I_d=nI_1<\pi M_n
\end{equation}
and the infimum $I_d$ is not attained.
\end{enumerate}
\end{theorem}

In degree zero the minimizers are the gauge transforms of the vacuum.
In case \textup{(iii)}, Corollary~\ref{splitunit} describes the convergence near the $n$ centers and shows that no energy is lost between them.

\begin{theorem}\label{order}
For every $\lambda>0$ one has $I_{-d}=I_d$. If $0<\lambda<1$, then
\begin{equation}\label{increments}
 0<I_d-I_{d-1}-\pi\sqrt\lambda
 \le \frac{2\pi(1-\sqrt\lambda)}{1+\sqrt{1+4d}}\qquad(d\ge1).
\end{equation}
If $\lambda\ge1$, then $I_d-I_{d-1}=I_1$ for every integer $d\ge1$.

The function $s\mapsto M_s/s$ is continuously differentiable on $(0,\infty)$. It is strictly decreasing for $0<\lambda<1$, identically one for $\lambda=1$ and strictly increasing for $\lambda>1$.
\end{theorem}

For positive integers $j,k$, Theorems~\ref{theorem} and~\ref{order} give $I_{j+k}<I_j+I_k$ below critical coupling. Above critical coupling we have
\[
 M_{j+k}>M_j+M_k,\qquad I_{j+k}=I_j+I_k .
\]

\subsection{Relation to earlier work}

We use the fixed-degree formulation of the Jaffe--Taubes conjectures \cite{JT} discussed in \cite[Remarks~1.2 and~1.3]{CJ} and \cite[Section~8.1]{Je}. Classifying all stable critical points is a separate problem.

At $\lambda=1$, Bogomolny's identity \cite{Bo} gives $E_1\ge\pi|d|$, with equality precisely for solutions of a first-order system. Taubes \cite{Ta} proved existence and uniqueness up to gauge for prescribed zeros. Coincident zeros give the radial vortex.

Berger and Chen \cite{BC} proved existence of radial vortices for every $\lambda>0$ and every $d\ge1$. Uniqueness was proved near critical coupling in \cite{Cl}, for positive profiles with $\lambda\ge4d^2$ in \cite{ABG}, and for all $\lambda>0$ and $d\ge1$ in \cite[Theorem~A]{Mu}. Ohashi \cite{Oh} studied small real winding at critical coupling, and Avadanei and Schlag \cite{AS} analyzed the magnetic core at large winding.

The planar equations also have nonradial solutions \cite{TW}. Gustafson and Sigal \cite{GS} proved linear stability of the unit vortex for all $\lambda>0$. In higher degrees they proved stability for $\lambda<1$ and instability for $\lambda>1$. For the supercritical double vortex, Wang, Wei and Ye \cite{WWY} proved that the Morse index is two and that the translation modes span the kernel after gauge fixing.

For each fixed $d\ne0$ and sufficiently large $\lambda$, Rivi\`ere \cite[Theorems~I.1, I.2 and Corollary~I.1]{Ri} proved $I_d=|d|I_1$, uniqueness up to translation and gauge in degree one, and nonattainment for $|d|\ge2$. Theorem~\ref{theorem}\textup{(iii)} extends additivity and nonattainment to every $\lambda>1$.

Czubak and Jerrard \cite[Theorem~4.1]{CJ} proved existence under strict subadditivity for all nontrivial integer splittings of the degree. In particular, they obtained existence in degree one for $1/5<\lambda<5$. For $m\ge1$ they proved $I_m<I_n$ for every $n>m$ when $m/(m+1)\le\lambda\le(m+1)/m$ and conjectured that the ordering holds for all $\lambda>0$ \cite[Lemma~2.1 and Remark~2.2]{CJ}. Theorem~\ref{order} gives quantitative bounds on each increment.

For $\lambda>1$ sufficiently close to one, Wei and Wu \cite{WW} proved that any nontrivial least-energy minimizer of positive degree is the unit vortex up to translation and gauge. In degree one, Murakami \cite[Theorem~A]{MuOne} proved uniqueness up to the same symmetries for all $\lambda>0$ using rearrangement of the modulus and a magnetic P\'olya--Szeg\H{o} inequality. Our proof for $\lambda>1$ yields a local estimate on disks that we also use in higher degrees.

\subsection{Outline of the proof}

By Corollary~\ref{decomp}, every minimizing sequence of degree $d>0$ has a subsequence that splits, up to translations and gauge, into finitely many minimizers of nonzero degrees $d_\alpha$ with
\[
 d=\sum_\alpha d_\alpha,\qquad I_d=\sum_\alpha I_{d_\alpha}.
\]
\emph{Why the degrees have the same sign.}
At fixed modulus, minimization over the phase and the magnetic field gives a quadratic form in the local winding numbers. The unwinding inequality in \cite[Theorem~4.1]{MuOne} compares a positive total winding with one unit at a single zero. We transfer one unit between two zeros, preserving the degree (Lemma~\ref{exchange:unit}). This gives $h\ge0$. Removing a unit at a zero where $h$ is maximal then gives $\pi\|h\|_\infty<I_p-I_{p-1}$ for a minimizer of degree $p>0$.

Choosing any positive summand $p=d_\alpha$, we obtain $I_d-I_{d-1}\ge I_p-I_{p-1}>0$ by subadditivity. If two summands had opposite signs, reducing each absolute value by one would preserve the total degree and lower the energy. Thus every $d_\alpha$ is positive. In particular, degree one cannot split.

\emph{Below critical coupling.}
We compare the sublevel sets of $|u|$ with disks of equal area, retaining the flux through each set. This gives $I_p=\pi M_p$ whenever $I_p$ is attained. Since $M_s/s$ decreases strictly, a split into two or more profiles would cost more than the radial competitor of degree $d$. Equality in the comparison forces all the sublevel disks to have the same center.

\emph{Above critical coupling.}
A degree-one minimizer has just one zero of nonzero index. We center disks there, keep the flux through each disk and minimize over the radial modulus $f$. A radial variation controls the energy on the inner disk. On exterior circles avoiding the zeros, $u/(fe^{\ii\theta})$ has winding number zero, which improves the angular estimate. Optimizing the flux absorbs the remaining error. The inner estimate extends to higher degrees. It requires $u$ to vanish at the center and allows other zeros in the disk (Proposition~\ref{innerdisk}).

It remains to prove $I_p\ge pI_1$ whenever $I_p$ is attained and $p>0$, with equality only for $p=1$. Subadditivity then gives $dI_1\ge I_d=\sum_\alpha I_{d_\alpha}\ge dI_1$, forcing every $d_\alpha$ to equal one.

For $1<\lambda\le45$, $h+(1-|u|^2)/2$ decreases strictly along the unit vortex. We compare the two fields at equal values of this quantity, extending the comparison above its central value. The radial stress determines a weight that cancels the linear terms in the energy difference.

For $\lambda>45$ we select separated zeros and compare on disks around them. We choose the reference radius where the magnetic field of the unit vortex equals $I_1/(2\pi)$. On the exterior portions of the Voronoi cells we gain enough energy to offset the cost of shrinking the disks. The gain is strict for more than one center.

Section~\ref{sec:final} concludes the proof. Appendix~\ref{sec:verify} describes the computations in Parts~\mbox{III--V}.

\paperpart{I}{Degree comparisons and radial minimizers}
\section{Degree, compactness and the stationary equations}\label{sec:prelim}\label{red7:sec}

We first show that, after translations and gauge transformations, finitely many limits account for the entire degree and energy of a minimizing sequence. The next question will be which degrees can occur.

\subsection{The degree of a finite-energy configuration}
We write $\mathcal A$ for the magnetic potential whenever $A$ is also used as a scalar coefficient. Set
$D=\nabla-i\mathcal A$, $s=|u|^2$, $\rho=|u|$ and $q=(1-s)/2$.
Integrals without a specified domain are over the whole plane.
Local approximation by smooth fields gives
\[
 \omega=\operatorname{curl}(j+\mathcal A)
 =2\operatorname{Im}(\overline{D_1u}D_2u)+2qh\in L^1,\qquad
 \deg u=\frac1{2\pi}\int\omega .
\]
We abbreviate $\deg(u,\mathcal A)$ to $\deg u$. To identify this integral with a winding number, choose a sequence of radii $R\to\infty$ such that
\[
 R\int_{\partial B_R}\bigl(|Du|^2+h^2+\lambda q^2\bigr)\dd s\to0,
\]
with $H^1$ traces on the corresponding circles and $\int_{B_R}\omega=\int_{\partial B_R}(j+\mathcal A)\cdot\tau\dd s$.
The trace property follows by slicing and the integral identity by radial truncation, both for almost every radius. Finite energy and $\int_1^\infty\dd R/R=\infty$ therefore give such a sequence.
On each circle, Cauchy--Schwarz and $|\nabla\rho|\le|Du|$ bound the squared oscillation of $\rho$ by $2\pi R\int_{\partial B_R}|Du|^2\dd s$. The oscillation tends to zero, so the potential term forces $\rho\to1$ uniformly there. In particular $\rho\ge1/2$ on the selected circles for all sufficiently large $R$, and
\[
 \left|\int_{\partial B_R}(j+\mathcal A-\nabla\arg u)\cdot\tau\dd s\right|
 \le 2\int_{\partial B_R}|1-s|\,|Du|\dd s\to0 .
\]
Thus the integer winding numbers converge to $\deg u$ and eventually equal it.

Projection onto the closed unit disk preserves this degree. Indeed, on $\{\rho>1\}$ the projection removes the radial part of $Du$ and divides its tangential part by $\rho$. Neither $|Du|$ nor $|q|$ increases, so we can choose the preceding radii simultaneously for the original and projected fields. Their winding numbers agree.

From $2|qh|\le(h^2+\lambda q^2)/\sqrt\lambda$ we obtain
\[
 E_\lambda\ge\pi\min(1,\sqrt\lambda)|\deg u|.
\]
Compactly supported perturbations preserve the degree, since the change in $\omega$ is the curl of a compactly supported field.
Every integer $n$ occurs. For instance, multiply $(e^{in\theta},n\nabla\theta)$ by a smooth radial cutoff vanishing near the origin and equal to one outside the unit disk.
Conjugating $u$ and reversing $\mathcal A$ gives $I_{-n}=I_n$. The vacuum gives $I_0=0$. Zero energy forces $h=0$, $|u|=1$ and $Du=0$. On the plane the potential is then the gradient of an $H^2_{\loc}$ function, and removing it leaves a constant of modulus one.

\subsection{Stationarity and regularity}\label{u:pre}
Write $\mathcal J(x_1,x_2)=(-x_2,x_1)$, $\gradp=\mathcal J\nabla$,
$D_\pm=D_1\pm iD_2$ and $\partial_+=\partial_1+i\partial_2$.
A minimizer is stationary under compactly supported variations, so
\begin{equation}\label{pde}
 -\Delta_{\mathcal A}u=\lambda q u,\qquad \nabla h=\mathcal J j .
\end{equation}
Wherever $u\ne0$, the vector field $X=\nabla h/s$ satisfies
$\nabla\arg u-\mathcal A=-\mathcal J X$ and $\operatorname{div}X=h$.

To obtain local bounds independent of the center, we translate the configuration and choose a divergence-free gauge with mean zero on the unit disk. For any finite-energy configuration this gives
\[
 \operatorname{div}\mathcal A=0,\qquad
 \|\nabla\mathcal A\|_2\le C\|h\|_2,\qquad
 \|\mathcal A\|_{H^1(B_R)}\le C_R\|h\|_2\quad(R\ge1).
\]
Indeed, let $P_{ij}=\partial_j(\mathcal J\nabla)_i\Delta^{-1}h$, defined by bounded Fourier multipliers on $L^2$.
The rows are curl-free, $\operatorname{tr}P=0$ and $P_{21}-P_{12}=h$. Taking a primitive of each row and fixing the mean gives the desired potential.
The last estimate follows from the Poincar\'e inequality. The new and old potentials differ by the gradient of a real $H^2_{\loc}$ function.

In this gauge Maxwell's equation becomes $-\Delta\mathcal A=j$. An energy bound controls $u$ locally in $L^4$ through the potential term. Since $\nabla u=Du+i\mathcal A u$, it also controls $u$ locally in $H^1$.
In the expanded scalar equation the lower-order terms belong locally to $L^{4/3}$ with uniform bounds, as does $j$.
Interior estimates give local $W^{2,4/3}$ bounds for both fields, hence local $W^{1,4}$ bounds. Bootstrapping yields interior estimates of every order.
The principal part is the diagonal Laplacian and the lower-order terms are polynomial in the fields and their first derivatives. Analytic regularity \cite{Mo} therefore gives real analyticity of the solution in this gauge.
In particular, the gauge invariants $s,h,|D_\pm u|^2$ are real analytic.

The equation $\Delta q=\lambda sq-|Du|^2$ implies that $q_-=\max(-q,0)$ is distributionally subharmonic.
Since $q_-\in L^2(\R^2)$, letting the radius tend to infinity in the mean value inequality gives $q_-=0$.
The strong minimum principle then gives $q>0$ for every nonvacuum solution.

\subsection{Decay and integral identities}\label{sec:decay}
Translate a finite-energy stationary field by any sequence tending to infinity. The energy on each fixed disk tends to zero. By the preceding interior estimates, a subsequence in the normalized divergence-free gauges converges smoothly on compact sets to a vacuum.
It follows that $q,h,Du$ tend uniformly to zero at infinity. In particular $s$ is bounded away from zero in the exterior. There the equations
\[
 (-\Delta+\nabla\log s\cdot\nabla+s)h=0,\qquad
 (-\Delta+\lambda\rho(1+\rho)/2)(1-\rho)=\rho|X|^2
\]
yield exponential decay of $h,q,Du$ and their covariant derivatives. First compare $\pm h$ with
$Ce^{-\sigma |x|}$ for $0<\sigma<\min(1,\sqrt\lambda)$.
Indeed, $\nabla\log s\to0$ and the zeroth-order coefficients tend to $1$ and $\lambda$, respectively.
Interior estimates give the same exponential bound for $\nabla h$, so the right-hand side of the second equation is $O(e^{-2\sigma|x|})$. Comparison with the same barrier now bounds $1-\rho$. The coefficients have uniform bounds of every order on exterior unit disks. Interior estimates for the two equations in turn give exponential bounds for all derivatives of $h$ and $1-\rho$.
In a local phase gauge with $u=\rho$ the potential is $\mathcal J X$, which gives the asserted covariant derivative estimates. The constants may depend on the solution.
In particular $\int_{\partial B_R}j\cdot\tau\dd s\to0$, so the degree formula gives $\int h=2\pi n$ for $n=\deg u$.

The scalar equation and dilation invariance of the kinetic term give two identities that we will use repeatedly. First, integrating $\Delta q=\lambda sq-|Du|^2$ gives $\int|Du|^2=\lambda\int sq$.
To derive the scaling identity, take a smooth compactly supported vector field $V$, put $\Phi_t(x)=x+tV(x)$
and consider the variation $(u\circ\Phi_t,(D\Phi_t)^{\mathsf T}(\mathcal A\circ\Phi_t))$.
The magnetic field becomes $(h\circ\Phi_t)\det D\Phi_t$, so
\[
 0=\int\left(\sum_{k,l=1}^2\operatorname{Re}(\overline{D_ku}D_lu)\partial_k V_l
       +\tfrac12(h^2-|Du|^2-\lambda q^2)\operatorname{div} V\right).
\]
Take $V=x\eta(x/R)$ with $\eta$ smooth, compactly supported and equal to one on the unit disk.
Finite energy allows us to let $R\to\infty$, yielding
\begin{equation}\label{virial:charges}
 \int h^2=\lambda\int q^2,\qquad 2E_\lambda=\lambda\int q .
\end{equation}
For the second identity combine the first with $\int|Du|^2=\lambda\int sq$ and $s+2q=1$. In particular, for stationary fields the modulus determines the total energy. If $h\ge0$, the first identity and the total flux give $n>0$ for every nonvacuum solution.

\subsection{Decomposition of minimizing sequences}
\begin{lemma}\label{split}
Let $(u_j,\mathcal A_j)$ be any minimizing sequence of degree $n\ne0$.
After passage to a subsequence, there are finitely many sequences of centers $a_j^\alpha$ with pairwise distances tending to infinity.
For each such sequence, after translating the center to the origin and choosing a divergence-free gauge, the extracted subsequence converges weakly in $H^1_{\loc}$ to
a smooth stationary configuration $(u^\alpha,\mathcal A^\alpha)$ of finite energy and degree $n_\alpha\ne0$. Moreover,
\begin{equation}\label{red7:pieces}
 \sum_\alpha n_\alpha=n,\qquad \sum_\alpha E_\lambda(u^\alpha,\mathcal A^\alpha)\le I_n .
\end{equation}
\end{lemma}
\begin{proof}
\textit{Locating the zeros.}
To locate the centers we replace the original sequence, which need not be continuous, by one with uniform local H\"older bounds in suitable gauges and the same weak limits.
Project $u_j$ onto the closed unit disk and denote the projection by $w_j$. The degree is unchanged, and the decrease in potential energy is at least $\lambda\|w_j-u_j\|_2^2/8$. By minimality of the limiting energy, $\|w_j-u_j\|_2\to0$.
Keeping $\mathcal A_j$ fixed, let $v$ range over $H^1_{\loc}$ with $v-w_j\in L^2$. We impose no degree constraint and minimize
\[
 E_\lambda(v,\mathcal A_j)+\tfrac12\|v-w_j\|_2^2 .
\]
Neither term increases under projection onto the closed unit disk. Weak compactness in $H^1$ on bounded disks, a diagonal argument and lower semicontinuity
give a minimizer $v_j$ with $|v_j|\le1$.
Its degree agrees with that of $w_j$. Indeed, for each $j$ choose radii $R\to\infty$ as in the degree formula for both fields, with $R\int_{\partial B_R}|v_j-w_j|^2\dd s\to0$ as well. The inequality
$|\nabla|v_j-w_j||\le |D_{\mathcal A_j}v_j|+|D_{\mathcal A_j}w_j|$
then implies that the two fields are uniformly close on these circles. Since both moduli tend uniformly to one, the straight-line homotopy avoids zero there.
Consequently,
\[
 I_n+\tfrac12\|v_j-w_j\|_2^2
 \le E_\lambda(w_j,\mathcal A_j)\to I_n,
 \qquad \|v_j-u_j\|_2\to0 .
\]

\textit{Stationarity of translated limits.}
After any sequence of translations, choose the normalized divergence-free gauges above, transforming $u_j,w_j,v_j$ simultaneously.
The potential and the three order parameters are uniformly bounded in $H^1$ on each fixed disk, and
\[
 -\Delta_{\mathcal A_j}v_j=\frac{\lambda}2(1-|v_j|^2)v_j-(v_j-w_j).
\]
Thus $v_j$ is locally bounded in $W^{2,4/3}$. In particular, $|v_j|$ satisfies local H\"older bounds independent of the center.
Since $H^2_{\loc}$ gauge transformations are continuous, $v_j$ is continuous even in the original gauge. Finite potential energy then gives,
for each $j$, $|v_j|\to1$ at infinity.
By local compactness and a diagonal argument, along a subsequence the potentials converge weakly in $H^1_{\loc}$ and strongly in $L^4_{\loc}$.
On the same subsequence $v_j$ converges locally uniformly and strongly in $H^1_{\loc}$ by the compact embeddings of $W^{2,4/3}$ into $C^0$ and $H^1$ on disks.
Since $\|v_j-u_j\|_2\to0$, the original order parameters $u_j$ converge to the same limit locally weakly in $H^1$ and strongly in $L^4$.

The limit satisfies the scalar equation since $v_j-w_j\to0$ in $L^2$ and $\mathcal A_j v_j$ converges strongly in $L^2_{\loc}$. Since we held the potential fixed, we obtain Maxwell's equation directly from the minimizing property of the sequence. For any smooth compactly supported vector field $B$,
$E_\lambda(v_j,\mathcal A_j+tB)$ is a quadratic polynomial in $t$.
Its quadratic coefficient is uniformly bounded, its constant term is $I_n+o(1)$, and for all $t$ its value is at least $I_n$.
Thus its linear coefficient
\[
 \int\big(h_j\curl B-\im(\bar v_jD_{\mathcal A_j}v_j)\cdot B\big),
 \qquad h_j=\curl\mathcal A_j ,
\]
tends to zero by the discriminant inequality. The current converges locally in $L^1$ and $h_j$ converges weakly in $L^2_{\loc}$, giving the Maxwell equation in the limit. Lower semicontinuity and interior estimates show that the limit is smooth and has finite energy.

\textit{Recovering the total degree.}
Since $n\ne0$, the continuous map $v_j$ vanishes somewhere. Choose a maximal $1$-separated subset of $\{|v_j|\le1/2\}$. The uniform H\"older estimate gives a radius less than $1/2$, independent of $j$, on which $|v_j|\le3/4$ around each chosen point. These disks are disjoint and each carries a fixed positive amount of potential energy. Thus the cardinalities are uniformly bounded.
Pass to a subsequence of constant cardinality on which each pairwise distance stays bounded or tends to infinity, and group points at bounded distance from one another.
Translate one center from each group to the origin and take the limits above along a common subsequence. Fix a radius large enough that each resulting disk contains all the closed unit disks of its group
and each limit is zero-free on and outside the boundary circle. In the original coordinates these disks are pairwise disjoint for large $j$.
By local uniform convergence the winding number of $v_j$ on each boundary equals the degree of the corresponding limit, since the gauge transformations have zero degree on these circles.
By maximality $|v_j|>1/2$ outside the disks. Additivity of the winding number, applied inside a large circle enclosing them, gives the sum $n$.
Apply lower semicontinuity to the original sequence on the fixed-radius disks, then let the radius tend to infinity and discard contributions of degree zero.
This gives \eqref{red7:pieces}.
\end{proof}

\begin{lemma}[Subadditivity]\label{glue}
For any finite collection of integers $p_i$ we have $I_{\sum p_i}\le\sum I_{p_i}$.
\end{lemma}
\begin{proof}
We can glue the stationary limits of Lemma~\ref{split} even when the original infima are not attained.
For such a limit of degree $p$, the map $e^{-ip\theta}u/|u|$ has winding number zero on large circles and hence admits a smooth real lift in the exterior. Remove the lift there by a gauge transformation with a cutoff.
There $u=\rho e^{ip\theta}$ and $\mathcal A=p\nabla\theta+\mathcal J\nabla h/s$.
Choose a smooth radial cutoff $\eta_R$ equal to one on $B_R$, zero outside $B_{2R}$ and satisfying $|\nabla\eta_R|\le C/R$. Keep the fields on $B_R$ and for $r>R$ set
\[
 u_R=\big(1-\eta_R(1-\rho)\big)e^{ip\theta},\qquad
 \mathcal A_R=p\nabla\theta+\eta_R\mathcal J\nabla h/s .
\]
By exponential decay the change in energy is $o(1)$ as $R\to\infty$.
Separate the disks of radius $2R$ by translation, multiply the order parameters and add the magnetic potentials. In each disk the remaining factors act only by a gauge transformation. Outside the disks the energy density is zero, and the winding number on a large enclosing circle is the sum of the degrees.
Thus for any finite collection of integers $p_i$, applying \eqref{red7:pieces} to each and gluing the resulting configurations gives
$I_{\sum p_i}\le\sum I_{p_i}$, with the vacuum used in degree zero.
\end{proof}

\begin{corollary}\label{decomp}
Every $n\ne0$ admits a finite decomposition $n=\sum_\alpha n_\alpha$ with $n_\alpha\ne0$ such that each $I_{n_\alpha}$ is attained and $I_n=\sum_\alpha I_{n_\alpha}$.
Along the subsequence of Lemma~\ref{split}, the original fields converge strongly in $H^1_{\loc}$ after the stated translations and gauge transformations, and
\begin{equation}\label{vanishing:charges}
 \lim_{R\to\infty}\limsup_{j\to\infty}
 E_\lambda\Bigl(u_j,\mathcal A_j\,\Bigm|\,\R^2\setminus
                 \bigcup_\alpha B_R(a_j^\alpha)\Bigr)=0 ,
\end{equation}
where the vertical bar specifies the domain of integration.
\end{corollary}
\begin{proof}
By subadditivity and \eqref{red7:pieces},
\[
 I_n\le\sum_\alpha I_{n_\alpha}
 \le\sum_\alpha E_\lambda(u^\alpha,\mathcal A^\alpha)\le I_n.
\]
Equality holds throughout, so each limiting configuration minimizes the energy in its own degree. To see why convergence is strong, fix $R$. The lower limit of the energy in each translated disk is at least the energy of the corresponding limit in $B_R$.
Applying the same argument on the annulus $B_L\setminus\overline{B_R}$ about each center and letting first $j\to\infty$ and then $L\to\infty$,
we see that the lower limit of the exterior energy is at least the sum of the energies of the limiting fields outside $B_R$.
Equality of the total energies therefore forces convergence of every term, giving in particular \eqref{vanishing:charges}.
On each fixed disk after translation, $D_{\mathcal A_j}u_j,h_j$ converge weakly and their norms converge, giving strong $L^2$ convergence.
Local strong convergence of $\mathcal A_j u_j$ in $L^2$ now implies local strong convergence of $u_j$ in $H^1$.
The difference of the magnetic potentials is divergence-free and tends to zero in $L^2_{\loc}$ together with its curl. Applying $\|\nabla B\|_2^2=\|\operatorname{div}B\|_2^2+\|\curl B\|_2^2$ to this difference times a compactly supported cutoff gives local strong $H^1$ convergence of the potentials.
\end{proof}

\subsection{The zero set of a minimizer}
\begin{lemma}\label{zeros}
In a smooth gauge every minimizer of nonzero degree has only finitely many zeros.
\end{lemma}
\begin{proof}
In a global divergence-free gauge, regularity and decay give a real analytic order parameter with compact zero set. We show that any nonisolated zero would force a closed curve of zeros. Changing the sign of $u$ inside this curve will contradict analyticity.
At any zero the first nonzero homogeneous term of the order parameter is harmonic by the scalar equation.
Let $b$ be its order. Rotate the phase so that the real part has a nonzero term of this order and choose coordinates in which this leading harmonic term has no vertical nodal line.
With the zero at the origin write $y=xt$. The analytic extension of $x^{-b}\operatorname{Re}u(x,xt)$ to $x=0$
has $b$ distinct real roots in the slope variable. The implicit function theorem gives $b$ analytic branches of the zero set of the real part.
Writing the branches as $y=xt_j(x)$, divide successively by $y-xt_j(x)$. The quotient at each step still vanishes on the other branches by continuity. The final factor is nonzero at the origin since the order is $b$.
On each branch the imaginary part either vanishes identically or has an isolated zero at the origin. Thus in a sufficiently small neighborhood the common zero set consists of the point alone or of finitely many full analytic arcs through it with distinct tangents.
In particular the isolated points and crossings cannot accumulate.

Suppose now that there are arcs. Remove small disjoint open disks about the finitely many crossings, with boundaries transverse to the arcs, and set aside the isolated zeros. What remains is a compact one-dimensional manifold with boundary, hence has finitely many components. Restoring the disks gives a finite graph in which each vertex has even valence, allowing also circle components.
A nonempty finite graph of positive even valences contains a cycle, so there is a piecewise analytic simple closed curve of zeros. Its interior is a Lipschitz domain since at a crossing the two chosen arcs either continue smoothly or have distinct tangent lines.
Reverse the sign of $u$ inside this curve, leaving $\mathcal A$ fixed. The traces on both sides vanish, so the new order parameter is locally in $H^1$. The energy is unchanged, and the degree is preserved by compact support of the perturbation. It is thus a minimizer.
Both order parameters are real analytic in the same divergence-free gauge and agree on the exterior, contradicting analytic continuation.
Hence there are only finitely many zeros, denoted by $z_i$.
\end{proof}

\section{Comparison of winding numbers at fixed modulus}\label{sec:charges}

We now determine the signs of the degrees in Corollary~\ref{decomp}. At fixed modulus, minimizing over the phase and magnetic potential leaves a quadratic function of the local winding numbers. Transferring one unit of winding from one zero to another preserves the degree. Removing one unit instead compares consecutive degrees.

\subsection{Orthogonal projection for the phase and magnetic field}
Fix a global minimizer of positive degree $d$ in a smooth gauge, and write $Z=\{z_i\}$ for its finite zero set.
Off $Z$ set $v=\nabla\arg u-\mathcal A$, so that
$|Du|^2=|\nabla\rho|^2+\rho^2|v|^2$.

\textit{Point values in a weighted space.}
Consider smooth compactly supported real functions constant near each zero, with possibly different constants. Equip this space with the norm
\[
 \|\xi\|_\rho^2=\int(\xi^2+\rho^{-2}|\nabla\xi|^2)
\]
and denote its completion by $\mathcal H$. Since $\rho\le1$, convergence in this norm implies convergence in $H^1$. Off $Z$ the weighted gradient of the limit agrees locally with the limit of the weighted gradients. Since $Z$ has measure zero, this identifies $\mathcal H$ with a subspace of $H^1$.

The singular weight makes evaluation at each zero continuous on $\mathcal H$. Indeed,
$\rho(x)\le C|x-z_i|$, and along each ray
\[
 |\xi(z_i+r\theta)-\xi(z_i)|^2
 \le\frac{r^2}2\int_0^r|\partial_t\xi(z_i+t\theta)|^2\,\frac{\dd t}{t}.
\]
For $U_r=B_r(z_i)\setminus B_{r/2}(z_i)$, averaging this estimate gives
\[
 \frac{1}{|U_r|}\int_{U_r}|\xi-\xi(z_i)|^2
 \le C r^2\int_{B_r(z_i)}\rho^{-2}|\nabla\xi|^2.
\]
Fixing $r$ gives the trace bound. The same inequality extends by density, and letting $r\downarrow0$ identifies the trace of a continuous member with its point value.
If $F:\R\to\R$ is $1$-Lipschitz and $F(0)=0$, then $F(\xi)\in\mathcal H$,
its norm does not increase, and the traces become $F(\xi(z_i))$. This holds first for smooth $F$ and functions in the defining class,
then by smooth $1$-Lipschitz approximation preserving $F(0)=0$ and weak compactness in $\mathcal H$. Multiplication by a smooth compactly supported cutoff constant near each zero also preserves $\mathcal H$, since $\rho$ is bounded below on the support of its gradient.

Let $G_i$ be the Riesz representative of evaluation at $z_i$ and put $K_{ij}=G_i(z_j)$. The matrix $K$ is the Gram matrix of the $G_i$. Since we can prescribe the traces independently, it is positive definite. Also $G_i$ minimizes $\|\xi\|_\rho^2-2\xi(z_i)$, so comparison with its positive part gives $G_i\ge0$.

\textit{The minimum at prescribed winding numbers.}
For any integer vector $N$ of winding numbers, set $H=2\pi\sum_iN_iG_i$.
Among configurations with modulus $\rho$ and local winding numbers $N_i$ we have
\begin{equation}\label{red7:min}
 \min\int (h^2+\rho^2|V|^2)=(2\pi)^2N^tKN,\qquad
 V=\nabla\arg u-\mathcal A .
\end{equation}
To justify the winding constraints for arbitrary competitors, let $\zeta=u/\rho$ on $\R^2\setminus Z$. Then $\zeta\in H^1_{\loc}(\R^2\setminus Z,S^1)$ and the phase gradient $\alpha=\im(\bar\zeta\nabla\zeta)$ has zero distributional curl there. Indeed, local smooth approximation gives $\curl\alpha=2\im(\overline{\partial_1\zeta}\,\partial_2\zeta)$, which vanishes since both derivatives are tangent to the same circle.
On almost every small circle about $z_i$, the circulation of $\alpha$ equals $2\pi$ times the winding number of the $H^1$ trace of $\zeta$. Testing with radial functions supported in a punctured disk shows that this integer is constant for almost every such radius. Denote it by $N_i$.
For $\xi$ in the defining class of $\mathcal H$, subtract a sum of radial cutoffs about the individual zeros, multiplied by the respective constants $\xi(z_i)$. The remainder is supported away from $Z$, so its rotated gradient pairs to zero with $\alpha$. The cutoff terms give
\[
 \int(h\xi-V\cdot\mathcal J\nabla\xi)
 =-\int\alpha\cdot\mathcal J\nabla\xi=2\pi\sum_iN_i\xi(z_i).
\]
Taking a cutoff about a large disk enclosing $Z$ shows that the winding on almost every large circle is $\sum_iN_i$, hence this is the degree.
By density the preceding identity holds for all $\xi\in\mathcal H$, with the pairing involving $V$ interpreted using $\rho V\in L^2$.
The isometry $T\xi=(\xi,-\rho^{-1}\mathcal J\nabla\xi)$ embeds $\mathcal H$ into
$L^2(\R^2,\R\times\R^2)$. The last identity shows that the orthogonal projection of $(h,\rho V)$ onto its range is $TH$. Hence
\begin{equation}\label{phase}
 \int(h^2+\rho^2|V|^2)=(2\pi)^2N^tKN+\|(h,\rho V)-TH\|_2^2 .
\end{equation}
\textit{Realizing the projection by a phase.}
To attain equality, choose a divergence-free potential with curl $H$. Since $H\in H^1$, this potential is locally in $H^2$.
The weak equation for $H$ gives, off $Z$, the identity $\operatorname{div}(\rho^{-2}\nabla H)=H$.
Thus $H$ and the potential are smooth off $Z$.
Set $V=-\rho^{-2}\mathcal J\nabla H$. Then $\mathcal A+V$ is closed off $Z$.
Take a radial cutoff $\xi$ equal to one near $z_i$ and supported in a disk containing no other zero. For every sufficiently small $\epsilon>0$, closedness and the defining equation of $H$ give
\[
 \int_{\partial B_\epsilon(z_i)}(\mathcal A+V)\cdot\tau\dd s
 =-\int(\mathcal A+V)\cdot\mathcal J\nabla\xi=(H,\xi)_\rho=2\pi N_i .
\]
The small circles generate the first homology of the punctured plane. All periods of $\mathcal A+V$ thus lie in $2\pi\Z$, so exponentiating $i$ times its path integral from a fixed base point gives a single-valued phase. Multiplying by $\rho$ yields a competitor.
It extends across $Z$ as a locally $H^1$ field. Indeed, first replace $\rho$ by
$(\rho-\epsilon)_+$ and then pass to the limit in $H^1_{\loc}$ by dominated convergence, using $|\nabla\rho|,\rho |V|\in L^2$ and $\rho|\mathcal A|\in L^2_{\loc}$.
Its total degree is $\sum_i N_i$. This proves \eqref{red7:min}.
For the actual winding numbers $N$ of the original minimizer, the competitor has the same degree and the same modulus. Minimality therefore forces the squared norm in \eqref{phase} to vanish.
In particular $h=H$ in $\mathcal H$ and $v=-\rho^{-2}\mathcal J\nabla H$ off $Z$. The traces of $H$ are the ordinary values $h(z_i)$ by continuity of $h$.

\subsection{Transfer of winding number and the sign of the magnetic field}
Retain only the indices with $N_i\ne0$, take $K$ to be the corresponding principal submatrix and leave $\mathcal H$ unchanged.
The next step is a maximum principle for the traces. Let $e_i$ be the minimum-norm extension of the $i$th standard basis vector of traces at the retained points.
The orthogonal complement of the subspace with zero trace at these points is spanned both by the $e_i$ and by the retained $G_i$. Thus
\[
 Y_i=(KN)_i=\frac{h(z_i)}{2\pi},\qquad
 \frac{h}{2\pi}=\sum_i Y_i e_i,\qquad
 G_k=\sum_j K_{kj}e_j.
\]
Taking positive parts gives $e_i\ge0$. Set $C_{ij}=(e_i,e_j)_\rho$. We claim that
\begin{equation}\label{matrix}
 C_{ij}\le0\quad(i\ne j),\qquad c_i:=\sum_j C_{ij}=\int e_i>0.
\end{equation}
For $i\ne j$, the functions $|e_i-e_j|$ and $e_i+e_j$ have the same prescribed traces. Minimality and contraction give $\|e_i+e_j\|_\rho\le\|e_i-e_j\|_\rho$, proving the off-diagonal sign.
For the row sums take radial cutoffs $\eta_R$ equal to one on $B_R$ and zero outside $B_{2R}$, increasing to one as $R$ tends to infinity.
Since $\eta_R-\sum_j e_j$ has zero trace at the retained points for large radii,
$(e_i,\eta_R)_\rho=c_i$. Now $\rho$ is bounded away from zero in the exterior, $\|\nabla\eta_R\|_2$ stays bounded, and the tail of the squared norm of
$\nabla e_i$ tends to zero. The gradient term in $(e_i,\eta_R)_\rho$ therefore tends to zero, while monotone convergence gives $\int e_i=c_i$. This is strictly positive because $e_i\ge0$ and its $i$th trace is one.

\begin{lemma}[Transfer of one unit of winding number]\label{exchange:unit}
Choose $k$ so that $K_{kk}=\max_i K_{ii}$. Then $N_k>0$ and
\[
 Y_j\ge K_{kj}\quad\text{for every retained index }j,\qquad
 h\ge2\pi G_k\ge0.
\]
If $d=1$, then $N_k=1$ and all other local winding numbers vanish.
\end{lemma}
\begin{proof}
Transfer one unit of winding number in either direction between the points indexed by $k,j$. The total degree is unchanged. By \eqref{red7:min} and minimality,
\begin{equation}\label{exchange}
 |Y_k-Y_j|\le\tfrac12(K_{kk}+K_{jj}-2K_{kj})\le K_{kk}-K_{kj}.
\end{equation}
Set $\sigma=\operatorname{sgn}N_k$ and $W=\sigma h/(2\pi)-G_k$.
Indeed, $W(z_j)-W(z_k)=K_{kk}-K_{kj}-\sigma(Y_k-Y_j)\ge0$ by \eqref{exchange}, so $W$ has its smallest retained trace at $z_k$.
Using $W=\sum_j W(z_j)e_j$, \eqref{matrix} and the fact that $N_k$ is a nonzero integer, we obtain
\[
 0\le |N_k|-1=(W,e_k)_\rho
   = c_kW(z_k)+\sum_{j\ne k} C_{kj}\bigl(W(z_j)-W(z_k)\bigr)\le c_kW(z_k).
\]
Hence $W(z_j)\ge0$ and consequently $W\ge0$. Taking the inner product of $W$ with $\sum_j e_j$ gives
\[
 \sigma d-1=\sum_j c_jW(z_j)\ge0 .
\]
Since $d>0$, we have $\sigma=1$. If $d=1$, each summand is zero, so $W=0$.
The winding number assertion follows from linear independence of the $G_i$.
\end{proof}

\subsection{A bound on the magnetic field and strict energy increments}

\begin{lemma}[Magnetic field and energy gap between consecutive degrees]\label{hbound}
Every global minimizer of positive degree $d$ satisfies $h\ge0$ and
\[
 \pi\|h\|_\infty<I_d-I_{d-1}\le I_1.
\]
\end{lemma}
\begin{proof}
Choose $i$ with $Y_i=\max_j Y_j$. Since $h$ is the minimum-norm extension of its traces at the retained points,
truncating from above gives $\|h\|_\infty=2\pi Y_i$.
By Lemma~\ref{exchange:unit}, $Y_i\ge Y_k\ge K_{kk}\ge K_{ii}$.
Subtract one unit of winding number at the point indexed by $i$ and realize the minimum in \eqref{red7:min} for the resulting configuration of degree $d-1$. The energy drops by exactly
\[
 2\pi^2(2Y_i-K_{ii})\ge 2\pi^2Y_i=\pi\|h\|_\infty>0 .
\]
If the new configuration were also a minimizer, the two configurations would be stationary with the same modulus, hence with equal energies by \eqref{virial:charges}. This is impossible.
Thus $I_d-I_{d-1}>\pi\|h\|_\infty$. The last inequality follows from subadditivity.
\end{proof}

We can now drop the assumption of attainment. For arbitrary $d>0$ choose a positive summand $p$ in Corollary~\ref{decomp}. Replacing just this summand by $p-1$ and using subadditivity gives
\[
 I_d-I_{d-1}\ge I_p-I_{p-1}>0 .
\]
Thus all nonzero summands in an energy-preserving decomposition of a positive degree are positive. Otherwise, decreasing the absolute values of a positive and a negative summand by one would preserve the total degree
and strictly decrease the sum of the energies, contrary to subadditivity. At subcritical coupling the difference of the radial stresses will give the sharp uniform lower bound for these increments.

\begin{corollary}\label{onecharge}
For every $\lambda>0$ the infimum $I_1$ is attained. Every degree-one minimizer has exactly one zero with nonzero winding number, and that winding number is one.
\end{corollary}
\begin{proof}
By Corollary~\ref{decomp} and positivity of the summands, degree one cannot split.
Apply Lemma~\ref{exchange:unit} to the minimizer. At this stage additional zeros of winding number zero are still possible.
\end{proof}
\section{Radial profiles and energy per unit degree}\label{sec:radial}

The radial problem interpolates between integer degrees. Varying the trace gives estimates for successive energy increments, while dilation reveals how the energy per unit degree varies with the trace.

\subsection{Existence of radial minimizers}

In this section $s$ denotes the trace $b(0)>0$ in $\mathcal R$. We use the normalization of Section~\ref{sec:intro}, with endpoint values interpreted as one-sided limits.

\begin{proposition}\label{radexist}
For every $\lambda>0$ and $s>0$, the infimum $M_s$ is attained. Every normalized minimizing pair is smooth for $r>0$ and satisfies
\begin{equation}\label{radODE}
 (rf')'=\frac{fb^2}r-\frac{\lambda r}2 f(1-f^2),\qquad
 k=-b'/r,\qquad k'=-f^2 b/r .
\end{equation}
On the positive half-line, $0<f<1$, $0<b<s$, and $k$ decreases strictly to zero.
If $s=d$ is a positive integer, every normalized profile pair defines by \eqref{pair} an admissible configuration of degree $d$. Hence $I_d\le\pi M_d$.
\end{proposition}

\begin{proof}
For locally absolutely continuous profiles on $(0,\infty)$ we first require only finite radial energy and $b(0)=s$. This larger class contains, for instance, $f(r)=\min(r,1)$ and $b(r)=s(1-r^2)_+$. Replacing $f$ by $\min(|f|,1)$ and projecting $b$ onto $[0,s]$ do not increase the energy. By Cauchy--Schwarz,
\begin{equation}\label{btrace}
 |b(r)-s|\le\frac r{\sqrt2}
       \left(\int_0^r b'(\tau)^2\,\frac{\dd\tau}{\tau}\right)^{1/2}.
\end{equation}
The energy bound and truncation give uniform $H^1$ bounds on compact subintervals of $(0,\infty)$. A diagonal subsequence converges locally uniformly and weakly in $H^1_{\loc}$. The limit retains the prescribed trace by \eqref{btrace} and minimizes in the larger class by lower semicontinuity on compact intervals and exhaustion. Arbitrary variations supported in the open half-line give \eqref{radODE} and interior smoothness.

If $f$ or $b$ vanishes at an interior point, its derivative vanishes there as well. Uniqueness of the initial value problem then forces that profile to vanish identically, contradicting finite potential energy or $b(0)=s$. By the first equation, $f$ cannot attain the maximum $1$ in the interior. Since $k$ is strictly decreasing and $\int_0^\infty r k^2\dd r<\infty$, we have $k\downarrow0$, and hence $b$ is strictly decreasing. Near the origin $b\ge s/2$, so the first two kinetic terms give $f(e^t)\in H^1(-\infty,0)$ and thus $f(0)=0$. At infinity $1-f\in H^1(1,\infty)$, so $f(\infty)=1$. Monotonicity of $b$ and $\int_1^\infty f^2 b^2\dd r/r<\infty$ then give $b(\infty)=0$. The two classes therefore have the same minimum, and every normalized minimizer also minimizes in the larger class.

We must also check admissibility in the plane for any normalized pair of integer trace $s=d$. Near zero, $b\ge d/2$, so $f^2/r$ is integrable there. For the potential put $a=d-b$. By \eqref{btrace}, $a=o(r)$. Integrating by parts on $(\epsilon,1)$ gives
\[
 \int_\epsilon^1\frac{a^2}{r^3}\dd r
 \le \frac{a(\epsilon)^2}{2\epsilon^2}
 +\left(\int_\epsilon^1\frac{a^2}{r^3}\dd r\right)^{1/2}
  \left(\int_\epsilon^1\frac{a'^2}{r}\dd r\right)^{1/2}.
\]
Hence $a^2/r^3$ is integrable near the origin. The ordinary gradients of both fields in \eqref{pair} are therefore square integrable on a punctured neighborhood of the origin. A point in the plane has zero $H^1$ capacity, so both fields extend as $H^1_{\loc}$ fields. In particular, the magnetic potential has curl $-b'/r$ with no point mass at the origin. The energy is $\pi\mathcal R(f,b)$, and the winding number on large circles is $d$.
\end{proof}

\subsection{Comparison of positive profiles}

Dilation changes the coefficients of both equations in \eqref{radODE}. To compare profiles before and after dilation, we allow a coefficient $\mu>0$ in the magnetic equation.
Write $\Delta f=f''+f'/r$ and $\mathcal L b=b''-b'/r$.
\begin{proposition}\label{radunique}
Let $(f_i,b_i)$ be positive finite-energy solutions on the positive half-line with the endpoint conditions of \eqref{pair}, traces $s_i>0$ and equations
\[
 \Delta f_i=\left(\frac{b_i^2}{r^2}-\frac{\lambda_i}2(1-f_i^2)\right)f_i,
 \qquad \mathcal L b_i=\mu_i f_i^2 b_i,\qquad \lambda_i,\mu_i>0 .
\]
If $s_1\le s_2$, $\lambda_1\ge\lambda_2$ and $\mu_1\ge\mu_2$, then
\[
 f_1\ge f_2,\qquad b_1\le b_2 .
\]
If any one of the three parameter inequalities is strict, both profile inequalities are strict on the positive half-line.
In particular, taking $\mu_1=\mu_2=1$ gives uniqueness of the positive finite-energy solution of \eqref{radODE} for every real $s>0$. This solution is therefore the normalized minimizer.
\end{proposition}

\begin{proof}
By the interior maximum principle and the endpoint conditions, $0<f_i<1$. Moreover, $k_i=-b_i'/r$ decreases strictly to zero,
and $k_i(0)<\infty$ because $-k_i'=\mu_i f_i^2 b_i/r$ is integrable near the origin.
Thus $0<b_i<s_i$. For $\sigma\ge1$ put
\[
 u(r)=f_1(\sigma r),\quad v(r)=b_1(\sigma r),\quad f=f_2,\quad b=b_2 .
\]
Dilation changes the first pair of coefficients to $\sigma^2\lambda_1,\sigma^2\mu_1$.
We start with $u\ge f$ and $v\le b$ for large $\sigma$ and decrease $\sigma$ to one. To continue both inequalities, it suffices to compare $v$ and $b$ on a fixed interval and $u$ and $f$ at its right endpoint.

\smallskip\noindent\textbf{Exterior comparison.}
Put $z=u-f$ and $w=b-v$. Then
\[
\begin{aligned}
 -\Delta z+\left[\frac{v^2}{r^2}+\frac{\lambda_2}2(u^2+uf+f^2-1)\right]z
 &\ge \frac{f(b+v)}{r^2}w,\\
 -\mathcal L w+\mu_2u^2 w&\ge \mu_2(u+f)b z .
\end{aligned}
\]
The differences between the left- and right-hand sides are $(\sigma^2\lambda_1-\lambda_2)u(1-u^2)/2$ and $(\sigma^2\mu_1-\mu_2)u^2v$, respectively.
As $r\to\infty$, the functions $u,f$ tend to one and $v,b$ to zero, uniformly for $\sigma\ge1$.
Fix $R$ so large that for $r\ge R$ the zeroth-order coefficient on the left of each inequality strictly exceeds the nonnegative coefficient on the right.
It follows that $z(R),w(R)\ge0$ imply $z,w\ge0$ on $[R,\infty)$. Otherwise the smaller of their two minima is negative and attained at an interior point, since both differences tend to zero. At that point the strict coefficient inequality contradicts the corresponding differential inequality.

\smallskip\noindent\textbf{The magnetic comparison suffices in the interior.}
Suppose $v\le b$ on $(0,R]$ and $u(R)\ge f(R)$. On any connected component where $u<f$ we have
\[
 \big[r(u'f-uf')\big]'
 =ruf\left[\frac{v^2-b^2}{r^2}
 -\frac{\sigma^2\lambda_1}2(1-u^2)+\frac{\lambda_2}2(1-f^2)\right]<0 .
\]
At a positive left endpoint $r(u'f-uf')$ is nonpositive. If the component reaches zero, $\int_0^1 r(u'^2+f'^2)\dd r<\infty$ gives a sequence tending to zero along which $ru'$ and $rf'$ both vanish in the limit.
Thus $rf^2(u/f)'=r(u'f-uf')<0$ throughout the component, which prevents $u/f$ from returning to one at its right endpoint.

\smallskip\noindent\textbf{Choice of dilation.}
For large $\sigma$ we have $u(R)>f(R)$. Choose $K$ so that $b_1(K)<b(R)$.
For $r\le R$, if $\sigma r\ge K$ then $v<b$. If $\sigma r\le K$, then
\[
 s_1-v(r)\ge\frac{r^2}2\sigma^2 k_1(K),\qquad
 s_2-b(r)\le\frac{r^2}2 k_2(0).
\]
Since $s_1\le s_2$ and $k_1(K)>0$, the same comparison $v\le b$ holds in the second region for large $\sigma$. The interior argument gives $u\ge f$ up to $R$, and the exterior comparison gives both inequalities beyond $R$.

Let $\sigma_*$ be the infimum of those $\sigma\ge1$ for which both comparisons hold on the positive half-line. They still hold at $\sigma_*$ by continuity. If $\sigma_*>1$, the two differential inequalities in the exterior argument are strict for all $r>0$. Thus $u>f$ and $v<b$ at every interior point.
The only possible obstruction to decreasing $\sigma$ is contact at zero when $s_1=s_2$. In that case $\sigma_*^2\mu_1>\mu_2$ and $b(0)=v(0)>0$, so near zero
\[
 (w'/r)'=(\mu_2 f^2 b-\sigma_*^2\mu_1 u^2 v)/r<0 .
\]
As $w(0)=0$ and $w>0$, this gives $\lim_{r\downarrow0}w'(r)/r>0$.
Thus $w/r^2$ extends to the origin with value $(\sigma_*^2 k_1(0)-k_2(0))/2>0$,
and this extension is continuous in $(r,\sigma)$.
If $s_1<s_2$, we already have $w(0)>0$.
Compactness of $[0,R]$ now allows us to decrease $\sigma$ slightly while preserving $v\le b$ on $(0,R]$ and $u(R)>f(R)$. The two comparison arguments then preserve both inequalities on the entire half-line, contradicting the definition of $\sigma_*$. Hence $\sigma_*=1$.

Finally, at $\sigma=1$, the second differential inequality and the strong minimum principle imply either $w>0$ or $w\equiv0$.
In the latter case the magnetic equations and $u,f\to1$ give first $\mu_1=\mu_2$ and then $u=f$, so all three parameters coincide.
If $w>0$, the first inequality excludes an interior zero of $z$. When all parameters coincide, interchanging the solutions proves uniqueness.
\end{proof}

\subsection{Sign comparison and differentiation with respect to the trace}

For radial profiles the following lemma compares the radial and angular parts of the kinetic energy. The case $\alpha=1$ is due to Gustafson and Sigal \cite[Proposition~1]{GS}. We allow a measurable weight $\alpha$ because in Section~\ref{sec:sub} it will be determined by the geometry of the sublevel sets of $|u|$.

\begin{lemma}\label{signlemma}
Let $\alpha$ be measurable, positive almost everywhere and bounded above. Let $f,b,p,k$ be locally absolutely continuous on $(0,\infty)$ with $f,b>0$. Suppose that $p=rf'/\alpha$ and $k=-b'/r$ almost everywhere and that
\begin{equation}\label{eq}
 p'=\frac{\alpha f b^2}{r}-\frac{\lambda r}{2}f(1-f^2),
 \qquad k'=-\frac{\alpha f^2 b}{r}.
\end{equation}
Suppose that as $r\downarrow0$ we have $fb\to0$, while as $r\to\infty$ we have $k\to0$ and $f\to1$. If along some sequence $r_j\downarrow0$ we have $p(r_j)\to0$, then
\[
 p>fb\quad(0<\lambda<1),\qquad
 p=fb\quad(\lambda=1),\qquad
 p<fb\quad(\lambda>1).
\]
When $0<\lambda<1$ it suffices to have a sequence $r_j\downarrow0$ with $p(r_j)\ge0$.
\end{lemma}

\begin{proof}
Put $W=p-fb$, $H=k-\lambda(1-f^2)/2$ and
\[
 I(r)=\exp\left(\int_1^r \alpha(t)b(t)\,\frac{\dd t}{t}\right).
\]
The equations give
\begin{equation}\label{sign}
 (IW)'=IrfH,\qquad
 H'=\frac{\alpha f}{r}\big[\lambda W+(\lambda-1)fb\big].
\end{equation}
Choose $\sigma=1$ for $\lambda<1$ and $\sigma=-1$ for $\lambda>1$. At $\lambda=1$ use both signs. On any component of $\{\sigma W<0\}$ the second equation makes $\sigma H$ strictly decreasing. At a positive left endpoint $\sigma IW$ vanishes. If the component reaches zero, then $I\le1$ near zero and $fb\to0$, so $\sigma I(r_j)W(r_j)\to0$ under the sequence hypothesis. Under the weaker hypothesis for $\lambda<1$ we still have $\liminf_{j\to\infty}I(r_j)W(r_j)\ge0$.

If $\sigma H$ were nonnegative at some point of the component, $\sigma IW$ would increase strictly from the left endpoint up to that point, contradicting its negativity. Hence $\sigma H<0$, so $\sigma IW$ decreases strictly on the component. The component must then extend to infinity, where the negative and strictly decreasing function $\sigma H$ cannot tend to zero. Thus $\sigma W\ge0$.

If $\lambda\ne1$ and $\sigma W$ has an interior zero, the continuity of the right-hand side of the first identity in \eqref{sign} forces $H$ to vanish there. By the second identity $\sigma H$ decreases strictly near this point, making $\sigma IW$ negative immediately to its right, a contradiction. When $\lambda=1$ the two choices of sign give $W=0$ and then $H=0$.
\end{proof}

\begin{proof}[Proof of the radial energy assertions in Theorem~\ref{order}]
For the normalized minimizer of trace $s$ take $\alpha=1$ and $p=rf_s'$. Since $\int_0^1p^2\dd r/r<\infty$, the sequence hypothesis of Lemma~\ref{signlemma} holds.
For $\sigma>1$ the dilated pair $(f_s(\sigma r),b_s(\sigma r))$ has coefficients
$\sigma^2\lambda$ and $\sigma^2$. By Proposition~\ref{radunique},
$f_s(\sigma r)>f_s(r)$, so $f_s'\ge0$.
In fact $f_s'>0$. If $f_s'(r_0)=0$, then $f_s''(r_0)=0$,
whereas the equation gives $f_s'''(r_0)=f_s(r_0)(b_s^2/r^2)'(r_0)<0$, contradicting $f_s'\ge0$.

Denote the radial and angular kinetic energies and the magnetic and potential energies in $\mathcal R(f_s,b_s)$ by $G_s,T_s,B_s,V_s$, respectively. We first check that these four quantities depend continuously on $s$. Substituting $b=\sqrt t\,\tilde b$ fixes the trace of $\tilde b$ at $1$ and expresses $M_{\sqrt t}$ as an infimum of affine functions of $t$. Concavity of this infimum gives continuity of $M_s$ for $s>0$.

If $s_j\to s$, Proposition~\ref{radexist} gives local uniform and weak $H^1_{\loc}$ compactness of $(f_{s_j},b_{s_j})$. Every limit has trace $s$ in the larger class. Lower semicontinuity and continuity of the minimum show that this pair minimizes. By Propositions~\ref{radexist} and~\ref{radunique} it is $(f_s,b_s)$. Each term is nonnegative and lower semicontinuous, so convergence of the sum implies convergence term by term.

To differentiate the minimum we need only vary $b_s$. Keeping $f_s$ fixed and taking $(t/s)b_s$ as a trial function at trace $t$, then interchanging $s,t$, gives
\[
 \frac{t^2-s^2}{t^2}(T_t+B_t)\le M_t-M_s
 \le \frac{t^2-s^2}{s^2}(T_s+B_s).
\]
The two bounds have the same derivative at $t=s$. To express it in terms of the central field, write $k_s=-b_s'/r$ and integrate $-(b_s k_s)'=f_s^2 b_s^2/r+rk_s^2$ over the half-line. Since $k_s(0)$ is finite, this gives $T_s+B_s=s k_s(0)$ and hence
\begin{equation}\label{rad:traceprime}
 \frac{\dd M_s}{\dd s}=\frac2s(T_s+B_s)=2k_s(0).
\end{equation}
To compute the derivative of the energy per unit degree, we also vary the length scale. The profiles $f_s(r/\sigma),b_s(r/\sigma)$ have energy
$G_s+T_s+\sigma^{-2}B_s+\sigma^2 V_s$. Its minimum occurs at $\sigma=1$, so $B_s=V_s$. Hence
\[
 \frac{\dd}{\dd s}\left(\frac{M_s}{s}\right)
  =\frac{T_s-G_s}{s^2}
  =\frac{1}{s^2}\int_0^\infty
       \big[(f_s b_s)^2-(rf_s')^2\big]\frac{\dd r}{r}.
\]
This derivative is continuous. By Lemma~\ref{signlemma} and $f_s'\ge0$, it is strictly negative in the subcritical case and strictly positive in the supercritical case. For $\lambda=1$ the same lemma gives $rf_s'=f_sb_s$ and $k=(1-f_s^2)/2$. The radial energy density then equals $-[b_s(1-f_s^2)]'$, so $M_s=s$.
\end{proof}

\subsection{The central magnetic field and asymptotics at small and large trace}\label{sec:sharp}
Write $\kappa=\sqrt{\lambda}$. By \eqref{rad:traceprime}, comparing $\partial_s M_s$ with $\kappa$ amounts to comparing the central magnetic field with $\kappa/2$.

\begin{proposition}\label{rad:surface}
For $s>0$ we have
\begin{equation}\label{rad:slope}
\begin{array}{lll}
 \kappa<\partial_s M_s<M_s/s<1 &\text{if}& 0<\lambda<1,\\
 1<M_s/s<\partial_s M_s<\kappa &\text{if}& \lambda>1 .
\end{array}
\end{equation}
Set $a=\min(1,\kappa)$ and $c=\max(1,\kappa)$. For every $s>0$,
\begin{equation}\label{rad:sqrt}
 \frac{a s}{4(\sqrt s+a)}\,|1-\kappa|
 \ \le\ |M_s-\kappa s|\
 \le \frac{\sqrt{c^2+4cs}-c}{2}\,|1-\kappa| .
\end{equation}
In particular, as $s\to\infty$, both $M_s/s$ and $\partial_s M_s$ differ by at most $O_\lambda(s^{-1/2})$ from $\kappa$.
As $s\downarrow0$,
\begin{equation}\label{rad:smalltrace}
 M_s=s+s^2\log\kappa+o_\lambda(s^2).
\end{equation}
\end{proposition}

\begin{proof}
We first compare the central field to $\kappa/2$ by integrating the difference of the radial and angular stresses. Write $f=f_s$, $b=b_s$, $k=-b'/r$, $p=rf'$ and $Q=(1-f^2)/2$. By \eqref{radODE},
\[
 (f^2b^2-p^2)'=r^2(k^2-\lambda Q^2)' .
\]
Put $\psi=(f^2b^2-p^2)/r^2$. At the origin $p$ tends to zero along a sequence and $k^2-\lambda Q^2$ extends continuously.
Integration by parts therefore gives
\[
 \psi(r)=k^2(r)-\lambda Q^2(r)
 -\frac{2}{r^2}\int_0^r t(k^2-\lambda Q^2)\dd t\longrightarrow0 .
\]
The same formula gives $\psi\to0$ at infinity, since $k,Q\to0$ and $\int_0^\infty t(k^2+\lambda Q^2)\dd t<\infty$. Thus the radial stress difference satisfies
\begin{equation}\label{rad:stress}
 (\psi+\lambda Q^2-k^2)'=-2\psi/r,\qquad
 \frac{\lambda}{4}-k(0)^2=2\int_0^\infty\psi\,\frac{\dd r}{r}.
\end{equation}
By Lemma~\ref{signlemma} the last integral has the sign of $\lambda-1$.
Combining this with \eqref{rad:traceprime} and the strict sign of the derivative of $M_s/s$ gives the inequalities involving $\partial_s M_s$ in \eqref{rad:slope}.
To compare $M_s/s$ with $1$, recall that $M_s(1)=s$. Evaluating the two energies at the minimizing profile for the larger coupling gives strict increase in $\lambda$, since the integral of $r(1-f^2)^2$ is positive.

\smallskip\noindent\textbf{Magnetic flux and kinetic energy.}
We next estimate the difference $M_s-\kappa s$. The relevant part of the flux is the portion weighted by $f^2$. Write
\[
 D=\int_0^\infty\left(rf'^2+\frac{f^2b^2}{r}\right)\dd r,\qquad
 L=\int_0^\infty rkf^2\dd r=\int_0^\infty b(f^2)'\dd r\le D .
\]
The inequality follows from $2bff'\le rf'^2+f^2b^2/r$. Since $\int_0^\infty rk\dd r=s$, completing the square gives
\begin{equation}\label{rad:layers}
 M_s-\kappa s=D-\kappa L+\int_0^\infty r(k-\kappa Q)^2\dd r .
\end{equation}
Using $-rk'=f^2b$ and integrating by parts gives
\begin{equation}\label{rad:mag}
 B_s=-\int_0^\infty r^2kk'\dd r
 =\int_0^\infty b(r) f(r)^2 rk(r)\dd r,\qquad
 \frac{L^2}{2}\le B_s\le\frac{s^2}{2}.
\end{equation}
Here $rk(r)\to0$ at both endpoints by monotonicity of $k$ and the bound $\int_0^\infty rk^2\dd r<\infty$.
The upper bound follows by integrating $b(-b')$ and using $f\le1$. For the lower bound, insert
$b(r)=\int_r^\infty tk(t)\dd t\ge\int_r^\infty f(t)^2tk(t)\dd t$
in the preceding expression for $B_s$. The resulting integral over $0<r<t$ equals $L^2/2$ by symmetry. Since $B_s=V_s$, we obtain
\[
 L^2+L\le 2B_s+D=M_s.
\]

Let $D_{\rm c},L_{\rm c}$ denote $D,L$ evaluated on the critical profile with the same trace $s$. The identity $rf'=fb$ at critical coupling gives $D_{\rm c}=L_{\rm c}$ and hence $D_{\rm c}^2+D_{\rm c}\le s$.
Evaluating the critical profiles at $\sqrt\kappa\,r$ leaves the kinetic energy unchanged and multiplies both the magnetic and the potential energies by $\kappa$. Thus
\begin{equation}\label{rad:criticaltest}
 M_s\le\kappa s+(1-\kappa)D_{\rm c} .
\end{equation}
For $\kappa\ne1$ set $X=(M_s-\kappa s)/(1-\kappa)>0$.
When $\kappa<1$ we have $X\le D_{\rm c}$. When $\kappa>1$, \eqref{rad:layers} and $D\ge L$ give
$X\le L$ and hence $X^2+X\le M_s=\kappa s-(\kappa-1)X$.
In both cases $X^2+cX\le cs$, which proves the upper bound in \eqref{rad:sqrt}.

\smallskip\noindent\textbf{A lower bound from the transition region.}
First suppose $0<\kappa\le1$. We choose the radius so that the remaining flux $b(R)$ is at least $\kappa R/2$. Take $R=2s/(\sqrt s+\kappa)$ and let $x=f(R)^2$.
By $B_s\le M_s/2\le s/2$ and \eqref{btrace},
$b(R)\ge s-R\sqrt s/2=\kappa R/2$.
Since $2\kappa Q\le1$,
\[
 (k-\kappa Q)^2+\frac12 kf^2
 \ge \frac{f^2}{2}\big[(k-\kappa Q)^2+k\big]\ge\frac{\kappa^2f^2Q^2}{2}.
\]
Use $D\ge(D+L)/2$. On $(0,R)$ apply the arithmetic--geometric mean inequality to the two terms of $D/2$. On $(R,\infty)$ combine the radial term of $D/2$ with the preceding bound, using $L=\int_0^\infty rkf^2\dd r$. This gives
\[
\begin{aligned}
 D+\int_0^\infty r(k-\kappa Q)^2\dd r
 &\ge \frac12\int_0^R b(f^2)'\dd r+\kappa R\int_R^\infty f'fQ\dd r\\
 &\ge \frac{b(R)x}{2}+\frac{\kappa R}{8}(1-x)^2
 \ge\frac{\kappa R}{8}.
\end{aligned}
\]
When $\kappa<1$, \eqref{rad:layers} and $D\ge L$ show that $X$ is at least the left-hand side.
When $\kappa=1$ the left-hand side equals $D_{\rm c}$, while for $\kappa>1$ we have $X\ge D_{\rm c}$ by \eqref{rad:criticaltest}.
This proves the lower bound in \eqref{rad:sqrt}. By \eqref{rad:slope},
$|\partial_s M_s-\kappa|\le |M_s/s-\kappa|$, which gives both limits at large trace.

\smallskip\noindent\textbf{Varying the coupling at fixed trace.}
For the expansion at small trace we compare with the critical profile by dilating the modulus alone. Let $(f_i,b_i)$ minimize the radial energy at $\lambda_i$ with the same trace $s$,
where $0<\lambda_1<\lambda_2$. Put $\sigma=\sqrt{\lambda_2/\lambda_1}$.
Use $(f_1(\sigma r),b_1(r))$ at $\lambda_2$ and $(f_2(r/\sigma),b_2(r))$ at $\lambda_1$.
The Dirichlet integral of the modulus is invariant under dilation, the magnetic term is unchanged, and $\lambda_2/\sigma^2=\lambda_1$ compensates for the change in the potential term.
Thus the two trials, in reverse order, give
\[
 \int_0^\infty b_2^2(r)\big[f_2^2(r)-f_2^2(r/\sigma)\big]\frac{\dd r}r
 \le M_s(\lambda_2)-M_s(\lambda_1)
 \le\int_0^\infty f_1^2(r)\big[b_1^2(r/\sigma)-b_1^2(r)\big]\frac{\dd r}r .
\]
Both integrands are nonnegative. We claim that for $0<\delta<1$,
\begin{equation}\label{rad:dilate}
\begin{aligned}
 b_2(\delta)^2 f_2(\delta/\sigma)^2\log\sigma
 &\le M_s(\lambda_2)-M_s(\lambda_1)\\
 &\le s^2\log\sigma-(1-\sigma^{-2})\left(\frac{s^2}2-B_s(\lambda_1)\right).
\end{aligned}
\end{equation}
For the lower bound restrict the left integral to $r<\delta$, use $b_2(r)\ge b_2(\delta)$ and note that
\[
 \int_0^\delta [f_2^2(r)-f_2^2(r/\sigma)]\frac{\dd r}r
 =\int_{\delta/\sigma}^\delta f_2^2(r)\frac{\dd r}r .
\]
For the upper bound put $k_1=-b_1'/r$. Since $b_1 k_1$ decreases,
\[
 \mathcal D(r):=b_1^2(r/\sigma)-b_1^2(r)
 =2\int_{r/\sigma}^r t b_1(t)k_1(t)\dd t
 \ge (1-\sigma^{-2})r^2 b_1(r)k_1(r).
\]
Interchanging the integrals gives $\int_0^\infty\mathcal D(r)\dd r/r=s^2\log\sigma$.
To estimate the part to be subtracted, use \eqref{rad:mag} to obtain
\[
 \int_0^\infty (1-f_1^2)\mathcal D\,\frac{\dd r}r
 \ge(1-\sigma^{-2})\int_0^\infty(1-f_1^2)b_1(-b_1')\dd r
 =(1-\sigma^{-2})\left(\frac{s^2}2-B_s(\lambda_1)\right).
\]
This proves \eqref{rad:dilate}.

By \eqref{btrace} and \eqref{rad:mag}, $b_2(\delta)\ge (1-\delta/2)s$.
Also $f_2(\delta/\sigma)\to1$ as $s\downarrow0$, by monotonicity in $r$ and
$V_s(\lambda_2)\le M_s(\lambda_2)=O_{\lambda_2}(s)$.
Divide \eqref{rad:dilate} by $s^2$, let $s\downarrow0$ and then $\delta\downarrow0$.
The quotient tends to $\log\sigma$. Taking one coupling equal to one proves \eqref{rad:smalltrace}.
\end{proof}

\subsection{Recovery of the phase from the modulus and the magnetic field}

To use the preceding results in the plane, it will suffice to prove radial symmetry of two gauge invariants. Maxwell's equation then determines the phase up to gauge.
\begin{lemma}\label{recover}
Suppose that the modulus and the magnetic field of a minimizer of positive degree $d$ are radial about the same point. Then $I_d=\pi M_d$, and the minimizer has the form \eqref{orbit}.
\end{lemma}

\begin{proof}
Translate the center to the origin. A zero away from the origin would give a whole circle of zeros, contrary to Lemma~\ref{zeros}. Since $d>0$, the origin must therefore be the unique zero. Put $f(r)=|u(x)|$ and $b(r)=d-\int_0^r t h(t)\dd t$. Set
\[
 A_0(x)=\frac{d-b(r)}{r}e_\theta
       =(-x_2,x_1)\int_0^1 t h(tx)\dd t .
\]
The second expression follows by integrating $-b'=rh$. It is smooth on the plane and has curl $h$. Since $A-A_0$ is curl-free and the plane is simply connected, the Poincar\'e lemma gives a real function $\chi_0\in H^2_{\loc}(\R^2)$ such that $A=A_0+\nabla\chi_0$. Set $u_0=e^{-\ii\chi_0}u$. The local equations in this gauge imply that $(u_0,A_0)$ is smooth.

On the punctured plane set $\zeta=u_0/f$, so that $|\zeta|=1$. Although a global real lift of the phase need not exist, the real vector field $\im(\bar\zeta\nabla\zeta)$ is globally defined there. By \eqref{pde},
\[
 \im(\bar\zeta\nabla\zeta)-A_0=\frac{j}{f^2}
      =-\frac{h'(r)}{f(r)^2}e_\theta .
\]
Thus $\im(\bar\zeta\nabla\zeta)$ is tangential to circles and its tangential component depends only on $r$. The winding number on large circles is $d$, and there are no zeros away from the origin. Hence the circulation on every concentric circle is $2\pi d$. It follows that
\[
 \im(\bar\zeta\nabla\zeta)=\frac d r e_\theta,\qquad
 \nabla\big(\zeta e^{-\ii d\theta}\big)=0.
\]
The quotient is therefore a constant phase, which can be absorbed into $\chi_0$. By Lemma~\ref{hbound} and the total flux formula, $b$ decreases from $d$ to zero. Consequently
\[
 \pi M_d\le\pi\mathcal R(f,b)=I_d\le\pi M_d .
\]
Proposition~\ref{radunique} identifies the profile. The unique zero fixes the center, and any two gauges in \eqref{orbit} have the same gradient and differ by a multiple of $2\pi$.
\end{proof}

\section{Minimizers of arbitrary degree at subcritical coupling}\label{sec:sub}

Fix $0<\lambda<1$. The strict decrease of $M_s/s$ rules out splitting among radial profiles. To use it for unrestricted minimizing sequences, it suffices to prove $I_d=\pi M_d$ in every positive degree in which the infimum is attained. Corollary~\ref{decomp} will then give attainment in all degrees.

\subsection{Sublevel sets of the modulus and a one-dimensional energy bound}

Let $(u,A)$ be a minimizer of degree $d>0$ in a smooth gauge and write $\rho=|u|$. By Section~\ref{sec:prelim}, $\rho^2$ is real analytic, $\rho<1$, and $\rho$ tends uniformly to $1$ at infinity. To each sublevel set we associate a disk of the same area carrying the same total flux. More precisely, for $0<t<1$ define
\[
 \begin{gathered}
 \Omega_t=\{\rho<t\},\qquad S(t)=|\Omega_t|=\pi r(t)^2,\\
 f(r(t))=t,\qquad b(r(t))=d-\frac{1}{2\pi}\int_{\Omega_t}h\dd x .
 \end{gathered}
\]
Since the degree is nonzero, $\rho$ vanishes somewhere and takes every value in $(0,1)$. Both the zero set and the critical set of the nonconstant real analytic function $\rho^2$ have area zero. Hence coarea gives local absolute continuity of $S$ and of the flux as functions of $t$. Almost every $t$ is regular by Sard's theorem, and at almost every such value
\[
 S'(t)=\int_{\partial\Omega_t}\frac{\dd s}{|\nabla\rho|}>0,
 \qquad I(t)=\int_{\partial\Omega_t}|\nabla\rho|\dd s .
\]
As $t$ increases from $0$ to $1$, the radius $r(t)$ increases strictly from zero to infinity, with $r'(t)>0$ almost everywhere. The inverse function theorem for absolutely continuous monotone functions gives local absolute continuity of $f$. Thus both changes of variable preserve null sets. Composing the flux with the monotone locally absolutely continuous inverse $f$ gives local absolute continuity of $b$ as well.

The loss in passing from a sublevel set to a disk is measured by a single function $\alpha$. Indeed, Cauchy--Schwarz and the planar isoperimetric inequality give
\[
 I(t)S'(t)\ge P(\Omega_t)^2\ge4\pi S(t),
 \qquad
 \alpha(r):=\frac{2\pi r f'(r)}{I(f(r))}\in(0,1]\quad\text{a.e.},
\]
where $P$ denotes perimeter and we used $S'(f(r))f'(r)=2\pi r$.

On $\{\rho>0\}$ let $v=\im(\bar u\nabla u)/\rho^2-A$. For a regular value $t$, choose a sufficiently large disk $B$ containing $\overline{\Omega_t}$. Applying Stokes' theorem to the closed phase differential on $B\setminus\overline{\Omega_t}$ shows that the winding numbers along the oriented boundary components of $\Omega_t$ sum to $d$. This requires no isolation hypothesis on the zeros. Thus for $r=r(t)$,
\[
 \int_{\partial\Omega_t}v\cdot\tau\dd s=2\pi b(r),\qquad
 \int_{\partial\Omega_t}\frac{|v|^2}{|\nabla\rho|}\dd s
 \ge\frac{4\pi^2 b(r)^2}{I(t)} .
\]
Differentiation of the magnetic flux and another application of Cauchy--Schwarz give
\[
 \int_{\partial\Omega_t}\frac{h^2}{|\nabla\rho|}\dd s
 \ge \frac{1}{S'(t)}
    \left(\int_{\partial\Omega_t}\frac{h}{|\nabla\rho|}\dd s\right)^2
 =\frac{(2\pi b'(r)/f'(r))^2}{S'(t)} .
\]
Inserting $|D_Au|^2=|\nabla\rho|^2+\rho^2|v|^2$ into the coarea formula and changing variables by $t=f(r)$ yields
\begin{equation}\label{bound}
 \frac{\E(u,A)}{\pi}\ge\F(f,b,\alpha):=
 \int_0^\infty\left[\frac{rf'^2}{\alpha}
 +\frac{\alpha f^2b^2}{r}+\frac{b'^2}{r}
 +\frac{\lambda r}{4}(1-f^2)^2\right]\dd r .
\end{equation}
Here $f(0)=0$, $b(0)=d$ and $f(\infty)=1$. The trace of $b$ follows from
$\int_{\Omega_t}|h|\dd x\le\sqrt{S(t)}\|h\|_2$. We need no prescribed limit of $b$ at infinity. The reciprocal weights $\alpha^{-1}$ and $\alpha$ have competing effects on the two kinetic terms. We therefore minimize also over $\alpha$ and show that at subcritical coupling the minimum forces $\alpha=1$.

\begin{proposition}\label{relaxed}
Suppose that $f,b$ are locally absolutely continuous on $(0,\infty)$ with $f(0)=0$ and $b(0)=d$,
and that $\alpha$ is measurable with $0<\alpha\le1$ almost everywhere. Then $\F(f,b,\alpha)\ge M_d$.
In the equality case $\alpha=1$ almost everywhere and $(|f|,b)$ is the normalized minimizing pair.
\end{proposition}

\begin{proof}
For $0\le\delta<1$ impose the additional constraint $\alpha\ge\delta$ on the class in the statement and denote the resulting infimum by $m_\delta$.
Replacing $f$ by $\min(|f|,1)$ and projecting $b$ onto $[0,d]$ cannot increase the energy. We first characterize minimizers, allowing $\delta=0$. We then prove attainment for $\delta>0$ and pass to the limit in the infima.

\paragraph{Every minimizing triple satisfies $\alpha=1$.}
Suppose a truncated triple attains $m_\delta$. It also minimizes in the untruncated class. Compactly supported variations of $b$ give the second equation in \eqref{eq},
where $k=-b'/r$ is locally absolutely continuous.
For $f$ there is a difficulty when $\delta=0$. Since $1/\alpha$ need not be locally integrable, even a smooth test function may have infinite weighted energy. We therefore prescribe the derivative of the variation.
On any compact interval $[a,c]\subset(0,\infty)$ let
\[
 g=\alpha f b^2/r-\lambda r f(1-f^2)/2,\qquad
 G(r)=\int_a^r g(t)\dd t,\qquad
 \eta(r)=\int_a^r\frac{\alpha(t)}t\xi(t)\dd t ,
\]
where $\xi$ is any bounded measurable function satisfying $\int_a^c \xi\alpha\dd r/r=0$.
Extending $\eta$ by zero gives $\int_0^\infty(r\eta'^2/\alpha)\dd r<\infty$, so $\eta$ is an admissible variation.
The first variation and integration by parts give
\[
 0=\int_a^c\left(\frac{rf'}{\alpha}\eta'+g\eta\right)\dd r
   =\int_a^c\left(\frac{rf'}{\alpha}-G\right)\xi\,\frac{\alpha}{r}\dd r .
\]
Since $rf'/\alpha$ is square integrable with respect to $\alpha\dd r/r$ on this interval, we conclude that $rf'/\alpha-G$ is constant almost everywhere.
Thus $p=rf'/\alpha$ has a locally absolutely continuous representative satisfying the first equation in \eqref{eq}.

If $f$ vanishes at an interior point, then $f'=\alpha p/r$, $f\ge0$ and continuity of $p$
force $p=0$ there. Local uniqueness for the initial value problem gives $f\equiv0$, contradicting finite potential energy.
Indeed, on each compact subinterval the right-hand side of the first-order system is locally Lipschitz in the unknowns, uniformly in the independent variable.
Applying the same argument to $b,k$ and using $b(0)=d$ gives $b>0$.
Consequently $k$ is strictly decreasing and $\int_0^\infty rk^2\dd r<\infty$ implies $k\downarrow0$.
Also $1-f\in H^1(1,\infty)$, so $f(\infty)=1$.
As $f(0)=0$ and $f>0$, there is a sequence $r_j\downarrow0$ with $p(r_j)\ge0$.
Lemma~\ref{signlemma} gives $p>fb$.

The sign of $p-fb$ now determines which way to vary the weight. On $[a,c]$ replace $\alpha$ by $\alpha_t=\alpha+t(1-\alpha)$ with $0<t<1$. The difference quotient of the first integrand is $-(1-\alpha)(\alpha/\alpha_t)p^2/r$. Since $\alpha/\alpha_t\le1$ and $p$ is locally bounded, minimality and dominated convergence give
\[
 0\le\int_a^c(1-\alpha)(f^2b^2-p^2)\,\frac{\dd r}{r}\le0 .
\]
Since $p>fb$, the integrand forces $\alpha=1$ almost everywhere. Taking $\alpha=1$ in the trial class gives $m_\delta\le M_d$, and the larger class in Proposition~\ref{radexist} gives the reverse inequality for this minimizing triple. Thus $m_\delta=M_d$
and the truncated profiles are normalized. On the positive half-line they satisfy $0<f<1$ and $0<b<d$,
so truncation could only have changed the sign of the original $f$.

\paragraph{Comparison of the infima.}
When $\delta>0$, truncated minimizing sequences have uniform $H^1$ bounds on each compact subinterval.
Pass to a subsequence along which the profiles converge locally uniformly and weakly in $H^1_{\loc}$, and the coefficients converge in the weak star topology of $L^\infty$.
By \eqref{btrace} the limit still satisfies $b(0)=d$. On any compact subinterval $J$, the identity
\[
 \int_J\frac{rf'^2}{\alpha}\dd r
 =\sup_{z\in L^\infty(J)}\int_J r(2zf'-\alpha z^2)\dd r
\]
gives lower semicontinuity of the first term. The integral of the second term over $J$ converges. Exhaustion by compact intervals thus bounds the limiting energy from above by $m_\delta$.
Since near the origin $b\ge d/2$ and $\alpha\ge\delta$, we have $f(e^t)\in H^1(-\infty,0)$,
hence $f(0)=0$. We have obtained a minimizer, so the preceding argument gives $m_\delta=M_d$.

To pass to $\delta=0$, the only difficulty is that $f^2 b^2/r$ may fail to be integrable without its weight. We modify a given finite-energy triple at the two ends of the half-line before increasing $\alpha$. Truncate as above and choose $0<\eta<1<R$. On $(0,\eta)$ replace $f$ by $f(\eta)r/\eta$ and set $\alpha=1$, leaving $b$ unchanged. This costs at most $C_d f(\eta)^2+C_\lambda\eta^2$ in energy. On $[R,R+1]$ replace $b$ by $b(R)(R+1-r)$ and put $b=0$ to the right of the interval, at an energy cost of at most $C_d/R$.

Now replace $\alpha$ by $\max(\alpha,\delta)$. The first term does not increase, and the second increases by at most
\[
 \delta\int_0^{R+1} f^2 b^2\,\frac{\dd r}{r}.
\]
For fixed $\eta,R$ this integral is finite. Apply the preceding lower bound, then let $\delta\downarrow0$ followed by $\eta\downarrow0$ and $R\to\infty$, using $f(0)=0$.
This proves $m_0=M_d$. The first step already gives the equality case.
\end{proof}

\subsection{Attainment and the equality case}

Whenever $I_d$ is attained for $d>0$, \eqref{bound} and Proposition~\ref{relaxed} give $I_d\ge\pi M_d$, and the radial competitor gives equality. To rule out splitting, recall that $M_s/s$ is strictly decreasing by Section~\ref{sec:radial}. Thus for $s,t>0$,
\[
 M_{s+t}
 =s\frac{M_{s+t}}{s+t}+t\frac{M_{s+t}}{s+t}
 <M_s+M_t .
\]
By \eqref{rad:traceprime}, $M_s$ is strictly increasing. Thus if the decomposition of Corollary~\ref{decomp} has at least two summands, then
\[
 I_d=\pi\sum_j M_{|n_j|}>\pi M_{\sum_j |n_j|}\ge\pi M_d ,
\]
in contradiction with the radial upper bound. Hence the infimum is attained for every positive degree and $I_d=\pi M_d$.

\paragraph{The sublevel disks are concentric.}
By \eqref{bound} and Proposition~\ref{relaxed}, the triple associated with any minimizer satisfies
\[
 M_d=\E(u,A)/\pi=\F(f,b,\alpha),\qquad
 \alpha=1\quad\text{a.e.}.
\]
For almost every $r>0$, therefore, $t=f(r)$ is a regular value and
\[
 1=\alpha(r)=\frac{4\pi S(t)}{I(t)S'(t)} .
\]
Thus both inequalities in $4\pi S\le P(\Omega_t)^2\le I S'$ are equalities. The first shows that $\Omega_t$ agrees with a disk up to a null set. At a regular level every neighborhood of every boundary point meets both sides in sets of positive area, so $\Omega_t$ is exactly that open disk. The second equality shows that $|\nabla\rho|$ is constant on the boundary circle.

The disks are nested, but their centers could still move. To use the constancy of $|\nabla\rho|$ along each regular circle, consider the barycenter
\[
 c(r)=\frac1{\pi r^2}\int_{\Omega_{f(r)}}x\dd x .
\]
At the radii just considered, this is the center of the disk. The sublevel sets are uniformly bounded for radii in compact subintervals.
The coarea formula and monotone absolute continuity of $f$ therefore imply that $c$ is locally absolutely continuous. For almost every $r$,
\[
 \begin{aligned}
 (\pi r^2c(r))'
 &=f'(r)\int_{\partial\Omega_{f(r)}}\frac{x}{|\nabla\rho|}\dd s\\
 &=f'(r)S'(f(r))c(r)=2\pi r c(r).
 \end{aligned}
\]
Hence $c'=0$ almost everywhere and $c$ is constant. Translate the common center to the origin. For $x\ne0$, take radii with the disk property on either side of $|x|$ and let them approach $|x|$. Nesting implies $\rho(x)=f(|x|)$. The same identity holds at the origin by continuity.

\paragraph{Radial symmetry of the magnetic field.}
The difference in \eqref{bound} is the integral of the nonnegative remainders in the two applications of Cauchy--Schwarz to the phase and magnetic terms. Both remainders must vanish almost everywhere. In particular, for almost every regular value $t$,
\[
 \int_{\partial\Omega_t}
 \left|h-\frac1{S'(t)}\int_{\partial\Omega_t}
           \frac{h}{|\nabla\rho|}\dd s\right|^2
 \frac{\dd s}{|\nabla\rho|}=0 .
\]
Hence $h$ is constant on almost every concentric circle and by continuity on every such circle. Lemma~\ref{recover} proves \eqref{orbit} and identifies the minimum.

\section{Critical coupling and prescribed zeros}\label{sec:critical}

For completeness, we recall the classical argument of Bogomolny and Taubes \cite{Bo,Ta}. Let $\lambda=1$ and $d>0$. Integrating the vorticity identity from Section~\ref{sec:prelim} gives the Bogomolny decomposition
\begin{equation}\label{bog}
 E_1(u,A)=\pi d+\frac12\int_{\R^2}
 \left(\left|(D_1+\ii D_2)u\right|^2+
       \left(h-\frac{1-|u|^2}{2}\right)^2\right)\dd x ,
\end{equation}
where $D_j=\partial_j-\ii A_j$. By Section~\ref{sec:radial}, $M_d=d$, so the radial configuration attains this lower bound. Thus $I_d=\pi d$, and the minimizers are precisely the finite-energy configurations of this degree satisfying the first-order equations
\begin{equation}\label{bps}
 (D_1+\ii D_2)u=0,\qquad h=(1-|u|^2)/2 .
\end{equation}

\subsection{Reduction to a scalar equation}

The first equation of \eqref{bps} makes $u$ holomorphic up to a smooth nonvanishing factor. Indeed, choose a smooth representative of a minimizer and write $z=x_1+\ii x_2$. Locally solve
$\partial_{\bar z}\psi=\ii(A_1+\ii A_2)/2$ by multiplying the right-hand side by a cutoff and convolving with the Cauchy kernel. Then $e^{-\psi}u$ is holomorphic. Thus each zero is isolated and has positive integer multiplicity. Since $\rho=|u|$ tends to $1$ at infinity, there are only finitely many zeros. Denote the distinct zeros by $z_1,\ldots,z_l$ and their multiplicities by $n_1,\ldots,n_l$. The degree formula on large circles gives $\sum_j n_j=d$.

Put $H=\log|u|^2$. Away from the zeros choose a local phase $\varphi$. The first equation in \eqref{bps} becomes
\[
 \nabla\varphi-A=\tfrac12\gradp H.
\]
By the local factorization, $H-2n_j\log|z-z_j|$ is smooth near $z_j$. Taking the curl off the zeros, substituting the second equation in \eqref{bps} and then restoring the logarithmic singularities gives the scalar equation of Taubes
\begin{equation}\label{taubes}
 \Delta H=e^H-1+4\pi\sum_{j=1}^l n_j\delta_{z_j},
 \qquad H(x)\longrightarrow0\quad (|x|\to\infty).
\end{equation}
There is at most one such $H$ for the prescribed zeros and multiplicities. Indeed, the difference $w$ of two solutions with these singularities extends smoothly across the zeros, tends to zero at infinity and satisfies $\Delta w=c(x)w$ with $c\ge0$ locally bounded. Applying the maximum principle to $\pm w$ on disks of increasing radius gives $w=0$.

\subsection{Existence for arbitrary prescribed zeros}

Conversely, prescribe distinct points $z_j$ with positive integer multiplicities $n_j$ summing to $d$. We first remove the logarithmic singularities and then solve for a smooth remainder by monotone iteration. Identify $\C$ with $\R^2$, take $a\ge4d$, write $r_j=|x-z_j|$ and put
\[
 H_0=\sum_j n_j\log\frac{r_j^2}{a+r_j^2},
 \qquad g=\sum_j\frac{4a n_j}{(a+r_j^2)^2}.
\]
Then $\Delta H_0=4\pi\sum_j n_j\delta_{z_j}-g$ and $e^{H_0}$ is smooth. Since $n_j\ge1$ and $0\le r_j^2/(a+r_j^2)\le1$,
\[
 0\le g\le \frac{4d}{a}\max_j\frac{a}{a+r_j^2}
 \le 1-e^{H_0}.
\]

Let $G$ be the fundamental solution of $-\Delta+1$ on the plane,
\[
 G(x)=\int_0^\infty \frac{e^{-t-|x|^2/(4t)}}{4\pi t}\dd t .
\]
The heat kernel formula gives $G>0$ and $\int G=1$.
Writing $H=H_0+v$, we obtain
\[
 (-\Delta+1)v=1-g+v-e^{H_0+v}.
\]
The choice of $a$ makes the right-hand side nonnegative at $v=0$. It is nondecreasing for $0\le v\le-H_0$, since its derivative in $v$ is $1-e^{H_0+v}$. To see that the iteration also preserves the upper bound, note that $-H_0\in L^2(\R^2)$ and
\[
 -H_0=G*(-g-H_0)+4\pi\sum_j n_jG(\,\cdot-z_j).
\]
Indeed, applying $-\Delta+1$ to $-H_0$ gives $-g-H_0$ plus the prescribed point masses. Inverting by Fourier transformation gives the identity in distributions.
Starting from $v_0=0$, define
\[
 v_{m+1}=G*(1-g+v_m-e^{H_0+v_m}) .
\]
The right-hand side of the equation for $v$ at $v=-H_0$ equals $-g-H_0$. Hence
\[
 0\le 1-g+v_m-e^{H_0+v_m}\le-g-H_0\le-H_0
\]
whenever $0\le v_m\le-H_0$. Positivity of $G$, the formula for $-H_0$ and induction now give $0\le v_m\le v_{m+1}\le-H_0$ almost everywhere.
The bound by $-H_0$ gives convergence of the right-hand sides in $L^2$ by dominated convergence. Since $G\in L^1$, we may pass to the limit in the convolution, obtaining a solution $v$. The equation and $0\le e^{H_0+v}\le1$ bound $\Delta v$. As $e^{H_0}$ is smooth even at the zeros, interior elliptic estimates and bootstrapping give smoothness of $v$ throughout the plane.

The bounds $H_0\le H\le0$ imply $H=O(|x|^{-2})$ at infinity. Applying interior estimates to \eqref{taubes} on exterior unit disks gives $\nabla H=O(|x|^{-2})$ as well.

\subsection{Reconstruction and uniqueness up to gauge}

We can now restore the phase explicitly. Write $x^\perp=(-x_2,x_1)$ and define
\[
 u=e^{v/2}\prod_j\left(\frac{z-z_j}{\sqrt{a+r_j^2}}\right)^{n_j},
 \qquad
 A=\sum_j\frac{n_j(x-z_j)^\perp}{a+r_j^2}
                -\frac12\gradp v .
\]
Both fields are smooth on the plane. Away from the zeros, $|u|^2=e^H$ and $\nabla\varphi-A=\gradp H/2$, which give the first equation in \eqref{bps}. Taking the curl of the latter identity and using \eqref{taubes} gives the second equation. By smoothness both equations hold also at the zeros. Moreover, away from the zeros $|D_Au|^2=e^H|\nabla H|^2/2$, so the decay estimates imply finite energy. The winding number on large circles is $d$, and by \eqref{bog} the energy is exactly $\pi d$.

If two minimizers have the same zeros and multiplicities, uniqueness of $H$ gives the same modulus and magnetic field for both. Their magnetic potentials differ by a curl-free field, so a gauge transformation makes them agree as in Lemma~\ref{recover}. By the first equation in \eqref{bps} the quotient of the order parameters is then holomorphic on the connected complement of the finite zero set. Its modulus is $1$, so it is a constant phase factor. Each unordered collection of zeros counted with multiplicity thus determines exactly one gauge class.

For $d=1$, translate the prescribed zero to the origin and apply uniqueness to the radial solution. For $d\ge2$, prescribe multiplicity $d-1$ at the origin and a simple zero at $(t,0)$ with $t>0$. The diameter $t$ distinguishes these classes even after translation. Conjugation and reversal of the magnetic potential give the corresponding statements for $d<0$. This proves Theorem~\ref{theorem}\textup{(ii)}.

\paperpart{II}{Uniqueness in degree one above critical coupling}
\section{Magnetic flux and the comparison profile in degree one}\label{sec:flux}

Assume $\lambda>1$. We shall prove $I_1=\pi M_1$ and characterize equality. We call the local winding number at a zero its index. By Corollary~\ref{onecharge} a degree-one minimizer exists. Fix one and translate its unique zero of index one to the origin. All other zeros have index zero. Thus $u$ has winding number one on every concentric circle disjoint from the zero set $Z$. We shall exclude zeros of index zero only at the end.

We first keep the magnetic flux through each concentric disk fixed and minimize the radial energy over the modulus. The resulting profile allows us to compare the energy on an inner disk by stationarity and on the exterior circles by their winding number. Only after these comparisons will we optimize the flux to absorb the exterior error.

\subsection{A circle estimate for the magnetic field}

Write $\av{\cdot}$ for the average in $\theta$ at fixed radius. We first prove that
\begin{equation}\label{trace}
 h\ge0,\qquad \int_{\R^2}h\dd x=2\pi,\qquad r^2\av{h^2}\le1 .
\end{equation}
The total flux formula in Section~\ref{sec:prelim} and the proof of Lemma~\ref{hbound} give $\int h=2\pi$ and $0\le h\le h(0)$. By \eqref{phase}, for every $\xi\in\mathcal H$ we have $(h,\xi)_\rho=2\pi\xi(0)$. On $\R^2\setminus Z$ the equation
$-\operatorname{div}(\rho^{-2}\nabla h)+h=0$ and the strong maximum principle give $h>0$.

Choose a regular value $s$ of $h$ with $0<s<h(0)$ and $s\notin h(Z)$. We claim that $\Omega_s=\{h>s\}$ is connected. Indeed, this bounded open set has compact smooth boundary with finitely many components. Distinct components of $\Omega_s$ have disjoint closures, since locally the set lies on one side of a smooth graph at each boundary point.

If there were a component missing the origin, multiply $(h-s)_+$ by a smooth compactly supported cutoff equal to one on that component and zero on all others. Since $s\notin h(Z)$, we can take the cutoff constant near every point of $Z$. The product belongs to $\mathcal H$. Testing the Riesz representation formula gives zero on the right, while the left is the strictly positive integral of $h(h-s)+\rho^{-2}|\nabla h|^2$ over that component.

Put $p(s)=P(\Omega_s)/(2\pi)$, where $P$ denotes perimeter, and set $F(s)=(2\pi)^{-1}\int_{\{h<s\}}h\dd x$. By real analyticity, the critical set and every level set have area zero. The coarea formula thus gives absolute continuity of $F$. Test the Riesz representation formula with $\min\{1,(h-s)_+/\epsilon\}$ and let $\epsilon\downarrow0$. For $\epsilon<h(0)-s$ the test function has trace one at the origin. Using the total flux and the coarea formula, we obtain for almost every $s\in(0,h(0))$
\[
 \int_{h=s}\frac{|\nabla h|}{\rho^2}\dd\ell=2\pi F(s),\qquad
 2\pi F'(s)=s\int_{h=s}\frac{\dd\ell}{|\nabla h|}.
\]
Cauchy--Schwarz and $\rho\le1$ give $p(s)^2\le F(s)F'(s)/s$.

\paragraph{The fraction of a circle above level $s$.}
Fix $r>0$ and let $\theta_s$ be the fraction of $\partial B_r$ lying in $\Omega_s$. We claim that $p(s)\ge r\sqrt{\theta_s}$. Assume $\theta_s>0$. Since $\Omega_s$ is connected and contains the origin, the closed convex hull of the origin and the covered arcs lies in the convex hull of the outer Jordan curve of $\Omega_s$. Taking the convex hull of a simple closed curve cannot increase its length, and perimeter is monotone under inclusion for convex sets. Thus the perimeter of the first hull is at most $P(\Omega_s)$. If the missing arcs subtend angles $\phi_j$, the same perimeter equals
\[
 2\pi r\theta_s+2r\sum_j\sin\big(\min\{\phi_j,\pi\}/2\big).
\]
Indeed, if $S$ is the closure of the directions covered by the arcs, the support function of the hull is $r\max\{0,\cos\operatorname{dist}(\theta,S)\}$. Integration over the directions gives the formula. Analyticity implies that only finitely many arcs are missing unless the whole circle lies on the level set, in which case $\theta_s=0$.

Concavity and subadditivity bound the sum below by $\sin(\min\{2\pi(1-\theta_s),\pi\}/2)$. For $\theta_s\le1/2$ use $\sqrt{\theta_s}-\theta_s\le1/4<1/\pi$. For $\theta_s\ge1/2$ use $\sin(\pi\theta_s)\ge2(1-\theta_s)$ and $\sqrt{\theta_s}-\theta_s\le(1-\theta_s)/2$. This proves the claim in both cases. Layer-cake integration, together with $F(0)=0$ and $F(h(0))=1$, now gives
\[
 r^2\av{h^2}=2\int_0^{h(0)}s r^2\theta_s\dd s
 \le 2\int_0^{h(0)}F F'\dd s=1 .
\]

\subsection{The scalar profile at fixed flux}

The flux through $B_r$ determines the mean tangential component of the potential on $\partial B_r$. We choose a gauge in which this component is constant on each circle. Set $t=\log r$, denote $\partial_t$ by a dot and $\partial_r$ by a prime, and write
\[
 \bar h=\av h,\qquad b=1-\int_0^r s\bar h(s)\dd s,\qquad c=-\dot b=r^2\bar h .
\]
By \eqref{trace}, $b$ decreases strictly from one to zero and $0<c\le r$. Viewing the magnetic potential as a one-form, we choose the gauge
\begin{equation}\label{gauge}
 A=\xi\,\dd t+(1-b)\dd\theta,\qquad
 \av{\xi}=0,\qquad \xi_\theta=-r^2(h-\bar h).
\end{equation}
To see that this is possible, let $R_s$ denote rotation through angle $s$ and set
\[
 \Psi(x)=\frac1{2\pi}\int_0^{2\pi}(s-\pi)h(R_s x)\dd s .
\]
Integration by parts gives $\Psi_\theta=h-\bar h$ and $\av{\Psi}=0$. The smooth vector potential $(1-b)e_\theta/r-x\Psi(x)$ has curl $h$ and gives $\xi=-r^2\Psi$ in \eqref{gauge}. Near the origin, $\xi=O(r^3)$.

\paragraph{Minimization at fixed flux.}
Keep this $b$ fixed and vary only $f$ in $\mathcal R(f,b)$. The admissible class is nonempty. Indeed, Jensen's inequality gives finite radial magnetic energy. For large $r$, $\rho\ge1/2$ and the circulation of $v$ around $\partial B_r$ is $2\pi b$. Finite phase energy and Cauchy--Schwarz give $\int_1^\infty b^2\dd r/r<\infty$, so $f=\min\{r,1\}$ has finite energy.

Truncation, weak compactness on compact subintervals and a diagonal argument give a minimizer $0\le f\le1$. Since truncation does not increase the energy, this profile minimizes under arbitrary local variations. Hence
\begin{equation}\label{f}
 \ddot f=b^2 f-\frac{\lambda r^2}{2}f(1-f^2),\qquad 0<f<1 .
\end{equation}
An interior zero would give zero Cauchy data and hence the identically zero solution, which has infinite potential energy. An interior maximum with $f=1$ would give $\ddot f=b^2>0$. Finite energy gives $f(e^t)\in H^1(-\infty,0)$ and, in the $r$ variable, $1-f\in H^1(1,\infty)$. Thus $f(0)=0$ and $f(\infty)=1$.

\paragraph{Behavior at the origin.}
Near zero, $U=f e^{\ii\theta}$ has finite $H^1$ norm. Since a point in the plane has zero $H^1$ capacity, the equation
$-\Delta U=[\lambda(1-|U|^2)/2+(1-b^2)/r^2]U$ holds weakly across the origin. The radial coefficient $(1-b^2)/r^2$ is smooth. Elliptic regularity and equivariance give $f=rJ(r)$, where $J$ extends smoothly and evenly across zero. If $J(0)=0$, then $(r^3J')'=O(r^3)J$ implies $\sup_{[0,r]}|J|\le Cr^2\sup_{[0,r]}|J|$, contradicting $f>0$. Thus $f=\gamma r+O(r^3)$ with $\gamma>0$.

\paragraph{Monotonicity.}
For $\sigma>1$ the quotient $f(\sigma r)/f(r)$ tends to $\sigma$ at zero and to one at infinity. At an interior minimum below one the two logarithmic derivatives agree. In the difference of the equations for $\log f(\sigma r)$ and $\log f(r)$, the squares of these derivatives cancel. Both remaining contributions are strictly negative, since $b(\sigma r)<b(r)$ and $\sigma^2(1-f(\sigma r)^2)>1-f(r)^2$. This contradicts minimality of the quotient. Hence $f$ is nondecreasing. Write $\alpha=\dot f/f\ge0$. By \eqref{f},
\begin{equation}\label{q}
 \dot \alpha=b^2-\alpha^2-\tfrac12\lambda r^2(1-f^2).
\end{equation}
Since $\alpha(-\infty)=1$ and $\dot \alpha<0$ whenever $\alpha>1$, we have $\alpha\le1$. Also $\alpha(+\infty)=0$, since once $b<\epsilon/2$ we have $\dot \alpha\le-3\epsilon^2/4$ wherever $\alpha\ge\epsilon$. If the nonnegative function $\alpha$ vanished at an interior point, then $\dot \alpha=0$ there, whereas differentiating \eqref{q} gives $\ddot \alpha=2b\dot b-\lambda r^2(1-f^2)<0$. This contradiction proves $\alpha>0$.

\section{Energy comparison on the inner disk}\label{sec:disk}

\subsection{The energy of the quotient}

To estimate the energy of the quotient $u/(fe^{\ii\theta})$, we first need a lower bound on the comparison profile. The bound is uniform down to $\lambda=1$. Set $x=\lambda r^2$. For every positive solution of \eqref{f} with $0\le b\le1$, $f(\infty)=1$ and $f(r)=\gamma r+O(r^3)$ smoothly at zero, $\gamma>0$, we have
\begin{equation}\label{floor}
 f^2\ge y^2:=\frac{x(x+14)}{x^2+16x+98}\ge\frac{x}{x+7}\ge\frac{r^2}{r^2+8}.
\end{equation}
Indeed,
\[
 \frac{\ddot y}y-1+\frac x2(1-y^2)=
 \frac{x(29x^4+574x^3+2254x^2+11564x+249704)}{(x+14)^2(x^2+16x+98)^2}.
\]
Thus wherever $y/f>1$ we have $\partial_t(f^2\partial_t(y/f))>0$.
The quantity $f^2\partial_t(y/f)$ tends to zero as $t\to-\infty$ and is nonnegative at the finite left endpoint of any such component. The quotient would therefore increase strictly and could not return to one at the right endpoint, even if that endpoint were infinity.

In the gauge \eqref{gauge} write $u=f e^{\ii\theta}w$. We separate the radial and angular kinetic terms of $w$ from the deviations of the modulus and the magnetic field. Set
\[
 \begin{aligned}
 X&=\av{|(\partial_t-\ii\xi)w|^2},\qquad
 Y=\av{|w_\theta|^2},\qquad J=\av{\im(\bar w w_\theta)},\\
 P&=\frac{\lambda r^2 f^2}{4}\av{(|w|^2-1)^2},\qquad
 K=r^{-2}\av{\xi_\theta^2}=r^2\av{(h-\bar h)^2}.
 \end{aligned}
\]
Unless otherwise indicated, integrals in $t$ extend over $\R$. Expanding the radial derivative, integrating $f\dot f\,\partial_t\av{|w|^2-1}$ by parts and applying \eqref{f}, we find
\begin{equation}\label{gap}
 \frac{\E(u,A)}{\pi}-\mathcal R(f,b)
 =\int\left[f^2(X+Y+2bJ+P)+K\right]\dd t .
\end{equation}
Indeed, the remaining coefficient of $\av{|w|^2-1}$ is
$-f\ddot f+b^2f^2-\lambda r^2 f^2(1-f^2)/2=0$.

Since $u=O(r)$ and $f/r\to\gamma>0$ near the origin and $f\to1$ at infinity, $w$ is bounded. As $\dot f=\alpha f$ tends to zero at both ends, the boundary term $f\dot f\av{|w|^2-1}$ vanishes there. The triangle inequality, boundedness of $w$ and $\int(\dot f^2+f^2b^2)\dd t<\infty$ show that the radial and angular kinetic energies suffice to bound $\int f^2(X+Y)\dd t$. The cross terms are then integrable by Cauchy--Schwarz. For the potential term use $f^4(|w|^2-1)^2=(\rho^2-f^2)^2$. The fluctuation of the magnetic field has zero angular mean by \eqref{gauge}.

The only term of indefinite sign in \eqref{gap} is $2bJ$. Expanding $w$ in Fourier modes and using $|n|\le n^2$ for integer $n$ gives $|J|\le Y$, in particular $Y-J\ge0$. We shall also need to control $K$ by the radial kinetic term. By \eqref{pde} and $\rho\le1$,
\begin{equation}\label{ampere}
 K\le r^2\av{|h_\theta|^2}
 = r^2 f^4\av{|\im(\bar w(\partial_t-\ii\xi)w)|^2}
 \le r^2 f^2 X .
\end{equation}
The first step uses the Poincar\'e inequality on the circle for $h-\bar h$, and the middle equality uses $h_\theta=\im(\bar u(\partial_t-\ii\xi)u)$. This controls only the deviation of $h$ from its circular mean. For this reason the gauge in \eqref{gauge} retains the actual magnetic flux through each disk.

\subsection{A local change of radial variable}

Set $T=5/2$ and let $R$ be the smaller of $T$ and the solution of $b(r)=1/2$. We prove that
\begin{equation}\label{inner}
 \int_{r<T}\left[f^2(X+Y+2bJ+P)+K\right]\dd t\ge0 .
\end{equation}
On $R<r<T$ we have $2b\le1$, so $|J|\le Y$ suffices. On $r<R$ the term $Y+2bJ$ can be negative. Our aim is to replace it by a nonnegative multiple of $Y-J$ using stationarity. As the calculation below shows, matching the two angular coefficients leads to the terminal value problem
\[
 \partial_t\!\big(f^2(1+2b)g\big)=-f^2(1+2b),\qquad g(R)=0 .
\]
Solving with zero terminal value and extending to the half-line gives
\begin{equation}\label{g}
 g(r)=\begin{cases}
 \displaystyle\frac{\displaystyle\int_r^R f(s)^2(1+2b(s))\dd s/s}
                 {f(r)^2(1+2b(r))},&0<r<R,\\[6pt]
 0,&r\ge R .
 \end{cases}
\end{equation}
We first derive the identity for a smooth compactly supported function $g$ of $t$. Put $\Phi(t)=t+\epsilon g(t)$. With $f,b$ fixed, replace $w$ by $w\circ\Phi$ and $\xi$ by $(\xi\circ\Phi)\Phi'$, where $\Phi'=\partial_t\Phi$. For small $|\epsilon|$ the variation is supported in a compact annulus and preserves the degree. It leaves the angular coefficient of $A$ unchanged and preserves the zero angular mean of the radial coefficient. Thus the mean magnetic field remains $-\dot b/r^2$, and the same $f,b$ can be used in \eqref{gap} throughout the variation.

Under this change, $X$ and $\av{\xi_\theta^2}$ are composed with $\Phi$ and multiplied by $(\Phi')^2$, whereas $Y,J$ and the angular average in $P$ are simply composed with $\Phi$. Differentiating \eqref{gap} and integrating by parts gives
\[
 0=\int\!\Big\{f^2\big[(\dot g-2\alpha g)X-(\dot g+2\alpha g)(Y+2bJ)
        +2cgJ-(\dot g+(2+4\alpha)g)P\big]+(\dot g+2g)K\Big\}\dd t .
\]
Subtract this vanishing integral from the right-hand side of \eqref{gap}. With $a=1+\dot g+2\alpha g$ the resulting integrand is
\begin{equation}\label{changed}
 f^2\left[L X+aY+(2ba-2cg)J+(a+2(1+\alpha)g)P\right]+S K,
 \quad
 \begin{cases}
 L=2+4\alpha g-a,\\
 S=2-a-2(1-\alpha)g.
 \end{cases}
\end{equation}
For the multiplier in \eqref{g} on $r<R$ we have $a=2cg/(1+2b)$, so the angular term is precisely $a(Y-J)$.

\paragraph{The endpoint at the zero.}
The multiplier \eqref{g} is continuous at $R$ and locally Lipschitz away from zero. Its growth at zero requires care because $Y$ and $J$ need not vanish there. Approximate $g$ away from zero by smooth multipliers and truncate at the left endpoint by $\chi(t+N)g$, where $\chi$ increases smoothly from zero to one on $[0,1]$ and is constant on each side. The terms containing $\chi'$ are
\[
 \chi'(t+N)g\,\big[f^2(-X+Y+2bJ+P)-K\big].
\]

In the smooth gauge \eqref{gauge}, Taylor expansion of $u$ at the origin gives
\[
 w=A_0+B_0e^{-2\ii\theta}+O(r),\qquad
 \dot w=O(r),\qquad
 w_\theta=-2\ii B_0 e^{-2\ii\theta}+O(r).
\]
No nondegeneracy of the zero is needed. The constant contributions of $Y$ and $2bJ$ cancel at $r=0$, giving
\[
 X=O(r^2),\qquad Y+2bJ=4(1-b)|B_0|^2+O(r),\qquad
 P=O(r^4),\qquad K=O(r^4).
\]
Before removing the cutoff we combine the terms in $Y$ and $J$. Since $f^2g=O(1)$, $gK=O(r^2)$ and $1-b=O(r^2)$, the terms involving $\chi'$ integrate to $O(e^{-N})$ over their support of length one. The remaining integrand is the convex combination, with weights $\chi(t+N)$ and $1-\chi(t+N)$, of \eqref{changed} and the original integrand in \eqref{gap}.
Since $a=O(1)$, $g=O(r^{-2})$ and $1-\alpha=O(r^2)$, both integrands are $O(r^2)$ near zero. This gives an integrable majorant in $\dd t$ independent of $N$. Continuity of $g$ at $R$ precludes an atom in its first weak derivative. This justifies using \eqref{g} in \eqref{changed}.

\paragraph{Sign of the radial terms.} Since $L-S=2(1+\alpha)g\ge0$, by \eqref{ampere} it suffices to prove $L+r^2 S>0$. Indeed, this implies $L>0$. If $S\ge0$ we may discard $S K$, while if $S<0$ we have $L f^2 X+S K\ge(L+r^2S)f^2 X$. On $r<R$,
\[
 \frac{L+r^2S}{2(1+r^2)}
 =1-g\left[\frac{c}{1+2b}+\frac{r^2}{1+r^2}
      -\left(1+\frac1{1+r^2}\right)\alpha\right].
\]
Using $c\le r$ and $b\ge1/2$, we reduce the claim to
\begin{equation}\label{scalar}
 g(r)\left[A(r)-D(r)\alpha(r)\right]<1,\qquad
 A(r)=\frac r2+\frac{r^2}{1+r^2},\qquad D(r)=1+\frac1{1+r^2}.
\end{equation}
To bound $g$ in terms of $\alpha(r)$, we need to estimate the growth of $f$ beyond $r$. We claim that
\begin{equation}\label{growth}
 \frac{f(s)^2}{f(r)^2}\le(1+\alpha(r))(s/r)^{2\alpha(r)}\qquad(s\ge r).
\end{equation}
If $\dot \alpha>0$ at some time, then by $\alpha(-\infty)=1$ and $\alpha\le1$ the function $\alpha$ has an earlier interior minimum $\alpha_*<\alpha$. At this minimum $\ddot \alpha\ge0$, so differentiating \eqref{q} gives
\[
 0\le 2b\dot b-\lambda r^2\big[1-(1+\alpha_*)f^2\big].
\]
Thus $f^2\ge1/(1+\alpha_*)$ at the minimum. Since $f$ is increasing, $f^2\ge1/(1+\alpha)$ at the original time. We apply this observation at the first upward crossing of $\alpha(r)$, if there is one.

Let $\tau=\inf\{u>\log r:\alpha(e^u)>\alpha(r)\}$, with $\inf\varnothing=\infty$. Up to time $\tau$, integration gives $f(s)/f(r)\le(s/r)^{\alpha(r)}$. If $\tau<\infty$, the mean value theorem gives times tending to $\tau$ from above with $\dot\alpha>0$. By continuity, $f(e^\tau)^2\ge1/(1+\alpha(r))$, even if $\tau=\log r$. For $s\ge e^\tau$ multiply the bound up to time $\tau$ by $f(s)/f(e^\tau)\le\sqrt{1+\alpha(r)}$. This proves \eqref{growth}.

Set $\ell=\log(T/r)$. By monotonicity of $b$, \eqref{g} and \eqref{growth} give
\[
 g\le(1+\alpha)\frac{e^{2\alpha\ell}-1}{2\alpha}.
\]
If $A-D\alpha\le0$, \eqref{scalar} is immediate. If $A-D\alpha>0$, set $x=\alpha\ell$ and use $2x/(e^{2x}-1)=x\coth x-x\ge1-x$. To prove \eqref{scalar} it now suffices to verify
\[
 \ell\left[A+(1+A-D)\alpha-D\alpha^2\right]
 \le\ell\left[A+\frac{(1+A-D)_+^2}{4D}\right]<1 .
\]
From $2r\le 1+r^2$ we get $A\le r$ and $D\ge 2-r/2$. For $r\le2/3$ the middle expression is at most $r\ell\le T/e<1$.
For $2/3\le r\le T$ use $\ell\le 2\sinh(\ell/2)=(T-r)/\sqrt{Tr}$ to obtain
\[
 \ell\left[A+\frac{(1+A-D)_+^2}{4D}\right]
 \le\frac{T-r}{\sqrt{Tr}}\left[r+\frac{(3r/2-1)^2}{8-2r}\right]
 =\frac{(5-2r)(r^2+20r+4)}{8\sqrt{10r}(4-r)}.
\]
To see that this quotient is strictly less than one, put $z=r-1\in[-1/3,3/2]$. The denominator squared minus the numerator squared is
\[
 135-480z+z^2\big[2694+2252z-(1617+164z+4z^2)z^2\big]
 \ge 135-480z+1700z^2>0 .
\]
Here we used $1617+164z+4z^2\le1872$ and the fact that the concave quadratic
$2694+2252z-1872z^2$ exceeds $1700$ at both endpoints.
This proves \eqref{scalar}. The radial and magnetic terms of \eqref{changed} are therefore nonnegative, as are $a(Y-J)$ and the coefficient of $P$ on $r<R$. Together with the direct estimate on $R<r<T$ this proves \eqref{inner}.

\section{A circle inequality in the exterior region}\label{sec:outside}

The inner disk argument used only the vanishing of $u$ at the center. In the exterior we use the full winding information. On each concentric circle disjoint from $Z$, the quotient $w$ has winding number zero and hence a periodic real phase. This will let us bound the negative part of $Y+2bJ$ by the variation of $|w|$ around the circle. Fix such a circle, take $1/2\le\beta\le1$ and write
\[
 M=\av{|w|^2},\quad \psi=\frac{|w|}{\sqrt M},\quad
 H=\av{\psi^{-2}}^{-1},\quad D=\av{|\psi_\theta|^2},\quad
 v=\av{(\psi^2-1)^2},\quad C=\frac{3\pi}{4}\beta^2 .
\]
Here $v$ is the variance of $\psi^2$. Write $w=\sqrt M\,\psi e^{\ii\varphi}$ with $\varphi$ real and periodic. Since $\av{\varphi_\theta+\beta}=\beta$, Cauchy--Schwarz applied to $\psi(\varphi_\theta+\beta)$ and $\psi^{-1}$ gives
\[
 Y+2\beta J=\av{|w_\theta+\ii\beta w|^2}-\beta^2 M
 \ge M\big[D-\beta^2(1-H)\big].
\]
By Cauchy--Schwarz, $H\le\av{\psi^2}=1$. In terms of the variance, the bound we need is
\begin{equation}\label{ring}
 \beta^2(1-H)-D\le C^2 v .
\end{equation}
\paragraph{Proof of the circle inequality.}
Put $m=\min\psi$. If $m=1$, then $\psi\equiv1$ and \eqref{ring} is immediate. Otherwise choose $k=\min(1,Cm/\beta)$ so that $C^2-\beta^2 k^2/\psi^2$ stays nonnegative. Since $\av{\psi^2}=1$, completing the square gives
\[
 \begin{aligned}
 D+C^2 v-\beta^2(1-H)
 &=D+\av{(\psi^2-1)^2(C^2-\beta^2 k^2/\psi^2)}\\
 &\hspace{10mm}-\beta^2(1-k)^2+\beta^2(H-k)^2/H .
 \end{aligned}
\]
The first two terms on the right have sum at least
\[
 \frac{2C}{\pi} I(m),\qquad
 I(m)=\int_m^1(1-s^2)\sqrt{1-m^2/s^2}\dd s
 =\frac{2+m^2}{3}\sqrt{1-m^2}-m\arccos m .
\]
Indeed, $C^2-\beta^2k^2/\psi^2\ge C^2(1-m^2/\psi^2)$. On each of the two arcs joining a minimum to a maximum, $\psi$ goes from $m$ to a value at least one. Estimating the sum of two squares by twice the product and integrating along each arc gives the stated bound.

For $0\le m\le1$ we have
\[
 I(m)\ge\frac23(1-3\pi m/8)_+^2.
\]
On $[0,8/(3\pi)]$ the difference and its derivative vanish at zero. Its second derivative $2\sqrt{1-m^2}-3\pi^2/16$ decreases and changes sign from positive to negative. The minimum is therefore at an endpoint, and the difference at the right endpoint is positive. The remaining interval is immediate. Since $C/\beta\ge3\pi/8$ and $4C/(3\pi)=\beta^2$, we obtain $2C I(m)/\pi\ge(\beta-Cm)_+^2=\beta^2(1-k)^2$, proving \eqref{ring}.

\paragraph{The deviation of the mean.} Put $p=\lambda r^2 f^2/4$, so that $P=p[M^2 v+(M-1)^2]$. By \eqref{ring},
\[
 L_\beta:=\big[\beta^2(1-H)-D\big]_+
 \le\min(C^2 v,\beta^2)\le C\beta\sqrt v .
\]
We must compare the factor $M$ in the angular estimate with the factor $M^2$ in the variance term of $P$. Writing $M=M^2+M(1-M)$ gives
\[
 M L_\beta
 \le C^2M^2v+C\beta M\sqrt v\,(1-M)_+
 \le (C^2+\beta^2/4)M^2v+C^2(1-M)_+^2 .
\]
Since $1/2\le\beta\le1$, we have $C^2+\beta^2/4\le(9\pi^2/16+1)\beta^4<(18/7)^2\beta^4$. Hence for $p\ge(18/7)^2\beta^4$,
\begin{equation}\label{ringfull}
 Y+2\beta J+P\ge M[D-\beta^2(1-H)]+P\ge p(M-1)_+^2 .
\end{equation}

\paragraph{Application to individual circles.} For $r\ge T$ set
\[
 \eta(r)=\frac{7rf(r)}{36},\qquad B=(b^2-\eta)_+ .
\]
By \eqref{floor}, $\eta>1/4$ in this range. We prove that
\begin{equation}\label{loss}
 f^2(Y+2bJ+P)\ge -f^2 B-\frac{B^2}{r^2} .
\end{equation}
If $b\le1/2$, use $|J|\le Y$. Otherwise choose $\beta^2=\min(b^2,\eta)$. This ensures both $1/2\le\beta\le1$ and $p\ge(18/7)^2\beta^4$, since $\lambda\ge1$. Replacing $\beta$ by $b$ in the periodic phase estimate decreases the lower bound by $M(b^2-\beta^2)(1-H)\le MB$. Thus \eqref{ringfull} gives
\[
 Y+2bJ+P\ge p(M-1)_+^2-MB\ge-B-\frac{B^2}{4p}.
\]
This proves \eqref{loss} since $4p=\lambda r^2f^2$ and $\lambda\ge1$. The finitely many excluded radii do not affect the integral.

\section{Optimization of the magnetic flux}\label{sec:opt}

The error in \eqref{loss} arises when $b$ is large. To absorb it, keep $f$ fixed and minimize the radial magnetic and phase energies over fluxes with $b(0)=1$. Truncation, $|b(r)-1|\le r(\int_0^r b'^2/s\dd s)^{1/2}/\sqrt2$ and local weak compactness give a minimizer $b_f$. Strict convexity gives uniqueness. We have
\[
 b_f''-b_f'/r=f^2 b_f,\qquad b_f(0)=1,\qquad b_f(\infty)=0 .
\]
Indeed, truncation and uniqueness for the linear initial value problem give $0<b_f\le1$. The equation and finite energy imply that $b_f'/r$ increases to zero. Integrability of $f^2 b_f^2/r$ then shows that $b_f$ decreases to zero. With $\delta=b-b_f$ we have
\[
 D_0=\int_0^\infty\frac{\delta'^2}{r}\dd r,\qquad
 \mathcal R(f,b)-\mathcal R(f,b_f)=D_0+\int_0^\infty\frac{f^2\delta^2}{r}\dd r .
\]
Indeed, truncation to $[0,1]$ can only lower the energy, so $b_f$ minimizes on the entire affine space of finite-energy fluxes of trace one. Differentiating along $b_f+\tau\delta$ at $\tau=0$ cancels the cross term without boundary terms.
\paragraph{Pointwise comparison.} Put $s=\sqrt{8+r^2}$ and $s_0=\sqrt8$. We have
\begin{equation}\label{U}
 b_f(r)\le U(r)=e^{s_0-s}\sqrt{\frac{s+1/2}{s_0+1/2}},\qquad
 \eta(r)\ge m(r)=\frac{7r^2}{36s}.
\end{equation}
Indeed, $(\partial_{rr}-r^{-1}\partial_r)U=(r/s)^2(U_{ss}-U_s/s)$ and $U_{ss}-U_s/s-U=-U/(2s+1)^2$. By \eqref{floor}, $U''-U'/r-f^2U\le0$. Since $U$ and $b_f$ have the same limits at both ends, the maximum principle proves the first inequality. The second follows from \eqref{floor}.

\section{Control of the exterior error and rigidity in degree one}\label{sec:checks}

For $r\ge7/2$ the term $f^2\delta^2$ alone controls the error in \eqref{loss} pointwise. On the intervening annulus $T\le r\le7/2$ we also use a fraction of $D_0$. To carry out both estimates we first show that for $r\ge T$,
\begin{equation}\label{degree:barriers}
 U(r)<\frac9{20}e^{-4(r-T)/7},\qquad
 m(r)\ge\frac5{16}+\frac7{36}(r-T).
\end{equation}
At $r=T$ we have $s-s_0>17/18$ and $s_0>14/5$, so
\[
 -\log U(T)\ge(s-s_0)\frac{2s_0}{2s_0+1}>\frac45,\qquad
 e^{4/5}>\sum_{j=0}^4\frac{(4/5)^j}{j!}=\frac{1389}{625}>\frac{20}9 .
\]
Moreover, $-(\log U)'=2r/(2s+1)$ is increasing and exceeds $4/7$ at $r=T$. On the other hand, $m(T)>5/16$ and
$m'=(7/36)x(2-x^2)$, where $x=r/s\in[33/50,1]$. The function $x(2-x^2)$ is at least one on this interval, proving \eqref{degree:barriers}.

We need only consider radii with $B>0$. Then $U^2<m\le\eta<b^2\le1$ and hence $\delta\ge b-U>0$.
The first bound below follows by expanding $(Ub-\eta)^2\ge0$ and using $\delta\ge b-U$. For the second, the numerator of the derivative of $(b^2-\eta)/(b-U)$ with respect to $b$ is $(b-U)^2+\eta-U^2>0$, so we can evaluate the quotient at $b=1$. We obtain
\begin{equation}\label{degree:two}
 \frac{B}{\delta^2}\le\frac{\eta}{\eta-U^2},\qquad
 \frac{B}{\delta}\le\frac{1-m}{1-U}.
\end{equation}
\paragraph{The region $r\ge7/2$.}
Here \eqref{degree:barriers} and $e^{4/7}\ge1+4/7+8/49$ give
$U<4/15$ and $m\ge1/2$, while \eqref{floor} gives $rf\ge 49/18>8/3$.
Since $m>U$, the quotient $(b^2-m)/(b-U)^2$ is increasing in the range under consideration, where $b\le1$. Thus
\[
 \frac{f^2 B+B^2/r^2}{f^2\delta^2}
 \le\frac{1-m+(1-m)^2/(rf)^2}{(1-U)^2}
 \le\frac{1/2+9/256}{(11/15)^2}<1 .
\]

\paragraph{The annulus $T\le r\le7/2$.}
Put $z=r-T$. In the first inequality of \eqref{degree:two} we retain the dependence of $\eta=7rf/36$ on $f$. Since
\[
 \frac{36U^2}{7r}\le\frac{36(9/20)^2}{7T}<\frac5{12},
 \qquad f-\frac59 f^2\ge\frac5{12}\quad(33/50\le f\le1),
\]
we obtain from \eqref{degree:barriers}
\[
 \begin{aligned}
 r f^2\left(\frac{B}{\delta^2}-1\right)
 &\le\frac{36U^2}7\frac{f^2}{f-36U^2/(7r)}
 \le\frac{36U^2}7\frac95\le\frac{15}{8(1+4z/7)^2},\\
 \frac{B^2}{r\delta^2}
 &\le\frac1T\left(\frac{11/16-7z/36}{11/20}\right)^2
 \le\frac58(1-z/4)^2 .
 \end{aligned}
\]
By Cauchy--Schwarz and $\delta(0)=0$ we have $|\delta(r)|^2\le r^2D_0/2$. The preceding pointwise estimate covers $r\ge7/2$, and the difference is nonpositive wherever $B=0$. Hence
\[
 \begin{aligned}
 \int_T^\infty (f^2B+B^2/r^2-f^2\delta^2)\frac{\dd r}{r}
 &\le\frac{D_0}{2}\int_0^1
 \left[\frac{15}{8(1+4z/7)^2}+\frac58(1-z/4)^2\right]\dd z\\
 &=\frac{D_0}{2}\left(\frac{105}{88}+\frac{185}{384}\right)
 \le\frac{17}{20}D_0 .
 \end{aligned}
\]
Combining \eqref{gap}, \eqref{inner} and \eqref{loss} with the radial energy identity above gives
\begin{equation}\label{main}
 \frac{\E(u,A)}{\pi}\ge\mathcal R(f,b_f)+\frac3{20}D_0\ge M_1 .
\end{equation}
\paragraph{Equality and gauge invariants.}
For our minimizer, the radial upper bound $I_1\le\pi M_1$ forces equality throughout \eqref{main}. Thus $I_1=\pi M_1$, $\mathcal R(f,b_f)=M_1$ and $D_0=0$. The common trace at zero gives $b=b_f$, so \eqref{U} and \eqref{degree:barriers} yield $b<1/2$ for $r\ge T$.

The left-hand side of \eqref{gap} now vanishes. In the exterior the original integrand is bounded below by
\[
 f^2\big[X+(1-2b)Y+P\big]+K\ge0 .
\]
The inner disk integral is nonnegative by \eqref{inner}. Hence the exterior integrand vanishes and $P=K=0$ for $r>T$. Equivalently, $|u|^2=f^2$ and $h=\bar h$ there.
For each rotation, the differences between these gauge invariants and their rotations are real analytic (Section~\ref{u:pre}) and vanish on the exterior. Hence both invariants are radial on the plane. Lemma~\ref{recover} gives \eqref{orbit} and shows that the origin is the only zero.

\paperpart{III}{Weighted integral comparisons above critical coupling}
\renewcommand{\av}{\mathop{\rm av}}
\section{The supercritical lower bound and the unit profile}\label{sec:unitprofile}
We continue to assume $\lambda>1$ and set $k=\lambda-1$, $m=M_1$ and $M=\pi m=I_1$.
Separating $n$ unit vortices gives the upper bound $I_n\le nM$ for $n>0$. To reverse it we can restrict attention to degrees in which the infimum is attained. We can then use both the stationary equations and the sign of the magnetic field.
\begin{proposition}\label{reduction}
Fix $\lambda>1$. Suppose that every global minimizer of positive degree $p$ satisfies $E_\lambda\ge pM$,
with equality only if $p=1$. Then $I_n=|n|M$ for every integer $n$, and the infimum is not attained for $|n|\ge2$.
\end{proposition}
\begin{proof}
By conjugation we may assume $n>0$, since $I_0=0$. The summands in Corollary~\ref{decomp} are positive by the argument following Lemma~\ref{hbound}. Subadditivity gives
\[
 nM\ge I_n=\sum_\alpha I_{n_\alpha}\ge M\sum_\alpha n_\alpha=nM .
\]
Thus $I_n=nM$, and each summand must attain equality in the assumed bound. In particular all $n_\alpha$ equal one. If $I_n$ itself is attained, the same equality condition applied to that minimizer gives $n=1$.
\end{proof}
By Lemmas~\ref{zeros} and~\ref{hbound}, a global minimizer of positive degree has only finitely many zeros and satisfies $0\le h<m$. For large $\lambda$ we will also use stability in Section~\ref{low:sec}. In the range considered in this part, stationarity and the lower bound $h\ge0$ suffice.
\begin{proposition}\label{fin:comparison}
Suppose $1<\lambda\le45$. Every smooth nonvacuum stationary field of finite energy and degree $n$ with $h\ge0$ satisfies $n>0$ and $E_\lambda\ge nM$
with $M=\pi m$. Equality holds only for the radial unit vortex up to translation and gauge.
\end{proposition}
The difficulty is to compare an arbitrary field with a radial vortex without first choosing a center. Recall that $s=|u|^2$ and $q=(1-s)/2$. On the unit vortex the quantity $l=h+q$ decreases strictly with radius. Thus, at every point where $l$ lies in this range, its value determines a radius on the unit vortex. We compare the two fields at this common level.

The equations for $l$ lead to a weighted identity in Section~\ref{bo7:sec}. The weights are chosen so that the energy difference has no constant or linear terms in the deviations from the unit vortex (Section~\ref{ct7:sec}). Sections~\ref{iv7:sec}--\ref{fin:outer} establish positivity of the resulting quadratic form and complete the proof of Proposition~\ref{fin:comparison}.

\subsection{Differential inequalities for the degree-one profile}
For the degree-one radial solution $u=f(r)e^{i\theta}$, $\mathcal A=(1-b(r))\nabla\theta$, write
$v=b/r$, $S=f^2$, $Q=(1-S)/2$, $T=-b_r/r$ and $T_*=T(0)$.
By Proposition~\ref{radunique}, the positive finite-energy solution with the boundary conditions in \eqref{pair} is the minimizing radial profile of degree one.
Strict monotonicity from Section~\ref{sec:radial} and Lemma~\ref{signlemma} give
\begin{equation}\label{flux:radstrict}
 0<f,b<1,\qquad T>0,\qquad 0<rf_r<bf\qquad(r>0).
\end{equation}

The ratio $a$ below compares the lengths of the radial and angular components of $Du$, while $J=-b_r/b$ measures the decay of $b$. It is convenient to measure radius by $p=\int_r^\infty v(t)\,\dd t$, which decreases from infinity to zero. In this subsection a prime denotes $d/dp=-v^{-1}d/dr$ and a dot denotes $r\,d/dr$. Set
\[
 a=\frac{f_r}{fv},\quad \ell=1-a^2,\quad
 B=\lambda Q-aT,\quad D=\ell v^2,\quad A=a',\quad J=T/v,\quad c=rJ .
\]
Here $A$ denotes a scalar. The radial equations yield
\[
 T'=S,\quad S'=-2aS,\quad Q'=aS,\quad
 b'=bT/v^2,\quad v'=T/v+1/r,\quad A=B/v^2-\ell .
\]
We shall need the inequalities
\begin{equation}\label{main:sign}
 0<a<1,\quad A>0,\quad 0<D<B<kQ<kaT,\qquad
 0<J<\sqrt S,\quad 0<j:=\dot J/J<1 .
\end{equation}

The bound $0<a<1$ follows from \eqref{flux:radstrict}. We first study $J$. Its equation $J_r=J^2+J/r-S$ precludes $J\ge1$, since after reaching $1$ the solution would exceed $1$ and blow up at finite radius by comparison with $y_r=y^2-1$.
At a critical point $J_{rr}=-J/r^2-S_r<0$. Thus a critical point would force $J$ to decrease thereafter to some limit below one. Its equation would then force $J_r$ to have a strictly negative limit. This also rules out a decreasing solution without critical points. It follows that $J_r>0$ and $J\to1$.
At any point of equality $J=\sqrt S$ we have $(J-\sqrt S)_r=\sqrt S(1/r-av)>0$. Once above $\sqrt S$ the function would satisfy $J_r>J/r$, contradicting boundedness. Thus $J<\sqrt S$ and $j<1$.

The smooth unit profile satisfies $f=\kappa r+O(r^3)$ and
$b=1-T_* r^2/2+O(r^4)$ at the origin, with $\kappa,T_*>0$.
To justify smoothness here, Proposition~\ref{radexist} gives an $H^1_{\loc}$ pair in the divergence-free radial gauge. It solves \eqref{pde} off the origin by \eqref{radODE}, and hence weakly across the origin by zero $H^1$ capacity. Indeed the first-order products in the expanded equations are locally in $L^{4/3}$, so the weak equations extend by $H^1$ approximation of the test functions. Section~\ref{u:pre} gives smoothness in this gauge. Thus $T$ is smooth and even, $b_r=-rT$ gives the stated expansion of $b$, and the argument after \eqref{f} gives $\kappa>0$.
Since $b_r=-Jb$ and $J\to1$, both $r^{-1}\log v$ and $r^{-1}\log T$ tend to $-1$.
Setting $w=1-f$ gives $-w_{rr}-w_r/r+\lambda f(1+f)w/2=v^2f$. For $1<\sigma<\min\{2,\sqrt\lambda\}$ we use $C e^{-\sigma r}$ as an upper barrier in the exterior
and integrate the equation for $(rf_r)_r$ to obtain $w,f_r=O(e^{-\sigma r})$.
Hence $a$ tends to $1$ at the center and to $0$ at infinity.

It remains to show that $a$ decreases strictly with radius. Set $\delta=1-a$. Differentiating $\delta_r=B/v-\ell v$ gives
\[
 \delta_{rr}=(2J+1/r-2av)\delta_r-kSa+2(1-a^2)(T+v/r).
\]
Since $0<\delta<1$ and its endpoint values are $0,1$, any interval of decrease would produce a local maximum followed by a local minimum of smaller value.
At the latter point $a$ would be larger. Since $S$ is strictly increasing and $T+v/r$ strictly decreasing,
the value of $\delta_{rr}$ would be strictly smaller at the minimum than at the maximum, a contradiction. Thus $\delta_r\ge0$.
If $\delta_r=0$ at an interior point, then $\delta_{rr}=0$ and
$\delta_{rrr}=-ka S_r+2(1-a^2)(T+v/r)_r<0$, contradicting minimality of $\delta_r$ there. Hence $A=\delta_r/v>0$, giving $D<B$.
Finally, integrating $Q'=aT'$ from $p=0$ gives $Q<aT$ and thus $B<kQ<kaT$.

\section{A weighted identity for the chiral derivative}\label{bo7:sec}

The choice $l=h+q$ eliminates one of the two chiral derivatives from $\Delta l$. For the next two identities we allow any $\lambda>0$ and either sign of $h$.
For a smooth stationary field write $k=\lambda-1$, $z=|D_-u|^2$, $B=h+\lambda q=l+kq$ and $V=s-2h-\lambda q$. The stationary equations yield
\begin{equation}\label{bo7:eq}
 |\nabla l|^2=sz,\qquad \Delta l=sB-z,\qquad D_+D_-u=-Bu.
\end{equation}
Indeed, $\partial_- l=-\bar uD_-u$, where $\partial_-=\partial_1-i\partial_2$.
On the set $z>0$ we also have
\begin{equation}\label{bo7:point}
 \frac12\Delta z=\frac{|\nabla z|^2}{2z}
   -\frac{B}z\nabla l\cdot\nabla z+sB^2+Vz+k\nabla q\cdot\nabla l .
\end{equation}
Let $\varphi=D_-u$. Since $D_-D_+=\Delta_{\mathcal A}+h$,
we have $\Delta_{\mathcal A}\varphi=-(B+h)\varphi-u\partial_- B$.
In $\frac12\Delta z=|D\varphi|^2+\operatorname{Re}(\bar\varphi\Delta_{\mathcal A}\varphi)$ the second term is therefore
$-(B+h)z+\nabla l\cdot\nabla B=Vz+k\nabla l\cdot\nabla q$.
The real part of $\bar\varphi D_j\varphi$ is $z_j/2$, and
$\bar\varphi D_+\varphi=B\partial_+ l$ determines both imaginary parts.
Consequently $|D\varphi|^2=|\nabla z|^2/(2z)-B\nabla l\cdot\nabla z/z+sB^2$.
This proves \eqref{bo7:point}.

\subsection{Weighted completion of the square}

We return to $k>0$ and $h\ge0$. The aim is to produce a square that vanishes when $z$ is the radial function of $l$. To adjust its mixed term we subtract the divergence of a multiple of $z\nabla l$. This also produces a quadratic term in $z$, which will control deviations from the radial value.

Unless otherwise specified, primes now denote differentiation with respect to $l$. For functions $W>0$ and $K$ of $l$, set $C=W'/2-WK$ and $R=C-sC'-sWK^2/2$.
Assume that $W,C$ are continuous and piecewise $C^1$, with bounded one-sided derivatives at positive breakpoints, that $K$ is piecewise continuous, and that near zero
$|W|+l(|W'|+|K|+|C|)+l^2|C'|\le C_1$.
\begin{lemma}[Weighted Bochner identity]\label{bo7:lemma}
Under these assumptions on the weights, every nonvacuum stationary field of finite energy with $h\ge0$ satisfies
\begin{align}
 0=\int_{\mathbb R^2}\Big\{&
 \frac W{2z}\big|\nabla z-(B-Kz)\nabla l\big|^2
       +R z^2 + z\big[WV+sB(2WK-W'/2)\big]\notag\\
 &\hspace{32mm} + kW\,\nabla l\cdot\nabla q + sWB^2/2\Big\}.
 \label{bo7:int}
\end{align}
\end{lemma}

\begin{proof}
Multiply \eqref{bo7:point} by $W$, add
$W'\nabla l\cdot\nabla z/2$ and subtract
$\operatorname{div}(Cz\nabla l)$. Completing the square gives the asserted integrand.
Indeed, the scalar product $\nabla l\cdot\nabla z$ has coefficient $-WB/z+W'/2-C=-W(B-Kz)/z$.
The square contributes $sW(B-Kz)^2/2$ in addition to the derivative terms, leaving the displayed coefficients of $1,z,z^2$.
The left-hand side is now $\operatorname{div}(W\nabla z/2-Cz\nabla l)$. Continuity and local Lipschitz regularity of $W,C$ on $l>0$ give the same weak divergence across the breakpoints.

There are two potential singularities in the integral, at zeros of $z$ and at $l=0$ at infinity. First, $q>0$ and $B>0$,
so $z$ cannot vanish identically by $D_+D_-u=-Bu$ and finite energy. The real analyticity of $z$ from Section~\ref{u:pre} implies that the set $z=0$ has measure zero.
Moreover, $|\nabla z|^2/z\le4|D\varphi|^2$ and $|\nabla l|^2/z=s$.

For the second issue, work in the exterior region where $s\ge1/2$. Equation \eqref{bo7:eq} gives
$\Delta l+(\nabla l/s)\cdot\nabla l-(sB/l)l=0$, with bounded drift and $0\le sB/l\le\lambda$.
Apply the local Harnack inequality and interior estimates to $l$ and, using the drift equation in Section~\ref{sec:decay}, to $h$.
We obtain
$|\nabla l|+|\nabla q|\le C_1 l$ and $z\le C_1l^2$.
In particular, $B-Kz=O(l)$ and $Rz^2=O(l^2)$. The first square is bounded by a constant times $|D\varphi|^2+l^2$, and the flux is bounded by a constant times $\sqrt z\,|D\varphi|+l^2$. Exponential decay therefore justifies integration with a spatial cutoff followed by passage to the limit.
Real analyticity and decay at infinity also imply that each positive level set of $l$ has measure zero.
\end{proof}

\subsection{Explicit formulas for the radial weights}

Along the radial unit vortex, $l=T+Q$ decreases strictly from $l_*=T_*+1/2$ to zero.
Put
\[
 d=(f_r+fv)^2,\quad M_0=-l_r=(1+a)Sv=\sqrt{Sd},\quad
 B_0=T+\lambda Q,\quad c=Q'=\frac{a}{1+a}.
\]
The function $d(l)$ is the radial value of $z$, so the relation $\nabla z=d'\nabla l$ must give equality in the first square of \eqref{bo7:int}. This fixes $K=(B_0-d')/d$. The remaining weight $W$ must also cancel the linear terms in the energy difference. As we shall see in Lemma~\ref{ct7:contact}, this requires a second-order identity for $Wd$. The radial stress provides just such a function. Set
\begin{equation}\label{bo7:F}
 \begin{gathered}
 \psi=(1-a^2)Sv^2,\qquad G=\psi+\lambda Q^2-T^2,\qquad
 F(r)=\int_r^\infty tG(t)\,dt,\qquad W=F/d .
 \end{gathered}
\end{equation}
By \eqref{rad:stress}, $G_r=-2\psi/r$, so $G$ and $F$ are positive.
The following moment identity relates these weights to the total energy $m$ of the unit vortex in units of $\pi$.
\begin{equation}\label{stress:moment}
 bT-r^2G-F=\int_r^\infty t\big(f_t^2+\lambda Q^2\big)\,\dd t>0 .
\end{equation}
Indeed, $(bT)_r=-r(T^2+Sv^2)$ and $(r^2G)_r=2r(\lambda Q^2-T^2)$, so the two sides have the same derivative and vanish at infinity.
Integrating $-(bT)_r$ over the half-line accounts for the angular and magnetic terms of $m$. Thus the integral in \eqref{stress:moment} at $r=0$ is $m-T_*$. It follows that
$F(0)=2T_*-m$ and $T_*<m$. Moreover $F_{rr}=\psi-\lambda Q^2+T^2$.

Write $R_0=C-SC'-SWK^2/2$ and set $X=d(3W'/2-2WK),\, e=(1-b)/r,\,  \xi=B_0/((1+a)v)$. We claim that
\begin{align}
 Cd&=F'/2+Fe/M_0>0,\qquad
 X=3F'/2+F(e/M_0-B_0/d),\label{bo7:C}\\
 R_0 d^2
 &=\lambda Q^2-T^2+TF+SB_0 X+SWB_0^2/2\notag\\
 &=\lambda Q^2-T^2+\tfrac32 SB_0 F'
              +F\big(T+\xi e-\xi^2/2\big).
 \label{bo7:touch}
\end{align}
Indeed, the radial equations and \eqref{bo7:eq} give
\[
 \begin{aligned}
 d'&=2B_0+2de/M_0,& M_0'&=(SB_0-d)/M_0+1/r,\\
 F'&=rG/M_0,& M_0^2 F''&=2\psi-G-M_0 M_0'F'.
 \end{aligned}
\]
The first two identities also follow from $(f_r+fv)_r=-B_0 f-e(f_r+fv)$.
In particular, $K=-B_0/d-2e/M_0$, which gives \eqref{bo7:C}.
With $E=e/M_0$, we use $dE-SdE'=T+SB_0 E$ to obtain
\[
 R_0d^2=(d/2+SB_0)F'-SdF''/2+
             F(T+SB_0 E-SB_0^2/(2d)).
\]
Substituting the expression for $F''$ gives \eqref{bo7:touch}.

At the center, $M_0/r$ has a strictly positive limit and $d$ is a smooth positive function of $r^2$.
Thus the weights extend smoothly to $l=l_*$. At the lower endpoint we have $T\sim v\sim l$,
$d\sim l^2$, $M_0\sim l$ and $\psi\sim l^2$. Using $G_r=-2\psi/r$ and
$v_r/v=-T/v-1/r\to-1$ successively, we obtain
\[
 G\sim v^2/r,\qquad F\sim v^2/2,\qquad
 F'\sim l,\quad d'\sim2l,\quad C\sim1/(2l),\quad
 R_0d^2\sim l^2/4 .
\]
The last equivalence follows from \eqref{bo7:touch} with $Q=o(T)$.
These formulas also give the derivative bounds near zero required for \eqref{bo7:int}.

\section{The energy difference and contact with the radial profile}\label{ct7:sec}

Here $n$ denotes the degree of a nonvacuum stationary field of finite energy with $h\ge0$, and $d(l)$ still denotes the radial value of $z$. No condition is imposed on the signs of the local winding numbers. We compare the field to the unit vortex using two deviations at fixed $l$. One is $z-d(l)$. The other measures the redistribution of $l$ between $h$ and $q$.
We use weights $W,C,K$ satisfying the hypotheses of \eqref{bo7:int}, with the radial formulas of Section~\ref{bo7:sec} on $0<l\le l_*$.

\subsection{An energy difference identity retaining the \texorpdfstring{$z^2$}{quadratic} term}

At a common level $0<l\le l_*$ put $t=q-Q(l)=T(l)-h$. For $l>l_*$ we keep the formula $t=q-Q(l)$ with the extension of $Q$ specified in Section~\ref{ct7:high}. In both regions $c=Q'$.
Let $U=U(l,t)$ and $J=J(l,t)$ be real functions that are continuous and piecewise smooth in the original coordinates $(l,q)$.
Subscripts $l,t$ denote partial derivatives at fixed $t,l$, respectively.
We choose $J$ so that $J=0$ when $s=0$ and $J/s$ is bounded near $s=0$.
Set
\[
 \begin{aligned}
 N&=\lambda q-mh+h^2-\lambda q^2+sBU-hJ+sWB^2/2,\\
 \widetilde A&=-U+sU_l-(1-c)J_l+W(V+ksc)+sB(2WK-W'/2),\\
 H_1&=J_l+sU_t-(1-c)J_t+ksW,\qquad \gamma=J_t .
 \end{aligned}
\]
When $\gamma>0$, write $A=\widetilde A-H_1^2/(4\gamma)$.

\begin{lemma}[Energy difference identity]\label{ct7:energy}
Assume $\gamma>0$. For the multipliers constructed below,
\begin{align}
 2(E_\lambda-nM)
 =\int_{\mathbb R^2}\Big\{&
 \frac W{2z}|\nabla z-(B-Kz)\nabla l|^2
 +\frac\gamma s\left|\nabla t+\frac{H_1}{2\gamma}\nabla l\right|^2
 \notag\\[-1mm]
 &\hspace{28mm}+N+Az+Rz^2\Big\}.
 \label{ct7:main}
\end{align}
\end{lemma}

\begin{proof}
By \eqref{virial:charges} and $\int h=2\pi n$ we may write
\[
 2(E_\lambda-nM)=\int(\lambda q-mh+h^2-\lambda q^2).
\]
To the right-hand side we add the integral in \eqref{bo7:int} and the identity
\[
 \int\left\{U(sB-z)+\nabla U\cdot\nabla l-Jh-\nabla J\cdot\nabla h/s\right\}=0 .
\]
The latter integrand is $\operatorname{div}(U\nabla l-J\nabla h/s)$ on $s>0$ by \eqref{bo7:eq} and the Maxwell equation. Substituting $\nabla h=(1-c)\nabla l-\nabla t$ gives, apart from the first square,
\[
 N+\widetilde A z+Rz^2+
 \frac{H_1}{s}\nabla l\cdot\nabla t+\frac{\gamma}{s}|\nabla t|^2 .
\]
Using $|\nabla l|^2=sz$ to complete the last square subtracts precisely $H_1^2z/(4\gamma)$, which gives \eqref{ct7:main}.

To justify the argument across the entire zero set, we first test the Maxwell equation with $\chi(s/\varepsilon)J$,
where $\chi$ is smooth, vanishes on $[0,1]$ and equals one on $[2,\infty)$.
Near the vortex cores we have $|J|\le C s$ and
$|\nabla J|+|\nabla h|+|\nabla s|\le C\sqrt s|Du|$
by the formulas for the multipliers below and the Maxwell equation.
The term arising from differentiation of the cutoff is bounded by $C\mathbf1_{\{\varepsilon<s<2\varepsilon\}}|Du|^2$,
whose integral tends to zero. The zero set has measure zero, and $\nabla J\cdot\nabla h/s$ is bounded near the cores.

At each interface we use $U,J$ as locally Lipschitz functions of the original variables $(l,q)$. The level interfaces have measure zero, and the two formulas on either side of $t=0$ have matching first derivatives there. Near the cores $|\nabla t|\le C\sqrt s\,|Du|$ and $|\nabla l|=\sqrt{sz}$. For our multipliers $H_1,\gamma$ are bounded there, and the positivity checks below bound $\gamma$ away from zero on compact ranges of $l>0$, including the limits as $s\downarrow0$. Thus the completed square is locally integrable there as well. We verify integrability at infinity when choosing the multipliers.
\end{proof}

\subsection{Choice of the multipliers}

To obtain a pointwise lower bound with equality on the radial vortex we require $N+Az+Rz^2$ to vanish there together with its first derivatives in $z,t$. We also require $H_1(l,0)=0$, since $\nabla t=0$ on the vortex. We first choose $J,U$ affine in $t$. The condition on $H_1$ determines the slope of $U$ in terms of that of $J$. On $0<l<l_*$ set
\begin{equation}\label{ct7:coeff}
 \begin{aligned}
 J_0&=2T-m-F-S,\qquad J=J_0+\gamma t,\qquad U=X-1+u_1t,\\
 u_1&=\frac{(1-c)\gamma-J_0'-kSW}{S},\qquad J_0'=2-F' .
 \end{aligned}
\end{equation}
The slope $\gamma_{\rm b}=-2J_0/S$ makes $J=-s\gamma_{\rm b}/2$, as required at a zero of $u$. We will vary this choice away from the zeros to obtain positivity.
For $1<\lambda\le14$ we use
\[
 \gamma=\gamma_{\rm b}+k\,\frac{S(1-2l)_+^2}{1-c}.
\]
Since $1-2l=s-2h\le s$, the correction to $J$ is $O(s^2)$ at the zeros.
For $14\le\lambda\le45$ we start from $\gamma_{\rm b}$ and modify the flux in Section~\ref{fin:sec}.

\begin{lemma}\label{ct7:gamma}
For $\lambda>1$ we have $0<F'<2(1-c)$ and $\gamma_{\rm b}>2$ on $0<l\le l_*$, using continuous extensions at the center.
For the reference slope $\gamma=\gamma_{\rm b}$ we also have $u_1+kW>0$ on $0<l<l_*$.
\end{lemma}
\begin{proof}
Using $G_r=-2\psi/r$ and $b_r=-rT$, we combine the derivative of $bf^2/r^2$ with $\psi/r$ to obtain
\[
 \frac{G(r)}2
 =\frac{b(r)f(r)^2}{r^2}-
 \int_r^\infty\left\{(f_\rho-fv)^2+Tf^2+
             \frac{2b(1-b)f^2}{\rho^2}\right\}\frac{d\rho}{\rho}.
\]
The integral is strictly positive and remains convergent at $r=0$. From $M_0=(1+a)Sb/r$ and $F'=rG/M_0$
we obtain $F'<2/(1+a)=2(1-c)$, with strict inequality also at the center.
To see the sign of the slope and evaluate the coefficients at the center, put $\Pi=r^2G/S$. Then
\begin{equation}\label{stress:inside}
 \gamma_{\rm b}=4-\Pi+\mathcal E,\qquad
 \mathcal E=\frac{2}{S(r)}\int_0^r(1-a)Sv\,[2-(1+a)b]\,\dd t .
\end{equation}
All factors under the integral are evaluated at $t$. Indeed, differentiate
$S(\gamma_{\rm b}-4)+r^2G=2(m+F-S-2T)+r^2G$
and use $F_r=-rG$, $S_r=2aSv$ and $T_r=-Sv$. The integration constant vanishes by \eqref{stress:moment} at zero.
Now $\Pi=b(1+a)F'<2b$ and $\mathcal E>0$ at positive radii, so $\gamma_{\rm b}>2$. For the reference choice, \eqref{ct7:coeff} yields
\begin{equation}\label{stress:linear}
 (1+a)S(u_1+kW)=2(1-a)+\Pi(1-b)/b+\mathcal E>0 .
\end{equation}
At the center $\Pi<2$ by the same strict integral estimate, while $\mathcal E=O(r^4)$ since $1-a,1-b=O(r^2)$.
\end{proof}

All terms in \eqref{stress:inside} are smooth in $r^2$ at zero. The right-hand side of \eqref{stress:linear} vanishes there to order at least two in $r$, so the quotient by $S$ is smooth as well.
Near the lower endpoint, the radial equations for the unit vortex and $T\sim v\sim l$ give
$|c'|=O(l^{-1})$, $d'=O(l)$, $d''=O(1)$,
$F'=O(l)$ and $F''=O(1)$. For instance, $a=f_r/(fv)$ is bounded and
$f_{rr}/f=-f_r/(rf)+v^2-\lambda Q=O(l)$,
whence $a_r=O(1)$. The remaining estimates follow from the differentiation formulas used to derive \eqref{bo7:C}.
Thus $J_0,\gamma,u_1,X$ are bounded and their first derivatives are $O(l^{-1})$.
At $l=0$ the reference choice $-2J_0/S$ tends to $2(m+1)$ and the linear choice for $1<\lambda\le14$ tends to $2(m+1)+k$. Since the given field satisfies $q,h\ge0$,
we have $|t|=O(l)$. Together with $|\nabla q|+|\nabla h|=O(l)$,
this shows that both multipliers and their gradients are bounded in the exterior. Exponential decay makes the outer cutoff error tend to zero,
and all terms in \eqref{ct7:main} are integrable at infinity.

\subsection{Radial contact and the quadratic form in the deviations}\label{sec:forced}

Fix $0<l<l_*$ and take the linear multipliers in \eqref{ct7:coeff}.
At this level $s=S-2t$, $h=T-t$ and $B=B_0+kt$. The constraints $q,h,s\ge0$ give exactly $-Q\le t\le\min(T,S/2)$.
Write $N_i,A_i,R_i$ for the coefficients of $t^i$ in $N,A,R$, respectively.
The choice of $u_1$ makes $H_1$ vanish at $t=0$. More precisely, put
\[
 U_0=u_1/k+W,\qquad \mathcal H=\gamma'/k-2U_0,\qquad B_{20}=-2U_0'+2X/d .
\]
Then $H_1=kt\mathcal H$, so completing the square affects only $A_2$.
The degrees of $N,A,R$ are at most three, two and one, respectively. Substitution gives
\[
 \begin{aligned}
 R_1&=2(C'+WK^2/2)=2(C-R_0)/S,\\
 N_1&=-F+(kS-2B_0)X+B_0F'+\gamma(1-c)(\lambda Q-aT)-WB_0^2,\\
 N_2&=k+\gamma-2kX+(kS-2B_0)kU_0-k^2SW/2,\qquad
 N_3=-k^2(2U_0-W),\\
 A_2&=k B_{20}-k^2\mathcal H^2/(4\gamma).
 \end{aligned}
\]

\begin{lemma}[Radial contact]\label{ct7:contact}
The constant and linear terms at $(z,t)=(d,0)$ vanish. Equivalently,
\begin{equation}\label{ct7:jets}
 N_0=R_0d^2,\qquad A_0=-2R_0d,\qquad N_1+dA_1+d^2R_1=0 .
\end{equation}
\end{lemma}
\begin{proof}
Substitution of $J_0$ gives
$N_0=\lambda Q^2-T^2+TF+SB_0 X+SWB_0^2/2=R_0d^2$
by \eqref{bo7:touch}.
The other two cancellations are linked. If we leave $F''$ unevaluated, the residuals $A_0+2dR_0$ and $N_1+dA_1+d^2R_1$ are respectively $S/(2d)$ and $-1$ times the difference between the two sides of
\[
 dF''+(d'-B_0)F'=\frac{\psi}{S}(2-F').
\]
Indeed, $SdF''=2\psi-G-M_0M_0'F'$, and
$G=M_0 F'/r$. The formulas for $d',M_0'$ following \eqref{bo7:touch}
and $d+\psi=2M_0v$ give the equation.

For clarity, let $E=e/M_0$. Then
$Cd=F'/2+FE$, $X=F'+Cd-WB_0$ and $SdE'=dE-T-SB_0E$.
Since $2WK-W'/2=W'-X/d$ and $B_0'=1+kc$, we obtain
\[
 \begin{aligned}
 A_0&=2c-1-X+S\big[F''+(Cd)'\big]+(1-c)F'-W(T+B_0)-SB_0X/d,\\
 A_0+2dR_0&=(2c-1)(1-F'/2)+\frac S{2d}\big[dF''+(d'-B_0)F'\big]=0 ,
 \end{aligned}
\]
where $1-2c=\psi/d$. For the linear term, differentiate
$kSU_0=(1-c)\gamma-2+F'$ and use
$d c'=(1-c)(\lambda Q-aT-\psi/S)$ from the radial equations.
This cancels both $\gamma'$ and $\gamma$ in $N_1+dA_1$. Using $X=F'+Cd-WB_0$ again gives
\[
 \begin{aligned}
 N_1+dA_1+d^2R_1
 &=B_0F'-dF''+\frac{\psi}S(2-F')-2Cdd'+W\big[(B_0-d')^2-B_0^2\big]\\
 &=(B_0-d')F'-dF''+\frac{\psi}S(2-F')=0 .
 \end{aligned}
\]
In the last line we used $2Cd=F'+W(d'-2B_0)$.
\end{proof}

Expanding about $z=d$ and using \eqref{ct7:jets} now gives
\begin{equation}\label{ct7:fact}
 N+Az+Rz^2=R(z-d)^2+t(z-d)(A_1+2dR_1+tA_2)+t^2(N_2+dA_2+tN_3).
\end{equation}
Write $\rho=dR/k=\rho_0+t\rho_1$ and $\bar A_1=A_1/k$, and set $X_t=\bar A_1+2\rho_1+tB_{20},\,  Y_t=N_{20}+tN_3,\, N_{20}=N_2+kdB_{20}$. The subscript $t$ in $X_t,Y_t$ indicates a parameter only. Undoing the completion of the square in $\nabla t$,
we obtain the density in \eqref{ct7:main}, apart from the first square, in the form
\begin{equation}\label{fin:unc}
 \frac{k\rho}{d}(z-d)^2+kt(z-d)X_t+t^2Y_t
 +\frac{kt\mathcal H}{s}\nabla l\cdot\nabla t+\frac\gamma s|\nabla t|^2.
\end{equation}
Since $|\nabla l|^2=sz$, completing the square in $\nabla t$ requires subtracting only
$k^2t^2 z\mathcal H^2/(4\gamma)$. Writing $z$ as $(z-d)+d$,
the matrix of the quadratic form in \eqref{ct7:fact} becomes
\begin{equation}\label{fin:common}
 \begin{pmatrix}
 k\rho/d & k(X_t+t B_{21})/2\\
 k(X_t+t B_{21})/2 & Y_t+kd B_{21}
 \end{pmatrix},\qquad B_{21}=-k\mathcal H^2/(4\gamma).
\end{equation}
This completion of the square also applies to the nonlinear multipliers below.

For affine multipliers the matrix \eqref{fin:common} is itself affine in $t$. It therefore suffices to test its positive definiteness at $t=-Q$ and $t=\min(T,S/2)$.
Since $R(S/2)=C>0$, the only test needed for $R$ is $R(-Q)>0$. We then have $R_0>0$.
Put $p=R_1/R_0$. Dividing the determinant by $R_0$ gives the endpoint criterion
\begin{equation}\label{ct7:Q}
 1+pt>0,\qquad
 (1+pt)(N_2+d A_2+N_3t)
   -\frac{(N_1-R_0d^2p-d A_2t)^2}{4R_0d^2}>0 .
\end{equation}
The positive definite cone is convex, so these two tests give positivity on the whole interval. The quadratic form can vanish only at $t=0$, $z=d$.

\subsection{Extension beyond the maximum radial level}\label{ct7:high}

A general field may have $l>l_*$. Here there is no matching radius. Instead, we extend the weights from the center and prove a strict lower bound by completing the square directly in $z$.

Set $H=T_*$, $D=4f_r(0)^2$, $A_*=\lambda/2-H$ and $B_*=\lambda/2+H$.
The subscript $*$ denotes evaluation at $l=l_*$. With $v_*=(\lambda/4-H^2)/D$ and $w_*=(2H-m)/D$, we have
\begin{equation}\label{ct7:end}
\begin{aligned}
 W_*&=w_*, &W'_*&=2[v_*-(B_*+H)w_*]/D, & C_*&=(v_*+Hw_*)/D,\\
 X_*&=3v_*-\lambda w_*/2, & \gamma_*&=4(1-v_*), & D(u_*+kw_*)&=A_*+4Hv_* .
\end{aligned}
\end{equation}
Here $u_*$ is the endpoint value of $u_1$. The expansion
$f(r)=f_r(0)r(1-B_*r^2/8+O(r^4))$ gives
\[
 S=Dr^2/4+O(r^4),\qquad 1-a=A_*r^2/4+O(r^4),\qquad
 1-b=Hr^2/2+O(r^4).
\]
Thus $\Pi\to4v_*$ and $F'_*=2v_*$. Equations \eqref{stress:inside} and \eqref{stress:linear} give the last two values in \eqref{ct7:end} directly. The remaining ones follow from $d'_*=2(B_*+H)$, $W=F/d$ and \eqref{bo7:C}.

For $\nu=l-l_*\ge0$, take $Q=1/2$, $c=0$ and $t=-s/2$, so that $h=H+\nu+s/2$.
Let $a_*=-W'_*/w_*$, $P=1+a_*\nu$ and $Z=2v_*-\lambda w_*/2-u_*s/2-w_*\nu$,
and put
\begin{equation}\label{ct7:ext}
 W=w_*/P,\quad C=C_*/P^2,\quad K=(W'/2-C)/W,\quad
 J=-s\gamma_*/2,\quad U=-\gamma_*/4+Z/P .
\end{equation}
At $\nu=0$, both choices give $t=-s/2$, and
$-\gamma_*/4+2v_*-\lambda w_*/2=X_*-1$. Thus $U,J$ agree in the original variables on the whole interface, including $s>0$. The definitions of $a_*$ and $P$ also match $W,W',C$. We first perform the polynomial calculations and then show that $a_*>0$.
Write $E=u_*+kw_*$. Using $H_1=sE/P-\gamma_*$ and $C_*+a_*w_*/2=w_*(\lambda/2+3H)/D$ gives
\[
\begin{aligned}
 \mathcal R=P^3R&=C_* P+s\left(2a_*C_*
             -\frac{w_*}2\left(\frac{\lambda/2+3H}D\right)^2\right),\\
 \mathcal N=PN&=P\left(\lambda q(1-q)-mh+h^2+\frac{\gamma_*s}4(h-\lambda q)\right)
                 +sB(Z+w_*B/2),\\
 \mathcal A=P^2A&=-PZ-s(w_*P+a_*Z)+w_*PV-sB(a_*w_*/2+2C_*)
              +sPE/2-\frac{s^2 E^2}{4\gamma_*}.
\end{aligned}
\]
To bound $N+Az+Rz^2$ from below by $3(s+\nu)^2/4$ it suffices, for $P,\mathcal R>0$, to prove nonnegativity of the quartic
\begin{equation}\label{ct7:bern}
 \mathcal D=(4\mathcal N-3P(s+\nu)^2)\mathcal R-\mathcal A^2
             =\sum_{2\le i+j\le4} d_{ij}s^i\nu^j .
\end{equation}
Indeed, $\mathcal D(0,\nu)=(C_*-w_*^2)P^2\nu^2$. At the origin, $A=-2DC_*$ and $R=C_*$,
and direct differentiation gives $\mathcal D_s(0,0)=4C_*(DE-A_*-4Hv_*)=0$.

\topic{Positivity on the entire half-strip.}
It suffices to consider $0\le s\le1$, $\nu\ge0$. We use the Bernstein basis in $s$ and ordinary powers of $\nu$, so every basis function is nonnegative on this unbounded strip.
Writing $d_{ij}=0$ outside the sum in \eqref{ct7:bern}, we obtain
\[
 \frac{\mathcal D}k=\sum_{i,j=0}^4 b_{ij}\binom4i s^i(1-s)^{4-i}\nu^j,
 \qquad b_{ij}=\sum_{h=0}^i\frac{\binom ih}{\binom4h}\frac{d_{hj}}k .
\]
Here $b_{00}=b_{10}=b_{01}=0$. We check the other $22$ coefficients directly.
Section~\ref{fin:verify} gives affine enclosures of $p_0=D/4$, $g_0=(H-1/2)/k$ and $P_0=(2H-m)/k$
on $117$ parameter intervals covering $0\le k\le44$.
To avoid division by $k$ at the critical endpoint use
\[
 \frac{v_*}k=\frac{1/4-g_0-kg_0^2}D,\qquad \frac{w_*}k=\frac{P_0}D,\qquad
 \frac{DE}k=1/2-g_0+4H\frac{v_*}k .
\]
Compute $C_*/k=(v_*/k+Hw_*/k)/D$ and
$a_*=2[(\lambda/2+3H)/D-(C_*/k)/(w_*/k)]$.
The polynomials $Z,\mathcal A,\mathcal R$ all have a factor $k$.
The script \texttt{high11.py} expands
$(4\mathcal N-3P(s+\nu)^2)(\mathcal R/k)-k(\mathcal A/k)^2$
by polynomial multiplication. The resulting bounds on every interval are
\[
 a_*>.53,\qquad C_*/k>.00020,\qquad
 \partial_s\mathcal R/k>.00016,\qquad b_{ij}>.00012\quad(i+j\ge2).
\]
In particular $P,\mathcal R>0$. The Bernstein weights with $i\ge2$ sum to
$s^2[1+2(1-s)+3(1-s)^2]\ge s^2$. Keeping just the columns $j=0,2$ therefore gives
$\mathcal D\ge .00012\,k(s^2+\nu^2)$. Completing the square yields
\begin{equation}\label{ct7:positive}
 N+Az+Rz^2=R\left(z+\frac A{2R}\right)^2+
 \frac{\mathcal D}{4P\mathcal R}+\frac34(s+\nu)^2\ge\frac34(s+\nu)^2 .
\end{equation}
Vanishing of the left-hand side requires $s=\nu=0$ and $z=D$.

\topic{Arithmetic for the central data.}
The three central quantities share one parameter interval. To preserve that dependence in products we keep the common linear and quadratic terms in the normalized parameter. With scale $U=2^{80}$ the script represents each quantity by
\[
 U^{-1}\big(v+\textstyle\sum_{i=0}^3 d_i\xi_i+q\xi_0^2+[-e,e]\big),
 \qquad |\xi_i|\le1 ,
\]
where $\xi_0$ is the normalized parameter and the other three variables represent the input errors.
The coefficients are integers. For multiplication put $r=e+\sum|d_i|+|q|$ and use tildes for the second factor.
Of the products of nonconstant terms retain $d_0\tilde d_0\xi_0^2$.
The error on scale $U^2$ is at most
$|v|\tilde e+|\tilde v|e+r\tilde r-|d_0\tilde d_0|$.
Divide this bound by $U$, round up and add six units for the six rounded coefficients.
For division by a positive denominator $Y$, form the six quotient coefficients successively by integer division.
In the residual $X-YQ$ each coefficient error on scale $U^2$ is less than the constant numerator of $Y$.
Bound the other terms as for multiplication and divide the residual bound by a certified positive lower bound for $Y$, minimizing the quadratic in $\xi_0$ explicitly.

The same arithmetic is used for the five groups of core data in Section~\ref{fin:verify}.
For each input fit a quadratic to the midlines of its affine enclosures at the endpoints and midpoint of the group.
After subtracting the rounded linear and quadratic terms, enclose the residual on each constituent interval at its endpoints and any interior critical point. Thus the fit requires no bound on interpolation error.
\subsection{A sufficient condition for linear multipliers and rigidity}\label{ct7:conclusion}

\begin{proposition}\label{ct7:rigid}
Fix $\lambda>1$. Suppose that on $0<l<l_*$ the functions $\gamma,R_0$ are strictly positive,
that \eqref{ct7:Q} holds and that the extension in Section~\ref{ct7:high} satisfies \eqref{ct7:positive} with the stated equality condition.
Then every stationary field of degree $n>0$ with $h\ge0$ satisfies $E_\lambda\ge nM$,
with equality only for the minimizing radial unit vortex up to gauge and translation.

\end{proposition}

\begin{proof}
By \eqref{ct7:fact} and the high-level bound, the right side of \eqref{ct7:main} is nonnegative. In the equality case \eqref{ct7:positive} rules out the open set $\{l>l_*\}$. On $\{l<l_*\}$ we have $q=Q(l)$ and $z=d(l)$ almost everywhere and hence everywhere by continuity. These two identities extend to $\{l=l_*\}$, since this level has empty interior. In particular $s=0$ exactly at $l=l_*$.

It remains to show that the radii assigned pointwise all refer to the same center. Off the zeros put $r_0=(T+Q)^{-1}(l)$. The first equation in \eqref{bo7:eq} gives $M_0^2|\nabla r_0|^2=Sd=M_0^2$. Applying the second equation to $l=(T+Q)(r_0)$ and comparing with the radial Laplacian yields $\Delta r_0=1/r_0$. Differentiating $|\nabla r_0|^2=1$ gives $\nabla^2r_0\,\nabla r_0=0$. Thus the eigenvalues of $\nabla^2r_0$ are $0$ in the gradient direction and $1/r_0$ in the tangential direction. Consequently $\nabla^2(r_0^2/2)=\operatorname{Id}$.
Near the center, $T+Q$ is a smooth function of $r^2$ with strictly negative derivative. Consequently $r_0^2$ is smooth and the identity extends to the entire plane.
Hence $r_0^2=|x-x_0|^2+c_0$ for constants $x_0,c_0$, and $|\nabla(r_0^2)|^2=4r_0^2$ forces $c_0=0$. The modulus and the magnetic field therefore coincide with the unit profiles about the same center.
After a gauge transformation equating the magnetic potentials, the Maxwell equation shows that the quotient of the two order parameters is constant away from that point.
\end{proof}

\section{Radial matching and a criterion on a finite interval}\label{iv7:sec}
The matrix in \eqref{fin:common} depends on the unit profile and on two integrals of that profile. To verify its sign we need bounds valid between radial nodes and throughout each interval of coupling constants. We construct a regular solution near $r=0$, a decaying solution on $[16,\infty)$ and a finite system matching them. The matching argument proves existence inside explicit boxes. Uniqueness of the positive radial solution then identifies the enclosed profile.

At critical coupling $T=Q$, $v=f_r/f$ and $F=0$. To work uniformly as $k\downarrow0$, set
\[
 g=(T-Q)/k,\qquad \omega=(v-f_r/f)/k,\qquad P=F/k .
\]
The equations for these variables remain regular at $k=0$. Only the enclosures use this endpoint.
\subsection{Decaying solutions in the exterior and the matching error}\label{tail7:sec}
Here $W$ temporarily denotes $\omega$, $\mu=\sqrt\lambda$ and primes denote radial derivatives. Writing $Q=T-kg$ and $s=1-2Q$, we obtain for $1\le\lambda\le45$
\begin{equation}\label{tail7:sys}
 \begin{aligned}
 T'&=-sv,& v'&=-T-v/r,\\
 g'&=-sW,& W'&=T-\lambda g-(2v+1/r)W+kW^2.
 \end{aligned}
\end{equation}
Prescribing $T,g$ at $r=16$ will determine a decaying solution. What we need at that radius is a linear relation giving $v,W$ in terms of $T,g$ up to a small continuous error.
\begin{lemma}[Exterior matching]\label{tail7:sol}
Given $T(16)=T_0$ and $g(16)=g_0$, write $a=|T_0|$ and $A=a+|g_0|$.
On the three intervals $[1,6],[6,14],[14,45]$, respectively, take
\[
 (A_*,c_1,c_2)=(2\cdot10^{-4},14,214),\quad(10^{-6},52,2700),\quad(10^{-6},120,17000).
\]
If $A\le A_*$, there is a solution on $r\ge16$ depending continuously on $(\lambda,T_0,g_0)$ and satisfying
\begin{equation}\label{tail7:bounds}
 \|v\|_*\le1.26a,\qquad \|W\|_*\le1.7(\mu+1/2)A,\qquad
 \|f\|_*:=\sup_{r\ge16}e^{(r-16)/2}|f(r)|.
\end{equation}
We have $s>0$, and whenever $T_0>0$, also $T,v>0$. With
$p_\mu=1/32-31/(65536\mu)$ and $d_\mu^0=(1+15/(32768\mu))/(1+\mu)$, we have
\begin{equation}\label{tail7:sharp}
 \begin{aligned}
 |v(16)-(1+p_1)T_0|&\le a/65536+c_1aA,\\
 |W(16)-(\mu+p_\mu)g_0+d_\mu^0 T_0|&\le A/64000+c_2 A^2 .
 \end{aligned}
\end{equation}
For $\lambda\le6$, putting $B=1.004(2.52a+5.1kA)\,5.1A$ gives
\begin{equation}\label{tail7:int}
 \int_{16}^\infty r|(2v-kW)sW|\,dr\le17B,\qquad
 \int_{16}^\infty \frac{|(2v-kW)sW|}{r}\,dr\le B/16 .
\end{equation}
\end{lemma}
\begin{proof}
We first separate the decaying and growing modes of the linearized system. The logarithmic derivatives for the two decay rates $1,\mu$ solve the same Riccati equation with different parameters. For $b\ge1$ set $\beta_b=b+1/(2r)-E_b$, where
\[
 E_b(r)=\int_r^\infty e^{-2b(t-r)}\left(E_b(t)^2+\frac1{4t^2}\right)dt .
\]
On $0\le E_b\le Y=1/(8br^2)$ the right-hand side is a contraction in the uniform norm with constant at most $1/2048$.
The upper bound is preserved by $Y'-2bY+Y^2+1/(4r^2)\le0$. Thus $\beta_b'=\beta_b^2-\beta_b/r-b^2$.
For $\mu>1$, subtraction gives
\[
 J:=\frac{E_1-E_\mu}{\mu-1}
 =\int_r^\infty 2E_1(t)\exp\left(-\int_r^t(2\mu-E_1-E_\mu)\,dx\right)dt.
\]
This also gives the continuous extension to $\mu=1$. Using the tangent line to $t^{-2}$ at $r$ twice as a lower bound yields
\[
 1-1/(br)\le8br^2 E_b\le1,\qquad
 (1-1/r)(1-1/(\mu r))\le8\mu r^2J\le(1-1/(8\mu r^2))^{-1}.
\]
Thus $d=(1+J)/(1+\mu)\le.501$, $kd=\beta_\mu-\beta_1$ and $d'=(\beta_\mu+\beta_1-1/r)d-1$, with the last equation at $\mu=1$ obtained by continuity.
At $r=16$ we have $|d-d_\mu^0|\le1/64000$ and $|\beta_\mu-\mu-p_\mu|\le1/65536$.

Let $R=v-\beta_1T$ and $L=W-\beta_\mu g+dT$. By \eqref{tail7:sys},
\[
\begin{aligned}
 T'+\beta_1T&=-R+2Qv,\qquad g'+\beta_\mu g=dT-L+2QW,\\
 R'-(\beta_1-1/r)R&=-2\beta_1Qv,\\
 L'-(\beta_\mu-1/r)L&=-dR-(2v-kW)W+2Q(dv-\beta_\mu W).
\end{aligned}
\]
We solve the first two equations forward from $16$. Boundedness determines the other two components by integration backward from infinity. In each iteration we evaluate the right sides at the input, except that in the term $-dR$ we use the new value of $R$ from the third equation.

Since $\beta_b\ge1$ and $\beta_b-1/r\ge15/16$, the two integral operators have norms at most $2$ and $16/23$ in $\|\cdot\|_*$, obtained by integrating exponentials with rates $1-1/2$ and $15/16+1/2$. For a forcing bounded by $C e^{16-r}$ the backward operator gives at most $16C e^{16-r}/31$.

Consider the closed box in which the component norms of $(T,g,R,L)$ are bounded by $(1.2a,1.7A,.01a,.1A)$,
equipped with the maximum norm with weights $(1.2,1.7,.01,.1)$. Write
$q_b=1.2+1.7k$, $v_b=1.26$ and $w_b=1.7(\mu+1/2)$.
The component norms of $(Q,v,W)$ are bounded by $(q_b A,v_b a,w_b A)$. For the difference of two inputs, replace both $A,a$ by the distance between the inputs.
Substituting the respective upper bounds for $(k,\mu)$, namely $(5,2.5),(13,3.75),(44,6.8)$, gives
\[
\begin{aligned}
 (31/16)c_1&\ge2(1+1/32)q_b v_b,\\
 (31/16)c_2&\ge.501c_1+(2v_b+kw_b)w_b+2q_b(.501v_b+(\mu+1/32)w_b).
\end{aligned}
\]
Hence the last two output components are quadratic, bounded pointwise by $(c_1aA,c_2A^2)e^{16-r}$. Before division by the weights, the four component Lipschitz constants are bounded by
\[
\begin{aligned}
 &2(.01+4q_bv_b A_*)<.04,&&2(.501\cdot1.2+.1+4q_bw_b A_*)<1.49,\\
 &2c_1 A_*<.006,&&2c_2 A_*<.086 .
\end{aligned}
\]
Here the difference of the third outputs is bounded by $2c_1A_* e^{16-r}$ times the input distance. The first two outputs are bounded by $a+.04a$ and $A-a+2(.501\cdot1.2a+.1A+2q_b w_b A_* A)<1.7A$ for $A>0$.
The zero box when $A=0$ is invariant as well. Dividing by the four weights gives a contraction factor below $.88$. The kernels are continuous in the parameters with uniform exponential bounds. Iteration from zero therefore gives a solution continuous in $(\lambda,T_0,g_0)$ in the weighted norm on each parameter group. At $r=16$ the linear approximation errors for $\beta_\mu,d$ and the quadratic estimates for $R,L$ give \eqref{tail7:sharp}.

Since $s\ge1-2q_b A_*>0$ and $(rT'/s)'=rT$, if $T_0>0$ and $T$ had a zero, multiplication by $T$ and integration from that zero to infinity would give
$T\equiv0$ thereafter, contradicting uniqueness. Hence $T>0$, and then $rv=\int_r^\infty tT(t)\,dt$ implies $v>0$.
For $\lambda\le6$, the bounds $|s|\le1.004$ and $w_b\le5.1$ give \eqref{tail7:int}.
\end{proof}

\subsection{Power series at the center and removable singularities}\label{ce7:sec}

Near the origin $S$ and $1-b$ vanish quadratically, while $\omega$ vanishes linearly. On $0\le r\le r_0$ we therefore work with
\[
 x=r^2,\qquad p=S/x,\qquad c=(1-b)/x,\qquad w=\omega/r .
\]
Here $c$ is local to the central expansion. We now use $\mu=(m-1)/k$ for the normalized energy difference. Integer subscripts in the series denote coefficients of $x^n$, so $g_0$ here means $g(0)$. The degree-one equations become
\begin{equation}\label{ce7:ode}
 \begin{aligned}
 p_x&=-p(c+kw),& (xc)_x&=T/2,\qquad T=Q+kg,\qquad Q=(1-xp)/2,\\
 g_x&=-xp w/2,& (x^2w)_x&=x(Q-g)/2+x^2(c+kw/2)w .
 \end{aligned}
\end{equation}
In particular, given $p_0,g_0$, the remaining initial values are
$c_0=1/4+kg_0/2$ and $w_0=(1/2-g_0)/4$. We use the same regularized equations at $k=0$.

Write $H=2-x(2c+kw)$ and $M_c=pH$, so that $-l_r=rM_c$ and $d=M_cH$.
In view of \eqref{bo7:F}, set
\[
 Y=G/k=x M_c w+Q^2-g(T+Q),\qquad Y_x=-M_c w,\qquad
 P=P_0-xJ,\qquad (xJ)_x=Y/2 .
\]
In particular $\mu=2g_0-P_0$ by $F(0)=2T_*-m$. The matrix test will involve two quotients and their first derivatives, namely
\[
 E=\frac{2g-\mu-P}{S},\qquad
 u_{10}=\frac{2(\alpha-E)/(1+a)+Y/M_c}{S},\qquad \alpha=\frac{xw}{b}.
\]
To expose the cancellations set $A=(2g-\mu-P)/x$ and $D=(Y-2A)/x^2$. Then
\[
 (xA)_x=Y/2-xp w,\qquad
 (x^3D)_x=xY_x+2xpw=x^2pw(2c+kw).
\]
Both primitives vanish at zero. The second integrand vanishes to order at least two, so $D$ extends smoothly to zero. The two quotients now take the regular form
\[
 E=A/p,\qquad u_{10}=\frac{2p w+2cA+xD}{p^2H},
 \qquad \frac{d}{dl}=-\frac2{M_c}\frac{d}{dx}.
\]
\topic{Uniform remainder bounds.}
Up to radius $r_0$ we truncate after $x^N$. Beyond it we use step size $h_0$ and order $d_T$. On the respective intervals
$[1,6],[6,14],[14,45]$ take
\[
\begin{aligned}
 (r_0,N,h_0,d_T)&=(1/2,48,1/8,14),\quad(1/2,128,1/16,14),\quad(1/4,64,1/16,27),\\
 (K,P_b,\rho)&=(5,1.6,1.6),\quad (13,3.5,2.8),\quad(44,9,8).
\end{aligned}
\]
Each box satisfies $0<p_0\le P_b$, $-.011\le g_0\le.16$ and $kg_0\le1.1$. Taking
$(C_b,W_b,G_b)=(.8,1/7,.16)$, we claim that $(|p_n|,|c_n|,|w_n|,|g_n|)\le(P_b,C_b,W_b,G_b)\rho^n,\, n\ge0$. The initial data have this bound. For $n\ge1$, the inequality $C_b+KW_b<\rho$ gives the bound on $p_n$ by induction,
and \eqref{ce7:ode} gives
\[
 \rho^{-n}|g_n|\le\eta:=P_bW_b/(2\rho^2)<G_b,\qquad
 \rho^{-n}|c_n|\le P_b/(8\rho)+K\eta/4<C_b .
\]
Finally, set $U=W_b(C_b+KW_b/2)$. Convolution yields $(n+2)\rho^{1-n}|w_n|\le P_b/4+\eta\rho/2+nU<(n+2)W_b\rho $. For the last inequality it suffices to compare values at $n=1$ and slopes.

The series converge absolutely. For two bounded solutions with the same initial data, the integral equations on $[0,\varepsilon]$ for $p,g$
bound the differences of these two components by $O(\varepsilon)$ times the largest difference over the four components. Substitution in the integral equations for $xc,x^2w$ gives the same control on the differences of $c,w$, proving uniqueness.

With $B_1=P_bW_b$ and $B_2=2P_bU$, convolution gives
$|D_n|/\rho^n\le B_2(n+1)/2$ and
$|Y_n|/\rho^n\le 2B_1/\rho+B_2(n-1)/(2\rho^2)$ for $n\ge1$.
From $B_2<2P_b,\ 2B_1/\rho<P_b,\ |Y_0|=|1/4-g_0(1+kg_0)|<P_b$
and the formulas for $(xA)_x,(xJ)_x$, the coefficients of all eight series are bounded by $P_b(n+1)\rho^n$.
Put $z=\rho r_0^2$ and $q=z/(1-z)$. Differentiating the geometric series gives
\[
 \frac{P_b}{r_0^2}\sum_{n>N}n(n+1)z^n
 =\frac{P_b z^{N+1}}{r_0^2(1-z)}
 \big[(N+1)(N+2)+2(N+2)q+2q^2\big]<4\cdot10^{-14}.
\]
In order of increasing coupling, the three bounds for derivatives are below $8.52\cdot10^{-16}$, $8.46\cdot10^{-15}$ and $3.46\cdot10^{-14}$. For function values, multiplying each derivative bound by $r_0^2/(N+1)$ bounds the tails of all eight series by $4\cdot10^{-17}$. For $p,c,w,g$ we can divide once more by $N+2$, since their coefficient bounds omit the factor $n+1$. This gives $6\cdot10^{-19}$. Thus the error radii $10^{-15},10^{-16},10^{-13}$ used for the eight values, the first four values and the derivatives, respectively, remain valid after rounding to binary64.
The code evaluates the series by interval Horner arithmetic, bisecting in $x$ as necessary and requiring every subinterval to pass.
\subsection{Radial matching and identification of the profile}\label{iv7:match}
We now join the central and exterior solutions. At first we allow independent unknowns at all nodes and regard the flow equations as matching constraints. Write $y=(T,g,v,\omega)$, $r_i=r_0+ih_0$ and $r_{j_*}=16$. The central series sends $(p_0,g_0)$ to
$y_0=(1/2-xp/2+kg,g,1/r_0-r_0c,r_0w)|_{x=r_0^2}$.
We then use the exact flow of \eqref{tail7:sys}, denoted by $y_{i+1}=\Phi_i(y_i,k)$, matching at the last node to the solution in Lemma~\ref{tail7:sol}.
We verify $T>0$ and $T+|g|<A_*$ on each terminal box, imposing also $T+|g|<10^{-7}$ in the third group.

\topic{Remainder on one step.}
Write $\tau=r-r_i$ and $L=d_T+1$. Dividing the coefficient of degree $j$ on the right-hand side by $j+1$ gives the next coefficient of the solution.
For $v/r$ the coefficients satisfy $b_j=(v_j-b_{j-1})/r_i$ with $b_{-1}=0$, and similarly for $\omega/r$.
For $0\le\tau\le h_0$ let $I$ enclose a component of the truncated series and enlarge it at both ends by $.1\sup_{w\in I}|w|+10^{-14}$. We recompute the coefficient of degree $L$ for every possible base point on the step and all initial values in the enlarged box. Adding this interval coefficient times $\tau^L$ to the truncation gives an enclosure strictly inside that box, as verified by directed rounding.

Indeed, at a first exit Taylor's theorem would still give this same enclosure, a contradiction. Since $r\ge r_0>0$ and the vector field stays bounded on the box, the solution also cannot cease to exist before reaching the next node. This proves the remainder bound on the whole step.

\topic{Prediction in the parameter.}
Let $k=k_c+hu$, $|u|\le1$ and $y_{-1}=(p_0,g_0)$. Denote the center map by $\Phi_{-1}$. Write
$y_i=s_i+e_i$ and $e_i=\sum_{j=1}^3W_{ij}u^j+\xi_i$, with $\xi_i\in E_i$ in a closed box $E_i$ centered at zero.
To bound the difference between the exact flow and its linear approximation, fix an input. Freeze the Taylor remainders at their actual values for that input, including the remainder of $g$ in the central product $kg$. The resulting expression agrees with the exact map at the input. Compare this expression at the input and at the predictor $\xi_i=0$ using the \emph{same} remainders. This avoids differentiating a remainder.

Let $J_i$ enclose the Jacobian of this expression on the segment joining predictor and input, for all admissible remainders, and let $A_i$ be its fixed midpoint. At the predictor the expression is enclosed by $\sum_{j=0}^3 C_{ij}u^j$, with powers above three absorbed into the cubic coefficient using $|u|\le1$. The mean value formula then gives
\[
 d_i:=\Phi_i(y_i,k)-s_{i+1}-A_i e_i
 \in C_{i0}-s_{i+1}+(J_i-A_i)E_i+\sum_{j=1}^3(C_{ij}-A_iW_{ij})u^j .
\]

\topic{Back substitution and a fixed point.}
Fix $k$ and the input $e$. The residuals $d_i$ are defined by the exact maps on the left above, so they are continuous in the input. No continuous choice of interval remainders is needed. To construct an output $\widetilde e$ consider the affine equations
$\widetilde e_{i+1}=A_i\widetilde e_i+d_i$.
We impose their first two rows in a forward sweep. A backward sweep accounts for the last two rows and the terminal condition. Split $e_i=(X_i,Y_i)$ into pairs for $0\le i\le j_*$. The backward relations have the form
$\widetilde Y_i=\widehat P_i\widetilde X_i+\widehat d_i$.
At the last node, \eqref{tail7:sharp} gives
\[
 \widehat P_{j_*}=\begin{pmatrix}1+p_1&0\\-d_\mu^0&\mu+p_\mu\end{pmatrix},\qquad
 \widehat d_{j_*}=\widehat P_{j_*}s_{j_*}^{(1)}-s_{j_*}^{(2)}+\eta ,
\]
where $\mu=\sqrt\lambda$, $s_{j_*}^{(1)},s_{j_*}^{(2)}$ are the two pairs in the seed and $\eta$ is the continuous exterior error evaluated at $s_{j_*}^{(1)}+X_{j_*}$.

At each node, including the last, take the midpoint $P_i$ of the slope enclosure over the whole parameter cell and replace the relation by
\begin{equation}\label{iv7:round}
 \widetilde Y_i=P_i\widetilde X_i+d_i^*,\qquad
 d_i^*=\widehat d_i+(\widehat P_i-P_i)X_i .
\end{equation}
The correction uses the \emph{input} $X_i$ with its full enclosure. This keeps the slope matrices fixed as the input varies, yet restores the exact slope when $X_i=\widetilde X_i$.
Substituting into the output equations for the preceding step and suppressing the index on $A_i$ gives
\[
 (A_{22}-P_{i+1}A_{12})\widetilde Y_i
 =(P_{i+1}A_{11}-A_{21})\widetilde X_i+
 P_{i+1}d_i^{(1)}-d_i^{(2)}+d_{i+1}^* .
\]
Solving for $\widetilde Y_i$ gives $\widehat P_i,\widehat d_i$ for the next application of \eqref{iv7:round}. At the center split the four rows of $A_{-1}$ into two pairs and solve
\[
 (A_{-1}^{(2)}-P_0 A_{-1}^{(1)})\widetilde e_{-1}
   = P_0d_{-1}^{(1)}-d_{-1}^{(2)}+d_0^* .
\]
Here $P_0$ is the slope matrix at node zero. Each two-by-two determinant interval excludes zero. Starting from $\widetilde e_{-1}$, we now use the first two rows at each step and \eqref{iv7:round} to propagate forward.

The elimination is performed simultaneously on all coefficients. For an output enclosure $\sum_{j=0}^3 D_{ij}u^j$, we verify componentwise that
\[
 D_{i0}+\sum_{j=1}^3 (D_{ij}-W_{ij})[-1,1]^j\subset\operatorname{int}E_i ,
 \qquad [-1,1]^j:=\{u^j: |u|\le1\}.
\]
For each fixed $u$ the map sending $(\xi_i)_i$ to $(\widetilde e_i-\sum_{j=1}^3W_{ij}u^j)_i$ is therefore a self-map of the compact convex product of the $E_i$. It is continuous because the exact flows, the terminal error and the slope corrections are continuous and the rounded matrices are fixed. Brouwer's theorem gives a fixed point.

At this point \eqref{iv7:round} restores every unrounded relation. The first two rows of each step hold by construction. Its last two follow from the backward equation and the restored relation at the next node. Since input and output agree, each affine equation now coincides with the exact flow equation. This gives a matching solution for every $u$, with no need to choose the fixed points continuously in $u$. In evaluating the profile we reduce the degree using $|u^3-3u/4|\le1/4$.

\topic{Identification of the profile.}
At the exterior end $S,T,v>0$. Since $S_r=2S(v-k\omega)$, we have $S$ positive throughout the positive half-line.
Integrating $T_r=-Sv$ and $(rv)_r=-rT$ inward then gives $T,v>0$.
Put $f=\sqrt S$ and $b=rv$. The identities $f_r/f=v-k\omega$ and $(v-k\omega)_r=-\lambda Q-(v-k\omega)/r+v^2-(v-k\omega)^2$ give a positive radial solution of degree one. The expansion at the center and decay in the exterior give finite energy. Hence Proposition~\ref{radunique} identifies this solution with the minimizing profile,
so for $k>0$ we may use \eqref{main:sign} and $G,F>0$. At $k=0$ the unnormalized quantities $G,F$ vanish.

\topic{Integration of the weights.}
Set $Z=\psi/k=(2v-k\omega)S\omega$ and $Y=G/k$. When $\lambda\le6$, use \eqref{tail7:int},
replacing the constants in $B$, namely $1.004,2.52,5.1$, by $1.005,2.53,5.11$. In the remaining two groups,
\eqref{tail7:bounds} and $0<a<1$ give
$0\le Z=(1-a^2)Sv^2/k\le B e^{16-r}$ with $B=1.6T(16)^2/k$.
Since $Z\ge0$ for $k>0$, reversing the order of integration gives
\[
 Y(16)=2\int_{16}^\infty Z(t)\,\frac{\dd t}t,\qquad
 P(16)=\int_{16}^\infty (t^2-16^2)Z(t)\,\frac{\dd t}t.
\]
For the last two groups, integrate the bound $Be^{16-t}$ using $2/t\le1/8$ and $(t^2-16^2)/t\le t$. For the first group use \eqref{tail7:int}. In all cases $Y(16)\in[0,B/8]$ and $P(16)\in[0,17B]$. These intervals give terminal values for the backward integration of $Y_r=-2Z/r$ and $P_r=-rY$.

On each step retain terms through degree $L-1$. For higher powers in products, factor out $\tau^L$ and bound the remaining factor on $[0,h_0]$.
For $Z/r$ use the final coefficient $(Z_L-b_{L-1})/(r_i+[0,h_0])$, where $b_{L-1}$ is the preceding coefficient of the quotient.
In termwise integration, the primitive of $I\tau^j$ vanishing at zero is enclosed by $I\tau^{j+1}/(j+1)$. This also holds for a remainder coefficient varying along the step. For fixed parameter its weighted average belongs to the same interval, since the weight $\tau^j$ is nonnegative. With interval coefficients in the normalized parameter the same assertion follows by evaluating the enclosure at that fixed parameter. Higher terms are again included in the remainder.
Subtract the increment over the step from the right endpoint value to get the constant at the left. Finally, $P_0=P(r_0)+r_0^2J(r_0^2)$ and $\mu=2g_0-P_0$.

\subsection{Interval evaluation of the radial criterion}\label{mid7:sec}
The matching argument encloses the profile itself. We next express the coefficients of \eqref{fin:common} in terms of these enclosures, taking care to cancel any division by $k$ before evaluation. Primes again denote $d/dl$ and $c=Q'$. In the intermediate region set $\alpha=\omega/v$ and $E_0=e/M_0$.
Evaluate $Q=T-kg$ by subtracting coefficientwise. Intersect the enclosure of $Y=G/k$ obtained by backward integration with the algebraic enclosure below.
By \eqref{bo7:F} and the radial equations,
\[
 \begin{aligned}
 Y&=G/k=M_0\omega+Q^2-g(T+Q),&
 P'&=rY/M_0,\qquad M_0^2 P''=2M_0\omega-Y-P'M_0 M_0',\\
 E_0'&=((d-SB_0)E_0-T)/M_0^2,&
 \alpha'&=\frac{\alpha(1+a)-(Q-g+\alpha T)/v^2}{(1+a)S},\qquad a'=-k\alpha'.
 \end{aligned}
\]
Since $g'=\alpha/(1+a)$, the functions $E,u_{10}$ introduced at the center satisfy
\[
 \begin{aligned}
 E'&=\frac{2\alpha/(1+a)-P'+2cE}S,\\
 u_{10}'&=\frac{2(2\alpha'+a'E)/(1+a)^2+P''-2E'/(1+a)+2cu_{10}}S .
 \end{aligned}
\]
On $0\le r\le r_0$ return to $x=r^2$ and $M_c=M_0/r$ as in Section~\ref{ce7:sec}.
Compute $E,u_{10}$ directly from the series. In the next display $c$ denotes the central series for $(1-b)/x$, including $c(0)=1/4+kg_0/2$. Since $M_c(0)=2p_0>0$, we may use
\[
 \begin{aligned}
 &\frac{d}{dl}=-\frac2{M_c}\frac{d}{dx},\qquad
 E_0=\frac c{M_c},\qquad E_0'=-\frac{2}{M_c^2}\big(c_x-E_0(M_c)_x\big),\\
 &P'=Y/M_c,\qquad P''=\frac2{M_c}\left(w+P'\frac{(M_c)_x}{M_c}\right).
 \end{aligned}
\]
We now use $c=Q'$ throughout. Take $\chi=(1-2l)_+^2$ for the linear multipliers and $\chi=0$ for the reference flux in the nonlinear case.
By \eqref{ct7:coeff} we have $\gamma=4+k[S(1+a)\chi-2E]$ and $U_0=u_{10}+\chi$.
Use a bar for division by $k$ and put $\rho_i=dR_i/k$ and $C_b=dC/k$. By \eqref{bo7:C} and \eqref{bo7:touch},
\[
 \begin{aligned}
 \bar W&=P/d,\quad C_b=P'/2+P E_0,\quad
 \bar X=3P'/2+P E_0-\bar W B_0,\\
 \rho_0&=\{Q^2-g(T+Q)+TP+SB_0(\bar X+\bar W B_0/2)\}/d,\\
 \rho_1&=2(C_b'-C_b d'/d)+PK^2,\qquad
 \rho_0=C_b-S\rho_1/2.
 \end{aligned}
\]
The last identity sharpens the enclosures of $\rho_0,\rho_1$. In the coefficient formulas of Section~\ref{sec:forced}, replace
$(\lambda Q-aT)/k$ by $Q-g+\alpha T$ and $\gamma'/k$ by $[S(1+a)\chi-2E]'$.
Let $\bar A_1$ be the linear coefficient in $\widetilde A/k$. When the lower bound for $S$ is positive, the contact identity allows us to intersect its enclosure with $-\bar N_1/d-\rho_1$. The code for the linear multipliers applies this intersection to $\bar A_1+2\rho_1$ using $\rho_1-\bar N_1/d$.
Then \eqref{ct7:Q} reduces to $\gamma,\rho(t)>0$ and
\[
 4\rho(t)(N_2+kd\bar A_2+tN_3)>kd(\bar A_1+2\rho_1+t\bar A_2)^2,\qquad
 \bar A_2=2(k\bar X/d-U_0')-k\mathcal H^2/(4\gamma).
\]
All these expressions are regular at $k=0$. For $S>0$ we may also use $\rho(t)=\rho_0+(2t/S)(C_b-\rho_0)$.

\topic{Joint enclosures in the parameter and the radius.}
Let $u,v\in[-1,1]$ denote the normalized parameter and radius, respectively, using $r^2$ near the center. Retain the terms $X=X_0+uX_1+vX_2+u^2X_{11}+uvX_{12}+v^2X_{22}$. In products use $|u^3-3u/4|\le1/4$ and $|u^2v-v/2|\le1/2$ and their symmetric counterparts, absorbing the errors into the constant term.
In pure fourth powers factor out a square and in mixed powers factor out $uv$, bounding the remaining factors by intervals.
For a quotient $X/Y$, first use formal division through degree one to find $L$, then use $X/Y=L+(X-YL)/Y$.
The residual starts in degree two. Factor out a square from pure cubic terms and $uv$ from mixed terms, bound the remaining factors by intervals, and divide by the enclosure of $Y$ over the whole step.
The full enclosure of the denominator must exclude zero. All coefficients are intervals. When a branch is undecided, ordinary interval evaluation is also available.
For two enclosures of the same quantity we may use either or intersect their ranges. Both C++ programs round binary64 interval endpoints outwards using SSE2, with fast math and contraction disabled.
The initial seeds, midpoints, predictor slopes and trial radii may be approximate. Their stored binary values are used as exact numbers in the subsequent enclosure test. The parameter and radial subdivisions have dyadic endpoints. On each accepted cell $k=k_c+hu$, $|u|\le1$, the midpoint and half-width are exact binary64 numbers. To pass from the matching calculation to the central tests, write each enclosure of $p_0,g_0,P_0$ as a polynomial in $u$ and, if present, an auxiliary variable $v\in[-1,1]$,
\[
 C_0+C_1u+C_2u^2+C_3v+C_4v^2+C_5uv,
\]
with interval coefficients. Store the midpoint $w$ of $C_1$. With directed rounding form
\[
 [L,H]=C_0+[-a,a]+C_2[0,1]+C_4[0,1],\qquad
 a=|C_1-w|+|C_3|+|C_5|,
\]
where $|I|=\sup_{x\in I}|x|$. The resulting enclosure $[L,H]+wu$ uses the same $u$ for all three quantities. The two parameter endpoints and the three triples $(L,H,w)$ are written as hexadecimal binary64 values, which the subsequent tests read as exact dyadic rationals. Comparisons with the thresholds $.0063$, $.11$, $L_\chi$ and the gap $.04$ are made after clearing denominators. For a binary64 upper endpoint $b$ and a decimal threshold $c$, the strict comparison $b<\operatorname{round}(c)$ implies $b<c$ because rounding is to the nearest binary64 number. This applies in particular to the tests at $1.1$ and $.0002$. The inflated tail constants for $\lambda\le6$ exceed those of \eqref{tail7:int} even after rounding, and the rounded $1.6$ exceeds $1.26^2$.
The case $k=0$ enters only as an endpoint of closed boxes. Claims about the actual supercritical profile, including intersections based on \eqref{main:sign}, need only hold for $k>0$. In the linear case, at $r=5$ we also check
$T\le.0063$ and $\omega\ge(1.5+k)(v-k\omega)$, i.e., \eqref{ot7:initial}.
\section{Exterior estimates and the criterion for linear multipliers}\label{ot7:sec}

As $l$ tends to zero, $d$ and $R_0d^2$ both tend to zero. We will estimate the determinant after factoring out their natural scales. This permits an analytic comparison on the whole exterior. First we record an energy bound needed both here and in Section~\ref{fin:outer}, namely $0<m(\lambda)-1<(\sqrt\lambda-1)/2$ for $\lambda>1$.
For the critical unit profile set $w=(1-f^2)/b$. From $rf'=bf$ and $-b'=r(1-f^2)/2$ we obtain $w'=-2f^2/r+rw^2/2,\,  w'=0\ \Longrightarrow\ w''=4f^2(1-b)/r^2>0$. We have $w(0)=1$ and $\liminf_{r\to\infty}w=0$, since otherwise $w'\ge rw^2/4$ eventually, forcing blow-up at finite radius.
Any interior critical point is a strict minimum, which is incompatible with $\liminf_{r\to\infty}w=0$ and $w>0$. Thus $w<1$ for $r>0$, and
\[
 2\int_0^\infty r\left(\frac{1-f^2}2\right)^2\dd r
 =\int_0^\infty(1-f^2)(-b')\dd r<\int_0^\infty b(-b')\dd r=\frac12 .
\]
Thus $D_{\rm c}=1-2B_1(1)>1/2$ in the notation of Section~\ref{sec:sharp}. The upper bound follows from \eqref{rad:criticaltest} with $s=1$ and the lower bound from \eqref{rad:slope}.
\begin{proposition}\label{ot7:comparison}
Suppose the unit profile satisfies
\begin{equation}\label{ot7:initial}
T(5)\le.0063,\qquad 1-a(5)\ge Dka(5),\qquad D=1.5+k .
\end{equation}
Then for $1<\lambda\le14$, at all levels corresponding to $r\ge5$ we have $\gamma,R_0>0$
and \eqref{ct7:Q} holds for all $-Q\le t\le T$.
\end{proposition}

The bounds at $r=5$ in \eqref{ot7:initial} are verified in Sections~\ref{iv7:sec} and~\ref{fin:verify}. We derive the exterior estimates simultaneously for this case and the nonlinear case $13\le k\le44$, $0<l\le.11$. For the latter the initial radial bounds are proved in Section~\ref{fin:entry} independently of the matrix estimates below.

\subsection{Joint estimates for the radial quantities}
The ratios $Z,w$ below measure the two stress integrals in units of the stress difference $\psi$. They have finite limits by the asymptotics in Section~\ref{bo7:sec}. Write $u=1/r$, $J_v=T/v$ and $L=(1+a)/J_v$, and put
\[
 \begin{gathered}
 p=Q/T,\quad \beta=(1-a)/(1+a),\quad
 \theta=(\lambda p-a)/(1-a),\qquad
 \xi=B_0/(TL)=J_v(1+\beta\theta),\\
 Z=rG/\psi,\quad w=F/\psi,\qquad
 X_b=X/(\beta TL),\quad V_b=R_0d/\beta .
 \end{gathered}
\]
By \eqref{main:sign}, we have $p\le a$ and $0<\theta\le ka/(1-a)$.
In the linear case $ka/(1-a)\le1/D$, $ka\le2/7$ and $k(1-\beta)\le2k/(2+Dk)<.47$.
In the nonlinear case $r>2$, $a<.097$, $2Q<.008$, $v<.136$ and $J_v\theta\le3.001v<.409$.
From $d=ST^2L^2$, $\psi=\beta d$, $F'=\beta TLZ$ and the identities \eqref{bo7:C} and \eqref{bo7:touch}, we have
\[
 X_b=\tfrac32 Z+w(u-v-\xi),\qquad
 V_b=(u+\tfrac32\xi)Z-1+w(u\xi-\xi^2/2-T\beta\theta).
\]
In the second identity we used $T^2-\lambda Q^2=\psi-G$.

The equation $-a_r=(\lambda Q-aT)/v-(1-a^2)v$ gives $\nu:=\partial_r\log((1-a^2)S)=(1-\beta)J_v\theta$ and
\[
 J_{v,r}=J_v^2+uJ_v-S,\quad
 Z_r=(2J_v+3u-\nu)Z-2,\quad w_r=(2J_v+2u-\nu)w-Z .
\]
Since $J_v$ determines the coefficients in the equations for $Z,w$, we bound these functions successively, starting with $J_v$. Set $j_0=1-u/2+3u^2/[8(1+u)]$ and $j_+=1-u/2+3u^2(16+5u)/[8(16+21u)]$. In the nonlinear case replace $j_0$ by $j_0+.06u^4/(1+u)^2$. The two rows correspond to the linear and nonlinear cases, respectively.
\[
\begin{array}{c|ccccc|cc}
 R&j_- & Z_- & Z_+ & w_+ & h_0 & V_* & C_*\\\hline
 5& j_0-.00003&\frac1{1+u}+\frac{u^2}{20}&\frac{1.0003}{1+u}+\frac{u^2}8&\frac{.501}{1+1.5u}&.00021&.215&1.283\\[2pt]
 2& j_0-.004&\frac1{1+u}+\frac{.12u^2}{(1+2.4u)^2}&\frac{1.044}{1+u}+\frac{u^2}{10}&\frac{.56}{1+1.5u}&.065&.16&1.36
\end{array}
\]
We claim that $j_0-2Q\le J_v\le j_+$. Indeed, writing $\partial_r=-u^2\partial_u$ and
$\mathcal P(j)=j^2+uj-1-\partial_r j$, we have $\mathcal P(j_0)\le0\le\mathcal P(j_+)$.
Replacing $j_0$ by $j_0-2Q$ and $1$ by $S$ changes the residual by
$2Q(1-2j_0-u+2Q)+2Q_r<0$. Any violation of the bounds would force the absolute difference to grow exponentially to the right, contradicting boundedness.
For $Z,w$ the same comparison from infinity applies. In fact, if $y_r-Ay\ge0$ on a half-line, $A$ has a positive lower bound and $y$ is bounded, then $y\le0$ there by the integrating factor formula. We use
\[
\begin{aligned}
 \partial_r Z_--(2j_++3u)Z_-+2&\ge0,\\
 (2j_-+3u-h_0)Z_+-\partial_r Z_+-2&\ge0,\\
 (2j_-+2u-h_0)w_+-\partial_r w_+-Z_+&\ge0 .
\end{aligned}
\]
Since $\nu\ge0$, the first inequality yields $Z\ge Z_-$. Set $w_-=1/(2+3.2u)$. The inequality $\partial_r w_--(2j_++2u)w_-+Z_-\ge0$ implies $w\ge w_-$, giving $w\ge.37,.277$ in the two cases, respectively.
In the nonlinear case, Section~\ref{fin:entry} gives $\nu<h_0$ and $J_v\ge j_->.809$, so $Z\le Z_+$ and $w\le w_+$.

In the linear case we keep track of the error in terms of $b=1-\beta$ (local notation, distinct from the radial profile). Since $a$ decreases, $b_r\le0$. Moreover $2Q\le2aT\le .0126 b$, $J_v>.899$ and $v<.00701$.
Since $2J_v+u-2av>1/.511$, integration from infinity in the equation following \eqref{main:sign} for $1-a$
and monotonicity of $a$ give $-a_r\le.511ka$. Indeed $y=-a_r$ satisfies $y_r\ge y/.511-ka$ and is nonnegative and integrable. Integrate with the factor $e^{-r/.511}$ to a sequence of endpoints tending to infinity on which $y$ tends to zero. Thus
\[
 \nu/b=J_v\theta=\frac{-a_r}{1-a}+(1+a)v\le .511/D+.01402,\qquad
 \theta<.395,\quad k\theta<.78,\quad \beta\theta<.14 ,
\]
where the last inequality follows from $k/(2+Dk)<1/4.3$. We have $\nu<.355b$, hence $Z\le Z_++ .24b$ and $w\le w_++ .27b$.
Indeed, substitute these upper bounds in the last two comparison inequalities with $J_v,\nu$ in place of $j_-,h_0$.
By $J_v+u>.987$ and $J_v\ge j_--.0126b$, the left-hand sides are bounded below, respectively, by $b[.24(1.974-.355)-.381\cdot1.001],\,  b[.27(1.974-.355)-.381\cdot.501-.24] $, both positive.

\topic{Common leading terms in the discriminant.}
A separate upper bound for $X_b$ and lower bound for $V_b$ would discard their common dependence on $Z$ and $w$. We bound their ratio first for values restricted to the preceding comparison intervals, then estimate the error. In both cases put $\bar w=\min(w,w_+)$, $b=1-\beta$, $\bar J=\max(J_v,j_-)$ and write
\[
 \bar X=\tfrac32Z+\bar w(u-\bar J),\qquad
 \bar V=(u+\tfrac32\bar J)Z-1+\bar w(u\bar J-\bar J^2/2).
\]
Then $\bar X\ge1.5Z_-+w_+(u-j_+)$. The right-hand side exceeds $.93,.88$ in the two cases, respectively, and
\begin{equation}\label{tail:ratio}
 \bar V>V_*,\qquad 4\bar V(C_*-\bar w/2)\ge\bar X^2.
\end{equation}
The differences in \eqref{tail:ratio} increase in $\bar J,Z$ and are concave in $\bar w$. Indeed, $\partial_{\bar J}\bar V=\bar X>0$,
\[
 4\bar V(C_*-\bar w/2)-\bar X^2
 =4C_*\bar V-\tfrac94Z^2-(5uZ-2)\bar w-u^2\bar w^2
\]
and $6C_*j_->4.5Z+5u w_+$, where we use $Z<1.241,1.044$ in the respective cases. Thus we take $Z_-,j_-$ and then $\bar w=w_-,w_+$, relaxing the lower endpoint to $.31$ in the linear case if desired. In the nonlinear case we also have
\[
 \bar X\le1.5Z_++w_-(u-j_-)<1.1,\qquad(2u+\xi)Z\le(2u+1+.409)Z_+<2.
\]
For the rational comparisons in $u$, including the differential inequalities for $\mathcal P$ and $Z_\pm,w_\pm$, substitute $u=x/(1+Rx)$ and clear positive denominators. For a numerator $\sum_{i=0}^{n}a_i u^i$ the coefficient of $x^j$ after multiplication by $(1+Rx)^n$ is $\sum_{i\le j}\binom{n-i}{j-i}R^{j-i}a_i$. The resulting numerators have nonnegative coefficients and positive leading coefficients. These checks use \texttt{tail11.py} for $R=5$ and \texttt{exact12.py} for $R=2$.

Put $y=J_v\theta/\bar X$ and let $X_0,V_0$ denote the expressions for $\bar X,\bar V$ with $\bar J,\bar w$ replaced by $J_v,w$. Direct expansion gives
\begin{equation}\label{tail:joint}
 X_b=X_0-w(v+\beta\theta J_v),\qquad
 V_b=V_0+\beta\theta J_v[X_0-w(v+\beta\theta J_v/2)] .
\end{equation}
In the nonlinear case $X_0=\bar X,V_0=\bar V$, so $V_b>.16$. In the linear case, with $\sigma=3.5$, we have
\begin{equation}\label{tail:ratio5}
\frac{\beta\bar X^2}{4V_b}(1+\sigma y)\le C_*-\bar w/2\le C_*-\beta w/2 .
\end{equation}
Indeed, $0\le w-\bar w\le.27 b$ implies $\beta w\le\bar w$.
From $Z<1.241$ we get $X_0\ge\bar X-.27b$ and $V_0\ge\bar V-.159b$.
Using \eqref{tail:joint} and $.215-.159-.27\cdot.14>0$ yields
$V_b\ge\beta\{\bar V+\theta J_v[\bar X-wv-\bar w J_v\theta/2]\}$. Since $4(C_*-\bar w/2)(1-(wv+\bar w J_v\theta/2)/\bar X)>\sigma$,
we obtain \eqref{tail:ratio5}. Moreover, $V_0\le V_b\le(u+3\xi/2)Z-1$, so $.056<V_b<1.4$.

\topic{A discriminant for both cases.}
We now divide $4NR-A^2$ by the factor $t^2$ forced by radial contact. To keep level derivatives bounded write $D_f=Tf'/\beta$, with the prime denoting $d/dl$. Put
\[
 \gamma_b=-2J_0/S,\quad H_b=(\gamma_b/(1+a)-2+F')/S,\qquad
 \gamma_0=\gamma_b+S(1+a)K_1,\quad H=H_b+K_1 .
\]
Use as reference the linear multipliers in \eqref{ct7:coeff} with $\gamma=\gamma_0$, so that $u_1+kW=H$.
In the linear case take $K_1=k(1-2l)^2$. In the nonlinear case take $K_1=0$ and add
$\delta U=kt\zeta$ and $\delta J=kst(1+a)\zeta$. In the linear case set $\zeta=0$.
Using \eqref{fin:fluxdelta} from the next section, with $Z=(1+a)\zeta,L=0$ in that formula alone, we get
\[
\begin{aligned}
 J_t&=\gamma_0+k(1+a)[(S-4t)\zeta+st\zeta_t],\\
 \frac{TH_1}{\beta t}&=D_{\gamma_0}-2TH/\beta+
 k\big[(2T(1+a)+sD_a)\zeta+Ts(1+a)\zeta_l/\beta\big].
\end{aligned}
\]
When $J_t>0$, write
\[
 \Delta=2T D_H+\frac{\beta}{4J_t}\left(\frac{TH_1}{\beta t}\right)^2,\qquad
 P_R=\frac{R_1}{R_0}=\frac2S\left(\frac{TL[Z+2w(u-v)]}{2V_b}-1\right).
\]
Since $R_0d=\beta V_b$, we obtain from \eqref{bo7:C}, $u\ge v$ and $t\ge-Q$ that
\[
 -2.03\le P_R\le0,\qquad \frac{S(1+tP_R)}s=1+\frac{tTL[Z+2w(u-v)]}{sV_b}>.993 .
\]
In the linear case the last expression exceeds $.997$. Indeed $\beta L^2=(1-a^2)/J_v^2$, and for the lower bound on this last expression one needs only $t<0$, where $s\ge S$. Use
\[
 \frac{QTL[Z+2w(u-v)]}{S V_b}
 \le \begin{cases}
 .0063^2\cdot2.23(1.241+.4\cdot.771)/(.987\cdot.056)<.003,\\
 .004\cdot.11\cdot1.357(1.044+.56)/(.992\cdot.16)<.007 ,
 \end{cases}
\]
respectively. The two quantities that remain to be estimated are the lower right entry of the matrix and the normalized mixed term. We denote them by $\mathcal N$ and $Y$ . In both cases we have
\begin{equation}\label{tail:det5}
 \frac S{s^2}\frac{4NR-A^2}{4R_0t^2}=
 \frac{S(1+tP_R)}s\frac{\mathcal N}s-\frac{\beta}{4V_b}\left(\frac Ys\right)^2 ,
\end{equation}
where at $t=0$ we take one-sided limits and where
\begin{align*}
 \mathcal N&=k+\gamma_0+(ks-2B_0)H-\beta k^2s w/2-\beta SL^2\Delta
       +k[s(\lambda+a)-2\beta T^2 L^2]\zeta,\\
 Y&=ks X_b+\gamma_0\theta/L+(t/T)SL\Delta+k(sJ_v\theta+2TtL)\zeta\\
 &\quad-[B_0(2X_b-Z)+TLw(S+\xi^2)+TSLV_bP_R].
\end{align*}
Indeed, the lower right entry of \eqref{fin:common} is $\mathcal N$ and the off-diagonal entry is $-\beta Y/(2STL)$.
Substituting $T^2(B_{20}+B_{21})/\beta=2TX_b/(SL)-\Delta/k$
cancels $-2kX$ in the lower right entry and replaces, in $Y$, the term $kSX_b$ by $ksX_b$.
The terms involving $\zeta$ follow from the last two identities in \eqref{fin:fluxdelta} and from $(STL/\beta)D_t=sJ_v\theta+2TtL$.
Translation from $z$ to $z-d$ preserves the discriminant of the quadratic polynomial in $z$. Consequently
\[
 4NR-A^2=4t^2\left(R\mathcal N-\frac{\beta^2Y^2}{4S^2T^2L^2}\right),
\]
and $R_0=\beta V_b/(ST^2L^2)$ gives \eqref{tail:det5}. Thus strict positivity of its right-hand side and $R>0$ imply strict positivity of $N+Az+Rz^2$ for $t\ne0$. At $t=0$ the expression is $R_0(z-d)^2$.

\topic{Estimates for linear multipliers.}
For the rest of this section we prove Proposition~\ref{ot7:comparison}. We bound $\Delta$ first, then $\mathcal N$ from below and $|Y|$ from above. Take $\gamma=\gamma_0$ and write $\delta=m-1$. Differentiating with the radial equations gives
\[
\begin{aligned}
 G_b&=(\gamma_b-4)/\beta=2[\delta/\beta+dw-2T(1-p)/\beta]/S,\\
 H_b/\beta&=[G_b/(1+a)+2+TLZ]/S,\qquad
 D_a=[\theta J_v^2-T(1+a)]/S,\\
 D_{\gamma_b}&=2T(-2+TLZ+cG_b)/S,\qquad
 D_{F'}=T[2-(2u+\xi-v-TcL)Z]/S,\\
 D_{H_b}&=\big[D_{\gamma_b}/(1+a)-\gamma_bD_a/(1+a)^2+D_{F'}+2TcH_b/\beta\big]/S .
\end{aligned}
\]
In the linear case, $S>.987$, $s>.974$, $L<2.23$, $B_0\le2T$, $k/\beta\le k+2/D<13.14$ and
$(1-p)/\beta\le(1+a)(1+1/D)$. By the bound in \eqref{rad:sqrt} at $\lambda=14$ and concavity of $m$,
we have $\delta\ge k(m(14)-1)/13\ge .175(\sqrt{14}-1)k/13>.036k$. Substitution gives $3.974+2\delta\le\gamma_b\le4.001+.507k,\, H_b\ge2\beta+(1+\beta)\delta-.026$. Using $0<D_a\le\theta/S$, $cG_b<.34$ and $ak/\beta<1.7$ successively, we obtain
\[
\begin{array}{c|ccccccc}
 & G_b & H/\beta & D_{\gamma_b} & D_{F'} & D_H & TH_1/(\beta t) &\Delta\\ \hline
 \text{Lower bound}&-.086&0&-.027&0&-2.4&-.78&-.04\\
 \text{Upper bound}&6.67&22.1&0&.013&.071&.78&.04
\end{array}
\]
Here $H_b/\beta<8.9$, $D_H=D_{H_b}-4Tk(1-2l)/\beta$ and
$-2Tak/\beta-4T(1+a)k/\beta\le D_\gamma-D_{\gamma_b}\le k\theta$.
Since $Q\le aT$, we have $S(1+a)\ge1$, $K_1\ge(1-8T)k$ and
\[
 kK_1=k^2(1-2l)^2\ge (1-4T)k^2-4Ta k^2
 \ge (1-4T)k^2-\tfrac87Tk ,
\]
where the last step uses $ka\le2/7$. Using $\beta L^2<1.24$, $s\le1$ and $k(1-\beta)<.47$, we get
\[
 \begin{aligned}
 \mathcal N/s+\beta k^2 w/2
 &\ge k+\gamma_b+K_1+kH_b+kK_1
       -(4T\cdot22.1+1.24\cdot.04)/.974\\
 &\ge 3.974-2\cdot.47-(4T\cdot22.1+1.24\cdot.04)/.974\\
 &\quad +(4-8T-.026-\tfrac87T+2\cdot.036)k
            +(1-4T+.036)k^2\\
 &>n:=2.35+3.98k+1.01k^2 .
 \end{aligned}
\]
In the bracket in $Y$, substitute $P_R,X_b,V_b$, use $v\xi=T(1+\beta\theta)$ and divide by $TL$ to obtain
$2-(2u+\xi)Z+w(1-2l)+TL[Z+2w(u-v)]\in[0,3]$.
By $k(X_0-\bar X)\le.0126\bar w kb<.003$, $X_b>0$ and
\[
 \gamma/[s(1+a)]-\beta wk\le2.06(1+\beta)+k(1.288-.109\beta)\le4.12+1.18k ,
\]
we get $|Y|/(s\bar X)\le k+.17+(4.12+1.18k)y$. In view of \eqref{tail:ratio5}, it suffices to show
\[
 (1+3.5y)n>1.288\,[k+.17+(4.12+1.18k)y]^2 .
\]
Indeed, applying this inequality both at $0$ and at the given $y$ gives $n>1.288\,D_*$ with
\[
 D_*=\max\left\{k^2,\frac{[k+.17+(4.12+1.18k)y]^2}{1+3.5y}\right\}.
\]
Since $.997\cdot1.288>1.283$, we have
$.997(n-\beta wk^2/2)>(1.283-\beta w/2)D_*$. By \eqref{tail:ratio5} this implies strict positivity in \eqref{tail:det5}.
In the cases $k\le2$ and $k\ge2$, the estimate $y\le(.511/D+.01402)/.85$ gives the respective upper bounds $.47,.22$.
By concavity first in $y$ and then at the endpoints in $k$, it suffices to check the four corners of each rectangle. The difference exceeds $.4$ at each corner. This proves Proposition~\ref{ot7:comparison}.
\section{Flux corrections for bounded coupling}\label{fin:sec}
For $14\le\lambda\le45$ we keep the radial weights and modify the multipliers $U,J$. The correction will preserve the cancellations in Lemma~\ref{ct7:contact} while allowing different estimates for $q>Q(l)$ and $q<Q(l)$. We first justify the exterior bounds used in the preceding section.
\subsection{Initial bounds for the exterior in the nonlinear case}\label{fin:entry}
Retain $k=\lambda-1$, $\mu=(m-1)/k$, $g=(T-Q)/k$ and $g_0=g(0)$. For $\lambda\ge14$ set $x=\lambda r^2$ and write $J=T/v$, $u=1/r$ and
\[
 P=1+\frac32r+\frac r{4+8r},\qquad H=\frac{r(17-5r+2r^2)}{2+r^3},\qquad M_f=-\log f .
\]
Let $U_0=1-P'/(2P)$, with primes in this subsection denoting differentiation in $r$. Since $U_0^2+uU_0-U_0'>1$, with numerator of the difference
$240r^4+264r^3+92r^2+29r+8$, backward comparison with $J'=J^2+uJ-S$ followed by integration gives $J\le U_0\le U:=1-2/(4r+3),\, b\ge e^{-r}\sqrt P$. We first prove that for $r\ge3/4$ we have $\lambda M_f\le Hv^2$. At $r=3/4$, by \eqref{floor},
$xM_f\le x(1-y^2)/(2y)<2.1<He^{-2r}P$. The second inequality requires only
$341x^3+3430x^2-98098x+605052>0$, which follows from $x^3\ge192x-1024$.
By $Q=f\sinh M_f$, we have $Q/M_f\ge f>3/4$. With $D=-\partial_{rr}-u\partial_r+\lambda Q/M_f$, we get $DM_f=(1-a^2)v^2\le v^2$ and
\[
 \frac{D(Hv^2)}{v^2}=-H''+(4J+3u)H'+[\lambda Q/M_f-2S-2(J+u)^2-2u^2]H\ge\lambda .
\]
Indeed, since $H>3/2$ and $H'<uH$, it suffices to take $J=U$ and use $14f-2S\ge6(1+S)\ge6(1+y^2)$.
For $y^2$ use \eqref{floor} with $x=14r^2$. After clearing positive denominators, we only have to check that
$-H''+(4U+3u)H'+[6(1+y^2)-2(U+u)^2-2u^2]H-14$ has positive numerator $p$.
Expanding $p(3/2+z)$ and $(1+z)^{16}p((3/4+3z/2)/(1+z))$ gives strictly positive coefficients.
The function $Hv^2-\lambda M_f$ is positive at $3/4$, tends to zero at infinity and has nonnegative image under $D$. The claim follows by the maximum principle.

Put $w=\sqrt r M_f$. Then $(\sqrt\lambda-\partial_r)(\sqrt\lambda+\partial_r )w\ge(1-a^2)\sqrt r v^2$.
Integrating the first-order inequality for $(\sqrt\lambda+\partial_r)w$ from infinity gives
\[
 (\sqrt\lambda+\partial_r)w(r)\ge
 \int_r^\infty e^{-\sqrt\lambda(t-r)}(1-a(t)^2)\sqrt t\,v(t)^2\dd t .
\]
Since $v'/v=-(J+u)\ge-(U+u)$ and $U+u$ is decreasing, $v(t)\ge v(r)e^{-(U(r)+u(r))(t-r)}$ for $t\ge r$. Using the monotonicity of $a$, the identity $M_f'=-av$ and the preceding bound for $M_f$ gives
\[
 a\le v\left[\frac{(\sqrt\lambda+u/2)H}{\lambda}-\frac{1-a^2}{\sqrt\lambda+2(U+u)}\right].
\]
Since $H>1$, the bracket decreases in $\lambda$. For $r\ge2$ we have $H<3.001$, and \eqref{floor} gives $2Q\le u^2/4$. The lower bound of Section~\ref{ot7:sec} can now be improved to $J\ge j_0-Q$, since the residual changes by
$Q(2-2j_0-u+Q)+Q_r<0$. If also $T\le.11$, we first get $J>.78$ and then use $Q\le Hv^2/14$ to obtain $J>.809$.
If $T(2)\le.11$, this improvement at $r=2$ gives $T(2)=J(2)v(2)>.809e^{-2}\sqrt{P(2)}/2>.11$, a contradiction.
Thus when $l\le.11$, we have $r>2$, $v<.136$ and $2Q<.008$. Dropping the negative term in the upper bound gives $a<.117$, and substitution back yields $a<.097$. Moreover,
\[
 \theta\le\lambda Q/T\le Hv/J<1,\qquad
 \nu\le 2a(Hv-Ja)/(1-a^2)<.065 .
\]
\subsection{Fluxes preserving radial contact}
We return to level derivatives. The correction will contain $\nabla t$, so we first compute $\Delta t$. For $0<l<l_*$ and $s>0$ write $D_t=1-2c+s a'/(1+a)$ and $M_t=s(\lambda+a)-2d(1-2c)/S$.
By \eqref{main:sign} we have $a'=da/dl>0$, hence $D_t>0$.
Using $\nabla h=(1-c)\nabla l-\nabla t$, $\Delta l=sB-z$ and
$\operatorname{div}(\nabla h/s)=h$, we find
\begin{equation}\label{fin:deviation}
 \Delta t=(1-c)[tM_t-D_t(z-d)]
 +\frac2s[(1-2c)\nabla l\cdot\nabla t-|\nabla t|^2].
\end{equation}
To see the signs of the two gradient terms, use $t=l-h-Q(l)$ and $\nabla s=-2(c\nabla l+\nabla t)$. Then
\[
\begin{aligned}
 \Delta t&=(1-c)(sB-z)-c'sz-sh-\nabla h\cdot\nabla s/s,\\
 \nabla h\cdot\nabla s
 &=-2\big[c(1-c)sz+(1-2c)\nabla l\cdot\nabla t-|\nabla t|^2\big].
\end{aligned}
\]
The terms independent of $\nabla t$ combine to $(1-c)[s(\lambda Q-aT+t(\lambda+a))-D_tz]$. On the radial vortex $t=0,z=d$, so $S(\lambda Q-aT)=dD_0$. Now use $sD_0-SD_t=-2t(1-2c)$ to obtain \eqref{fin:deviation}.

In \eqref{ct7:coeff} take $\gamma_{\rm b}=-2J_0/S$ as the reference value.
Then $J=-s\gamma_{\rm b}/2$ and $\mathcal H_{\rm b}=-2(1-2c)\gamma_{\rm b}/(kS)$.
To \eqref{fin:unc} add the divergence of the flux
\begin{equation}\label{fin:adapted}
 kt Z\nabla t+kt^2L\nabla l
 =\delta U\nabla l-\frac{\delta J}{s}\nabla h,\quad
 \delta U=kt((1-c)Z+tL),\quad\delta J=kstZ .
\end{equation}
Expand using \eqref{fin:deviation}, $\Delta l=sB-z$ and $|\nabla l|^2=sz$,
and write $z$ as $(z-d)+d$. Then $\rho$ is unchanged, and the other four coefficients have increments
\begin{equation}\label{fin:fluxdelta}
 \begin{aligned}
 \delta\gamma&=k\partial_t(st Z),&
 \delta\mathcal H&=s Z_l+2(1-2c)Z+s(2L+tL_t),\\
 \delta X_t&=-(1-c)D_t Z+t(sL_l-L),&
 \delta Y_t&=k[(1-c)M_t Z+sBL+d(sL_l-L)].
 \end{aligned}
\end{equation}
The two coefficients involving $\nabla t$ absorb all derivatives of $Z$. The remaining increments multiply only $t(z-d)$ and $t^2$, so the contact conditions are preserved automatically.

Throughout $14\le\lambda\le45$ take
\begin{equation}\label{fin:choice}
 \begin{gathered}
n_t=1+4\max(t,0),\quad\zeta=\chi(l)/n_t,\quad
 b=(b_0(l)+tb_1(l))/n_t,\quad j=j_0(l)/n_t,\\
 Z=(1+a)\zeta+tj,\quad L=b-(1-c)j,\quad
 \delta U=kt(\zeta+tb),\quad \delta J=kst Z .
 \end{gathered}
\end{equation}
Here $b$ denotes a coefficient of the flux. We may choose $b_0,b_1,j_0$ separately on the two sides of $t=0$. Only the common value of $\chi$ enters the first derivatives of $\delta U,\delta J$ there, so these derivatives agree across the interface.

\subsection{Positivity of the quadratic form}
The matrix after the flux correction need no longer be affine. The main difficulty is the quotient $\mathcal H^2/\gamma$ from completion of the square. Its sign in the energy density allows us to bound it from above. Indeed, let $\mathcal E(\eta)$ denote the quadratic form associated with \eqref{fin:common} for $B_{21}=-\eta$, evaluated on $(z-d,t)$. Then
\[
 \mathcal E(\eta_1)-\mathcal E(\eta_2)=kt^2z(\eta_2-\eta_1).
\]
Since $z\ge0$, increasing $\eta$ decreases the quadratic form on the pairs of interest.
\begin{lemma}\label{fin:matrix}
For \eqref{fin:choice} with $j=b_1=0$ on the negative side, take $m=1$ on $[-Q,0]$ and $m=3$ on any positive-side subinterval. In the Bernstein basis of degree $m$, denoted by $B_i$, expand
$G=n_t^2\gamma$ and $H=n_t^2\mathcal H$. Suppose $G_i>0$ and put
\[
 \mathcal B=\frac{k}{4}\sum_{i=0}^m B_i H_i^2/G_i,\qquad
 (x,y,w)=\big(n_t^2\rho,n_t^2 X_t-t\mathcal B,n_t^2Y_t-kd\mathcal B\big).
\]
If the Bernstein coefficients of degree $m+1$ satisfy
\begin{equation}\label{fin:pd}
 x_i>0,\qquad 4x_iw_i>kd\,y_i^2 ,
\end{equation}
then $\gamma>0$, and for $z\ge0$ we have $\mathcal E(k\mathcal H^2/(4\gamma))\ge0$ with equality only when $t=0,z=d$.
\end{lemma}
\begin{proof}
On the negative side, $n_t=1,\ j=b_1=0$, so $\gamma,\mathcal H$ are affine and $X_t,Y_t$ are at most quadratic.
On the positive side, \eqref{fin:fluxdelta} and $\partial_t(t/n_t)=1/n_t^2$ show that $G,H$ are at most cubic and $x,y,w$ at most quartic.
The Bernstein weights are nonnegative and sum to one. Thus $G>0$ and weighted Cauchy--Schwarz yields
\[
 n_t^2\frac{k\mathcal H^2}{4\gamma}=\frac{kH^2}{4G}
 \le\frac{k}{4}\sum_{i=0}^m B_i H_i^2/G_i=\mathcal B .
\]
Taking $\eta=\mathcal B/n_t^2$ in the preceding comparison gives
\[
 n_t^2\mathcal E(k\mathcal H^2/(4\gamma))
 \ge kx(z-d)^2/d+ky(z-d)t+wt^2 .
\]
After degree elevation the matrix on the right is a convex combination of matrices with leading entry $kx_i/d$ and determinant $k(4x_iw_i-kd\,y_i^2)/(4d)$. These are positive definite by \eqref{fin:pd}, proving the lemma.
\end{proof}

\topic{From the flux to the polynomial coefficients.}
For direct evaluation the derivatives of $b,j$ can be grouped into
$F_t=s\partial_l b-b-(sj'-2cj)/(1+a)$, where $j'=\partial_l j$ at fixed $t$. Indeed,
\[
 \delta X_t=-D_t\zeta+tF_t,\qquad
 \delta Y_t=k[M_t\zeta+s(Bb-(T-t)j)+dF_t].
\]
To verify these formulas substitute \eqref{fin:choice} into \eqref{fin:fluxdelta} and use
\[
 sc'+(1-c)(1-D_t)=2c/(1+a),\qquad
 tM_t-sB+dD_t=-s(1+a)(T-t).
\]
The second identity uses $dD_0=S(\lambda Q-aT)$. Consequently the derivatives $b_0',b_1'$ enter the matrix only through $\mathcal B-n_t^2F_t$.

For clarity we give the polynomials used in the coefficient test. With $G,H$ as in Lemma~\ref{fin:matrix}, differentiating \eqref{fin:choice} on each side gives
\[
\begin{aligned}
 n_t F_t&=sb_0'-b_0+t(sb_1'-b_1)-(s j_0'-2cj_0)/(1+a),\\
 G&=n_t^2\gamma_{\rm b}+k\{(1+a)\chi(s-2tn_t)+j_0t[s(1+n_t)-2tn_t]\},\\
 H&=n_t^2\mathcal H_{\rm b}+n_t[(2-2a+sa')\chi+s(1+a)\chi']+s(1+n_t)b_0\\
 &\quad+t[s(1+2n_t)b_1+n_t(sj_0'-2cj_0)]-\frac{j_0}{1+a}[s(1+n_t)-2tn_t].
\end{aligned}
\]
On the negative side take $n_t=1$ and $j_0=b_1=0$.

In \texttt{finite/nonlin11/middle7.h} the basis functions are $(1-\sigma)^{m-i}\sigma^i$ in the normalized interval coordinate $\sigma$. Thus a Bernstein coefficient $c_i$ is stored with the factor $\binom mi$. Products use ordinary convolution and degree elevation amounts to multiplication by $(1-\sigma)+\sigma$. On the positive side the arrays \texttt{G}, \texttt{hh} and \texttt{df} represent $4G$, $H$ and $n_t^2F_t$ in this basis. By homogeneity the same binomial factor passes through the quotient $H_i^2/G_i$. Hence \texttt{cost} represents $\mathcal B-n_t^2F_t$, which is multiplied by $t$ and $kd$ in the two subtractions. The negative side uses $F_t=sb_0'-b_0$. In both cases every final matrix is multiplied by a positive scalar, preserving the test \eqref{fin:pd}.

\subsection{A common choice of multipliers in the level variable}\label{fin:mult}
Set $L_\chi=1.39+k/80$ and let $\hat l$ be the projection of $l$ onto $[.11,L_\chi]$. Write
$x=13(\hat l-.11)/(L_\chi-.11+12(\hat l-.11))$ and $y=1-x$. For $t<0$ take $j=b_1=0$. The coefficients for the two signs of $t$ are given by
\[
 \begin{pmatrix}\chi\\ b_0^-\\ b_0^+\\ j_0^+\\ b_1^+\end{pmatrix}
 =\frac y{40}
 \begin{pmatrix}
 74&48&22&7\\0&0&-20&-8\\-170&-93&-5&-16\\0&53&65&-25\\-680&641&96&39
 \end{pmatrix}
 \begin{pmatrix}y^3\\4xy^2\\6x^2y\\4x^3\end{pmatrix}.
\]
For $0<l\le.11$ replace the positive-side coefficients by $b_0^+=32l-7.77,\ b_1^+=4b_0^+$, matching the first column at $l=.11$.
Then $\chi=1.85,j=0$, with $b=32l-7.77$ on the positive side and $b=0$ on the negative side, so that $\delta U,\delta J/s=O(l)$. For $l\ge L_\chi$ the correction vanishes.
Every nonlinear parameter box satisfies $l_*=1+kg_0>L_\chi+.04$. For an independent check, if $g_0\ge L+wu$ on $k=k_c+hu$, the lower bound $1+(k_c+hu)(L+wu)-L_\chi$ is quadratic in $u$. The script \texttt{levels11.py} checks its minimum at the two endpoints and any interior minimum. The flux is continuous and locally Lipschitz at both interfaces, so the weak divergence has no interface term.
\section{Verification on closed boxes at finite radii}\label{fin:verify}
The checks at finite radii have two purposes. For $1<\lambda\le14$ we verify the endpoint conditions \eqref{ct7:Q} up to $r=5$. For $14\le\lambda\le45$ we verify Lemma~\ref{fin:matrix} in the region $.11\le l\le L_\chi$ and return to the affine test for $L_\chi\le l<l_*$. Section~\ref{ct7:high} treats the extension above $l_*$ in both cases.

We use the enclosures of Section~\ref{iv7:sec}. In tightening these bounds we may also use $0\le Q\le aT$, $a'\ge0$,
$Q^2-g(T+Q)=(\lambda Q^2-T^2)/k$ for $k>0$, and the following identity for the linear reference before any nonlinear correction.
\[
 N_{20}+tN_3=k+\gamma+(ks-2B_0)kU_0-k^2sW/2-2kdU_0' .
\]
Here $\gamma=\gamma_{\rm b}$ for the reference in the nonlinear case.

\topic{Covering the intermediate levels.}
For the nonlinear multipliers we check $\rho$ at both endpoints and verify \eqref{fin:pd}. We treat the entire negative interval at once and allow eight levels of bisection on the positive side. At most five were needed. If the order of $T$ and $S/2$ is undecided, we check up to $S/2$, where $\rho=C_b$. This covers the true interval since its upper endpoint is $\min(T,S/2)$.

On a box crossing either level interface we test the smooth rational extension of the intermediate formula throughout the box. The adjoining region has its own proof. We stop at the first node satisfying $100(2T-kg)<11$ throughout the parameter box. Since $l=2T-kg$ decreases strictly, all larger radii are covered by Section~\ref{fin:outer}. A failed parameter box is bisected and accepted only if both children pass. The counts for the two ranges are
\[
\begin{array}{c|rrrr|r}
 \lambda &[1,6]&[6,14]&[14,36]&[36,45]&\text{Total}\\\hline
 \text{Parameter boxes}&25&17&56&19&117\\
 \text{Intermediate checks}&940&1\,256&1\,957&1\,156&5\,309
\end{array}
\]
The last row includes the parents of radial bisections within the final parameter boxes. Counting parent parameter boxes as well gives $5\,444$ checks. For the nonlinear multipliers the successful radial subintervals, including those in the region evaluated by the central series, require $2\,884$ negative intervals and $4\,046$ positive subintervals. The respective matrix degrees are two and four, giving $3\cdot2\,884+5\cdot4\,046=28\,882$ coefficient matrices.

\topic{The remaining levels near the center.}
For $l\ge L_\chi$ the correction vanishes. Combine the central data for $13\le k\le44$ into five groups.
Set $u=16kr^2/9$. On $0\le u\le1$ we first check the uncorrected matrix in \eqref{fin:common},
denoted by $\mathcal M$. This requires only $r^2\le9/(16k)<1/16$. The script \texttt{core11.py} uses $kr^2$ in the series recurrences, dividing the central variables $p,c,D$ by $k,k,k^2$, respectively. For each value or derivative in $kr^2$ the error $2^{-42}$ dominates the bounds of Section~\ref{ce7:sec}, since all rescalings of these tails divide by nonnegative powers of $k$.
Write each resulting series as
$\sum_{i=0}^3 a_i u^i$, absorbing higher terms into the cubic coefficient and truncation errors into the constant term. Treat products in the same way. For division first compute through degree two, then divide the residual by $u^3$ and the original denominator.
To see how to bound the resulting cubic, write it as a weighted sum of its partial sums $\sum_{i=0}^j a_i$, $0\le j\le3$. The respective weights $1-u,u-u^2,u^2-u^3,u^3$ are nonnegative and sum to one.
In the notation of Section~\ref{ce7:sec} put $\varpi=kw/M_c$, $\mathcal V=ku_{10}$ and $E_0=c/M_c$, using the original, unscaled variables. Then
\[
 \varpi=\frac{1-a}{(1+a)S},\quad
 \mathcal V=2\varpi+2kE E_0+\frac{kxD}{pM_c},\quad
 \frac{M_c'}{M_c}=\frac{B_0}{d}+2E_0+\varpi,\quad (kE)'=\gamma_{\rm b}\varpi-\mathcal V ,
\]
where primes are level derivatives. The last two identities follow by differentiating $M_c=pH$ and using $\mathcal H_{\rm b}=-2\gamma_{\rm b}\varpi/k$, respectively. In particular the off-diagonal and bottom-right entries used in the test are given by
\[
 \begin{aligned}
 2\mathcal M_{12}&=dR_1-N_1/d+t(-2\mathcal V'+2kX/d-\gamma_{\rm b}\varpi^2),\\
 \mathcal M_{22}&=k+\gamma_{\rm b}+(ks-2B_0)\mathcal V
 -k^2sW/2-2d\mathcal V'-d\gamma_{\rm b}\varpi^2 .
 \end{aligned}
\]
These expressions have no division by $S$ when evaluated with the central formulas. At $t=-Q,S/2$, the script gives
\[
 \gamma>2.9,\qquad dR(t)>.23,\qquad 4d\det\mathcal M(t)/k>.04,\qquad L_\chi-l\big|_{u=1}>.011 .
\]
The last inequality and $l_r<0$ show that these endpoint tests cover $L_\chi\le l\le l_*$ without further radial subdivision.

\section{Exterior estimates for nonlinear multipliers and rigidity}\label{fin:outer}

\begin{proof}[Proof of Proposition~\ref{fin:comparison}]
By \eqref{virial:charges} and the discussion following it, $n>0$. For $1<\lambda\le14$,
the finite-radius verification in Section~\ref{fin:verify} and Proposition~\ref{ot7:comparison} establish all hypotheses of Proposition~\ref{ct7:rigid}.

It remains to check the exterior for $14\le\lambda\le45$. Here $0<l\le.11$ and the formula for the correction is particularly simple. We will retain its level derivative when estimating the mixed term of \eqref{tail:det5}. This gives a strict bound even at the upper end of the interval in $t$.

Write $p=\max(t,0)$ and $B_*(x)=7.77-32x$.
Then $j=0$ and $\zeta=1.85/(1+4p)$. Take $b=-B_*(l)$ on the positive side and $b=0$ on the negative side. Set
\[
 \varepsilon=1/k,\quad \Gamma=\gamma_b/k,\quad U_*=H_b/k,\quad
 h_v=J_v\theta,\quad g=J_t/k,\quad D=\Delta/k .
\]
By $D_a\ge0$ and Section~\ref{fin:entry},
we have $TL\le h_v\le3.001v<.409$, $S>.992$, $s\ge.78$, $\beta>.823$, $L<1.357$ and $B_0<.166$.
To bound $\Gamma$ and $U_*$, first estimate the normalized energy $\mu=(m-1)/k$. For the lower bound use monotonicity of $m$ and the upper bound for $|\sqrt\lambda-m|$ in \eqref{rad:sqrt}, which gives
\[
 m(14)-1\ge(\sqrt{14}-1)
 \left(1-\frac{2}{1+\sqrt{1+4/\sqrt{14}}}\right)>.49 .
\]
The critical profile estimate of Section~\ref{ot7:sec} and $(\sqrt\lambda-5)^2\ge0$ now give
$.98\varepsilon<2\mu\le(\sqrt\lambda-1)/k\le.1+1.6\varepsilon$.
The same critical profile comparison at $\lambda=4$ gives $2(m(4)-1)<1$.
Applying \eqref{rad:dilate} with $s=1$ and $\lambda_1=4$, we obtain
\[
 2(m(\lambda)-1)<1+\log(\lambda/4)<.89(\sqrt\lambda-1)\qquad(\lambda\ge14).
\]
The second inequality holds at $14$ since $\log(7/2)<1.3$ and $\sqrt{14}>3.74$, and the difference between its right and left sides is strictly increasing. Hence
\[
 4.54\varepsilon<\Gamma<.101+5.64\varepsilon<.538,\quad
 \Gamma/1.097-2\varepsilon<U_*<.40,\quad -.26<D_{U_*}<.06T .
\]
For the last estimate, use $F'\le TLZ,\ G_b<6.26,\ H_b/\beta<8.5$. The differentiation formulas in Section~\ref{ot7:sec} give
\[
 \begin{aligned}
 S^2D_{U_*}&\ge-(4T\varepsilon+\Gamma h_v),\\
 S^2D_{H_b}/T&\le-2(2-TLZ-cG_b)/(1+a)+2-.65\cdot 2/3+2cH_b/\beta ,
 \end{aligned}
\]
where $2u+\xi-v-TcL>.65,\ Z>2/3$.

\topic{Retaining the derivative of the multiplier.}
The exterior discriminant derived in Section~\ref{ot7:sec} already includes the $\zeta$ correction. We now include $b$. By \eqref{fin:fluxdelta} it adds $2sb$ to $\mathcal H$, and the terms it adds directly to $\mathcal N,Y$ in \eqref{tail:det5} are
$k[s(B_0+kt)b+d(sb'-b)]$ and $-kSTLt(sb'-b)/\beta$, respectively. With $b$ held fixed, the coefficient of $b'$ in the quadratic form is exactly $kst^2z$. Let $I=T\mathcal H/\beta$ and $K=SD/T^2+2\zeta-S(sb'-b)/\beta$. Then
\[
\begin{aligned}
 g&=\Gamma+(1+a)\zeta(s/n_t-2t),\qquad D=2TD_{U_*}+\beta I^2/(4g),\\
 I&=\zeta[(2-s/S)T(1+a)+sh_vJ_v/S]-2T(\Gamma/S-bs/\beta).
\end{aligned}
\]
On both sides $D\ge-.52T$ once $g>0$. When $t\le0$, we have $g>.99\zeta$. Since $T(1+a)\le h_vJ_v$, $s/S<2$ and $\Gamma/S<\zeta$, the formula for $I$ gives $0<I\le2\zeta h_v$, hence $D<.32$.

For $t>0$ the choice $b'=32$ gives a favorable term in $K$. We show that it suffices to ensure $K<-15$. Put
\[
 g_-=\zeta[(.992-2p)/n_t-2p]>.4,\qquad
 K_*=\Gamma/.992+B_*(l)(1-2p)/\beta-\zeta .
\]
Then $g\ge\Gamma+g_->0$. From $T(1+a)\le h_vJ_v\le3.001T$ we obtain
$-2K_*\le I/T\le1.85[(1+.22/.992)1.097+3.001]-8.5\cdot.78<2K_*$. Thus
\[
 K\le .12+\frac{\beta K_*^2}{\Gamma+g_-}
 +2\zeta-\frac{.992}{\beta}\left[B_*(l)+32(.992-2p)\right].
\]
The right-hand side increases with $B_*(l)$, since $2\cdot.78(4.25\cdot.78-1.85)>.992\cdot1.85$, $2\cdot.78\cdot.823>.992^2$ and $g_-\le1.85$. We can therefore replace this quantity by $B_*(p)$ and make the same replacement in $K_*$ below. Put $U=.992[B_*(p)+32(.992-2p)]$. After clearing denominators it suffices to show $(U-\beta(15.12+2\zeta))(\Gamma+g_-)>(\beta K_*)^2$.
Since $0<\beta K_*<B_*(p)$, the derivative of the difference with respect to $\Gamma$ is at least $U-18.82-2B_*(p)/.992>1$, evaluated at $p=.11$. Take $\Gamma=.1$ and $\tau=.075$ and set $M=n_t\beta K_*+256(.11-p)(p-\tau)^2$. The last term is nonnegative and cancels the cubic term exactly, so $M\ge n_t\beta K_*$. Outside the square replace $\zeta$ by its secant $\zeta_+=1.85(1-4p/1.44)$. It remains to check
\[
 (U-\beta(15.12+2\zeta_+))\big[.1n_t^2+1.85(.992-4p-8p^2)\big]-M^2>0.
\]
The left-hand side is concave in $\beta$. For $\beta=0,1$, substitute $p=.11x/(1+x)$ and multiply by $(1+x)^4$. The coefficients of $x^i$, divided by $\binom4i$, exceed $7,.41$, respectively.

\topic{Reduction to a single discriminant.}
Temporarily write $W=\beta w$ and $A=S(1+tP_R)/s$. Then $.22<W\le.56$ and $p/1.1\le y=h_v/\bar X<.465$. By \eqref{tail:det5},
\[
 \frac{\mathcal N}{k^2s}=\zeta+tb-W/2+U_*+
 \varepsilon\left[\frac{1+\Gamma}{s}+(1+a)\zeta+bB_0-
 \frac{2B_0U_*+\beta T^2 L^2 K}{s}\right].
\]
On the positive side, $K<0$ and $B_*(l)B_0\le B_*(l)[l+3.001(l/.809)^2]<.71$ give $\mathcal N/(k^2s)>n-W/2$, where $n=\zeta-pB_*(p)+.8\Gamma$.
On the negative side, $A>.993$, $b=0$ and $T^2K=SD+3.7T^2<.32+3.7T^2$ give $.993\mathcal N/(k^2s)>n-W/2$.
To verify both bounds, put $C_0=2\cdot.166\cdot.40$. Subtract $n-W/2$ in the two assertions and divide by $\varepsilon$. Using $U_*>\Gamma/1.097-2\varepsilon$, $\Gamma>4.54\varepsilon>.1$ and $1/\varepsilon\le44$, the respective lower bounds are
\[
\begin{aligned}
 &(1/1.097-.8)4.54+1.284-1+.1-.71-C_0/.78>0,\\
 &(.993/1.097-.8)4.54-.007\cdot1.85\cdot44\\
 &\qquad +.993\left[1.85-1+.1-\frac{C_0+1.357^2(.32+3.7\cdot .11^2)}{.992}\right]>.045 .
\end{aligned}
\]
In the second bound we used $s\ge S>.992$.

In $Y/(ks)$ the three terms containing $t$ combine to give $tTLK/s$. On the positive side use $K<-15,\ s\le1-2p,\ TL\ge p,\ wv\ge.277p$. On the negative side $|t|\le aT$ gives $tTLK/s\le.52aTL<wv$. Since $(2u+\xi)Z<2$, the bracket estimate from the linear case still holds. Consequently,
\[
 -.65<\frac{Y}{ks\bar X}\le
 1+(\zeta+\Gamma/.78-W)y-19.3p^2=:C .
\]
Here we use $.277+15p/(1-2p)\ge21.23p$, and $C>.65$. The lower bound follows from $Y/(ks)\ge.88-.56(.136+.409)-3TL\varepsilon/s+tTLK/s$,
whose last term is bounded below on the positive side by $-TL[.52/s+T(7.77/s+32)/\beta]$ and on the negative side by $-L(.32+3.7T^2)/s$.

Use \eqref{tail:ratio}, \eqref{tail:joint}, $wv/\bar X<.087$ and, on the positive side,
$4(A-1)V_b/(\beta\bar X^2)\ge2.1p^2$. Taking the tangent line for $1/(1.36-W/2)$ at denominator $1.16$, we need only prove
\begin{equation}\label{tail:retained}
 (n-W/2)\left[\frac2{1.16}-\frac{1.36-W/2}{1.16^2}
     +4y(.913-Wy/2)+2.1p^2\right]-C^2>0 .
\end{equation}
For fixed $p,\zeta$ the left side is separately concave in $y,\Gamma,W$. In particular the terms in $y^2W^2$ cancel, leaving the coefficient $-1/(4\cdot1.16^2)$ for $W^2$. We may therefore take $y=p/1.1,.465$, $\Gamma=.1,.538$ and $W=.22,.56$.
In $n,C$ replace $\zeta$ by the lower bound $1.75-4.4p>1.25$.
This decreases the left-hand side, since its derivative with respect to $\zeta$ is at least $.79+4y(.913-.28y)-2y[1+(1.85+.538/.78-.22)y]>0$.
Put $x=p-\tau$ and write the resulting left-hand side as $a_0+a_1x+x^2Q(x)$. At each of the four pairs $(\Gamma,W)$, expansion shows that $Q$ is a concave quadratic. Evaluating at $x=-.075,.035$ gives
\[
 \begin{array}{c|ccc}
 y&a_0>&|a_1|<&Q>\\\hline
 p/1.1&.042&1.42&47\\
 .465&.09&4.1&96
 \end{array}
\]
Completing the square shows that the left-hand side of \eqref{tail:retained} exceeds $.03$. Moreover, $-2.03\le P_R\le0$, $t\le.11$ and $V_b>0$ imply $R=R_0(1+tP_R)>0$.

\topic{Equality in the comparison.}
For $0<l\le.11$ we have proved strict positivity in \eqref{tail:det5} when $t\ne0$, while at $t=0$ the remainder is $R_0(z-d)^2$ with $R_0>0$. On $.11\le l\le L_\chi$ the same conclusion follows from Lemma~\ref{fin:matrix} and Section~\ref{fin:verify}. For $L_\chi\le l<l_*$ the correction vanishes and the two affine endpoint tests apply. Thus $J_t>0$ on the radial range and the remainder outside the two squares is nonnegative, vanishing only at $t=0,z=d$. Section~\ref{ct7:high} excludes equality at higher levels except for contact at the center.
The corrected flux is continuous across the interfaces, and $J=O(s)$ at the cores. At the lower endpoint $|t|=O(l)$, $a'=O(l^{-1})$ and $\zeta,b$ and their one-sided derivatives are bounded. Thus $\delta U,\delta J=O(l)$, their spatial gradients are $O(l)$, and $J_t\to2(m+1)+1.85k>0$. The weak integration argument of Section~\ref{ct7:sec} and the rigidity argument of
Proposition~\ref{ct7:rigid} now give the conclusion.
\end{proof}

\paperpart{IV}{Radial estimates for large parameters}
\section{Parameter dependence of the unit vortex at the core scale}\label{rad:start}
The disk and exterior comparisons in Part~V meet at a radius where the magnetic field of the unit vortex equals $I_1/(2\pi)$. We first locate this radius and then estimate the profiles beyond it, where distance from a zero will replace the radial variable.

We work at the scale of the vortex core. For $L=\sqrt{\lambda}>1$ put $r=L|x|$ and $m=M/\pi=M_1$. We retain the value of the magnetic field at the corresponding point, so $T(r)$ is the original field at distance $r/L$. Part~V will use only $\lambda\ge45$. At the new scale the radial profiles satisfy
\[
 \Delta f=(b^2/r^2-Q)f,\qquad b'=-rT/\lambda,\qquad T'=-Sb/r,\qquad
 S=f^2,\quad Q=(1-S)/2 .
\]
Here $\Delta u=u''+u'/r$. The boundary conditions are $f(0)=b(\infty)=0,\ b(0)=f(\infty)=1$,
and for $r>0$ we have $0<f<1,\ 0<B=rf'/f<b<1,\ T>0$.

Put $v=b/r$ and $a=B/b$. The angular component of $\nabla\arg u-\mathcal A$ in the original coordinates is $Lv$, and the logarithmic slope $B$ is invariant under this change of scale. In particular, \eqref{main:sign} gives
\[
 J=\frac{T}{Lv},\qquad 0<J<\sqrt S,\qquad J'>0,\qquad a'\le0
\]
with primes denoting derivatives in the rescaled radius. Indeed, the
variable $p$ of Section~\ref{sec:unitprofile} satisfies $dp/dr=-v$,
so $a'=-v\,da/dp<0$ and $rJ'/J$ is invariant under the dilation.
In particular $0<T<L v$.
To express the exterior estimates in terms of the drop in magnetic field, set
\[
 w=Sv=-T',\quad E=\frac{B}{Sb},\quad
 D_*=Q-Q^2-2Sv^2-\frac{T^2}{\lambda},\qquad t(r)=m/2-T(r).
\]
By \eqref{rad:traceprime} and \eqref{rad:slope},
$2T(0)=\partial_sM_s|_{s=1}>M_1=m$.
Since $T$ decreases strictly to zero, there is a unique matching radius $R$ with $t(R)=0$.
On $[R,\infty)$, $t$ increases from zero towards $m/2$ and $t'=w$. Thus a lower bound on $t$ gives a lower bound on the radius. It also gives upper bounds on $Q$ and $E=a/S$, since $S$ increases and $a$ decreases. For $\lambda\ge45$ we will show that $w$ decreases from just inside $R$ onwards. We will also prove $D_*<0$ on $(0,\infty)$. This sign controls the part of a radial integral that lies outside a Voronoi cell.

\subsection{Ordering the profiles}
At the origin all profiles satisfy $f(0)=0$ and $b(0)=1$. To compare their first nonzero coefficients, write
\[
 y=f/r,\qquad A=(1-b)/r^2 .
\]
Both functions are regular at the origin, with values $f'(0)>0$ and $T(0)/(2\lambda)>0$, respectively, and vanishing first derivatives.

If $1<\lambda_1<\lambda_2$, then at each fixed core radius $r>0$,
\begin{equation}\label{rad:order}
 f_{\lambda_1}> f_{\lambda_2},\qquad b_{\lambda_1}<b_{\lambda_2}.
\end{equation}
This follows directly from Proposition~\ref{radunique} with the two parameter triples $(1,1,1/\lambda_i)$.
We shall also compare approximate profiles with exact solutions. For this purpose we record the conditions at a point of contact.
Write $\mathcal L v=v''-v'/r$ and set
\[
 D_f(u,v)=\frac{\Delta u}u-\frac{v^2}{r^2}+\frac{1-u^2}2,\qquad
 D_b^\lambda(u,v)=\lambda\mathcal L v-u^2v.
\]
We call two pairs ordered if $u_1\ge u_2,\ v_1\le v_2$. Suppose both pairs are positive and satisfy
\begin{equation}\label{rad:resorder}
 D_f(u_1,v_1)<D_f(u_2,v_2),\qquad
 D_b^\lambda(u_1,v_1)>D_b^\lambda(u_2,v_2).
\end{equation}
Then neither component of two ordered pairs can touch in the interior. Indeed, at a point where $u_1=u_2$ we have $\Delta(u_1-u_2)\ge0$
and $v_1^2\le v_2^2$, contradicting the first strict inequality. If $v_1=v_2$, then
$\mathcal L(v_1-v_2)\le0$ and $u_1^2\ge u_2^2$, contradicting the second.
For piecewise smooth $C^1$ functions we use second derivatives from the same side at each breakpoint.
If we replace $v_1$ in the first pair by its positive part, we need only check the second inequality where $v_1>0$, since $v_2$ is strictly positive.

At the origin we compare the continuous extensions of $Y=u/r$ and $H=(1-v)/r^2$. The order becomes $Y_1\ge Y_2,\ H_1\ge H_2$. With
$\Delta_4 Y=Y''+3Y'/r$ we obtain
\[
 D_f=\frac{\Delta_4Y}Y+2H-r^2H^2+\frac{1-r^2Y^2}2,\qquad
 \frac{D_b^\lambda}{r^2}=-\lambda\Delta_4 H-Y^2(1-r^2 H).
\]
When the first derivatives of $Y,H$ vanish at the origin, $\Delta_4$ there equals four times the second derivative.
Thus, if the inequalities in \eqref{rad:resorder} remain strict in the limit after division of the second one by $r^2$,
contact at the origin is also impossible.

\subsection{Ordering the logarithmic derivatives and the magnetic fields}
The ordering of $f$ and $b$ does not immediately order their derivatives. The next comparison lets us pass from estimates at individual parameter values to bounds on a whole interval.
\begin{proposition}
Let $1<\lambda_1<\lambda_2$ and use the subscript $i$ for the parameter $\lambda_i$.
At each fixed core radius $r>0$ we have
\begin{equation}\label{rad:BT}
 B_1(r)<B_2(r),\qquad T_1(r)<T_2(r),\qquad (A_1-A_2)'(r)<0 .
\end{equation}
\end{proposition}

\begin{proof}
Set $p=f_2/f_1,\ k=(b_2-b_1)/r^2=A_1-A_2$. By \eqref{rad:order} we have $0<p<1,\ k>0$.
In this proof only, write $v=(\log p)'=(B_2-B_1)/r,\ z=-k'$. Subtracting the radial equations gives
\[
 \begin{aligned}
 v'+\frac{1+2B_1}r v+v^2
  &=(b_1+b_2)k-\frac{1-p^2}{2}S_1,\\
 k''+\frac3r k'
  &=\frac{S_2}{\lambda_2}k-\frac{y_1^2 b_1}{\lambda_1}
          \left(1-\frac{\lambda_1}{\lambda_2}p^2\right).
 \end{aligned}
\]
Differentiating gives a coupled system in which the coefficients of $z$ in the first right-hand side and of $v$ in the second are positive.
\[
 \begin{aligned}
 -v''-\frac{1+2B_2}r v'+\left[S_2-\left(\frac{1+2B_1}r\right)'\right]v
 &= (b_1+b_2)z-(b_1+b_2)'k+\frac{1-p^2}{2}S_1',\\
 -z''-\frac3r z'+\left(\frac3{r^2}+\frac{S_2}{\lambda_2}\right)z
 &=\frac{2 y_2^2 b_1}{\lambda_2}v+\frac{S_2'}{\lambda_2}k
   -\frac{(y_1^2b_1)'}{\lambda_1}\left(1-\frac{\lambda_1}{\lambda_2}p^2\right).
 \end{aligned}
\]
The remainders on both right-hand sides are strictly positive, since $S_i'>0$,
$b_i'<0$ and $r y_i'=(B_i-1)y_i<0$.
Also $B_i'=a_i'b_i+a_i b_i'<0$ by \eqref{main:sign} in core coordinates.

To apply the maximum principle to both equations at once, we divide $z$ by a weight harmonic in dimension four. Set
\[
 x=r^2,\qquad C=\frac16+\frac1{3x},\qquad C''+\frac3r C'=0.
\]
In the system for $v,z/C$, the zeroth-order coefficient in each equation strictly exceeds the coupling coefficient.
In view of the sign of $B_1'$, it suffices to prove
\begin{equation}\label{rad:diag}
 S_2+\frac1{x}> (b_1+b_2)C,\qquad
 \left(\frac3{x}+\frac{S_2}{\lambda_2}\right)C>
 \frac{2y_2^2 b_1}{\lambda_2}.
\end{equation}

In core coordinates \eqref{floor} gives $S_2\ge x/(x+8)$. The first inequality follows from $b_1+b_2\le2$ and
\[
 \frac{x}{x+8}+\frac1x-2C=\frac{2x^2-7x+8}{3x(x+8)}>0.
\]

For the second, set $u=x S_2/\lambda_2$. Since $y_1,b_1$ are nonincreasing in $r$,
\[
 1-b_1(r)
 =\frac1{\lambda_1}\int_0^r tT_1(t)\,dt
 \ge\frac1{2\lambda_1}\int_0^r s S_1(s)b_1(s)\,ds
 \ge\frac{xS_1(r)b_1(r)}{8\lambda_1}\ge\frac{u b_1(r)}8.
\]
Hence $b_1\le(1+u/8)^{-1}$. Substituting into the second inequality in \eqref{rad:diag} reduces the claim to
\[
 \left(\frac{\lambda_2}{S_2}+\frac2u\right)(3+u)(8+u)>96 .
\]
Here $\lambda_2/S_2>1$ and
\[
 (u+2)(u+3)(u+8)-96u=u^3+13u^2-50u+48
 \ge13u^2-47u+46>0,
\]
where we used $u^3\ge3u-2$. This proves \eqref{rad:diag}.

Substituting $z=C(z/C)$ in the second equation introduces a first derivative of $z/C$ but leaves its zeroth-order coefficient unchanged after division by $C$, since $C''+3C'/r=0$.
Both $v,z/C$ tend to zero at the origin and at infinity. If either function is nonpositive in the interior,
the minimum over both functions is nonpositive and attained at an interior point. Evaluating the corresponding equation there
contradicts \eqref{rad:diag} and the strict positivity of the remainder. Thus $v,z>0$.

It remains to order the magnetic fields. To compare their values at the origin, we first return to a common physical radius.
Let $\rho_0=\sqrt{\lambda_2/\lambda_1}$. Apply Proposition~\ref{radunique} to
$(f_2(\rho_0 r),b_2(\rho_0 r))$ and $(f_1(r),b_1(r))$.
The corresponding triples are $(1,\rho_0^2,1/\lambda_1)$ and $(1,1,1/\lambda_1)$,
so $b_2(\rho_0 r)\le b_1(r)$.
Comparing the quadratic terms at the origin gives $T_2(0)\ge T_1(0)$.

Finally, let $\mathcal P_i=\partial_r^2+(1-2B_i)\partial_r/r-S_i/\lambda_i$.
Since $T_i'=-S_i b_i/r$, we have $\mathcal P_i T_i=0$. Thus
\[
 \mathcal P_2 T_1=\frac{2(B_1-B_2)}r T_1'
      +\left(\frac{S_1}{\lambda_1}-\frac{S_2}{\lambda_2}\right)T_1>0.
\]
Consequently $\mathcal P_2(T_2-T_1)<0$. By the ordering at the origin and the common zero limit at infinity,
$T_2-T_1$ is strictly positive in the interior.
\end{proof}

\section{Enclosures for the radial profiles on a bounded parameter interval}\label{rad:finite}
For $45\le\lambda\le196$ we establish the bounds
\[
 2.196<m<2.846,\qquad 2.43<R<3.81 .
\]
To bound $Q,w,E$ at specified values of $t=m/2-T$, we need bounds $m_\pm,R_\pm$ on each parameter interval. We use spacing $1/8$ on $[45,48]$ and $1$ on $[48,196]$.

At each of the $173$ nodes, the files in \texttt{v14/pair} specify piecewise polynomials $g,\beta$ approximating $f,b$. Write $y_0=g/r$, $A_0=(1-\beta)/r^2$ and $B_0=rg'/g$, with continuous extensions at zero. On the entire half-line we have
\begin{equation}\label{rad:output}
 \left|\frac{y}{y_0}-1\right|\le 3\cdot10^{-8},\qquad
 \left|\frac{A}{A_0}-1\right|\le 11\cdot10^{-8},\qquad
 |B-B_0|\le 21\cdot10^{-9}r^2 .
\end{equation}
On an interval $a\le\lambda\le b_*$ between consecutive parameter nodes, lower bounds for $y,A$ therefore come from $b_*$ and upper bounds from $a$. By \eqref{rad:BT}, at fixed core radius $r>0$ both $B$ and $T$ increase strictly with
$\lambda>1$, so their lower and upper bounds come from $a,b_*$, respectively.
\subsection{From residual bounds to pointwise estimates}

We first explain why the residual bounds below suffice. The construction and verification of the polynomials follow in the next subsection.
Fix a parameter node $\lambda$. The $C^1$ functions $g,\beta$ constructed below are constant on $r\ge512$,
with respective values $1,0$. At the origin they satisfy
\[
 g(r)=g_1r+O(r^3),\quad \beta(r)=1-\beta_2 r^2+O(r^4),\qquad g_1,\beta_2>0 .
\]
On each smooth piece, including the one-sided limits at the breakpoints, we have
\begin{equation}\label{rad:verified}
 \begin{aligned}
 &0<g\le1+10^{-9},\qquad -10^{-10}\le\beta<1,\qquad 0<A_0\le 1/25,\\
 &|D_f(g,\beta)|\le 10^{-9},\qquad
 |D_b^\lambda(g,\beta)|\le 7\cdot10^{-8}g^2
 \qquad(r>0).
 \end{aligned}
\end{equation}
A slight dilation gives the first residual a prescribed sign. A separate change in $1-\beta$ does the same for the second residual without moving the boundary value at the origin.
Set $\epsilon=1/80000000,\ \eta=8\cdot10^{-8},\ c_\pm=1\pm\epsilon$ and take
\[
 g_\pm(r)=c_\pm g(c_\pm r),\qquad
 \beta_\pm(r)=(1\pm\eta)\beta(c_\pm r)\mp\eta,\qquad
 v_+=\max(0,\beta_+),\quad v_-=\beta_- .
\]
Then $v_->0$ and $g_-<1$. Writing $c=c_\pm,\ s=cr$, we obtain
\[
 D_f(g_\pm,v_\pm)=
 c^2 D_f(g,\beta)(s)+\frac{\beta(s)^2-v_\pm(r)^2}{r^2}
 +\frac{1-c^2}2 .
\]
The middle term has absolute value at most $c^2(2+\eta)\eta/25$. Where the truncation is inactive, this follows from
$|\beta_\pm-\beta(s)|=\eta(1-\beta(s))$.
Where the truncation is active, $-10^{-10}\le\beta(s)\le\eta/(1+\eta)$ and the same bound holds.
The sum of the absolute values of the first two terms is less than $8\cdot10^{-9}$, while the last term has absolute value greater than $12\cdot10^{-9}$.
For the $+$ sign, $D_f$ is therefore strictly negative, and for the $-$ sign it is strictly positive.
Moreover, where the truncation is inactive,
\[
 D_b^\lambda(g_\pm,\beta_\pm)
 =c^2\big((1\pm\eta)D_b^\lambda(g,\beta)(s)\pm\eta g(s)^2\big).
\]
This expression is strictly positive for the upper sign and strictly negative for the lower sign. The signs persist at the origin after division by $r^2$.

We claim that
\begin{equation}\label{rad:barriers}
 g_-\le f\le g_+,\qquad v_+\le b\le v_- .
\end{equation}
In the contact argument below, $b>0$ excludes contact at a corner introduced by truncation of $v_+$. At a polynomial breakpoint we can use either one-sided second derivative.
For the rescaled solution $u=f(\rho r),\ v=b(\rho r)$ the two residuals are, respectively,
$(1-\rho^2)(1-u^2)/2,\ (\rho^2-1)u^2v$. To prove $u\ge g_-,\ v\le v_-$,
start with $\rho$ sufficiently large. Since $\sup g_-<1,\ \inf v_->0$, we can choose $K$ so that both inequalities hold for $\rho r\ge K$.
For $\rho r\le K$, the positive minima on $[0,K]$ of $f(s)/s$ and
$(1-b(s))/s^2$, multiplied by $\rho$ and $\rho^2$, respectively,
eventually exceed the suprema of $g_-(r)/r$ and $(1-v_-(r))/r^2$. For every $\rho\ge1$
the order holds automatically when $r\ge K$. Strict separation of the residuals precludes contact on the remaining compact interval, so we may decrease the scaling factor to $\rho=1$.

For the opposite comparison start with $\rho$ sufficiently small. On $[0,512/c_+]$ the functions $u/r,(1-v)/r^2$ tend uniformly to zero,
whereas the continuous extensions of $g_+/r,(1-v_+)/r^2$ have positive minima. Outside this interval $g_+=c_+>1,\ v_+=0$.
The same strict comparison allows us to increase the scaling factor to $\rho=1$, proving \eqref{rad:barriers}.

Since $B<1$, the function $y$ is decreasing. Also,
\[
 A(r)=\lambda^{-1}\int_0^1 t T(rt)\,dt,
\]
so $A$ is decreasing as well. Applying \eqref{rad:barriers} at radii $r/c_\pm$ gives
\[
 c_-^2 y_0(r)\le y(r)\le c_+^2 y_0(r),\qquad
 (1-\eta)c_-^2 A_0(r)\le A(r)\le(1+\eta)c_+^2 A_0(r).
\]
This proves the first two estimates in \eqref{rad:output}.

To estimate the logarithmic derivative, use the Wronskian $W=r(g f'-f g')=fg(B-B_0)$. The equations give
\[
 W'=rfg\left(\frac{b^2-\beta^2}{r^2}+\frac{f^2-g^2}2-D_f(g,\beta)\right).
\]
The absolute values of the three terms in parentheses are bounded by $8.8\cdot10^{-9},\,3.01\cdot10^{-8},\,10^{-9}$, respectively.
Moreover, $W(0)=0$, and for $0<t\le r$ we have $f(t)\le f(r)$ and
$g(t)\le (1+3\cdot10^{-8})g(r)/(1-3\cdot10^{-8})$.
Integrating piece by piece gives the last estimate in \eqref{rad:output}.

\subsection{Polynomial certificates and their verification}

The input consists of endpoint data. On each cell the check uses the coefficients of the residual polynomials and therefore controls every radius between the endpoints.
Partition $[0,512]$ at the points
$0,12,32,96,160,320,512$ and use mesh sizes
$1/4,1/2,1,2,4,8$, respectively, on the six pieces. This gives $248$ cells.
The file \texttt{jets8.bin} contains little-endian signed $64$-bit integers in an array of shape
$(173,2,5,249)$, with the last index varying fastest. The indices run over the parameter nodes in increasing order,
the functions $g,\beta$, the orders $j=0,\dots,4$ and the mesh nodes. Dividing the integers by $2^{60}$ gives the data used to construct the polynomials.

On $[a,a+h]$ put $t=(r-a)/h$. Multiply the data of order $j$ at each endpoint by $h^j$
and round to the nearest multiple of $2^{-60}$, breaking ties to even. Use the results as Taylor coefficients in $t$ at the two endpoints.
They uniquely determine a Hermite polynomial of degree at most nine.
The script \texttt{tools14.py} checks values and first derivatives at the endpoints of every cell to ensure $C^1$ matching,
and checks the conditions at the origin and at the last node. Numerical solution of the boundary value problem serves only to find the integers.

To verify \eqref{rad:verified} we first multiply by positive factors to clear the denominators involving $r$ and $g$.
On each cell, for the resulting polynomial $P(t)=\sum_{j=0}^d p_jt^j$, we use the identity
\[
 P(t)=\sum_{i=0}^d\binom di t^i(1-t)^{d-i}
       \sum_{j=0}^i\frac{\binom ij}{\binom dj}p_j .
\]
Nonnegativity of the inner sums gives $P\ge0$. The endpoint coefficients ensure strict positivity where required.
More precisely, let $H=2^{60},\ x=r/h$. The variables \texttt{F} and \texttt{G8} in the code stand for
\[
 32H^3 r^2g\,D_f(g,\beta),\qquad
 128H^3h^2x\,D_b^\lambda(g,\beta),
\]
respectively. Clearing common denominators reduces all operations to integer arithmetic. We express the numerator and its positive majorant in the Bernstein basis of the same degree
and compare their coefficients term by term. Wherever a coefficient of the majorant vanishes, the corresponding numerator coefficient must also vanish.

In \texttt{v14/pair}, using Python 3.9 or later and NumPy, run
\texttt{python3 check.py} to check all $42904$ cells.
With the residuals measured in units of $10^{-9}$ and $7\cdot10^{-8}g^2$, respectively,
the largest coefficient ratios, rounded upward to twelve decimal places, are
$0.417525399415$ and $0.944330765450$.
Running \texttt{python3 evaluate.py} then uses \eqref{rad:output} to produce \texttt{out8.bin}.
The array has shape $(173,8193,6)$. The second index corresponds to the radius $k/128$, $0\le k\le8192$,
and the last index enumerates the lower and upper bounds for each of $y,A,B$ in turn. Each rational number is rounded outward to a multiple of $2^{-51}$
and then stored exactly in little-endian IEEE 754 double precision. At the origin we use the continuous extensions.
We further intersect the bounds with $0\le B\le1$.
\subsection{From nodes to intervals}

The regular variables $y$ and $A$ have vanishing first derivatives in $r$ at zero. We interpolate in the squared radius and estimate second derivatives in that variable to control the errors between nodes.
In this subsection and the next, $x=r^2$ is the independent variable and a dot denotes differentiation with respect to $x$. Set $z=y^2b$ and $F=Q+2A-xA^2$. Then
\[
 -4(x\ddot y+2\dot y)=Fy,\quad -4(x\ddot A+2\dot A)=z/\lambda,
 \qquad \dot T=-z/2,\quad \dot b=-T/(2\lambda),\quad
 \dot Q=-By^2/2.
\]
Since $2A-xA^2=A(1+b)>0$, multiplying the first two equations by $x$ and integrating shows that $y,A$ decrease.
Using the data at the origin and the parameter ordering, the program verifies $y<.5$, $A<.04$ and $T(0)=2\lambda A(0)<4$.
Hence $F\le.58$ and
\[
 0\le-\dot A\le\frac{.25}{8\lambda},\qquad
 0\le-\dot y\le \min\left(.04,\frac{y}{2x}\right).
\]
The constant in the second bound follows from $-x^2\dot y=\frac14\int_0^x u F(u)y(u)\,du$ and the other term from $2x\dot y=(B-1)y$.
Moreover, $\dot F=\dot Q+2b\dot A-A^2$ lies in $[-.13,0]$. The differential equation gives
$-x^3\ddot y=\frac14\int_0^x u^2(Fy)^{\displaystyle\cdot}(u)\,du$, so
\[
 0\le\ddot y\le\min\left(.01,\frac{2|\dot y|}{x}\right).
\]
At $x=0$ we use only the constant bound, which follows from $(.13\cdot.5+.58\cdot.04)/12<.01$.

On each interval $[x_i,x_{i+1}]$ we use an upper bound $Y\ge y$ at the left endpoint and the preceding inequalities to obtain
$p\ge|\dot y|,\ p_2\ge\ddot y$. Since
$\dot B=(b^2-B^2)/(2x)-Q/2\in[-Q/2,0]$ and $\ddot b=z/(4\lambda)$, we have
\begin{align*}
 0\le\ddot Q&\le Y^2 Q/4+Yp,&
 0\le-\dot z&\le 2Yp+2Y^2/\lambda,\\
 0\le\ddot z&\le2(p^2+Yp_2)+8Yp/\lambda+Y^4/(4\lambda),&
 |\ddot B|&\le \frac{2}{\lambda x}+\frac Q{2x}+\frac1{2x^2}+\frac{Y^2}4.
\end{align*}
We use the last estimate only for $x\ge1$. Throughout the right-hand sides, $Q$ can be replaced by its upper bound at the left endpoint. To cover $\lambda_-\le\lambda\le\lambda_+$, use for $Y$ the upper bound at $\lambda_-$ and for $Q$ the upper bound at $\lambda_+$.

Write $h=x_{i+1}-x_i$. If $0\le\ddot g\le C$, the graph of $g$ lies between its chord and the same chord translated down by $Ch^2/8$.
The trapezoidal approximation minus the integral on each cell belongs to $[0,Ch^3/12]$. This applies to $Q,b,T$ and $z$. In particular, if $Z_1$ bounds
$-\dot z$, the chord errors for $b$ and $T$ are bounded by
$Y^2h^2/(32\lambda)$ and $Z_1h^2/16$, respectively.
For $S=1-2Q$ the sign of the interpolation error is reversed. For $B$ we intersect the two-sided error bounds with those from monotonicity.

\subsection{Magnetic field and energy}

At each parameter endpoint the quadrature estimates give bounds on $\tfrac12\int_0^x z$ and $\tfrac12\int_0^x Q$. They determine both the field and the energy. For the field we have
\[
 T(x)=T(0)-\tfrac12\int_0^x z(u)\,du,\qquad
 T(0)=2\lambda A(X)+\tfrac12\int_0^X(1-u/X)z(u)\,du
\]
where $x$ is still the independent variable. The second formula follows by substituting the first into $2\lambda X A(X)=\int_0^X T(u)\,du$.
Take $X=64$ and intersect the resulting enclosure with that from $2\lambda A(0)$. The second derivative of the weighted integrand lies between $0$ and $\ddot z+2|\dot z|/X$.

Returning to the radial variable, we use stationarity under dilation of the unit vortex to obtain $\int_0^\infty rT^2/\lambda\,dr=\int_0^\infty rQ^2\,dr$.
Multiplying the modulus equation by $rf$ and integrating, we find
\[
 m=\int_0^\infty r(f'^2+Sv^2+Q^2+T^2/\lambda)\,dr
  =\int_0^\infty r(SQ+2Q^2)\,dr=\int_0^\infty rQ\,dr.
\]
Hence $m$ also increases with the parameter. To avoid accumulating errors when $Q$ is small, we evaluate the tail using
\[
 \int_s^\infty rQ\,dr=B(s)+\int_s^\infty(1-a^2)b^2\,\frac{dr}{r},
 \qquad 1-a(s)^2\le 1-a(r)^2\le1\quad(r\ge s).
\]
This follows by integrating $B'=(b^2-B^2)/r-rQ$. On $s\le r\le64$ we integrate $g(x)=b^2/(2x)$ using
\[
 0\le\ddot g=
 \frac{\dot b^2+b\ddot b}{x}-\frac{2b\dot b}{x^2}+\frac{b^2}{x^3}
 \le \frac{4/\lambda^2+1/(4\lambda x)}x+\frac4{\lambda x^2}+\frac1{x^3}.
\]
Farther out, $-(bT)'=r(T^2/\lambda+Sv^2)$ and $T<\sqrt\lambda\,v$ yield
\[
 \tfrac12 b(64)T(64)\le \int_{64}^\infty b^2\,\frac{dr}{r}
 \le b(64)T(64)/S(64).
\]
For $s=16,17,\ldots,37$ we intersect all the resulting enclosures of $m$. Adjacent parameter nodes now give enclosures of $m,S,b,T,B$ on every parameter cell.
Monotonicity further tightens the bounds at the radial nodes in each parameter cell. For example, the lower bound for $T$ at a node can be raised to the maximum of the lower bounds there and at all subsequent nodes.

\subsection{Inverting the magnetic field}

We locate a level of $T$ by comparing values on either side, without dividing by the slope of $T$. For a given $t$, enclose $z_*=m/2-t$ by $z_-\le z_*\le z_+$. Compare the lower nodal bounds for $T$ with $z_+$ and the upper ones with $z_-$. In each case the program checks that the values at $r=1$ and $r=64$ bracket the target, then bisects to find consecutive nodes bracketing it. At $t=0$ this locates the matching radius $R$.

More precisely, suppose the lower bounds at consecutive nodes satisfy $u\ge z_+\ge v_0$ and $u>v_0$. Let $e_T$ bound the chord error on this cell.
Then $x_i+h[(u-z_+-e_T)/(u-v_0)]_0^1$ bounds the squared target radius from below, where $[\ ]_0^1$ denotes truncation to $[0,1]$. If the numerator is negative we use only the left node.
Using the nodal upper bounds and $z_-$, with numerator $u-z_-$, gives an upper bound for the squared radius. For $t=0$ the program uses the resulting bounds $R_-,R_+$ to check
\[
 2.196<m_-\le m_+<2.846,\qquad
 2.43<R_-\le R_+<3.81
\]
on all $172$ parameter intervals.

\subsection{Verification of the radial tables}
The program \texttt{v14/radial/api8.py} builds tables of nodal bounds
for $S,b,T,B$, chord errors and bounds for $m$ from \texttt{out8.bin}.
The programs use little-endian IEEE 754 binary64 storage.
The first check, \texttt{check8.py}, uses expanded floating-point intervals. The independent check, \texttt{common/dyadic.py}, recomputes bounds by integer arithmetic. It verifies that each proposed interval contains the corresponding recomputed interval. Thus the proof requires no assumption on the accuracy of the procedure used to propose the table entries or radii.

\paragraph{Nodal data and masses.}
The second verifier decodes each binary entry of these arrays as an
integer multiple of $1/H$, where $H=2^{120}$. It checks exact
representability on this grid. For an operation whose exact result is $u$,
we use $\lfloor Hu\rfloor/H$ for a lower bound and
$-\lfloor-Hu\rfloor/H$ for an upper bound. Integer sums are exact.
With $x_i=i^2/2^{14}$ and $h_i=(2i+1)/2^{14}$ the program recomputes
the bounds for $S,b,Q,z$ and the derivative bounds above.
For example, the contribution to $\tfrac12\int z$ on cell $i$ lies between
\[
 \frac{h_i}4(z_i^-+z_{i+1}^-)-\frac{h_i^3}{24}Z_{2,i},
 \qquad \frac{h_i}4(z_i^++z_{i+1}^+),
\]
where $Z_{2,i}$ bounds $\ddot z$. For the weighted integral at $X=64$
the extra term in this bound on the second derivative is $2Z_{1,i}/64$.
The same procedure gives $\tfrac12\int Q$ and the exterior integral of
$b^2/(2x)$, with factors $1/2,1/12$ in place of $1/4,1/24$ for the latter.
After taking the intersections for $T(0)$ and $m$, we combine adjacent
parameter endpoints and apply the radial monotonicity bounds.
The verifier compares the resulting mass intervals and, on $1\le r\le64$,
all nodal intervals and all four bounds for the chord errors with the tables
used in the proof. For each quantity these comparisons cover
$172\cdot8065$ nodal intervals and $172\cdot8064$ interpolation cells.
The error for $S$ is twice the one stored for $Q$.
The driver saves the tables and the two candidate radii for each parameter cell in a temporary file. Each process that reconstructs them checks agreement byte for byte. The verification concerns the tabulated bounds and the evaluations described below. It does not require a uniform error estimate for arbitrary floating-point queries.

\paragraph{Inversion and evaluation.}
For a candidate radius $r$ in cell $i$, linear interpolation uses the
rational weight $((128r)^2-i^2)/(2i+1)$. The chord bounds give enclosures
$T_-(r),T_+(r)$. On every parameter cell \texttt{common/exterior\_link.py}
checks directly that
\[
 T_-(R_-)\ge m_+/2,\qquad T_+(R_+)\le m_-/2 .
\]
Strict decrease of $T$ proves $R_-\le R\le R_+$.
At the other subdivision levels the two analogous comparisons with
$m_\pm/2-t$ are made in \texttt{v14/check\_inputs.py},
as detailed in Section~\ref{sec:outerfield}.
The disk estimates in \texttt{common/geometry\_check.py} also
evaluate chords in the squared radius. These tests read the binary
endpoints as exact dyadic rationals and use rational arithmetic with
outward rounding where indicated. In particular, inversion requires
no lower bound on $|T'|$.

\section{Comparison with the nonmagnetic vortex and the sign of the radial defect}\label{rad:defect}
At a Voronoi edge the exterior comparison stops. If $D_*<0$, omitting the rest of the radial integral improves the lower bound. As $b$ decreases, the term $2Sv^2$ loses strength, but $T^2/\lambda$ and the increase of $f$ over the nonmagnetic profile compensate for this loss. We quantify both effects below.
\subsection{Rational bounds for the nonmagnetic profile}
Let $F$ denote the nonmagnetic core profile, which satisfies
$\Delta F=(1/r^2-(1-F^2)/2)F$, $F(0)=0$ and $F(\infty)=1$.
Write $S_\infty=F^2$, $Q_\infty=(1-S_\infty)/2$ and $X=rF'/F$.

We obtain $F$ by letting $\lambda\to\infty$ at fixed core radius.
By \eqref{rad:traceprime} and \eqref{rad:slope},
$T(0)<\sqrt\lambda/2$, so $0\le1-b(r)\le r^2/(4\sqrt\lambda)$.
By \eqref{rad:order} and \eqref{floor}, $f$ decreases to a limit $F$ with
$r/\sqrt{r^2+7}\le F\le1$. The radial equation and $0<rf'/f<1$
give convergence in $C^1$ on compact subintervals of $(0,\infty)$
and the stated equation for $F$.
For $U=F e^{i\theta}$ we have $-\Delta U=(1-|U|^2)U/2$ off zero.
Subtract a local solution of the Poisson equation with this bounded
right-hand side. The remaining bounded harmonic function extends
across zero, so elliptic regularity gives smoothness of $U$. Thus $F/r$ extends
smoothly and evenly to zero and $F'(0)>0$ by the lower bound.
In particular \eqref{rad:BT} gives $0<B\le X\le1$.

We use the same scalar comparison as in the proof of Proposition~\ref{radunique}.
For positive sub- and supersolutions $u,v$ of the same scalar equation,
$r(vu'-uv')$ has derivative at least $ruv(u^2-v^2)/2$.
With regular linear behavior at zero and $\limsup_{r\to\infty}u/v\le1$,
this excludes every component of $\{u>v\}$ and in particular gives uniqueness.

Let $z=r^2/(r^2+8)$ and define
\[
 S_\pm=z p(z)(1\pm(1-z)^2/100),\qquad
 10^6 p(z)=\sum_{j=0}^{10} p_j z^j ,
\]
where
\[
 \begin{aligned}
 (p_j)={}&(1360471,2424,-347557,2754390,-21961568,90975520,\\
  &-224035072,335520768,-299980800,147054592,-30343168).
 \end{aligned}
\]

Use a dot for $r\,d/dr=2z(1-z)d/dz$ and set
\[
 \mathcal R(Y,Z)=\dot Y+Y^2-1+\frac{4z(1-Z)}{1-z}.
\]
On $0<z<1$ one verifies
$\mp\mathcal R(\dot S_\pm/(2S_\pm),S_\pm)>0$, so $\sqrt{S_-},\sqrt{S_+}$ are a subsolution and a supersolution, respectively.
Comparison yields $S_-\le S_\infty\le S_+$. The rational bounds give
\begin{equation}\label{rad:infty}
 S_+\le .172 r^2,\qquad 2Q_\infty\le\frac{3}{r^2},\qquad
 Q_\infty\le\frac{C_0}{r^2}\quad(r\ge5.713),\qquad C_0=1.271 .
\end{equation}
Moreover,
\[
 S_->\frac{r^2}{r^2+7},\qquad
 2Q_\infty\le \frac2{r^2}+\frac{18}{r^4}\quad(r\ge3.685).
\]

\subsection{Logarithmic slopes of the magnetic and nonmagnetic profiles}
The bound $T(0)<m$ obtained from \eqref{stress:moment} is unchanged by the rescaling. If $T(0)/\lambda\le\mu$, in particular if $m/\lambda\le\mu$, then
$1-b^2=(2/\lambda)\int_0^r t b(t)T(t)\,dt\le\mu r^2$. We obtain
\begin{equation}\label{rad:bounds}
 S_\infty(r)\le S(r)\le \kappa S_\infty(\sqrt\kappa r),\qquad
 B\le X,\qquad \kappa=1+2\mu .
\end{equation}

The lower bound on $S$ and the slope comparison follow from the preceding limit.
For the upper bound set $V(r)=\sqrt\kappa F(\sqrt\kappa r)$. Then
\[
 \frac{\Delta V}{V}-\frac{b^2}{r^2}+\frac{1-V^2}{2}
 =\frac{1-b^2}{r^2}-\mu\le0,
\]
so comparison gives $f\le V$.

For a sharper estimate of the logarithmic slope, take
\[
 \overline X=(1-z)\left(1+\frac{z p'(z)}{p(z)}+.003+.213(1-z)^2\right),
 \qquad z=\frac{r^2}{r^2+8}.
\]
Here $p'$ denotes differentiation with respect to $z$. Writing a dot for $r\,d/dr=2z(1-z)d/dz$, we deduce from $\dot X=1-X^2-r^2 Q_\infty$ that
\[
 -\ddot X-2X\dot X+r^2S_\infty X=r^2(1-S_\infty).
\]
On $r\ge3$ the function $\overline X$ is nonnegative, nonincreasing and satisfies
\[
 -\ddot{\overline X}-2\overline X\dot{\overline X}
 + r^2 S_-\overline X\ge r^2(1-S_-).
\]
A positive interior maximum of $X-\overline X$ would contradict the inequality obtained by subtracting the equation for $X$ at that point.

To check the left endpoint, on $0<r\le3$ set
$X_0=(1-z)(1+zp'(z)/p(z))+z/30$. Direct calculation gives $\mathcal R(X_0,S_+)>0$.
Hence $(X_0-X)^{\displaystyle\cdot}+(X_0+X)(X_0-X)>0$, and the limit at the origin gives $X\le X_0$.
At $r=3$ we have $X_0<\overline X$. Also $X\to0$, since $X\ge0$ is integrable at infinity with respect to $\log r$ and
\eqref{rad:infty} bounds $\dot X$. Thus $X\le\overline X$ on $r\ge3$.
Since $B\le X$, the quantity $\overline X/(b S)$ bounds $E$ from above. We need this estimate at only finitely many radii.
For the polynomial checks in these first two subsections, we clear denominators and divide each indicated $z$-interval into four equal parts. On each part all the Bernstein coefficients are nonnegative and at least one is positive. We check the endpoints separately in \texttt{profile\_barriers.py}. The denominators are positive since $p>.5$ and $z<1$, with endpoint values taken by continuity. Specifically, write $\overline X=A/p$,
$A_1=\dot A p-A\dot p$ and $A_2=\dot A_1 p-2A_1\dot p$. To check the supersolution it suffices, for $9/17\le z\le1$, to verify
\[
 -A_1\ge0,\qquad -(1-z)(A_2+2AA_1)+8z(S_-(A+p)-p)p^2\ge0 .
\]

\subsection{A joint estimate for the magnetic field and potential}

To prove $D_*<0$ we retain the term $T^2/\lambda$ to offset the loss as $b$ departs from $1$.
Write $x=r^2$ and $\mathcal V=(1-b^2)/x$. For every $\lambda>1$ we have
\begin{equation}\label{rad:joint}
 \frac14 S b^2\le\lambda\mathcal V-bT
 =\frac1{x}\int_0^r t\left(S b^2+\frac{t^2T^2}{\lambda}\right)\,dt
 \le\frac9{16}.
\end{equation}
Indeed, $\lambda\mathcal V$ is the disk average of $bT$. Integration by parts using $-(bT)'=r(T^2/\lambda+Sv^2)$
gives the identity, and the lower bound follows from the monotonicity of $S/x,b$.

For the upper bound, let $P=T/b$ and use a dot for differentiation with respect to $\log r$. By \eqref{main:sign},
$\dot P=xP^2/\lambda-S=J^2-S<0$, with $J=T/(Lv)$. Consider $N=xP(P-1)/\lambda$.
Since $P<L/r$ and $P(0)$ is finite, if $N$ takes a positive value, it attains a positive maximum in the interior.
At this point put $a_0=P-1>0$. Since $\dot N=0$ and $S\le1$,
\[
 N=\frac{P-1}P\left(S-\frac{2P(P-1)}{2P-1}\right)
 \le\frac{a_0(1-2a_0^2)}{(1+a_0)(1+2a_0)}<\frac18 .
\]
The last inequality follows from $16a_0^3+2a_0^2-5a_0+1
 =(a_0-2/7)^2(16a_0+78/7)+3a_0/49+31/343>0$.
Since $xbT/\lambda\le1-b^2$, we obtain
$S b^2+xT^2/\lambda\le b^2+xbT/\lambda+b^2N\le9/8$, proving \eqref{rad:joint}.

\subsection{How the magnetic field raises the modulus}\label{rad:lift}
Assume from now on that $\lambda\ge45$. We need more than $f\ge F$ at radii where $1-b^2$ is appreciable. The quotient $f/F$ measures this improvement, and the equation for its logarithm has source $\mathcal V=(1-b^2)/r^2$. We claim that
\begin{equation}\label{rad:lift0}
 \sigma_1:=\log(f/F)\ge .7\mathcal V,\qquad
 S\ge S_\infty(1+1.4\mathcal V).
\end{equation}
Set $\bar S=(S-S_\infty)/(2\sigma_1)$, taking the continuous extension when $\sigma_1=0$.
Subtracting the two profile equations gives
\[
 \mathcal P\sigma_1=\mathcal V,\qquad
 \mathcal P=-\Delta-\frac{B+X}r\frac d{dr}+\bar S,\qquad
 S_\infty\le\bar S\le S .
\]
Differentiating and using \eqref{rad:joint} and $B,X\le1$, we find
\[
 \mathcal P\mathcal V
 =\bar S\mathcal V+\frac2\lambda(T^2/\lambda+Sv^2)
 -\frac{4-2(B+X)}{x}(\mathcal V-bT/\lambda)
 \le S\mathcal V+\frac2\lambda(T^2/\lambda+Sv^2).
\]

Below we use the comparison of magnetic potentials and \eqref{rad:bessel} proved independently in the next section. The comparison $b\ge b_0(r/L)$ needs only $S\le1$, and the bounds on
the Bessel functions are independent of $L$.
Combining $b(r)\ge b_0(r/L)$ and $1-S\le3/x$ gives $T(r)\ge K(r/L)-1.5/x$.
As $4/L<.6$, evaluation at $.6$ in \eqref{rad:bessel} yields $b(4)>.76$ and $T(4)>.67$.
The upper bound in \eqref{rad:slope} for unit trace gives $2T(0)<L$, and we have already shown that $T/b$ decreases.
For $r\le4$ we have $bT>1/2$ and $T/b\le T(0)<L/2$, whence
\[
 \frac{\mathcal P\mathcal V}{\mathcal V}
 \le S+\frac{2T}{\lambda b}+\frac{2Sb}{xT}
 \le S(1+4/x)+1/L<1.25+1/L<10/7 .
\]
Indeed, $1-b^2\le T(0)x/\lambda\le (3/40)x$, so for the supersolution in \eqref{rad:bounds} we can take $\kappa=23/20$.
Setting $z=\kappa x/(\kappa x+8)$ and using the upper bound $\kappa S_+(\sqrt\kappa r)$, we need only check
\[
 \tfrac54-\tfrac{23}{20}p(z)\big[1+(1-z)^2/100\big]
 \big[z+\tfrac{23}{40}(1-z)\big]>0 \qquad(0\le z\le1).
\]
For $r\ge4$, it follows from \eqref{rad:joint} and $S(4)>16/23$ that
$\lambda x\mathcal V\ge16[b(4)T(4)+S(4)b(4)^2/4]>28/3$.
Since $x T^2/\lambda<S b^2<1$, we again have
$\mathcal P\mathcal V/\mathcal V\le1+4/(\lambda x\mathcal V)<10/7$.
Both $\sigma_1,\mathcal V$ tend to zero at infinity. Comparison therefore proves \eqref{rad:lift0}.
At the origin both functions are smooth and even. The second-order radial operator in $\mathcal P$ has limiting value $-4\partial_r^2$,
so a negative minimum there is also impossible.

\subsection{Strict negativity at every radius}
\begin{proposition}\label{rad:strictD}
For $\lambda\ge45$ and $r>0$ we have $D_*=Q(1-Q)-2Sv^2-T^2/\lambda<0$.
\end{proposition}
\begin{proof}
We use the equivalent inequality $S^2+8Sv^2+4T^2/\lambda>1$. At bounded radii it follows from the preceding joint estimates. At larger radii we compare $Q(1-Q)$ directly with a multiple of $v^2$.
\textbf{Bounded radii.}
Suppose $0<r\le11/2$ and set $s=S_-(r)$, $d=7/5$ and $c=9/16$.
By \eqref{rad:joint} and \eqref{rad:lift0},
\[
 S\ge s(1+d\mathcal V),\qquad
 \frac{T^2}{\lambda}\ge\frac{(45\mathcal V-c)_+^2}{45(1-x\mathcal V)} .
\]
For the second estimate we used that $(\sqrt\lambda\,\mathcal V-c/\sqrt\lambda)_+$ is nondecreasing in $\lambda$.
Substituting the first lower bound into $S^2+8S v^2-1$ gives the quadratic $A_0+A_1\mathcal V+A_2\mathcal V^2$,
where
\[
 A_0=s^2+8s/x-1,\quad A_1=ds(2s+8/x)-8s,\quad A_2=d^2s^2-8ds<0.
\]
If $45\mathcal V\ge c$, multiplying the resulting lower bound for $-4D_*$ by $1-x\mathcal V$ gives
\[
 g_0+g_1\mathcal V+g_2\mathcal V^2-xA_2\mathcal V^3,\qquad
 \begin{aligned}
 g_0&=A_0+4c^2/45,\\
 g_1&=A_1-xA_0-8c,\\
 g_2&=A_2-xA_1+180 .
 \end{aligned}
\]
This expression is strictly positive since $g_2>0$ and $4g_0g_2-g_1^2>0$.
If $0\le45\mathcal V\le c$, the concave quadratic is positive at both endpoints.
At the left endpoint this follows from $A_0>0$ and at the right from the preceding case and $xc/45<1$.

A single test suffices for these algebraic inequalities. Set $z=x/(x+8)$ and $z_0=121/153$.
The polynomials $A_0,(1-z)g_2,(1-z)^2(4g_0g_2-g_1^2)$ have degrees $26,27,54$, respectively.
For each $P(z)=\sum_{i=0}^n p_i^*z^i$, direct substitution gives
\[
 \sum_{i=0}^j\binom{n-i}{j-i} p_i^* z_0^i>0\quad (0\le j\le n).
\]
These are the coefficients of $(1+t)^nP(z_0t/(1+t))$.
The polynomial of degree thirteen in the preceding subsection passes the same test with $z_0=1$.

\textbf{Exterior region.}
Set $r_0=11/2$ and $J=T/(L v)$. By \eqref{main:sign}, $J$ increases and $a=B/b$ decreases.
At $r_0$ we have $S_->.90$ and $\overline X<.12$, while $b\ge b_0(5/6)>.60$,
so for $r\ge r_0$ we have $S>.90$ and $a<.20$.
Using $(-\Delta+S)Q=S(1+a^2)v^2$ and $Q'=-aSv$, we obtain
\[
 \left(-\Delta+\frac{2S^2}{1+S}\right)[Q(1-Q)]
 =S^2(1+3a^2)v^2 .
\]
Set $C=2S(r_0)+J(r_0)^2$. Since $\Delta v=(S/\lambda+1/r^2)v$ and $J<1$,
\[
 \frac{\Delta(v^2)}{v^2}\le\frac4{r^2}+\frac4{rL}+\frac4{L^2}<.33,\qquad
 C\left(\frac2{1+S}-\frac{.33}{S^2}\right)
 \ge1.8\left(\frac2{1.9}-\frac{.33}{.9^2}\right)>1+3a^2 .
\]
The expression in parentheses is increasing in $S$ on $[.9,1]$. Thus $Cv^2$ is a strict supersolution.
At $r_0$ we have just proved $Q(1-Q)<Cv^2$, and both sides vanish at infinity.
Hence throughout the exterior region $Q(1-Q)<Cv^2\le(2S+J^2)v^2$.
\end{proof}

\subsection{Monotonicity in the exterior region}
To pass from a level of $t$ to a bound on $w=t'$, we locate the maximum of $w$.
Since $U=-\dot b/b=rJ/L$ and $J$ is strictly increasing by \eqref{main:sign}, so is $U$.
Since $(\log w)^{\displaystyle\cdot}=2B-1-U$ decreases strictly and $w$ vanishes at both ends,
$w$ has a unique critical point.

For $45\le\lambda\le196$ the parameter table of Section~\ref{rad:finite} gives
$m>2.196$ and $R_->2.43$. On the cells in $60\le\lambda\le196$ we also have $R_->8/3$. The test in \texttt{exterior\_link.py} checks this last inequality and verifies $T_-(R_-)\ge m_+/2$ and $T_+(R_+)\le m_-/2$ on every cell, using exact rational arithmetic on the tabulated bounds.
When $45\le\lambda\le60$, at $r=2.4<.99R_-$ we have
\[
 2B-1\le2X_0(2.4)-1<.104<2.4^2\cdot1.098/60\le U .
\]
When $60\le\lambda\le196$, at $r=2.64<.99R_-$ we have $B\le X_0(2.64)<1/2$.
Thus $w$ decreases on $[.99R_-,\infty)$.
For $\lambda\ge196$ we prove below that $R>3.685$. As before, it follows from $B(2.64)<1/2$
that $w$ decreases on $[.99R,\infty)$.
\section{Energy and matching radius for large parameters}\label{rad:large}
Let $L=\sqrt\lambda\ge14$. A subscript $14$ denotes the profile for $L=14$, hence $\lambda=196$, whereas $m(\lambda)=M_1(\lambda)$ always takes the coupling itself as argument. The matching equation $2T(R)=m$ compares two quantities of logarithmic size. To locate $R$ we retain the constant terms in both estimates. We will prove that
\begin{equation}\label{rad:radii}
 \begin{gathered}
 h L<R^2<1.2L,\qquad
 (L_0,h)\in\{(14,.97),(16,.98),(20,1.01),(24,1.03)\},\\
 L\ge L_0 .
 \end{gathered}
\end{equation}
From the bounded parameter range we need only $m(196)<2.846$ and enclosures of $S,b$ at a few radii for this endpoint parameter.

\subsection{A comparison function for the magnetic potential}
Replacing $S$ by $1$ in the equation for $b$ gives a linear equation whose decaying solution is explicit. The error made in this replacement will be expressed as an integral of $1-S$.
Let
\[
 K(z)=\int_0^\infty e^{-z\cosh w}\,dw,\qquad b_0(z)=-zK'(z).
\]
Integration by parts gives $K''+K'/z=K$, so $b_0'=-zK$ and $b_0''-b_0'/z=b_0$. The substitution $u=z\sinh w$ yields
$b_0(z)=\int_0^\infty e^{-\sqrt{z^2+u^2}}\,du$ with endpoint values $1,0$. Comparison of the equations gives $b(r)\ge b_0(r/L)$. Set
\[
 c_0=\lim_{z\downarrow0}(K(z)+\log z)
 =\log2+\int_0^1\frac{e^{-u}-1}{u}\,du+\int_1^\infty\frac{e^{-u}}{u}\,du .
\]
To obtain the limit, substitute $u=ze^w/2$. Omitting the factor $\exp(-z^2/(4u))$ introduces an error at most $z/2$. Since $(K+\log z)'=(1-b_0)/z\ge0$, we have $K(z)\ge c_0-\log z$.

The same substitution gives $K(z)\le c_0-\log z+z/2$, since
$\int_0^{z/2}(1-e^{-u})\,du/u\le z/2$. Also, $b_0(z)\ge e^{-z}$.
Put $A_n=\sum_{j=1}^n j^{-1}-\log n-1/(2n)$.
Replacing $e^{-u}$ in the integral by $(1-u/n)_+^n$ and using $\int_0^1[1-(1-v)^n]\,dv/v=\sum_{j=1}^n1/j$ and dominated convergence gives $c_0=\log2-\lim A_n$.
Expanding in $z=(2n+1)^{-1}$, we find
\[
 0<A_{n+1}-A_n=\sum_{j\ge1}\frac{4jz^{2j+1}}{2j+1}
 <\frac{4z^3}{3(1-z^2)^2}=\frac1{12n^2}-\frac1{12(n+1)^2}.
\]
Hence $\log2-A_{10}-1/1200<c_0<\log2-A_{10}$, which gives $.1158<c_0<.117$.
Integrating $(K+\log z)'=(1-b_0)/z$ and $b_0'=-zK$ in turn yields
\begin{equation}\label{rad:bessel}
 \begin{aligned}
 \frac{z^2}2(.6158-\log z)&\le1-b_0(z)
 \le\frac{z^2}2(.617-\log z+z/3),\\
 K(z)&\ge c_0-\log z+\frac{z^2}4(1.1158-\log z).
 \end{aligned}
\end{equation}
\[
 0\le K(y)+\log y-c_0\le
 \varepsilon(y):=\tfrac14 y^2(1.117-\log y+2y/9).
\]
For $0<y\le2$ define
\[
\begin{aligned}
 b_-(y)&=\max\{0,1-\tfrac12 y^2
    [.617-\log y+\tfrac18 y^2(1.367-\log y+8y/45)]\},\\
 b_+(y)&=\min\{1,1-\tfrac12 y^2
    [.6158-\log y+\tfrac18 y^2(1.3658-\log y)]\}.
\end{aligned}
\]
Substituting the bounds on $K$ into $1-b_0(y)=\int_0^y t K(t)\,dt$
gives $b_-(y)\le b_0(y)\le b_+(y)$. Extending $b_+$ to $y\ge2$ by the constant $b_+(2)$ preserves the upper bound.
Write $G(r)=\tfrac34(2+\log(r^2/3))$. For $r\ge\sqrt3$ we have
\begin{equation}\label{rad:bb}
 b(r)\le b_0(r/L)+G(r)/L^2.
\end{equation}
Indeed, $u=b-b_0(r/L)\ge0$ satisfies
$-u''+u'/r=((1-S)b-u)/L^2\le\min(1,3/r^2)/L^2$.
Divide by $r$ and integrate from $r$ to infinity, then multiply by $r$ and integrate from zero to obtain the estimate.

Furthermore, $T'=-Sb/r$ and $1-S\le3/r^2$ give
\[
 T(r)\ge K(r/L)-1.5/r^2\ge\log(L/r)+.1158-1.5/r^2.
\]
Write $\beta(t)=\beta_L(t)=b_0(t/L)$. From the equations for $b,\beta$ we obtain
\[
 \left(\frac{b'\beta-b\beta'}{r}\right)'
  =-\frac{(1-S)b\beta}{rL^2},\qquad
 D(r):=\int_r^\infty (1-S)b\beta\,\frac{dt}{t}.
\]
The expression in parentheses tends to zero at infinity. Integrating from infinity and then using $b(0)=\beta(0)=1$ gives
\begin{equation}\label{rad:wronskian}
 T(r)=\frac{b(r)}{\beta(r)}K(r/L)-\frac{D(r)}{\beta(r)},\qquad
 \frac{b(r)}{\beta(r)}-1=\int_0^r\frac{tD(t)}{L^2\beta(t)^2}\,dt .
\end{equation}
Since $\beta\le b\le1$, reversing the order of integration yields
\[
 \frac{b(r)}{\beta(r)}-1
 \ \ge\ \frac{1}{2L^2}\int_0^\infty
 \min(t^2,r^2)(1-S(t))\beta(t)^2\,\frac{dt}{t}.
\]

\subsection{A lower bound for the unit energy}
We use $\beta$ for the magnetic part of the energy. A second comparison function for the modulus leaves only elementary integrals after we complete the squares.
Take $\psi=r/\sqrt{r^2+7}$ and $V=r^{-2}-\Delta\psi/\psi=(r^2+28)/(r^2+7)^2$.
Using $(\lambda\beta'/r)'=\beta/r$ and completing squares simultaneously in $b,f$ gives
\[
\begin{aligned}
 rf'^2+\frac{\lambda b'^2+b^2 S}r+rQ^2
 & =\left(\frac{\lambda b^2\beta'}{r\beta}+\frac{rS\psi'}\psi\right)'
 -\frac1r+r(V-V^2)+\frac{2Q(1-b^2)}r\\
 &\quad+\frac{\lambda}r\left(b'-\frac{b\beta'}\beta\right)^2
 +r\left(f'-\frac{f\psi'}\psi\right)^2+r(Q-V)^2 .
\end{aligned}
\]
The magnetic boundary term $-b^2K(r/L)/\beta$ equals $\log r-\log L-c_0+o(1)$ near zero and tends to zero at infinity.
The other boundary term vanishes at both ends. Since $\int_0^B rV\,dr=\log B+3/2-\tfrac12\log 7+o(1)$ and
$\int_0^\infty rV^2\,dr=1/2$, integration yields
\begin{equation}\label{rad:mlow}
 m\ge\log L+c_0+1-\tfrac12\log7>\log L+.141 .
\end{equation}

\subsection{A uniform upper bound from the endpoint profile}
The dilation inequality \eqref{rad:dilate} transfers the energy bound at $L=14$ to all larger $L$. The improvement over the leading logarithm depends on a magnetic integral at that endpoint.
Set $x=r^2$, $p=1-S_{14}$ and $\beta_L=b_0(r/L)$. Since $dp/dx=-B_{14}(f_{14}/r)^2$, the function $p$ is decreasing and convex. Similarly, $d\beta_L/dx=-K(r/L)/(2L^2)$ is increasing. With $q=29/8$ we have
\[
 A=\tfrac14\int_0^{225}\min(1,q^2/x)p\beta_{14}^2\,dx>1.70,
 \qquad C=\tfrac12\int_0^\infty p\,d(1-b_{14}^2)>.036.
\]
Partition at radii $0,1,2,3,q,5,6,8,11,15$ and take the midpoint in the squared radius on each subinterval. For $A$ the integrand on each piece is a product of positive decreasing convex functions, so Jensen's inequality applies. In $C$ the density $d(1-b_{14}^2)/dx=b_{14}T_{14}/196$ is decreasing. Chebyshev's integral inequality followed by Jensen's inequality bounds each contribution below by $p(\mathrm{mid})$ times half the drop in $b_{14}^2$. Round each midpoint radius up to the next mesh point of spacing $1/128$, and bound $\beta$ from below by $1-z^2(.617-\log z+z/3)/2$. The two lower bounds exceed $1.7348246,.0366529$, respectively.

Apply \eqref{rad:dilate} with $s=1$, $\lambda_1=196$ and $\lambda_2=L^2$
(with equality at $L=14$). Writing $B_1(196)$ for the magnetic
energy of Section~\ref{sec:sharp}, we have by \eqref{rad:mag}
\[
 C=\int_0^\infty(1-S_{14})b_{14}T_{14}\,\frac{r\,dr}{196}
 =\frac12-B_1(196).
\]
Here $r\,dr/196$ is the radial measure before dilation. Hence
\[
 m\le m(196)+\log(L/14)-C(1-196/L^2)< \mathcal M(L)=\log L+.171+7.056/L^2 .
\]
Both $\mathcal M/L,\mathcal M/L^2$ decrease. At six left endpoints this gives the following upper bounds on $m/L^2$.
\[
\begin{array}{c|rrrrrr}
L_0 &14&16&18&20&24&32\\\hline
L\ge L_0& .01465&.01166&.00958&.00798&.00584&.00356
\end{array}
\]

Here we used $m(196)<2.846$ and $.036\cdot196=7.056$. Likewise, at $L=14,16,32$
the expression $1.2(\mathcal M+2)/L$ has upper bounds $.48,.38,.22$, respectively. Since $S_L\le S_{14}$ and
$\beta_L\ge\beta_{14}$, the integral bound following \eqref{rad:wronskian} implies that
for $r\ge q$ we have $b/\beta_L\ge1+A/L^2$.
At $r=471/128<3.685$ the endpoint enclosures give $r^2p>2$. At this radius and beyond we have
\begin{equation}\label{rad:lowerq}
 Q>v^2\qquad (r\ge471/128),
\end{equation}
since $(-\Delta+S)(Q-v^2)=f'^2+\Delta(v^2)>0$ and the difference tends to zero at infinity.

\subsection{An improved exterior lower bound for the modulus}
The bound $Q\le Q_\infty$ controls the defect on the scale $r^{-2}$. To pass to the scale $v^2$ we prove
\begin{equation}\label{rad:sharp}
 Q\le Q_\infty-\eta S_\infty\,\frac{1-b^2}{r^2}.
\end{equation}

In each row of the following table, for $L\ge L_0$ take $\eta(r)=\max\{\eta_0,\eta_1-(\eta_1-\eta_0)(r_c/r)^k\}$.
The table includes a lower bound for $b(r_c)T(r_c)$, denoted by $u_4$, obtained from \eqref{rad:bessel} and
$T(r)\ge\log(L/r)+.1158-1.5/r^2$.
\[
\begin{array}{c|rrrr|r}
 L_0&\eta_0&\eta_1&r_c&k&u_4\\\hline
 14&.65&.83&5&3&.79\\
 16&.65&.845&5&3&1.07\\
 32&.8&.935&6&4&.95\cdot1.745
\end{array}
\]
We use the notation of Subsection~\ref{rad:lift} for $\mathcal P,\mathcal V,\sigma_1$.
In the first two rows \eqref{rad:lift0} already gives $\sigma_1\ge\eta_0\mathcal V$.
In the third row $L\ge32$ and $b(4)T(4)>1.85$.
Taking in \eqref{rad:bounds} the value $\kappa=1+1/32$ yields $S/r^2\le.172\kappa^2<.184$.
For $r\le4$ we have $\mathcal P\mathcal V/\mathcal V\le1+1/L+2\cdot.184/1.85<1.25$,
and for $r\ge4$ the same quotient is at most $1+4/(16\cdot1.85)<1.25$. Comparison again gives
$\sigma_1\ge\eta_0\mathcal V$. For $r\ge r_c$ put
$j=(\eta_1-\eta_0)(r_c/r)^k$, so $\eta=\eta_1-j$.
Since $\lambda r^2\mathcal V\ge r_c^2u_4$ and $-\mathcal V'/\mathcal V\le2/r$,
\[
 \frac{\mathcal P(\eta\mathcal V)}{\mathcal V}
 \le(\eta_1-j)\left(1+\frac4{r_c^2u_4}\right)-\eta''+3\eta'/r
 \le(\eta_1-j)\left(1+\frac4{r_c^2u_4}\right)+\frac{k(k+4)j}{r_c^2}<1.
\]
For the last inequality it suffices to substitute $j=0,\eta_1-\eta_0$. Applying the boundary comparison at $r_c$ gives
$\sigma_1\ge\eta\mathcal V$. Together with $Q_\infty-Q=\bar S\sigma_1$ this proves \eqref{rad:sharp}.

\subsection{An upper bound for the matching radius}
Since $T$ decreases, to prove $R<\sqrt{1.2L}$ it suffices to show that $m-2T$ is positive at that radius.
Take $h=1.2,r=\sqrt{hL},z=r/L,\ell=-\log z,\varepsilon=z^2(1.117+\ell+2z/9)/4$. Set $D=\int_r^\infty (1-S)b\beta_L\,dt/t$. By \eqref{rad:lowerq},
\[
 D\ge2\int_r^\infty\beta_L(t)^4\,dt/t^3
 \ge\frac1{hL}\int_1^9 b_0(\sqrt{hx/14})^4\frac{dx}{x^2}>.385/L.
\]
Partition at $1,2,4,9$ and apply weighted Jensen's inequality to the convex function $x\mapsto b_0(\sqrt{hx/14})^4$. On each interval $[a,b]$ the weight has mass $W=1/a-1/b$ and barycenter $\log(b/a)/W$, so the elementary lower bounds above suffice. Write $G=3(2+\log(r^2/3))/4$. Using the identity in \eqref{rad:wronskian}, namely $T=bK/\beta_L-D/\beta_L$, and $m>\log L+c_0+.027$, we obtain
\[
 m-2T>\log h-.117+.027-2\varepsilon+.77/L
 -2G(.117+\ell+\varepsilon)/(L^2\beta_L(r)).
\]
The right-hand side increases with $L$. Indeed, $h(.617+\ell)/2>.77$, the two factors in the numerator of the last term in absolute value have logarithmic derivatives with respect to $\log L$ less than one, and $\beta_L(r)$ increases. At $L=14$ the positive margin exceeds $.0006002$.

\subsection{A lower bound for the matching radius}
For a lower bound we need the opposite sign, so we now estimate the tail integral $D$ from above. This is where the correction to the nonmagnetic profile in \eqref{rad:sharp} enters.
By \eqref{rad:sharp} we have $Q\le Q_\infty-.65S_\infty(1-b^2)/r^2$.
For $r\ge3.685$ we have $2Q_\infty\le2/r^2+18/r^4$ and
$.65 S_\infty\ge.65(1-3/r^2)>.5$. Thus for $t\ge r$,
$1-S(t)\le(1+b(r)^2)/t^2+18/t^4$.
Take $(L_0,h)=(14,.97),(16,.98),(20,1.01),(24,1.03)$ with $L\ge L_0$. Retain the notation $r,z,\ell$ from the preceding subsection and set $s=1/L,\ell_0=\log(L_0/h)/2$. Let
\[
 a=h(.6158+\ell_0)/2,\quad d=a-G(\sqrt{hL_0})/L_0,\quad c=d(1-d/(2L_0)).
\]
Then $\beta_L(r)\le1-as$, $b(r)\le1-ds$ and $(1+b(r)^2)/2\le1-cs$. Set $I_j=\int_r^\infty\beta_L(t)t^{-j}dt$. Integration by parts gives
\[
 2I_3=\beta_L(r)/r^2-s^2\int_z^\infty K(y)dy/y,\qquad
 4I_5=\beta_L(r)/r^4-s^2\int_r^\infty K(t/L)dt/t^3 .
\]
For the first remainder integral, integrate on $[\sqrt{h/L_0},1]$ the lower bound $K_-(y)=.1158-\log y+y^2(1.1158-\log y)/4$ and add $K_-(1.5)\log(1.5)>.04$. This yields the lower bound
\[
 J=.1158\ell_0+\ell_0^2/2+[.8079-(.8079+\ell_0/2)h/L_0]/4+.04 .
\]
For the second remainder integral, integration over $[r,L]$ of the lower bound $.1158-\log(t/L)$ against $dt/t^3$ gives at least $(\ell_0+.1158-.5)/(2r^2)$. Thus
\[
 \begin{aligned}
 \int_r^\infty(1-S)\beta_L\frac{dt}{t}
 &\le(1+b(r)^2)I_3+18I_5\le V_*,\\
 V_*&=(1-cs)[s/h-(a/h+J)s^2]+4.5(1-as)s^2/h^2\\
 &\qquad-2.25(\ell_0+.1158-.5)s^3/h .
 \end{aligned}
\]
Let $K_*=.1158+\ell+hs(1.1158+\ell_0)/4$. By monotonicity of $b(t)/\beta_L(t)$ and the identity $T=\int_r^\infty S b\,dt/t$, we obtain $T\ge(1+1.7s^2)(K_*-V_*)$. After cancellation of the logarithms, $P=2(K_*-V_*+1.7\cdot1.39s^2)-\mathcal M(L)$ is a cubic polynomial. The linear and quadratic coefficients are negative, the cubic coefficient is positive, and the linear coefficient plus three times the cubic coefficient divided by $L_0^2$ is still negative. Thus the minimum occurs at $s=1/L_0$. The four lower bounds, rounded down, are $.0022751,.0117352,.0081059,.0025834$. This also gives $K_*-V_*>\mathcal M/2-1.7\cdot1.39s^2>1.39$, so $2T>m$. Together with the upper bound and strict monotonicity, this proves \eqref{rad:radii}.
The rational checks for the nine quadrature intervals, the three applications of Jensen's inequality and the four cubics are in \texttt{opt16/large/radius.py}. In the cubic test we may round $\ell_0$ down and $G(\sqrt{hL_0})$ up before forming $a,d,c,J$. This weakens the bounds for $K_*$ and $V_*$ in the required directions, since both factors in the first product of $V_*$ remain positive. The resulting constants are used consistently in every coefficient.

\subsection{Uniform estimates for the inner disk}\label{rad:common}
We collect the bounds needed in the disk comparison of Section~\ref{sec:inner}. For each $\lambda\ge45$ there is a unique $R$ satisfying $T(R)=m/2$, and
\begin{equation}\label{rad:diskbounds}
 R>2.43,\qquad m>2,\qquad \frac{m}{\lambda}<.048826,\qquad
 \frac{mR^2}{\lambda}<.8,\qquad S(r)\ge\frac{r^2}{r^2+7}.
\end{equation}
The lower bounds on $R,m$ follow from the enclosures on the bounded parameter range, \eqref{rad:radii} and \eqref{rad:mlow}.
The lower bound on $S$ is \eqref{floor} in core coordinates.

To estimate $m/\lambda$, we use a monotonicity that will also enter Section~\ref{low:field}.
At fixed field in the original coordinates, the energy divided by $\lambda$ is nonincreasing in $\lambda$. Taking the infimum gives
\begin{equation}\label{rad:massratio}
 \frac{m(\lambda)}{\lambda}\le\frac{m(\Lambda)}{\Lambda}<\delta
 \qquad (\lambda\ge\Lambda)
\end{equation}
for the following pairs $(\Lambda,\delta)$.
{\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{c|rrrrrrrrrr}
\Lambda&45&48&50&54&56&64&81&100&121&144\\\hline
10^6\delta&48826&46333&44822&42101&40872&36652&30219&25900&22200&19000
\end{array}
\]}
For the ten columns in the table use cutoff radius $64$ in the energy formula of Section~\ref{rad:finite}.
Since $\sqrt\Lambda\le12$ and $T(64)<\sqrt\Lambda\,b(64)/64$, we have
\[
 m(\Lambda)\le
 \sum_{i=0}^{8191}\frac{x_{i+1}-x_i}{4}\big(Q_i^++Q_{i+1}^+\big)
 +B_+(64)+\frac{12 b_+(64)^2}{64 S_-(64)}
 <\Lambda\delta-\frac1{20000}.
\]
Here $x_i=(i/128)^2$, $y=f/r$ and $Q_i^+=(1-x_i y_-(i/128)^2)/2$.
The first term uses convexity of $Q$ as a function of the squared radius. For the other terms use radial bounds at the same parameter endpoint,
with $S_-(64)=64^2 y_-(64)^2$ and $b_+(64)=1-64^2 A_-(64)$.
Subscripts $+$ and $-$ indicate upper and lower bounds, respectively. The last inequality uses only the dyadic rationals in
\texttt{out8.bin} and is checked in \texttt{common/low\_mass.py}.
In particular, in the column $\Lambda=54$ the quadrature and both endpoint terms are evaluated at $54$. Using the mass bound at $55$ in the numerator would lose precision in the quotient.
The first column gives the required bound. For $\Lambda=196,256,400$, respectively, Section~\ref{rad:large} gives \eqref{rad:massratio} with $\delta=.01465,.01166,.00798$.

Finally, \eqref{rad:wronskian} and $b\le1$ imply $T(Lz)\le K(z)/b_0(z)$.
For $z>0$ one has $-K'/K>\sqrt{1+1/z}$. Indeed, put $v=-K'/K$ and $w=\sqrt{1+1/z}$.
The integral representation $K(z)=\int_0^\infty e^{-z\cosh s}\,ds$ gives $v>1$, while the equation yields
\[
 (v-w)'=(v+w-1/z)(v-w)+\frac{1-w}{2z^2w(1+w)} .
\]
If the difference were nonpositive somewhere, it would remain negative thereafter and decrease strictly for $z\ge1$, contradicting $v>1$ and $w\to1$.
Thus $T(Lz)<1/\sqrt{z^2+z}$.
Taking $z=\sqrt{.8/m}$ gives $m^2(z^2+z)=.8m+\sqrt{.8}m^{3/2}>4$,
so $T(Lz)<m/2$, or $R<Lz$. This proves \eqref{rad:diskbounds}.
\section{Exterior level estimates for large parameters}\label{rad:tables}
Here $d$ denotes distance from a center. For $d\ge R$, the drop in the magnetic field from its value at $R$ is
\[
 t(d)=T(R)-T(d)=\int_R^d S(r)b(r)\,\frac{\dd r}{r}.
\]
The exterior comparison in Section~\ref{sec:outerfield} uses intervals of $t$. For each entry of the tables below we prove the implication
\begin{equation}\label{rad:levels}
 t(d)\ge t_0\quad\Longrightarrow\quad
 d\ge r_*,\quad E(d)<E_*,\quad Q(d)\le P_*w(d)^2,\quad e^{t(d)}w(d)<V_* .
\end{equation}
On a strip $l\le t(d)\le u$ we use the largest listed threshold $t_0\le l$. In particular $w(d)<V_*e^{-l}$ and $Q(d)\le P_*w(d)^2$. We also need upper bounds for $t(2R+D)$ to decide which strips can meet the set where the modulus is small. The elementary estimate $t(d)\le\log(d/R)$ loses precision near $R$. We recover it by estimating $1-Sb$, first using $Q\ge v^2$ and then retaining part of $Q-v^2$ on the two lowest parameter intervals.

\subsection{Uniform level estimates for large parameters}
Let $L\ge32$. By \eqref{rad:radii}, $R>r_0=5.713$.
\[
\begin{array}{c|rrrrrr}
 t_0&0&.10&.20&.30&.35&.40\\ \hline
 E_*&.120&.091&.069&.052&.046&.040\\
 P_*&1.56&1.44&1.34&1.27&1.24&1.21\\
 V_*&.161&.160&.159&.157&.156&.155\\[3pt]\hline
 t_0&.50&.55&.60&.65&.68&.70\\ \hline
 E_*&.032&.028&.025&.023&.021&.020\\
 P_*&1.17&1.15&1.14&1.13&1.12&1.115\\
 V_*&.152&.151&.149&.147&.146&.145
\end{array}
\]
In addition, $t(2R+1.03)<.716$.
Since $t(d)\le\log(d/R)$, for each threshold $t_0$ we may choose a radius $r_*\le5.713\exp(t_0)$ such that $t(d)\ge t_0$ implies $d\ge r_*$. In the order of the table, take
\[
 \begin{aligned}
 r_*={}&5.713,\ 6.313,\ 6.977,\ 7.711,\ 8.107,\ 8.522,\\
       &9.419,\ 9.902,\ 10.409,\ 10.943,\ 11.276,\ 11.504 .
 \end{aligned}
\]
At $r_*$ set $S_0=S_-$, $C_1=r_*^2(1-S_0)/2$ and take $B_0$ to be the lower bound from \eqref{rad:bessel}, evaluated at $z=r_*/32$, for $b_0$. Since $b\ge B_0$ and $a\le\overline X/B_0$, we have
\[
 E(r_*)\le\frac{\overline X(r_*)}{B_0 S_0}<E_*,\qquad
 \frac{Q(r_*)}{v(r_*)^2}
 \le\frac{C_1-\eta(r_*)S_0(1-B_0^2)}{B_0^2}
 < C:=P_* S_0^2 .
\]
Here we used $C_1>\eta(r_*)S_0$. The equations give
\[
 (-\Delta+S)Q=S(1+a^2)v^2,\qquad
 \frac{\Delta(v^2)}{v^2}
 =\frac{2S}{\lambda}+\frac2{r^2}
     +2\left(\frac{T}{\lambda v}+\frac1r\right)^2
 \le\frac4{r^2}+\frac4{rL}+\frac4{L^2}.
\]
Use the four numbers $r_*,32,S_0,\overline X(r_*)/B_0$ as lower bounds for $r,L,S$ and an upper bound for $a$, respectively. Substitution gives
$C(1-\Delta(v^2)/(Sv^2))>1+a^2$ on $r\ge r_*$. Comparison yields $Q\le C v^2\le P_*w^2$, while $E$ is nonincreasing in $r$.

\subsection{Flux loss in an annulus}
The loss relative to the logarithmic bound is the integral of $(1-b)+2Qb$ against $\dd r/r$. We estimate these two terms separately. In this subsection $I_1$ and $I_2$ denote the two lower bounds.
Let $h=1.02$ and $j=1.2$. With this fixed value of $h$ we have $h<R^2/L<j$. For $1\le x\le 5/2$ define
\[
 \begin{aligned}
 U(R,x)
 &=1-\frac{x^2 h^2}{2R^2}\left(.6158+\log\frac{R}{xh}\right)
        +\frac{h^2}{R^4}G(xR),\\
 I_1(R,x)
 &=\frac{h^2}{4R^2}
   \left[\left(1.1158+\log\frac Rh\right)(x^2-1)-x^2\log x\right]
     -\frac{h^2}{R^4}G(xR)\log x,\\
 I_2(R,x)
 &=\frac{1-x^{-2}}{R^2}
  -\frac{3j^2}{R^4}\left[
       \left(.617+\log\frac Rj-\frac12\log x\right)\log x+\frac{(x-1)j}{3R}\right].
 \end{aligned}
\]
Then
\[
 b(xR)\le U(R,x),\quad
 \int_R^{xR}(1-b)\frac{dr}r\ge I_1,\quad
 \int_R^{xR}2Qb\frac{dr}r\ge I_2 .
\]
For the first bound, use \eqref{rad:bessel} and \eqref{rad:bb}, initially taking in $U$ the value of $h$ to be $R^2/L$. Decreasing this value to $h$ increases the right-hand side, since $xj/R<.53$ and $2G(xR)/(xR)^2<.21$.
The second estimate follows by integration, bounding $G$ by its value at the right endpoint.
For the third we use $Q\ge v^2$ and $b^3\ge1-3(1-b_0(r/L))$. By \eqref{rad:bessel},
the upper bound for $1-b_0(r/L)$ increases with $r/L$, so we may replace $1/L$ by $j/R^2$ before integrating.

Write $I=\max\{0,I_1+I_2\}$ and $U_0=\min\{1,U\}$. Since $1-Sb=1-b+2Qb$,
for $d=xR$ we have
\[
 \begin{aligned}
 t(d)&\le\log x-I,\\
 e^{t(d)}w(d)&\le
 \frac{U_0}{R(1+I+I^2/2)}\left(1-\frac{2U_0^2}{x^2R^2}\right).
 \end{aligned}
\]
In the second estimate we used $Sb\le b(1-2b^2/d^2)$, whose right-hand side increases with $b$. For $d\ge5R/2$,
since $b$ decreases and $\log(d/R)-t(d)$ increases, we obtain an upper bound from the second estimate by setting $x=5/2$ and omitting the last factor in parentheses.

We now describe how to check the bounds from these explicit expressions.
Take $D=1.03$. To bound $t(2R+D)$ on $R\ge32$ use $t(2R+D)\le\log(2+D/32)$.
For the remaining values of $R$, bisect starting from $[r_0,32]$ and set $x=2+D/R$.
To check $V_*$ on $R\ge10$ use $e^tw\le1/R$.
Otherwise begin with the rectangle $[r_0,10]\times[1,5/2]$ and bisect along its longer side.
If the upper bound on $t$ is below a given threshold, we omit that column for the current rectangle. For $x\ge5/2$ we bisect only in $R$.

The script bounds each term separately for $R\in[l,r]$ and $x\in[a,b]$. In the square brackets in $I_1$,
use $l,a$ in the positive term and $b$ in the negative term. Divide the result by $r^2$ if nonnegative and by $l^2$ otherwise.
In the square brackets in $I_2$, separate $\log^2x$ and bound it from below.
After reduction to $[1,2]$ we use the first sixteen terms of the series for $2\operatorname{arctanh}((x-1)/(x+1))$ and a geometric remainder bound.

More precisely, for $y\in[1,2]$ and $\xi=(y-1)/(y+1)$ we use
\[
 0\le\log y-2\sum_{j=0}^{N-1}\frac{\xi^{2j+1}}{2j+1}
 \le\frac{2\xi^{2N+1}}{(2N+1)(1-\xi^2)} .
\]
The check of $V_*$ uses $106$ rectangles and $4$ tail intervals. See \texttt{v13/profile/check\_profile.py}.

\subsection{Exterior levels on the four intermediate intervals}
Let $16\le L\le32$. Write $L_0,L_1$ for the endpoints of each interval,
$h,j$ for lower and upper bounds on $R^2/L$, $l_0,r_1$ for lower and upper bounds on $R$, and $\mu$ for an upper bound on $m/\lambda$.
We take $j=1.2$ throughout. By \eqref{rad:radii} and the upper energy bound we may use
\[
\begin{array}{c|rrrr}
 L_0&16&18&20&24\\ \hline
 L_1&18&20&24&32\\
 h&.98&.98&1.01&1.03\\
 l_0&3.959&4.200&4.494&4.971\\
 r_1&4.648&4.900&5.367&6.197\\
 \mu&.01166&.00958&.00798&.00584
\end{array}
\]
The formulas for $U,I_1,I_2$ and the resulting estimates remain valid for $1\le x\le3$.
Indeed, for each of $[a,b]=[1,2],[2,3]$ we have
\[
 .1158+\log(3.95/(bj))>2G(3.95a)/(3.95a)^2.
\]
Since $G(r)/r^2$ decreases, this ensures that decreasing $R^2/L$ to $h$ increases $U$.
The same method verifies the bounds on $V_*$ on $[l_0,r_1]\times[1,3]$.
For the tail we use $x=3$. The verification for $t(2R+D)$ again requires only $l_0\le R\le r_1$.

The same estimate gives the initial radius $r_*$ by inversion. For $t_0=0$ take $r_*=l_0$.
For the entries with $t_0>0$ the claim is immediate if $R\ge r_*$. Otherwise set $x=r_*/R$
and successively bisect $[l_0,\min(r_*,r_1)]$ to obtain $x\le3$ and
\[
 t(r_*)\le\log x-I(R,x)<t_0 .
\]
Thus strict monotonicity of $t$ gives $d>r_*$, a stronger bound than that from $l_0 e^{t_0}$ alone.

At each $r_*$ we use the method for $L\ge32$, using the corresponding $L_0$ from the table in place of $32$. With
$S_0=S_-(r_*)$ and $C=P_* S_0^2$ we verify each bound $E_* $.
Except for $L_0=16,\ t_0=0$ we also obtain $C<2S_0$, $Q(r_*)<Cv(r_*)^2$ and
\[
 C\left(1-\frac{4/r_*^2+4/(r_*L_0)+4/L_0^2}{S_0}\right)
 >1+\frac{\overline X(r_*)^2}{B_0^2},
 \qquad
 B_0=1-\frac{r_*^2}{2L_0^2}
    \left(.617+\log(L_0/r_*)+\frac{r_*}{3L_0}\right).
\]
Thus for $r\ge r_*$ we have $Q\le P_*w^2$.

In the exceptional case, when $r\ge4.34$ we may use $P_*$ from the next row. Divide the remaining interval
$[3.959,4.34]$ into $32$ equal pieces. On each piece $[a,b]$ set $U_1=S_-(a)$ and use $b$ in place of $r_*$ to compute $B_0$.
By monotonicity of $S_\infty$ and, for $L_0=16$, using the corresponding $\eta$ in \eqref{rad:sharp}, we have
\[
 \frac{Q}{v^2}\le
 \frac{b^2(1-U_1)/2-\eta(a)U_1(1-B_0^2)}{B_0^2}
 <\min\{2U_1,2.42U_1^2\}.
\]
Here $b$ denotes the right endpoint of the interval.

The following tables give the data for \eqref{rad:levels}, verified by \texttt{v13/profile/check\_small.py}.
\[
\begin{array}{c|rrrr|rrrr}
 &\multicolumn{4}{c|}{L\in[16,18]}&\multicolumn{4}{c}{L\in[18,20]}\\
 t_0&r_*& E_*& P_*&V_*&r_*& E_*&P_*&V_*\\ \hline
.00 & 3.959 & .340 & 2.42 & .214 & 4.200 & .290 & 2.34 & .205\\
.08 & 4.340 & .269 & 2.23 & .214 & 4.600 & .228 & 2.03 & .205\\
.15 & 4.700 & .218 & 2.02 & .214 & 4.980 & .185 & 1.88 & .205\\
.20 & 4.970 & .188 & 1.92 & .213 & 5.270 & .158 & 1.78 & .204\\
.25 & 5.270 & .161 & 1.82 & .212 & 5.570 & .136 & 1.70 & .203\\
.30 & 5.580 & .138 & 1.73 & .210 & 5.900 & .116 & 1.62 & .201\\
.35 & 5.900 & .118 & 1.66 & .209 & 6.240 & .100 & 1.55 & .200\\
.40 & 6.250 & .102 & 1.59 & .206 & 6.600 & .086 & 1.50 & .198\\
.45 & 6.620 & .087 & 1.53 & .204 & 6.990 & .074 & 1.45 & .196\\
.50 & 7.010 & .075 & 1.48 & .201 & 7.400 & .064 & 1.40 & .193\\
.55 & 7.430 & .065 & 1.44 & .198 & 7.840 & .055 & 1.37 & .190\\
.60 & 7.880 & .056 & 1.40 & .194 & 8.310 & .048 & 1.34 & .187\\
.65 & 8.360 & .049 & 1.38 & .191 & 8.810 & .041 & 1.32 & .184\\
.70 & 8.880 & .042 & 1.35 & .187 & 9.350 & .036 & 1.30 & .180\\
.75 & 9.430 & .037 & 1.34 & .182 & 9.930 & .032 & 1.29 & .176\\
.80 & 10.030 & .033 & 1.33 & .178 & 10.550 & .028 & 1.28 & .172\\
.90 & 11.370 & .026 & 1.33 & .168 & 11.940 & .022 & 1.28 & .163\\
\end{array}
\]
\[
\begin{array}{c|rrrr|rrrr}
 &\multicolumn{4}{c|}{L\in[20,24]}&\multicolumn{4}{c}{L\in[24,32]}\\
 t_0&r_*& E_*& P_*&V_*&r_*& E_*&P_*&V_*\\ \hline
.00 & 4.494 & .241 & 2.05 & .195 & 4.971 & .181 & 1.82 & .180\\
.08 & 4.910 & .189 & 1.87 & .195 & 5.420 & .141 & 1.67 & .180\\
.15 & 5.320 & .152 & 1.74 & .194 & 5.860 & .114 & 1.56 & .179\\
.20 & 5.620 & .131 & 1.66 & .193 & 6.200 & .097 & 1.50 & .178\\
.25 & 5.950 & .112 & 1.58 & .192 & 6.550 & .084 & 1.44 & .177\\
.30 & 6.290 & .096 & 1.52 & .191 & 6.920 & .072 & 1.39 & .176\\
.35 & 6.660 & .082 & 1.46 & .189 & 7.320 & .062 & 1.35 & .175\\
.40 & 7.040 & .071 & 1.41 & .187 & 7.740 & .054 & 1.31 & .173\\
.45 & 7.450 & .061 & 1.37 & .185 & 8.180 & .046 & 1.28 & .171\\
.50 & 7.890 & .053 & 1.34 & .183 & 8.660 & .040 & 1.26 & .169\\
.55 & 8.350 & .046 & 1.31 & .180 & 9.160 & .035 & 1.24 & .167\\
.60 & 8.850 & .040 & 1.29 & .177 & 9.700 & .031 & 1.22 & .165\\
.65 & 9.380 & .035 & 1.27 & .174 & 10.270 & .027 & 1.21 & .162\\
.70 & 9.950 & .031 & 1.25 & .171 & 10.890 & .024 & 1.20 & .159\\
.75 & 10.560 & .027 & 1.24 & .167 & 11.540 & .021 & 1.19 & .156\\
.80 & 11.220 & .024 & 1.24 & .163 & 12.250 & .019 & 1.19 & .153\\
.90 & 12.680 & .019 & 1.24 & .155 & 13.820 & .015 & 1.19 & .146\\
\end{array}
\]

The same integral estimates give the three strict upper bounds $t(2R+D)<c$ needed in the exterior region.
\[
\begin{array}{c|rrr}
 L &[18,20]&[20,24]&[24,32]\\ \hline
 D &.970&1.145&1.070\\
 c &.705&.718&.714
\end{array}
\]

\subsection{Circulation and modulus deficit on the two lowest parameter intervals}
For the remaining estimates near $R$, replacing $Q$ by $v^2$ in the flux integral loses too much. We improve this lower bound by a factor $g$ and at the same time sharpen the upper bound for $b$.
Let $14\le L\le18$. Below, $a_0,a_1$ bound $R$ from below and above, respectively, and $M_0$ is the cutoff radius for the flux integral.
The table also gives the constants used in the comparison functions.
\[
\begin{array}{c|rrr|rrrr}
L&a_0&a_1&M_0&h&\alpha&c&d\\\hline
{}[14,16]&3.685&4.39&13.2&.97&1.34&6&12\\
{}[16,18]&3.95&4.65&10.7&.98&1.30&5.8&0
\end{array}
\]
Here $hL<R^2$. Only in this subsection and the next integral estimate does $d$ temporarily denote a constant.
Set
\[
 G_\alpha(r)=2.36+\alpha\log(r/4),\quad
 U(r,L)=b_+(r/L)+G_\alpha(r)/L^2,\quad
 g(r)=1+c/r^2-d/r^4 .
\]
We claim that
\[
 b(r)\le U(r,L)<1\quad(a_0\le r\le M_0),\qquad
 Q(r)\ge g(r)v(r)^2\quad(r\ge a_0).
\]
Indeed, the proof of \eqref{rad:bb} allows us to replace $G$ by
\[
 G_{\rm int}(r)=\tfrac12\int_0^\infty \min\{t^2,r^2\}(1-S_\infty(t))\,\frac{dt}t.
\]
The rational expression for $S_-$ gives $r^2(1-S_\infty)\le2+18/r^2$ for $r\ge a_0$, so

$rG_{\rm int}'(r)\le1+4.5/r^2<\alpha$. Taking $N=256$, we obtain
\[
 G_{\rm int}(a_0)
 \le\frac{a_0^2}{4N}\sum_{i=0}^{N-1}\left(1-S_-(a_0\sqrt{i/N})\right)
 +\tfrac12+\frac{9}{4a_0^2}<G_\alpha(a_0).
\]

In the first term we use left endpoint values in the squared radius. The remaining terms follow by integrating the rational bound directly.
Thus $G_{\rm int}(r)<G_\alpha(r)$, which implies $b(r)\le U(r,L)$.
On both parameter intervals $U$ decreases in $r$ and increases in $L$, with $U(a_0,L_1)<.99$.
Indeed, $b_+'(z)=-z K_-(z)$ on $0<z<1$. Using the partition points $a_0,5,8,M_0$ on the first interval
and $a_0,5,M_0$ on the second, we have on each subinterval $[a,b]$ the bound $a^2K_-(b/L_0)>4G_\alpha(b)>\alpha$.

At $a_0$ take $\kappa=1+2\mu$, where $\mu=.01465,.01166$ correspond to the two intervals, respectively.
Using $S(a_0)\le\kappa S_+(\sqrt\kappa\,a_0)$ and $b(a_0)\le U(a_0,L_1)$,
we verify $Q(a_0)\ge g(a_0)v(a_0)^2$ directly.
For $t\ge r$ the inequality $T<Lv$ implies $b(t)\ge b(r)\exp(-(t-r)/L)$. By monotonicity of $S$ and Jensen's inequality,
\[
 \frac{T(r)}{b(r)}\ge
 S(r)\int_0^\infty\frac{e^{-x}\,dx}{x+z}\ge\frac{S(r)}{1+z},\qquad z=r/L .
\]

The formula for $\Delta(v^2)$ and the product rule give, for $r\ge a_0$,
\[
 \frac{r^2}{v^2}(-\Delta+S)(Q-gv^2)
 \ge4-cS+\frac{16c}{r^2}-\frac{36d}{r^4}
   +Sz^2\left(2+\frac4{1+z}\right).
\]
The contributions of $r^2\Delta g$, $2r^2g'(\log v^2)'$ and $g r^2\Delta(v^2)/v^2$
to the coefficient of $r^{-4}$ are bounded below by $-16d,-16d,-4d$, respectively.
Here $g'<0$, and in the cross term involving $T$ we can use the preceding lower bound for $T/b$.
If $z\ge1$, the last term is at least $2S$. If $z\le1$, for $14\le L\le16$ we have
$96-432/a_0^2>64$, so the right-hand side is at least
$4-6S+64/r^2+4Sr^2/256\ge4-6S+2\sqrt S>0$.
For $16\le L\le18$ it is at least $4-cS+16\sqrt{cS}/L>0$,
since $16\sqrt c/18>c-4$. The comparison principle proves the claim.

\subsection{Endpoints and antiderivatives for the flux integral}
We combine the two estimates at the same value of $b$. Indeed $Sb=b(1-2Q)\le b(1-2gb^2/r^2)$, and the right-hand side is increasing in $b$ on the interval of interest. Set
\[
 \mathcal H(v_0,r)=v_0(1-2g(r)v_0^2/r^2),\qquad
 H(r,L)=\mathcal H(U(r,L),r),\qquad
 I(a,b;L)=\int_a^b H(r,L)\,\frac{dr}r .
\]
Since $6g(a_0)/a_0^2<1$, the function $\mathcal H$ on $0\le v_0\le1$ is nondecreasing in each argument.
Hence $Sb\le H$ and $t(2R+D)\le I(R,2R+D;L)$.
Take $.70\le D\le D_{\max}$ with $D_{\max}=1.527,1.40$ on the two intervals, respectively.
For fixed $L$ the integral decreases in $R$. Indeed, it suffices to check $(1+D/(2R))H(R,L)>H(2R+D,L)$.
We use the partition points $3.685,3.85,4.05,4.20,4.39$ on the first interval and all of $[a_0,a_1]$ on the second.
On each piece $[a,b]$ we verify
\[
 \left(1+\frac{.70}{2b}\right)\mathcal H(U(b,L_0),a)
 >\mathcal H(U(2a+.70,L_1),2b+D_{\max}).
\]
We can therefore set $R=\sqrt{hL}$. Along this curve let $r=Rx$ and $z=hx/R$. In the next computation a dot denotes
differentiation at fixed $x$ with respect to $\log R$. With $G=G_\alpha(r)$ we have
\[
 \dot U=z^2K_-(z)-(4G-\alpha)/L^2,\qquad
 \dot H=(1-6gU^2/r^2)\dot U+
 \frac{4U^3}{r^2}(1+2c/r^2-3d/r^4).
\]

Since $r^2K_-(r/L)>4G_\alpha(r)$, we obtain $\dot U,\dot H>0$.
On $[1,2]$ the integral of the lower bound for $\dot H$ against $dx/x$ exceeds the contribution of the moving endpoint,
$D H(2R+D,L)/(2R+D)$, by more than $.00049,.00458$ on the two intervals, respectively.
More precisely, subdivide $[1,2]$ into $32,16$ equal parts, respectively. On each part $[x,y]$ set
\[
 \begin{aligned}
 R_1&=\sqrt{hL_1},& l&=a_0 x,& u&=R_1 y,& z_-&=hx/R_1,& z_+&=hy/a_0,\\
 U_-&=b_+(z_+),& U_+&=b_+(z_-)+G_\alpha(u)/L_0^2 .
 \end{aligned}
\]
Let $W=1-6(1+c/l^2)U_+^2/l^2>0$ and $Z=z_-^2 K_-(z_+)-(4G_\alpha(u)-\alpha)/L_0^2$.
Sum the contributions
\[
 \log(y/x)\left(\min\{Z,WZ\}+\frac{4U_-^3}{u^2}(1+2c/u^2-3d/u^4)\right),
\]
and compare the result with $D_{\max}U(2a_0+.70,L_1)/(2a_0+D_{\max})$.
Thus $I$ strictly increases along the curve. For each $D$ we need consider only $L=L_1$.
The function $H$ is a finite linear combination of terms $r^k\log^j r$. With respect to the measure $dr/r$ their antiderivatives $P_{kj}$ satisfy
\[
 P_{0j}=\frac{\log^{j+1} r}{j+1},\qquad P_{kj}=\frac{r^k\log^j r-jP_{k,j-1}}{k}\quad(k\ne0),
\]
where for $j=0$ we omit the term containing the factor $j$. In expanding $U$ we use lower bounds for $\log L,\log 4$. This slightly increases $U$, which remains below one, thus increasing $H$. For each term we select the logarithmic bound according to the sign of its coefficient and the endpoint of evaluation. This gives the following strict upper bounds for $t(2R+D)$, denoted by $c_D$.

\[
\begin{array}{c|c|rrrrr}
L&D&1.020&1.130&1.250&1.380&1.527\\\hline
{}[14,16]&c_D&.6798109&.6896357&.7001818&.7114094&.7238643\\\hline
 &D&.970&1.100&1.200&1.270&\\
{}[16,18]&c_D&.6804650&.6916854&.7001870&.7060725&
\end{array}
\]

\subsection{Exterior levels on the lowest parameter interval}
For $14\le L\le16$ we use the following data in \eqref{rad:levels}.
\[
\begin{array}{c|rrrr}
 t_0&r_*&E_*&P_*&V_*\\ \hline
.00 & 3.685 & .411 & 2.67 & .217\\
.08 & 4.070 & .321 & 2.40 & .217\\
.15 & 4.435 & .259 & 2.20 & .217\\
.20 & 4.710 & .222 & 2.08 & .217\\
.25 & 5.000 & .190 & 1.98 & .216\\
.30 & 5.310 & .162 & 1.87 & .215\\
.35 & 5.640 & .138 & 1.78 & .213\\
.40 & 5.980 & .118 & 1.70 & .210\\
.45 & 6.350 & .101 & 1.63 & .207\\
.50 & 6.740 & .086 & 1.58 & .203\\
.55 & 7.170 & .074 & 1.53 & .199\\
.60 & 7.630 & .063 & 1.49 & .194\\
.65 & 8.110 & .055 & 1.46 & .189\\
.70 & 8.640 & .048 & 1.44 & .184\\
.75 & 9.210 & .042 & 1.43 & .178\\
.80 & 9.850 & .037 & 1.43 & .172\\
.90 & 11.300 & .029 & 1.43 & .159\\
\end{array}
\]
We verify each $E_*$ by evaluating at $r_*$ the bound $\overline X/(B_0 S_0)$, where
\[
 S_0=S_-(r_*),\qquad
 B_0=\mathcal B(r_*):=1-\frac{r_*^2}{2\cdot14^2}
       \left(.617+\log(14/r_*)+\frac{r_*}{42}\right).
\]
Since $E$ is nonincreasing in the radius, the bound holds for $r\ge r_*$ in each row.

First consider the rows with $4.435\le r_*\le9.85$.
Set $C=P_*S_0^2$. Applying the preceding argument for $E_*,P_*$ with $L_0=14$, we obtain
\[
 \begin{aligned}
 Q(r_*)/v(r_*)^2
 &\le\frac{r_*^2(1-S_0)/2-\eta(r_*)S_0(1-B_0^2)}{B_0^2}<C<2S_0,\\
 C\left(1-\frac{4/r_*^2+4/(14r_*)+4/14^2}{S_0}\right)
 &>1+\overline X(r_*)^2/B_0^2 .
 \end{aligned}
\]
Thus for $r\ge r_*$ we have
$Q\le Cv^2\le P_*w^2$.

For the last row, $r_*=11.30>9.85$, we use the preceding estimate on $[9.85,\infty)$, namely $Q\le1.43w^2$.

Consider next the initial intervals $[3.685,4.07]$ and $[4.07,4.435]$,
with $P_*$ equal to $2.67$ and $2.40$, respectively. Divide each interval into $32$ equal parts.
On each part $[a,b]$ set $U=S_-(a)$, $B_1=\mathcal B(b)$ and
$J_1=b^2(1-U)/2$, where $b$ denotes the right endpoint. Since $S_\infty$ increases and $b(r)\ge B_1>0$,
it follows from \eqref{rad:sharp} and $J_1>\eta(a)U$ that
\[
 \frac{Q(r)}{v(r)^2}
 \le \eta(a)U+\frac{J_1-\eta(a)U}{b(r)^2}
 \le W:=\eta(a)U+\frac{J_1-\eta(a)U}{B_1^2}.
\]

On each piece $W<P_*U^2$, giving $Q<P_*w^2$. Combining consecutive rows in reverse order gives the bounds in each row throughout $r\ge r_*$.
For the sixteen positive values of $t_0$ put $\rho=\sqrt{.97L}$. For each fixed upper endpoint $b$ with $\rho\le b\le13.2$, use $0\le\partial_U H\le1$ to obtain
\[
 \partial_{\log L}I(\rho,b;L)\le-H(\rho,L)/2+b_+(\rho/L)-b_+(b/L)<0.
\]
For the last step use $H(\rho,L)\ge\mathcal H(U(3.94,14),3.685)$ and bound the difference by $b_+(\sqrt{.97/16})-b_+(13.2/14)$. We may therefore check $I(3.685,r_*;14)<t_0$ for all rows. The smallest margin exceeds $.001562$. If $r_*<\rho$ we already have $r_*<R$.

To bound $V_*$ we divide the parameter range into four intervals of length $1/2$, each denoted by $[l,u]$. Take $a\le\sqrt{.97l}$ by rounding down to a multiple of $10^{-12}$. For $R\le r\le13.2$,
\[
 e^{t(r)}w(r)\le F(r):=e^{I(a,r;u)}H(r,u)/r .
\]
Write a dot for $d/d\log r$ and put $z=r/u$. Then $\dot U=-z^2K_-(z)+\alpha/u^2<0$ and $\ddot U<0$, since
\[
 \frac{d(z^2K_-(z))}{d\log z}=z^2[-.7684-2\log z+z^2(.8658-\log z)]>0 .
\]
The bracket decreases on $0<z\le1$ to $.0974$. Moreover,
\[
 \dot H=(1-6gU^2/r^2)\dot U+4U^3(1+12/r^2-36/r^4)/r^2 .
\]
The first term is negative and decreasing, while the second is positive with derivative at most $-2$ times itself. Thus $\ddot H<0$, and when $\dot H\ge0$ we have $\ddot H\le-2\dot H$. Since $0<H<1$,
\[
 (\log F)^{\displaystyle\cdot\cdot}=\ddot H/H-(\dot H/H)^2+\dot H<0.
\]
For the four intervals take tangent lines in logarithmic coordinates at radii $4.54,4.59,4.64,4.68$, respectively. Checking their values at the endpoints $a,5$ gives $F<.217$ on $[a,5]$. At $5$ the slopes are all negative, so for the remaining thirteen rows we need only check $F(r_*)<V_*$. In the tail, $e^t b/r$ decreases. It therefore suffices to check the last row at $13.2$ with $U$ in place of $H$.

Here $e^{-x}$ on $0\le x\le2$ is bounded below by its Taylor polynomial of degree thirteen.
The rational checks for the first two intervals are in \texttt{v13/profile}, in the files \texttt{check\_loss.py},
\texttt{check\_loss14.py} and \texttt{check\_fine.py}.
The antiderivatives, derivative comparisons and the values $r_*,V_*$ in the last table are checked by \texttt{opt16/large/flux\_exact.py}.

\paperpart{V}{Inner disk comparison and exterior flux}
\section{Comparison on a disk centered at an arbitrary zero}\label{sec:inner}
The comparison in degree one used the winding number on large circles. On a circle about an arbitrary zero the winding number may differ from one or be undefined if another zero lies on the circle. For $\lambda\ge45$ we can dispense with the winding number on individual circles. We compare the field on each disk with a unit vortex, keeping two boundary terms, one for the modulus and one for the magnetic flux.

Sections~\ref{sec:gradient} and~\ref{low:sec} control the field between the disks. In Section~\ref{sec:packing} we choose disjoint disks and show how the boundary terms combine with the flux through the exterior. The total degree enters only through the total magnetic flux in this comparison. Sections~\ref{sec:outerfield} and~\ref{sec:prism} establish the exterior inequality.

We retain the scaling $y=\sqrt\lambda\,x$ and put $A(y)=\mathcal A(x)/\sqrt\lambda$. The field $h$ still denotes the original magnetic field.
Write $D=\nabla_y-iA$ and let $J$ denote counterclockwise rotation through a right angle. For a minimizer of degree $n>0$ and a measurable set $U$ put
\[
 s=|u|^2,\quad q=(1-s)/2,\quad e=|Du|^2+q^2+h^2/\lambda,\quad
 \Phi(U)=\frac1{2\pi\lambda}\int_U h .
\]
Thus $2E_\lambda=\int e$ and $\Phi(\R^2)=n$. For comparisons about $p$ we denote by $e_*$ the energy density of the radial unit vortex centered at $p$, with the same normalization as $e$. By \eqref{pde} and Lemma~\ref{hbound}, in these coordinates a minimizer of positive degree satisfies
\[
 -\Delta_Au=qu,\qquad \nabla h=J\operatorname{Im}(\bar u Du),\qquad
 \curl A=h/\lambda,\qquad s\le1,\quad 0\le h\le m .
\]
\begin{proposition}\label{innerdisk}
Let $\lambda\ge45$ and let $p$ be any zero of a minimizer of positive degree.
Write $b_{\rm a}(r)=1-\Phi(B_r(p))$ and $\delta=b_{\rm a}-b$, and use angle brackets for averages over circles centered at $p$.
Let $R$ solve $2T(R)=m$. Then for every $1.3\le R_0\le R$,
\begin{equation}\label{disk:theorem}
 \begin{aligned}
 &\frac1{2\pi}\int_{B_{R_0}(p)}(e-e_*)
 -B(R_0)\big(\langle s\rangle(R_0)-S(R_0)\big)+2T(R_0)\delta(R_0)\\
 &\hspace{4em}\ge(\lambda-4)\int_0^{R_0}\frac{\delta'(r)^2}{r}\,dr .
 \end{aligned}
\end{equation}
Equality holds if and only if the field on this disk is gauge equivalent to the radial unit vortex centered at $p$.
\end{proposition}
We prove the estimate in two steps. First we keep the actual flux through every concentric disk and remove the angular oscillations. Then we compare the resulting radial pair with the unit vortex. For both steps, Lemma~\ref{hbound} and \eqref{rad:diskbounds} give
\[
 1\ge b_{\rm a}(r)\ge1-mr^2/(2\lambda)>.6\qquad(0\le r\le R).
\]
The same bounds hold for $b$ by applying the lemma to the unit vortex.
\subsection{A scalar profile with prescribed logarithmic slope at the boundary}

The boundary term in \eqref{disk:theorem} dictates the boundary condition for the intermediate profile $F$. Its logarithmic slope must agree with that of $f$ at $R_0$, while the flux in the equation is the actual flux. Set $\beta=B(R_0)\in(0,1)$ and consider
\begin{equation}\label{disk:F}
 (rF')'=rF\left(\frac{b_{\rm a}^2}{r^2}-\frac{1-F^2}{2}\right),
 \qquad F(0)=0,\qquad R_0 F'(R_0)=\beta F(R_0).
\end{equation}
In the energy space defined by $\int_0^{R_0}(rF'^2+F^2/r)\,dr<\infty$, minimize
\[
 \mathcal E(F)=
 \int_0^{R_0}\left[rF'^2+
     \left(\frac{b_{\rm a}^2}r-\frac r2\right)F^2+\frac r4F^4\right]dr
     -\beta F(R_0)^2 .
\]
The one-dimensional trace estimate on the outer half of the radial interval bounds the absolute value of the last term by an arbitrarily small multiple of the derivative energy plus a constant times $\int rF^2$. The quartic term absorbs the latter up to an additive constant. Since $b_{\rm a}>.6$, every minimizing sequence is bounded.
After taking absolute values we extract a subsequence converging weakly in this space and uniformly on compact subintervals of $(0,R_0]$. The estimate $\int_0^\epsilon rF^2\,dr\le\epsilon^2\int_0^\epsilon F^2\,dr/r$ gives convergence of the negative quadratic term. Lower semicontinuity and Fatou's lemma then yield a nonnegative minimizer. Since taking an absolute value preserves the energy, this minimizes over all real profiles.

To rule out the zero minimizer, test in the direction of the unit profile $f$. By $b_{\rm a}^2-b^2\le1-b^2\le mr^2/\lambda$ and the scalar equation for $f$, in $\mathcal E(\epsilon f)$ the coefficient of $\epsilon^2$ is at most
$\int_0^{R_0} rS(m/\lambda-S/2)\,dr$.
This is negative because $m/\lambda<.048826$ by \eqref{rad:diskbounds}, whereas $S\ge r^2/(r^2+7)$ and the Cauchy--Schwarz inequality give
\[
 \frac{\int_0^{R_0} rS^2\,dr}{2\int_0^{R_0} rS\,dr}
 \ge\frac1{R_0^2}\int_0^{R_0} rS\,dr
 \ge\frac12-\frac7{2t^2}\log(1+t^2/7)>.052 ,
 \qquad t=1.3.
\]
Here the lower bound for the average is nondecreasing in the radius. The final strict inequality follows by bounding $\log(1+x)$ above by its alternating series through $x^5/5$ at $x=169/700$.

The Euler--Lagrange equation and uniqueness for the initial value problem give $F>0$ on $(0,R_0]$.
Circular averaging of $h$ makes $(1-b_{\rm a})/r^2$ smooth and even at the origin. Hence the argument following \eqref{f}, applied to the finite-energy solution of \eqref{disk:F}, gives $F=\gamma_F r+O(r^3)$ with $\gamma_F>0$.

We next control the logarithmic slope throughout the disk. On any component of $F'<0$, the function $b_{\rm a}^2/r^2-(1-F^2)/2$ is strictly decreasing and is nonpositive at the left endpoint.
By \eqref{disk:F}, the quantity $rF'$ cannot return to zero, contrary to the outer boundary condition. Set $B_F=rF'/F$. We claim
\begin{equation}\label{disk:slope}
 0\le B_F\le1,\qquad F(\rho)\le (\rho/r)F(r)\quad(0<r\le\rho\le R_0).
\end{equation}
If $B_F$ exceeds one, at an interior maximum the identity
$r B_F'=b_{\rm a}^2-B_F^2+r^2(F^2-1)/2$ implies $F>1$.
There we have $r B_F''=2b_{\rm a} b_{\rm a}'+r(F^2-1)+r F^2 B_F>0$,
since $b_{\rm a}'\ge-rm/\lambda$, a contradiction. Integration gives the second estimate.

\subsection{Oscillation on circles and the flux error}
\begin{proof}[Proof of Proposition~\ref{innerdisk}]
\emph{Angular oscillations at fixed flux.}
Let $\mathcal R(F,b_{\rm a})$ be the inner disk energy of the radial pair
$F e^{i\theta},(1-b_{\rm a})\nabla\theta$, normalized as $\int e/(2\pi)$.
In the disk centered at $p$ use the gauge of \eqref{gauge} and write
\[
 t=\log r,\qquad A=\xi\,dt+(1-b_{\rm a})\,d\theta,\qquad
 u=F e^{i\theta}w,\qquad
 \xi_\theta=-r^2(h-\bar h)/\lambda,\qquad \langle\xi\rangle=0 ,
\]
where $\bar h=\langle h\rangle$. We use $X,Y,J$ as in Section~\ref{sec:disk}. Here $J$ temporarily denotes the scalar $\langle\operatorname{Im}(\bar w w_\theta)\rangle$. At this scale the potential term and the magnetic oscillation are
\[
 P=\frac{r^2F^2}{4}\langle(|w|^2-1)^2\rangle,\qquad
 K=\frac{\lambda}{r^2}\langle\xi_\theta^2\rangle
   =\frac{r^2}{\lambda}\langle(h-\bar h)^2\rangle
   \le\frac{r^2}{\lambda}F^2X .
\]
The last step follows as in \eqref{ampere} and uses only $|u|\le1$.
By \eqref{disk:F}, the energy difference identity \eqref{gap} on the finite disk gives
\[
 \begin{aligned}
 &\frac1{2\pi}\int_{B_{R_0}(p)}e-\mathcal R(F,b_{\rm a})
      -\beta\big(\langle s\rangle(R_0)-F(R_0)^2\big)\\
 &\qquad=\int_{r<R_0}\big[F^2(X+Y+2b_{\rm a}J+P)+K\big]\,dt .
 \end{aligned}
\]
At the outer endpoint $F\dot F=\beta F^2$ by \eqref{disk:F}, so the boundary term $F\dot F\langle |w|^2-1\rangle$ has precisely the required coefficient.

In \eqref{g} use $F,b_{\rm a},R_0$ in place of $f,b,R$ and put
$c=-\dot b_{\rm a}=r^2\bar h/\lambda$ and $a=2cg/(1+2b_{\rm a})$.
Since $g(R_0)=0$, the radial variation preserves the outer boundary value, so \eqref{changed} still applies.
To justify this step, first cut off at both ends as in Section~\ref{sec:disk}. At the outer endpoint $g=O(R_0-r)$, so the integral containing the cutoff derivative is $O(\epsilon)$ on a layer of width $\epsilon$.
At the center $u(p)=0$, $F/r\to\gamma_F>0$, $\xi=O(r^3)$ and $1-B_F=O(r^2)$.
As in Section~\ref{sec:disk}, $w=A_0+B_0 e^{-2i\theta}+O(r)$,
so $Y+2b_{\rm a}J=O(r)$ even if the linear part reverses orientation.
Thus the inner cutoff error tends to zero since $F^2g=O(1)$, $X=O(r^2)$
and $P,K=O(r^4)$.
This variation leaves $b_{\rm a}$ fixed. The new constant factors in $P,K$ do not affect the calculation.
We may therefore rewrite the integral as
\[
 \int_{r<R_0}\!\Big\{
 F^2\big[(2+4B_F g-a)X+a(Y-J)+(a+2(1+B_F)g)P\big]
 +(2-a-2(1-B_F)g)K\Big\}\,dt .
\]
By \eqref{disk:slope} and the monotonic decrease of $b_{\rm a}$,
\[
 0\le r^2g\le\frac{R_0^2-r^2}{2},\qquad
 0\le a\le\frac{mR_0^2}{\lambda(1+2b_{\rm a})}<.4,\qquad
 \frac{2r^2g}{\lambda}<.4.
\]
In the term containing $K$ discard $(2-a)K\ge0$ and use $K\le r^2F^2X/\lambda$ on the term with negative coefficient. Since $Y-J\ge0$, the resulting lower bound for the integrand is
\[
 F^2\big[(2-a-2r^2g/\lambda)X+2gP\big]\ge F^2(1.2X+2gP).
\]

\emph{Comparison of the two radial pairs.}
It remains to control the energy change when we replace $b_{\rm a}$ by $b$. Set $U=F^2-S$. Integrating by parts with the radial unit vortex equations
and using $b'=-rT/\lambda$ and $R_0 f'(R_0)/f(R_0)=\beta$, we obtain
\[
 \begin{aligned}
 &\mathcal R(F,b_{\rm a})-\mathcal R(f,b)-\beta U(R_0)+2T(R_0)\delta(R_0)\\
 &\quad=\int_0^{R_0}\left[rS|(F/f)'|^2+
 \frac{\lambda(\delta')^2+F^2\delta^2}r+\frac{2b\delta U}r+\frac r4 U^2\right]dr .
 \end{aligned}
\]
Here the magnetic cross term is $-2\int_0^{R_0} T\delta'\,dr$. Its boundary term cancels the correction on the left, and $T'=-Sb/r$ supplies the part $-2Sb\delta/r$ of the integrand. The last two terms in the integral equal
\[
 \frac r4\left(U+\frac{4b\delta}{r^2}\right)^2-\frac{4b^2\delta^2}{r^3}
 \ \ge\ -\frac{4\delta^2}{r^3}.
\]
The magnetic energy absorbs this loss by a weighted Hardy inequality. Since $\delta=O(r^2)$ at zero, expanding the square and integrating by parts gives
\[
 \int_0^{R_0}\left(\frac{(\delta')^2}r-\frac{\delta^2}{r^3}\right)dr
 =\int_0^{R_0}\left(\delta'-\frac{\delta}{r}\right)^2\frac{dr}{r}
   +\frac{\delta(R_0)^2}{R_0^2}.
\]
This proves \eqref{disk:theorem}, with the additional term $4\delta(R_0)^2/R_0^2$ on the right.

\emph{Equality.}
If equality holds in \eqref{disk:theorem}, the retained term $F^2\delta^2/r$ forces $\delta=0$. The square involving $U$ then gives $F=f$.
Since $g>0$ in the open disk away from its center, the first step gives $X=P=0$, whence $K=0$. Thus $\xi=0$ by its mean normalization, $|w|=1$, $\partial_t w=0$ and $h=\bar h=T$.
From $\partial_r h=-r^{-1}\operatorname{Im}\big(\bar u(\partial_\theta-i(1-b))u\big)$ and $T'=-Sb/r$
we get $\operatorname{Im}(\bar w w_\theta)=0$. Hence $w$ is a constant phase.
Conversely, any field gauge equivalent on the disk to the radial unit vortex gives equality.
\end{proof}
\section{Gradient bounds for the exterior comparison}\label{sec:gradient}
Two different gradient bounds enter the exterior argument. A bound on $|Du|$ controls the growth of $u$ near a zero. For the divergence inequality we need finer information on $\nabla(q+h)$. Away from the zeros, Maxwell's equation identifies $|\nabla(q+h)|^2/s$ with the squared norm of a chiral derivative. This leads to the scalar barrier \eqref{gradtight}.

\subsection{Pointwise bounds for the magnetic field and the covariant derivative}
We first work in the original coordinates, with $D=\nabla_x-i\mathcal A$.

\begin{lemma}\label{bo7:pointwise}
Let $(u,\mathcal A)$ be a smooth stationary field of finite energy, with
$\lambda>0$. For every $\alpha\ge0$ such that $\alpha(\lambda-2)\le1$,
\[
 |h|\le q+\tfrac12(\lambda-1)_+,\qquad
 |Du|^2+\alpha h^2\le\big[\lambda+(4+2\alpha)\|h\|_\infty\big]q .
\]
In particular $|Du|^2\le3\lambda q$ for $\lambda\ge1$.
For $\lambda\le2$, letting $\alpha\to\infty$ gives $h^2\le2\|h\|_\infty q$.
\end{lemma}
\begin{proof}
Write $Y=|Du|^2$ and $Z=2\operatorname{Im}(\overline{D_1u}D_2u)$.
Then $|Z|\le Y$, $\Delta q=\lambda sq-Y$ and $\Delta h=sh-Z$ by Maxwell's equation.
Since $0\le q\le1/2$,
\[
 (\Delta-s)\big(\pm h-q-\tfrac12(\lambda-1)_+\big)
 \ge s\big[\tfrac12(\lambda-1)_+-(\lambda-1)q\big]\ge0 .
\]
The first assertion follows by decay and the maximum principle.

For the joint estimate, commute the derivatives in \eqref{pde} using
$[D_1,D_2]=-ih$. More explicitly,
\[
 [\Delta_{\mathcal A},D_1]u=i(\partial_2h)u+2ihD_2u,\qquad
 [\Delta_{\mathcal A},D_2]u=-i(\partial_1h)u-2ihD_1u .
\]
Taking twice the real inner product with $Du$ and using Maxwell's
equation gives $2|\nabla h|^2-4hZ$ from these commutators.
Keeping the trace and the antisymmetric part of the covariant Hessian gives
\begin{align*}
 \Delta Y&=2\sum_{i,j}|D_iD_j u|^2+2\lambda|\nabla q|^2
     +2|\nabla h|^2-2\lambda qY-4hZ,\\
 2\sum_{i,j}|D_iD_j u|^2
 &\ge |\Delta_{\mathcal A}u|^2+|[D_1,D_2]u|^2=s(\lambda^2q^2+h^2).
\end{align*}
Set $P=Y+\alpha h^2-[\lambda+(4+2\alpha)\|h\|_\infty]q$.
Using $s+2q=1$ we obtain
\begin{align*}
 (\Delta-\lambda s)P
 &\ge s\lambda^2q^2+\big[1-\alpha(\lambda-2)\big]sh^2
    +2\lambda|\nabla q|^2+2(1+\alpha)|\nabla h|^2\\
 &\qquad +(4+2\alpha)(\|h\|_\infty Y-hZ)\ge0 .
\end{align*}
Since $P\to0$ at infinity, the maximum principle gives $P\le0$.
\end{proof}

\subsection{Chiral derivatives and scalar barriers}\label{sec:contact}
We test an upper bound of the form $|D_-u|^2\le\lambda F(q)$ at a point of contact. We still use the original coordinates. In this calculation and the barrier test below the scalars $e=1/\lambda$ and $x=h/\lambda$ denote the reciprocal coupling and the rescaled magnetic field. Put $z=|D_-u|^2$ and $l=q+h$. Let $F$ be a twice continuously differentiable function of $q$ and suppose that at some point
$z=\lambda F>0,\, \nabla(z-\lambda F)=0$.
Write $u=\sqrt s\xi$ with $|\xi|=1$, choosing $\xi$ arbitrarily at a zero. Set
\[
 w=-\operatorname{Re}(\bar\xi Du)/\sqrt z,\qquad
 v=w+\mathcal J\operatorname{Im}(\bar\xi Du)/\sqrt z .
\]
The definition of $D_-$ and Maxwell's equation give
\[
 |v|=1,\quad \nabla q=\sqrt{sz}\,w,\quad \nabla l=\sqrt{sz}\,v,\quad
 |Du|^2=z(|w|^2+|v-w|^2).
\]
The derivation of \eqref{bo7:point} used only the stationary equations on $z>0$, so it applies to either sign of $h$ and to every $\lambda>0$. At the point under consideration we have $\nabla z=\lambda F'\nabla q$. Substituting the preceding identities and $\Delta q=\lambda sq-|Du|^2$ into \eqref{bo7:point} gives
\begin{equation}\label{contact:general}
\begin{aligned}
 \lambda^{-2}\Delta(z-\lambda F)&=a|w|^2+2b\,v\cdot w+c,\\
 a&=s(F')^2+(2F'-sF'')F,\\
 b&=-s(q+x)F'+s(1-e)F-F'F,\\
 c&=2s(q+x)^2+2(se-2x-q)F+F'(F-sq).
\end{aligned}
\end{equation}
At a local maximum of $z-\lambda F$ the right-hand side is nonpositive.

\subsection{Rational barriers at the core scale}
Returning to the core scale, we write $e=1/\lambda$, $x=eh=\curl A$ and $s=|u|^2=1-2q$.
Choose a row of the table below containing $\lambda$ and suppose $|x|\le X$ throughout the plane.
Denote the row index by $\Lambda$ and set
\[
 P_\Lambda(q)=1+8q+\delta q^2,\qquad
 f(q)=Z_0(q)=q+q^2\frac{\alpha/5+\beta q+\gamma q^2}{P_\Lambda(q)} .
\]
We shall prove
\begin{equation}\label{gradtight}
 \max_{\pm}|D_1u\pm iD_2u|^2
 =|Du|^2+2|\operatorname{Im}(\overline{D_1u}D_2u)|
 \le f(q).
\end{equation}
\[
\begin{array}{r|c|r|rrrr}
 \Lambda&\lambda&10^6 X&\alpha&\beta&\gamma&\delta\\\hline
45&[45,54]&50000&2&12&28&20\\
54&[54,64]&42150&0&13&8&7\\
64&[64,81]&37000&0&7&66&47\\
81&[81,100]&30900&0&-1&127&91\\
100&[100,121]&25900&0&-7&158&115\\
121&[121,144]&22200&0&-12&175&128\\
144&[144,196]&19000&0&-14&183&135\\
196&[196,256]&14700&0&-23&214&160\\
256&[256,324]&11700&0&-27&221&166\\
320&[324,400]&9600&0&-30&227&171\\
400&[400,576]&8000&0&-32&231&175\\
550&[576,1024]&5900&0&-33&229&175\\
950&[1024,\infty)&3700&1&-40&254&195\\
\end{array}
\]
The first column indexes the coefficient sets in \texttt{common/gradient4.py}.
The indices $320,550,950$ stand for intervals with left endpoints $324,576,1024$, respectively.
For minimizers, Lemma~\ref{hbound}, \eqref{rad:massratio} and
the bounds on $m/L^2$ in Section~\ref{rad:large} give $|x|\le X$
on the indicated intervals. In particular, in the second row one uses the mass at $\lambda=54$ in \eqref{rad:massratio}. Monotonicity of $m(\lambda)/\lambda$ gives a uniform bound on that whole interval.

To obtain contact at a finite point, raise the proposed barrier by a multiple of $1+q$. Write $Z=|D_-u|^2$, so that in the original coordinates $z=\lambda Z$.
By Section~\ref{sec:prelim} we have $0\le q\le1/2$ everywhere, and $Z,q$ tend to zero at infinity.
If $Z\le f(q)$ fails, then
$p=\max_{\RR^2}\tfrac{Z-f(q)}{1+q}>0$
is attained at a finite point. Put $F(q)=f(q)+p(1+q)$. Below we verify that $f'>0$, so $f\ge0$.
At the maximizing point $z=\lambda F>0$ and $z-\lambda F$ attains its maximum of zero. Applying \eqref{contact:general} gives
\begin{equation}\label{grad:contact}
 0\ge a|w|^2+2b\,v\cdot w+c,
\end{equation}
with $a,b,c$ as in \eqref{contact:general}. Since $|v|=1$, it suffices to prove positive definiteness of the associated matrix.

\subsection{Positivity of the contact form}
We can treat all positive contact heights at once. Expand the matrix in powers of $p$ as
\[
 M=\begin{pmatrix}a&b\\b&c\end{pmatrix}
 =M_0+pM_1+p^2M_2,\qquad
 M_i=\begin{pmatrix}a_i&b_i\\b_i&c_i\end{pmatrix}.
\]
The quadratic coefficient $M_2=\left(\begin{smallmatrix}3&-(1+q)\\-(1+q)&1+q\end{smallmatrix}\right)$
has determinant $(1+q)(2-q)>0$, so $M_2$ is positive definite. It therefore suffices to prove that $M_1$ and $M_0$ are positive semidefinite.
Let $e_-,e_+$ be the lower and upper bounds for the reciprocal parameter in this row, with $1/\infty=0$.
The linear coefficient $M_1$ is affine in $(x,e)$. At the four corners $x=\pm X$, $e=e_\pm$ it suffices to check
$a_1>0$ and $\det M_1>0$. Convexity then gives positive definiteness throughout the rectangle.

For the constant term we shall verify the inequalities
\[
 f'>0,\qquad 2a_0-s(f')^2>0,\qquad a_0+b_0(X,e_+)>0 .
\]
Hence $f\ge0$, $a_0>0$, and $b_0$ is nonincreasing in both variables $x,e$. Thus
$\partial_e\det M_0=2sf(a_0+b_0)\ge0$.
It suffices to take $e=e_-$ and study $D_0(x)=\det M_0(x,e_-)$.
Write $\bar b=b_0(0,e_-)$ and $\bar c=c_0(0,e_-)$. Then
\[
 D_0(x)=a_0\big(\bar c+4(sq-f)x+2sx^2\big)-(\bar b-sf'x)^2 .
\]
This is convex in $x$, with quadratic coefficient $s(2a_0-s(f')^2)$. For large $q$ we locate the minimum on $[-X,X]$ at its right endpoint. For small positive $q$ we prove positivity on the entire real line.
In every row take $\tau=X(11/10-4X)$.
For $q\ge\tau$ we check $D_0(X)>0$ and $D_0'(X)<0$, so whenever $x\le X$ we have $D_0(x)>0$.
For $0<q\le\tau$ the quadratic coefficient is strictly positive.
Factoring the discriminant gives
\[
 \operatorname{disc}_xD_0=-4a_0 T,\qquad
 T=\det\begin{pmatrix}
 a_0&\bar b&-sf'\\
 \bar b&\bar c&2(sq-f)\\
 -sf'&2(sq-f)&2s
 \end{pmatrix}.
\]
It suffices to verify $T>0$, for then $D_0(x)>0$ for all real $x$.
At $q=0$ continuity gives positive semidefiniteness of $M_0$.

\topic{Univariate sign checks.}
Write $P=P_\Lambda$, $N=Pf$ and $G_1=N'P-NP'$. Substituting $f'=G_1/P^2$ and
$f''=(G_1'P-2G_1P')/P^3$ reduces the sign conditions to those for the polynomials in the table.
\[
\begin{array}{c|l}
 {}[l,r]&Y\\\hline
 {}[0,1/2]& P^2 f',\quad P^4(2a_0-s(f')^2),\quad P^3 a_1,\quad
 P^4(a_0+b_0(X,e_+))\\
 {}[0,1/2]& P^5\det M_1(\pm X,e_\pm)\quad\text{(all four choices)}\\
 {}[\tau,1/2]&-P^7 D_0'(X)\\
 {}[\tau,1/8],\ [1/8,1/2]&P^7 D_0(X)\\
 {}[0,\tau]&P^7 T
\end{array}
\]
For each $Y$ take $n=\deg Y$ and write $Y=\sum_k y_k q^k$ in the form
\[
 (1+z)^n Y\left(\frac{l+rz}{1+z}\right)
 =\sum_{k=0}^n y_k(l+rz)^k(1+z)^{n-k}.
\]
Expanding the right-hand side gives strictly positive coefficients in every degree, except in the last row where nonnegative coefficients with positive leading coefficient suffice.
Indeed, $z\in[0,\infty)$ covers $[l,r)$ and the leading coefficient gives the sign at $r$. In the last row only $q>0$ requires a strict inequality.
Each barrier requires twelve tests of degree at most $21$. The integer computations are in \texttt{gradient4.py}.

Thus for $p>0$ the matrix $M$ is positive definite, contradicting \eqref{grad:contact} and $|v|=1$.
Hence $|D_-u|^2\le f(q)$. For the conjugate field, $x$ changes to $-x$,
giving $|D_+u|^2\le f(q)$ and proving \eqref{gradtight}.
\section{Distance from points of small modulus to the zero set}\label{low:sec}

We continue to work at the core scale with a global minimizer of positive degree. Write $\mathcal Z=u^{-1}(0)$. We shall show that every point where $|u|$ is small lies close to $\mathcal Z$. We first bound $|\nabla |u||$ from below on the low positive levels. Descending along the gradient then leads to a zero in a controlled distance. This will restrict the range of $q$ far from the selected centers.

The lower bound uses stability. If $|u|$ and its slope were both too small at a point, a localized variation parallel to $u$ there would have negative second variation. At a zero the same argument applies in the direction of least growth. At the core scale $y=\sqrt\lambda\,x$ we retain $A(y)=\mathcal A(x)/\sqrt\lambda$, $s=|u|^2$, $q=(1-s)/2$ and $D=\nabla-iA$, with $h$ in the original units. Thus
\[
 -\Delta_Au=qu,\qquad \nabla h=\mathcal J\operatorname{Im}(\bar u Du),
 \qquad \curl A=h/\lambda,\qquad \mathcal J(x_1,x_2)=(-x_2,x_1).
\]

\subsection{Quantitative gradient and distance estimates}\label{low:distance}

\begin{proposition}[Low sublevel sets]\label{low:proposition}
Let $\lambda\ge\Lambda$ and choose any pair $(1000a,1000\beta)$ in the corresponding row below. Then
\begin{equation}\label{low:grad}
 \begin{aligned}
 0<|u(y)|\le a&\ \Longrightarrow\ \big|\nabla |u|(y)\big|>\sqrt2\,\beta,\\
 u(y)=0&\ \Longrightarrow\ \sigma_{\min}(Du(y))>\sqrt2\,\beta .
 \end{aligned}
\end{equation}
Here $Du$ is regarded as a real linear map and $\sigma_{\min}$ denotes its smallest singular value. Each component of $\{|u|<a\}$ is a topological disk containing exactly one zero. The last two columns record the contradiction used in the proof. If \eqref{low:grad} fails for any pair in the row, they bound from above the constant $E_0$ and the normalized second variation $Q$ defined below, both multiplied by $10^6$.
{\small\setlength{\arraycolsep}{4pt}
\[
 \begin{array}{r|l|rr}
 \Lambda &(1000a_i,1000\beta_i)\ \text{in increasing order of }a_i&10^6 E_0&10^6Q\\\hline
45&(50,34),\,(90,19)&-25320&-1260\\
48&(45,46),\,(75,37),\,(110,22)&-28914&-949\\
54&(50,60),\,(80,51)&-34421&-989\\
64&(45,76),\,(85,65),\,(120,50)&-39140&-797\\
81&(45,85),\,(80,76),\,(110,65),\,(140,49)&-40090&-1139\\
196&(65,114),\,(105,102),\,(140,87),\,(170,70)&-52323&-315\\
400&(70,129),\,(125,110),\,(160,93)&-59711&-722\\
 \end{array}
\]}
Set $a_0=0$. For $0\le t\le\max_i a_i$ we have
\begin{equation}\label{low:flow}
 |u(y)|\le t\quad\Longrightarrow\quad
 \operatorname{dist}(y,\mathcal Z)\le
 D_\Lambda(t):=\sum_i\frac{(\min(t,a_i)-a_{i-1})_+}{\sqrt2\,\beta_i}.
\end{equation}
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{low:proposition}]
Use the conventions $D_{50}=D_{48}$, $D_{56}=D_{54}$ and $D_{256}=D_{196}$.
We first deduce the geometric conclusions from \eqref{low:grad}. On each band of positive levels follow the vector field $-\nabla |u|/\big|\nabla |u|\big|^2$. Closed bands between these levels are compact since $|u|\to1$. The modulus decreases at unit speed. On $a_{i-1}<|u|\le a_i$ the path has speed at most $1/(\sqrt2\,\beta_i)$, and the time spent in this band is at most $(\min(t,a_i)-a_{i-1})_+$. Summing the length bounds gives \eqref{low:flow}. Finite length ensures convergence to a zero.
The second part of \eqref{low:grad} makes all zeros isolated, hence finite in number by compactness. By the inverse function theorem sufficiently small sublevels around the zeros are disjoint topological disks. The complement of the chosen neighborhoods has modulus bounded away from zero. The flow between positive levels therefore extends each disk to level $a$ without merging components. Subsequent distance comparisons reduce to rational inequalities by squaring \eqref{low:flow}. For instance, $D_{196}(.17)<1.270$.

\subsection{Magnetic field and growth estimates near a core}\label{low:field}

We now prove \eqref{low:grad}. We first estimate the low angular modes of the field about a putative point of failure. These modes carry the value and first derivatives at the center. The angular energy will control the higher modes.

For each threshold $\Lambda$ take $\delta$ from \eqref{rad:massratio}. Lemma~\ref{hbound} gives
$0\le h/\lambda\le m(\lambda)/\lambda<\delta$ for $\lambda\ge\Lambda$.
All decimals below denote exact rational numbers.

Take $\alpha=1/(\lambda-2)$ in Lemma~\ref{bo7:pointwise}.
At the core scale $\|h\|_\infty/\lambda\le m(45)/45\le .048826$ and
$(4+2/43)\cdot .048826<.198$, so
\[
 |Du|^2+\frac{h^2}{\lambda(\lambda-2)}\le .599(1-s).
\]
Consequently $\max(|\nabla h|,|\nabla s|/2)\le\sqrt s\,|Du|\le .387$
by Maxwell's equation and $s(1-s)\le1/4$. In the estimates below
we use the weaker bounds $|Du|\le .775\sqrt{1-s}$,
$|\nabla h|\le .388$ and $|\nabla s|\le .776$.

\topic{Choice of phase.}
Suppose one of the bounds in \eqref{low:grad} fails. Translate the point in question to the origin and choose the radial gauge $A=r\alpha e_\theta$. Write $u=w+iv$. At a nonzero value of the field, choose a constant phase so that $u(0)=i|u(0)|$. Then $\nabla v(0)=\nabla |u|(0)$. At a zero, the equality of the least singular values of a real matrix and its transpose allows us to choose the phase so that $|\nabla v(0)|=\sigma_{\min}(Du(0))$. In either case,
\begin{equation}\label{low:hyp}
 |u(0)|\le a,\qquad w(0)=0,\qquad |\nabla v(0)|\le\sqrt2\,\beta .
\end{equation}

In the radial gauge $\alpha=\lambda^{-1}\int_0^1 t h(ty)\,dt$, hence $0\le\alpha\le\delta/2$ and
$|\alpha_\theta|\le c_*:=.13r/\Lambda$. Write $\mathcal D_\theta=\partial_\theta-i r^2\alpha$.
From $-\Delta_Au=qu$ we have
\[
 \Delta u+qu=2i\alpha\mathcal D_\theta u+(i\alpha_\theta-r^2\alpha^2)u.
\]
Using $|\mathcal D_\theta u|\le .775 r\sqrt{1-s}$ and $q|u|\le 1/(3\sqrt3)$, we get for $r\le5$
\[
 |\Delta u+qu|\le\epsilon r,\quad |\Delta u|\le .193+\epsilon r,\quad
 \epsilon=\left\lceil\sqrt{(.775\delta)^2+(.13/\Lambda+5\delta^2/4)^2}\right\rceil_5 .
\]
In the first estimate we apply Cauchy--Schwarz to the two terms bounded respectively by $.775\delta r\sqrt{1-s}$ and $(.13/\Lambda+5\delta^2/4)r\sqrt{s}$. Here $\lceil x\rceil_5$ means rounding up to a multiple of $10^{-5}$. Set
\[
 d_1^+=\max(.5581,\lceil 1/4+4\cdot .193/3+2\epsilon\rceil_5),\qquad
 d_2^+=\max(.0625,\lceil .193/4+4\epsilon/9\rceil_5).
\]
Write $P_j$ for orthogonal projection onto absolute angular frequency $j$ and $\|\cdot\|$ for the normalized $L^2$ norm on the circle.

\topic{Bounds on the angular modes.}
In radial integrals $y$ denotes the source radius and the measure is $y\,dy$.
For the constant and first modes of the Laplacian the kernels for zero initial data on $0<y<r$ are respectively
$\log(r/y)$ and $(r^2-y^2)/(2ry)$. In the disk of radius $b$ the Dirichlet kernel for $-\Delta$
in mode $j\ge1$ is
\[
 \frac{1}{2j}\left(\frac{\min(r,y)}{\max(r,y)}\right)^j
 \left(1-(\max(r,y)/b)^{2j}\right).
\]
These formulas follow directly from the homogeneous solutions $1,\log r$ and $r^{\pm j}$.
The Dirichlet kernel is nonincreasing in $j$ since $(1-a^j)/j$ decreases in $j$ for $0\le a\le1$. For a collection of modes $j\ge m\ge1$ the source-to-solution map at fixed $(r,y)$ is diagonal in the orthonormal Fourier basis. Its operator norm is at most the kernel for $m$, and the boundary operator has norm at most $(r/b)^m$. We may therefore integrate these bounds against the circular norm of the source without summing individual estimates over the frequencies.
For the constant component of $u$ we use the initial value kernel and for the remaining modes the Dirichlet kernel on the disk of radius four. This gives
\[
 \|u\|\le U_0(r)=
 \min\left(1,\sqrt{(a+d_2^+r^2)^2+r^2(d_1^+-.064r)^2}\right)
 \qquad(r\le4).
\]
For $r>4$ put $U_0=1$. For $r\le4$, the coefficient of $r^2$ in the bound for the constant mode is at most $.193/4+4\epsilon/9$,
while the remaining modes divided by $r$ have norm at most $1/4+.193(4-r)/3+\epsilon(16-r^2)/8$.

Thus $U_0^2\le\eta=\min(1,.0289+.45r^2)$. Here we used $a\le.17$,
$(d_1^+)^2+.34d_2^+<.45$ and, for $r\le4$, the inequality $r(.064^2+(d_2^+)^2)\le.128d_1^+$.
We also have
\begin{equation}\label{low:Uc}
 |P_0u|\le a+d_2^+r^2,\qquad
 \|u-P_0u\|\le r(d_1^+-.064r)\qquad (0\le r\le6.2).
\end{equation}
On $4\le r\le6.2$ both right-hand sides are at least one, as follows for the second from concavity.
Likewise $|P_0w|\le d_2^+r^2$ since $w(0)=0$.

We need a sharper estimate on $v$ because it is the component in the direction of the variation. In the disk of radius five the boundary contribution to the higher modes of $v$ has norm at most $(r/5)^2$. For all $j\ge2$ bound the Dirichlet kernel by that of mode two and apply the integral triangle inequality. The source has circular norm at most $.193+\epsilon y$. Thus for $0<r\le4$,
\[
\begin{aligned}
 \frac{\|(1-P_0-P_1)v\|}{r^2}
 &\le \frac1{25}+\frac14\int_0^5
 \left(\frac{y^2}{\max(r,y)^4}-\frac{y^2}{5^4}\right)(.193+\epsilon y)y\,dy\\
 &=B_2(r):=.04+\frac{.193}4\log(5/r)+\epsilon(1-r/5).
\end{aligned}
\]
The zero-potential initial value kernels for the two low modes are bounded by $(r^2-y^2)/(2ry)$, so
$\|(P_0+P_1)v-v(0)-r\omega\|\le (.193/3+\epsilon r/8)r^2$,
where $\omega=\nabla v(0)\cdot e_r$ and $\|\omega\|=|\nabla v(0)|/\sqrt2\le\beta$. Adding gives
\[
 \|v-v(0)\|\le\beta r+C(r)r^2,\qquad
 C(r)=.04+.193/3+(.193/4)\log(5/r)+\epsilon.
\]
\topic{Refinement for the constant and first modes.}
The potential $q$ lies in $[0,1/2]$. Using its midpoint as the reference potential halves the bound on the perturbation. Apply $\Delta+1/4$ to the low modes. Since $|q-1/4|\le1/4$,
the norm of the right-hand side at radius $t$ is at most
$(a+\beta t+C(t)t^2)/4+\epsilon t$. Its contribution to the low modes is bounded using the first-mode kernel for zero potential by
\[
 L(r)=ar^2/12+(\beta/4+\epsilon )r^3/8+(C(r)+.026)r^4/60 .
\]
Here we wrote $C(y)$ as $C(r)+(.193/4)\log(r/y)$ and used $(.193/4)(1/3+1/5)<.026$.
Let $w_0,w_1$ be the regular solutions of the homogeneous equations in modes zero and one, respectively,
\[
 w_j(r)=r^j\sum_{k=0}^{\infty}\frac{(-r^2/16)^k j!}{k!\,(k+j)!}\qquad (j=0,1).
\]
For $0<r\le4$ the alternating series give
\[
 1-r^2/16\le w_0(r)\le f_0(r)=1-r^2/16+r^4/1024,
 \quad 0\le w_1(r)/r\le f_1(r)=1-r^2/32+r^4/3072.
\]
Both regular solutions are positive. At $r=4$ strictness of the remainder gives positivity of the constant mode.
Hence the corresponding kernel for zero initial data, $w_j(r)w_j(y)\int_y^r dt/(t w_j(t)^2)$, is positive.
Indeed, for fixed $y$ denote this kernel by $K_j(r,y)$ and its zero-potential counterpart by $K_j^0(r,y)$. Variation of constants gives
\[
 K_j(r,y)=K_j^0(r,y)-\tfrac14\int_y^r K_j^0(r,t)K_j(t,y)t\,dt\le K_j^0(r,y).
\]
Since $K_0^0\le K_1^0$, this proves the bound used in defining $L$.
Consequently $\|(P_0+P_1)v-v(0)w_0-\omega w_1\|\le L$.

We shall need the first projection of a product involving $v$. Subtracting the constant $v(0)$ near the origin gives a bound that vanishes at least linearly. For $r\le1/5$ put $\widehat v=v-v(0)$ and elsewhere put $\widehat v=v$. Define
\[
 \begin{aligned}
 N(r,p)&=\sqrt{r^4 B_2(r)^2+
       \big(\sqrt{\beta^2 r^2f_1(r)^2+p^2}+L(r)\big)^2},\\
 p_0(r)&=af_0(r),\qquad
 \widehat p_0(r)=\begin{cases}ar^2/16,&r\le1/5,\\p_0(r),&r>1/5,\end{cases}\\
 U_1(r)&=\min(.70711,N(r,\widehat p_0(r))),\qquad
 V(r)=\min(U_0(r),N(r,p_0(r))).
 \end{aligned}
\]
For $r>4$ take $U_1=.70711$ and $V=U_0$. All expressions containing logarithms at $r=0$ are interpreted by their limits after multiplication by the indicated powers of $r$. Orthogonality of the three projections onto frequencies $0,1,\ge2$ gives $\|v\|\le V$. For every real function $F$ on the circle,
$\|P_1(F\widehat v)\|\le\sqrt2 U_1\|F\|$.
Indeed, in the complex exponential basis each of the two Fourier coefficients at $\pm1$ is bounded by $\|\widehat v\|\|F\|$.
For $r\le4$ we have $\|\widehat v\|\le N(r,\widehat p_0(r))$. For $r>1/5$ we can also use
$|\widehat v|\le1$ and $\sqrt2\cdot.70711>1$. For $r\le1/5$,
$\|\widehat v\|\le\beta r+C(r)r^2<.70711$.

Finally set $U_c^{\flat}=\sqrt{c^2U_0^2+(1-c^2)V^2}$ for $0\le c\le1$. By Cauchy--Schwarz,
\begin{equation}\label{low:proj}
 \big(c^2|P_0(Fw)|^2+|P_0(Fv)|^2\big)^{1/2}\le U_c^{\flat}\|F\|.
\end{equation}

\subsection{Angular magnetic terms and radial initial data}

We test stability in the imaginary direction with a Gaussian. Its potential term contains a positive contribution from $v^2$. To bound this contribution we also test the field equation with a radial weight $g$ and complete squares separately for $w$ and $v$. The weights $h_1,h_2$ correspond to the lowest angular frequencies left after setting aside the constant modes of $w,v$ and the first mode of $v$.

Take $R=6.2$, $B=R^2$, $t=r^2/B$, $\ell=17/4$, $d\mu=2r\,dr/\ell$ and $\psi=e^{-r^2/\ell}$. The letters $R,B,S,T$ in the rest of this section are local to the stability argument.

For $(g,h_1,h_2)$ use $(1-t)^3$ times the Bernstein polynomials of degree ten in the table, extended by zero for $t>1$. The coefficients are scaled by $10^6$.
{\small\setlength{\arraycolsep}{4pt}
\[
\begin{array}{r|rrr|rrr}
 &\multicolumn{3}{c|}{\Lambda\le81}&\multicolumn{3}{c}{\Lambda\ge196}\\
 i&g&h_1&h_2&g&h_1&h_2\\\hline
0&971543&971543&1943086&1142503&1142503&2285006\\
1&671001&294930&658539&486306&450773&638174\\
2&559594&319550&498393&669976&7351&298657\\
3&509174&162659&257808&372695&425125&328673\\
4&302631&630175&636963&470496&690447&741614\\
5&687338&-571574&-430899&287236&-578213&-577045\\
6&72179&142847&64312&812043&152121&-11463\\
7&1144750&1373183&1601946&83016&1720692&1817220\\
8&89970&-1208881&-1163694&1506802&-491745&-611726\\
9&1000&-2621728&-2595871&5000&-1858356&-2001563\\
10&675065&7173422&8061522&7192167&7722035&8252792\\
\end{array}
\]}
More precisely, if $p_i$ are the integers in a column, the corresponding weight is
$(1-t)^3\sum_{i=0}^{10}10^{-6}p_i\binom{10}i t^i(1-t)^{10-i}$.
Set $\nu=2\delta$ and $K_*=3.94$.
On $0\le t<1$ we have $g>0$. Subdividing the degree-twelve Bernstein representation of $g'$ on $[0,1]$ by at most eight successive bisections gives $g'\le0$.

Set $D_0=1+r^2/16$, $S=1-D_0^{-2}$, $T=(1-r^2/16)/D_0$ and $Y=r/D_0$.
Primes denote differentiation in $t$ and a subscript $r$ denotes differentiation in $r$. Write
\[
 \gamma_j=\frac{j^2g-h_j^2/g}{r^2}-\frac2B h_j',\quad
 b_j=\frac{2j-1}2\psi+(1/2+\delta_j)g+\frac2B(tg')'-\gamma_j,
\]
\[
 \delta_1=\delta/2+\frac{.552(r^2+4)}{8\Lambda},\qquad
 \delta_2=\frac{13}{12}\delta^2r^2+\frac{.552(r^2+4)}{8\Lambda}.
\]
Since $h_j(0)=jg(0)$, the singularity of $\gamma_j$ at zero is removable. At $t=1$ interpret $h_j^2/g$ by continuity.
Put $u_1=w,u_2=v$, $z_j=P_0u_j$, $p=P_1v$ and $w_{\ge2}=w-P_0w-P_1w$.
Write $\langle\cdot\rangle$ for the circular mean and $\bar\alpha=\langle\alpha\rangle$.
\topic{Angular magnetic terms.}
The radial gauge formula and $|\nabla h|\le.388$ give the chord estimate
$|\alpha(\theta)-\alpha(\phi)|\le c_*|e^{i\theta}-e^{i\phi}|$.
Reflection by $\theta\mapsto\pi-\theta$ gives
$|\langle\alpha\cos\theta\rangle|\le c_*/2$. By rotation, $\|P_1\alpha\|\le c_*/\sqrt2$.
Using $\|\alpha_\theta\|\le c_*$ and Parseval's identity, we obtain
\[
 \|\alpha-\bar\alpha\|^2\le
 \tfrac34\|P_1\alpha\|^2+\tfrac14\|\alpha_\theta\|^2\le\tfrac58c_*^2.
\]

For real $f$ introduce the skew-adjoint angular operator $L_f=2f\partial_\theta+f_\theta$.
If $\phi=P_1\phi$ is real, integration by parts using $\phi_{\theta\theta}=-\phi$ gives
\begin{equation}\label{low:skew}
 \|L_f\phi\|^2=4\langle f^2\rangle\|\phi\|^2+\langle f_\theta^2\phi^2\rangle.
\end{equation}
Thus $\|L_{\alpha-\bar\alpha}P_1w\|\le\sqrt{7/2}\,c_*\|P_1w\|$.
Combining this with $\|\alpha_\theta(w-P_1w)\|\le c_*\|w-P_1w\|$ and using orthogonality in the domain gives a bound of $\sqrt{9/2}\,c_*\|w\|$ for the sum.
In the expansion of $r^{-2}\|\mathcal D_\theta u\|^2$ the mixed term is $2\langle v L_\alpha w\rangle$. Decomposing $L_\alpha w$ as
\[
 2\bar\alpha\partial_\theta P_1 w+L_{\alpha-\bar\alpha}P_1w
   +\alpha_\theta(w-P_1w)+2\alpha\partial_\theta w_{\ge2},
\]
gives
\[
\begin{aligned}
  2|\langle v L_\alpha w\rangle|-r^2\|\alpha v\|^2
 &\le 2\delta\|w\|\|p\|+.552\frac{r}{\Lambda}\|w\|\|v\|\\
 &\quad+4\|\alpha v\|\|\partial_\theta w_{\ge2}\|-r^2\|\alpha v\|^2\\
 &\le\delta_1\|w\|^2+\delta_2\|v\|^2+\nu\|p\|^2
    +\frac{3}{4r^2}\|\partial_\theta w_{\ge2}\|^2.
\end{aligned}
\]
Here $2\sqrt{9/2}\cdot.13<.552$ and $4r\le r^2+4$. After the last completion of the square the coefficient of
$r^2\|\alpha v\|^2$ is $16/3-1=13/3$, and we use $|\alpha|\le\delta/2$.
The last term is absorbed by the surplus at absolute frequencies $m\ge2$, since $m^2-1\ge3m^2/4$.

\topic{The stability inequality.}
With $A$ fixed, use $i\sqrt\psi$ as a variation of $u$. One may first insert a compactly supported cutoff and then send its radius to infinity using $|A|\le\delta r/2$ and Gaussian decay. Let $Q$ be the second variation divided by $\int\psi$.
Its numerator is
\[
 \int_{\mathbb R^2}\!\left(|\nabla\sqrt\psi|^2+
       (|A|^2-q+v^2)\psi\right)dy .
\]
Stability and $\int\psi\,dy=\pi\ell$ give
\[
 0\le Q\le -\tfrac12+\ell^{-1}+\tfrac{\ell}4\delta^2+\tfrac32 e^{-B/\ell}
   +\tfrac12\int_0^R\psi\left(\|w\|^2+3\|v\|^2\right)d\mu .
\]
Here outside radius $R$ we used $s\le1$, and $|A|^2\le\delta^2r^2/4$ on the entire plane.
Testing the equation against $g\bar u$, taking real parts and integrating by parts gives
\[
 \int_0^R\left(g\|Du\|^2-g\langle qs\rangle-
       \tfrac12\Delta g\langle s\rangle\right)d\mu=0.
\]
For any smooth real component $f$ vanishing at the origin, integration by parts gives
\[
 \begin{aligned}
 &\int_0^R g\left\|f_r-\frac{h_j}{rg}f\right\|^2 d\mu\\
 &\qquad=\int_0^R\left\{g\|f_r\|^2+
   \left(\frac{h_j^2}{r^2g}+\frac2B h_j'\right)\|f\|^2\right\}d\mu .
 \end{aligned}
\]
Subtract the identity obtained by testing the field equation from the upper bound for $Q$. Add the last nonnegative square with $j=1$ for $w-z_1$ and with $j=2$ for $v-z_2-p$. These are precisely the components for which the angular energy controls the respective weights $1/r^2$ and $4/r^2$. Keep the negative radial energy of the omitted modes. The boundary terms at $0$ vanish because these two inputs vanish at the center, and those at $R$ vanish because $h_j(1)=0$. This yields
\[
 0\le Q\le -\tfrac12+\ell^{-1}+\tfrac{\ell}4\delta^2+\tfrac32 e^{-B/\ell}
  +\int_0^R\left(b_1\|w\|^2+b_2\|v\|^2-\tfrac12g\langle s^2\rangle\right)d\mu
  +\mathcal L ,
\]
\[
 \mathcal L=\int_0^R\left[\sum_{j=1}^2
    \big(\gamma_j z_j^2-g|\partial_r z_j|^2\big)
       +(\gamma_2+\nu g-g/r^2)\|p\|^2-g\|\partial_r p\|^2\right]d\mu .
\]

In detail, the angular estimate leaves at most
\[
 -\frac{g}{r^2}\left(\|w-z_1\|^2+4\|v-z_2-p\|^2+\|p\|^2\right)
 +g\left(\delta_1\|w\|^2+\delta_2\|v\|^2+\nu\|p\|^2\right)
\]
as the contribution of $-g r^{-2}\|\mathcal D_\theta u\|^2$. The square completion changes $-j^2g/r^2$ into $-\gamma_j$ only on its two inputs. Extending these coefficients to the full components leaves the terms $\gamma_j z_j^2$ and $(\gamma_2-g/r^2)\|p\|^2$ displayed in $\mathcal L$.

\topic{Initial data in the low modes.}
We choose $T$ and $Y$ to reproduce the leading terms of the constant and first modes while solving the radial equations with potential $(1-S)/2$. By \eqref{low:hyp}, $c_1=0$ and
\[
 z_j=c_jT+d_j,\quad c_j=u_j(0),\qquad
 p=\omega Y+e_1,\quad \omega=\nabla v(0)\cdot e_r,\qquad \|\omega\|\le\beta .
\]
Direct differentiation gives $T_{rr}+T_r/r=-(1-S)T/2$ and $Y_{rr}+Y_r/r=(1/r^2-(1-S)/2)Y$. Since $T=1+O(r^2)$, $Y=r+O(r^3)$, the remainders satisfy $d_j=O(r^2)$ and $\|e_1\|=O(r^3)$ by Taylor expansion and projection.
For $d_j,e_1$ apply the same radial completion of squares separately. In the first mode this gives
\[
 \int_0^R\left((\gamma_2+\nu g-g/r^2)\|e_1\|^2-g\|\partial_r e_1\|^2\right)d\mu
   \le\int_0^R\frac{(3+\nu r^2)g}{r^2}\|e_1\|^2d\mu .
\]
For the constant mode the corresponding upper bound is the integral of $j^2 g d_j^2/r^2$. All boundary terms vanish because the remainders vanish at zero and $h_j(1)=0$.
Integration by parts in the mixed terms gives the coefficients
\[
 A_j=(\gamma_j-g(1-S)/2)T+g_rT_r,\qquad
 A_*=(\gamma_2+\nu g-g(1-S)/2)Y+g_rY_r .
\]
For example, $\int_0^R -gY_r\partial_r e_1\,d\mu$ equals the integral of $[g_rY_r+g(Y_{rr}+Y_r/r)]e_1$. The term $-gY/r^2$ in the mixed coefficient thus cancels exactly.
Retaining the derivatives of the initial profiles themselves, we need the rational bounds
\[
 \begin{aligned}
  \int_0^R (\gamma_j T^2-gT_r^2)\,d\mu&<.67,\\
  \int_0^R ((\gamma_2-g/r^2)Y^2-gY_r^2)\,d\mu&<2.1,\qquad
  \int_0^R gY^2\,d\mu<K_*.
 \end{aligned}
\]
We justify the upper bounds for these integrals at the end of the section. Put $J=\sqrt{3+\nu r^2}$ and write
\[
 \begin{aligned}
 W_0&=\sqrt{d_1^2+4d_2^2}/r,&
 W_0^*&=2|d_2|/r,&
 W_1&=J\|e_1\|/r,\\
 H_0&=ar |A_2|/(2g),&&&
 H_1&=\beta r |A_*|/(Jg).
 \end{aligned}
\]
Set $W=(W_0,W_1)$ and $H=(H_0,H_1)$. Summing the preceding estimates gives
\[
 \mathcal L\le .67a^2+(2.1+K_*\nu)\beta^2+
   \int_0^R g\big(|W|^2+2H_0 W_0^*+2H_1 W_1\big)d\mu .
\]
In the constant mode only $2c_2 A_2d_2$ requires an estimate. Its absolute value is at most $2gH_0W_0^*$.
The ratios defining $H_j$ are used for $0<r<R$. Although $g$ vanishes at the outer endpoint, the functions $gH_j^2$ extend continuously there, as shown below.

\subsection{Integral representation of the radial errors}

The negative quartic term in the estimate for $Q$ will absorb the errors in $\mathcal L$. Set $X=\|s-S\|$ and $\mathcal E=\int_0^R g X^2\,d\mu$. Completing the square in $s$ will produce $-\mathcal E/2$. We therefore express $W$ in terms of $X$ and estimate the resulting integral operator.

Write $d=\log(r/y)$. For the potential $(1-S)/2$ the constant-mode kernel for zero initial data is
$T(r)T(y)d+T(y)-T(r)$. Its absolute value is at most $d$ since
$T(y)-T(r)=(1-T(r)T(y))\tanh d$. The corresponding first-mode kernel is
\[
 F_1(r,y):=Y(r)Y(y)\int_y^r\frac{dt}{tY(t)^2}
 =\frac{(1+(ry/16)^2)\sinh d+2(ry/16)d}{D_0(r)D_0(y)}.
\]
Both formulas follow by checking the equation, the zero value on the diagonal and the initial radial derivative $1/y$. The constant-mode formula remains regular at the zero $r=4$ of $T$. Since $d\le\sinh d$ and $(1+ry/16)^2\le D_0(r)D_0(y)$, we have $0\le F_1\le\sinh d$.
The remainders have zero regular initial data. Their sources are the projections of
\[
 \Delta u+(1-S)u/2=(s-S)u/2+iL_\alpha u+r^2\alpha^2u .
\]
Integrating with the two kernels and applying \eqref{low:proj} and the bound for $P_1(F\widehat v)$ gives the componentwise estimate
\[
 W(r)\le Z(r)+\int_0^r \mathcal K(r,y)X(y)\frac{y\,dy}{r},
\]
where $Z(r)$ now denotes the error vector given by
\[
 \begin{aligned}
 Z_0&=\frac{.26}\Lambda\min\left(\frac{r^2}9,
       r^3\left(\frac{d_1^+}{16}-\frac{.064 r}{25}\right)\right)+\frac{\delta^2r^3}{32},\\
 Z_1&=J\left(.00388a+\frac{r^2}8\,M_*(r)+\frac{\delta^2r^3}{60}\right),\\
 M_*&=\delta\left(d_1^+-.064\frac{8r}{15}\right)
    +\frac{.0921d_2^+r^2}{3\Lambda}+\frac{d_1^+r^2}{350\delta\Lambda^2},\\
 \mathcal K_0&=|T(r)T(y)\log(r/y)+T(y)-T(r)|\,U^{\flat}_{1/2}(y),\\
 \mathcal K_1&=\frac{J(r)}{\sqrt2}F_1(r,y)\,U_1(y).
 \end{aligned}
\]
The bound for $W_0^*$ is the same as for $W_0$ except that in $\mathcal K_0$
we replace $U^{\flat}_{1/2}(y)$ by $V(y)$. Denote the resulting kernel by $\mathcal K_0^*$.
Indeed the factors $1,2$ in $rW_0$ turn the constant-mode source $(s-S)u/2$ into the expression in \eqref{low:proj} with $c=1/2$ and $F=s-S$. For $rW_0^*$ use $c=0$. For either constant-mode bound we use twice the Euclidean norm of the magnetic source.

For the constant-mode magnetic contribution, integration by parts gives
$|P_0 L_\alpha u|=|\langle\alpha_\theta(u-P_0u)\rangle|\le c_* \min(1,r(d_1^+-.064r))$.
Using the zero-potential kernel $\log(r/y)$ as a majorant and the identity
$\int_0^r y^j\log(r/y)\,dy=r^{j+1}/(j+1)^2$ gives $Z_0$.

For the first mode use skew-adjointness of $L_\alpha$ and \eqref{low:skew}, estimating the constant part separately. By \eqref{low:Uc},
\[
\begin{aligned}
 \|P_1L_\alpha w\|
 &\le\sqrt{\delta^2+c_*^2}\,\|w-P_0w\|+\|P_1\alpha_\theta\|\,|P_0w|\\
 &\le\delta r(d_1^+-.064r)+\frac{.13^2d_1^+r^3}{2\delta\Lambda^2}
       +.0921d_2^+r^3/\Lambda .
\end{aligned}
\]
Also $\|P_1(r^2\alpha^2v)\|\le\delta^2r^2/4$.
Using $\sinh d$ to bound $F_1$, together with
$r^{-1}\int_0^r \sinh d\, y^{j+1}dy=r^{j+1}/((j+1)(j+3))$ and $.13^2/6<1/350$,
gives the last two terms of $Z_1$. For $y\le1/5$ we must restore the term $v(0)P_1(s-S)/2$ removed by the definition of $\widehat v$. Since
$\|P_1(s-S)\|\le\|\partial_\theta s\|\le.776 y$ and $yF_1(r,y)/r\le1/2$, this contribution divided by $J$ is at most
$\int_0^{1/5}.776ay\,dy/4=.00388a$.

Returning to the quartic term, write
$-\langle s^2\rangle/2=-X^2/2-S\langle s\rangle+S^2/2$.
Estimating the remaining quadratic terms by $\langle s\rangle=\|w\|^2+\|v\|^2\le\eta$ gives
$Q\le E_0+\mathcal L-\mathcal E/2$,
\[
 E_0=-\tfrac12+\ell^{-1}+\tfrac{\ell}4\delta^2+\tfrac32e^{-B/\ell}
 +\int_0^R\big(g S^2/2+\eta\max(0,b_1-gS,b_2-gS)\big)d\mu .
\]

\subsection{Reduction of the kernel estimates to finite sums}

We bound the integral operator on each pair of radial intervals by a supremum of the kernel times the mesh size. A weighted estimate on the resulting matrix will allow $-\mathcal E/2$ to control every quadratic term in $X$.

Divide $[0,R]$ into $N=512$ equal intervals $I_i=[l_i,u_i]$ indexed from $i=0$, with mesh size $\Delta r$. Write
\[
 x_i=\|X\|_{L^2(I_i,g\,d\mu)},\qquad
 z_{ji}\ge\|Z_j\|_{L^2(I_i,g\,d\mu)},\qquad
 \zeta_{ji}\ge\|H_j\|_{L^2(I_i,g\,d\mu)}
 \quad(j=0,1).
\]
Here $z,\zeta$ are the vectors obtained by stacking the two families of nonnegative upper bounds, respectively.

Abbreviate $g(r)=g(r^2/B)$. Multiplication by $\sqrt{2rg(r)/\ell}$ maps $L^2(g\,d\mu)$ isometrically onto $L^2(dr)$. The three kernels then acquire a common factor
$\chi(r,y)=\sqrt{\tfrac{y g(r)}{r g(y)}}$.
On $0<y\le r<R$ set
\[
 \begin{aligned}
 G_0(r,y)&=\chi\log(r/y),\\
 G_1(r,y)&=2y\chi F_1(r,y)\\
 &=\frac{\chi r}{D_0(r)D_0(y)}
 \left(1-\frac{y^2}{r^2}+\frac{r^2y^2-y^4}{256}
                    +\frac{y^2}{4}\log(r/y)\right).
 \end{aligned}
\]
Thus
\[
 \chi\mathcal K_0\le G_0 U_{1/2}^{\flat}(y),\qquad
 \chi\mathcal K_0^*\le G_0 V(y),\qquad
 \chi\mathcal K_1=\frac{J(r)}{\sqrt8}\,G_1\,\frac{U_1(y)}{y}.
\]
Extend the kernels by zero for $y>r$. For $M_0,M_0^*,M_1$ use nonnegative upper bounds for the respective right-hand sides on $I_i\times I_j$ multiplied by $\Delta r$, with zero blocks for $j>i$. Null sets on the boundary of a block can be omitted. Indeed, a kernel bounded by $C$ on one such block has $L^2$ operator norm at most $C\sqrt{|I_i||I_j|}=C\Delta r$, also on the triangular part of a diagonal block. Stacking $M_0,M_1$ vertically gives $M$. Thus the interval norms of $W$ are bounded componentwise by $z+Mx$, and those of $W_0^*$ by $z_0+M_0^*x$. Put
\[
 \mathbf b=(M_0^*)^\top\zeta_0+M_0^\top z_0+M_1^\top(z_1+\zeta_1).
\]
Using Cauchy--Schwarz on each interval for the products with $H_j$ and noting that $\mathcal E=\|x\|^2$, we obtain
\begin{equation}\label{low:quad}
 \begin{aligned}
 Q\le{}&E_0+.67a^2+(2.1+K_*\nu)\beta^2+
            \|z\|^2+2\zeta\cdot z\\
       &+\|Mx\|^2-\tfrac12\|x\|^2+2\mathbf b\cdot x .
 \end{aligned}
\end{equation}
All vector norms here are Euclidean.

\topic{Bounds on the rectangles.} For $1\le j\le i$ set
$m_i=\sqrt{g(l_i)/l_i}$ and, if $j<N-1$, $n_j=\sqrt{u_j/g(u_j)}$.
The last column has only a diagonal entry. Set $n_{N-1}=1/m_{N-1}$, since $y\le r$ and monotonicity of $g$ give $\chi\le1$. Thus $\chi\le m_i n_j$ on every such block. Choose
$\log(u_i/R)\le\alpha_i^+\le0$ and $\alpha_j^-\le\log(l_j/R)$, taking $\alpha_{N-1}^+=0$ in the last row. Bounding each term gives
\[
 \begin{aligned}
 G_{0,ij}^{+}&=m_i n_j(\alpha_i^+-\alpha_j^-),\\
 G_{1,ij}^{+}
 &=\frac{m_i u_i n_j}{D_0(l_i)D_0(l_j)}
  \left(1-\frac{l_j^2}{u_i^2}
    +\frac{u_i^2u_j^2-l_j^4}{256}+\frac{u_j^2}{4}(\alpha_i^+-\alpha_j^-)\right).
 \end{aligned}
\]
In the last expression bound the entire nonnegative logarithmic term before separating its two logarithms. In the first column use $G_{0,i0}^{+}=3/4$ and $G_{1,i0}^{+}=u_i$ since $d e^{-d/2}\le 2/\mathrm e<3/4$ and $2y F_1\le 2y\sinh d\le r$. Multiply also by upper bounds for the input and output factors on the respective intervals.
Away from the first column the lower triangles of these arrays are sums of two and four separable terms, respectively. For instance, the parentheses in $G_{1,ij}^+$ are the dot product of
\[
 \left(1,-1/u_i^2,u_i^2/256,\alpha_i^+/4\right)
 \quad\text{and}\quad
 \left(1-l_j^4/256-u_j^2\alpha_j^-/4,l_j^2,u_j^2,u_j^2\right).
\]
Thus multiplication by the lower triangle uses prefix sums, while multiplication by its transpose uses suffix sums.

\topic{A weighted estimate.}
To control the last line of \eqref{low:quad} we need only one positive test vector. Take $\overline{\mathbf b}\ge\mathbf b$ and set
\[
 \phi_i=\overline{\mathbf b}_i+10^{-3}\sqrt{\mu(I_i)g(l_i)}+10^{-13},
 \qquad \mathbf w\ge M^\top M\phi .
\]
The entries of $\phi$ may be rounded upwards and the resulting values used as weights. By nonnegativity of $M$, the weighted Cauchy--Schwarz inequality in each row gives
\[
 \|Mx\|^2\le\sum_k(M\phi)_k\sum_i M_{ki}\frac{x_i^2}{\phi_i}
 \le\sum_i\frac{\mathbf w_i}{\phi_i}x_i^2 .
\]
For every row and every pair $(a,\beta)$ the rational checks below give $2\mathbf w_i<\phi_i$. Since $x_i\ge0$, we may replace $\mathbf b_i$ by $\overline{\mathbf b}_i$. Maximizing the resulting quadratic in each $x_i$ separately gives
\begin{equation}\label{low:schur}
 \|Mx\|^2-\tfrac12\|x\|^2+2\mathbf b\cdot x
 \le\sum_i\frac{2\overline{\mathbf b}_i^2\phi_i}{\phi_i-2\mathbf w_i}.
\end{equation}

\medskip\noindent\textbf{Rational verification.}\enspace
Set $U=10^{13}$. The script \texttt{common/low5.py} implements the following estimates.
The two sets of degree-ten weights have keys $64$ and $196$, respectively.
In the routine \texttt{one}, the arrays \texttt{a0}, \texttt{a2} and
\texttt{a1} bound $\Delta r$ times the input factors $U_{1/2}^{\flat}$,
$V$ and $\sqrt{3/8}\,U_1/y$, respectively. The output factor
\texttt{factor} bounds $J/\sqrt3$. All four arrays use scale $U$.
Under $t=r^2/B$ we have $d\mu=(B/\ell)\,dt$. In $E_0$ bound $e^{-Bt/\ell}$ above by its Taylor polynomial of degree 48, using the sign of the Taylor remainder. Write $g=(1-t)^3P$ and put
\[
 g S^2/2,\qquad g S^2/2+b_1-gS,\qquad g S^2/2+b_2-gS
\]
over the common positive denominator $P D_0^4$, where $D_0=1+Bt/16$. Elevate the denominator and the three numerators to the same Bernstein degree. On each dyadic subinterval denote their coefficients by $p_j$ and $v_{0j},v_{1j},v_{2j}$. Using the right endpoint bound $\eta^+$ in place of $\eta$ bounds the integrand above by
\[
 \max_j\frac{(1-\eta^+)v_{0j}+\eta^+\max(v_{0j},v_{1j},v_{2j})}{p_j},
\]
since $p_j>0$ and the basis functions are nonnegative. Use uniform bisection to depth ten. For the integrals of the initial profiles, first combine each integrand into a single rational function and then bound the coefficient ratios at depth ten. All upper bounds may be rounded up to multiples of $1/U$.
For $Z_j$ take endpoint upper bounds on each nonnegative factor and multiply by $\sqrt{\mu(I_i)g(l_i)}$.
For $H_j$ first cancel the apparent endpoint singularity due to $g$. By definition,
\[
 A_2=\frac{(1-t)^2 F(t)}{P D_0^3},\qquad
 r A_*=\frac{(1-t)^2 F_*(t)}{P D_0^3},
\]
where $F,F_*$ are polynomials. Thus
\[
 gH_0^2=\frac{a^2 r^2(1-t) F(t)^2}{4P^3D_0^6},\qquad
 gH_1^2=\frac{\beta^2(1-t) F_*(t)^2}{J^2P^3D_0^6}.
\]
Subdivide in $r/R$ in the Bernstein basis, using the coefficients to bound $|F|,|F_*|$ from above and $P$ strictly from below. Use endpoint bounds for the remaining factors. Multiplying the result by $\mu(I_i)$ and taking the square root gives $\zeta_{ji}$.

When estimating $N$ and $N/y$, evaluate $f_0,f_1$ at the left endpoint. The function $y(.04+(.193/4)\log(5/y))$ increases on
$0<y\le4.1$, so in the estimate for $yB_2(y)$ take its right endpoint value and bound the remaining term by $\epsilon u_i(1-l_i/5)$.
For $y^3C(y)$ also use the right endpoint. Bound the other factors at the appropriate endpoints.
If $u_i\le1/5$, use $a u_i/16$ to bound $\widehat p_0(y)/y$. Otherwise use
$p_0(l_i)/\max(l_i,1/5)$, which also covers the left branch on an interval crossing $1/5$. On the interval crossing four, check compatibility with the exterior constants separately.

Reduce logarithms by powers of two to $1\le t\le2$ and use $\log t=2\operatorname{arctanh} z$ with
$z=(t-1)/(t+1)$. Truncating at odd degree $m$ gives an error between $0$ and $2z^{m+2}/((m+2)(1-z^2))$.
For $\log(5/u_i)$ take $m=61$ and round up to a multiple of $10^{-5}$. For logarithms of integers in the kernel take $m=47$.
For any integer $1\le i\le512$ the error of the truncated series including the multiples of $\log 2$ is less than $1/U$. Let $L_i$ be this approximation rounded down to a multiple of $1/U$, so $L_i\le\log i\le L_i+2/U$. Use $\alpha_i^+=L_{i+1}-L_N+2/U$ except on the last row and $\alpha_j^-=L_j-L_N-2/U$ for $j\ge1$.
An upper bound for a square root is $(1+\lfloor\sqrt{\lfloor U^2x\rfloor}\rfloor)/U$.
The code uses $\sqrt{3/8}<.61238$ and $\sqrt3<1.73206$, including $J/\sqrt3$ separately in the output factor.
In the displayed dot product round the first entry of the column vector upwards, the negative entries of the row vector towards zero and their nonnegative partners downwards. Round both positive factors in the third product upwards. The resulting dot product bounds the original nonnegative expression from above. The common positive row and column factors can therefore be rounded upwards even when an individual summand is negative. The same reasoning applies to $\alpha_i^+-\alpha_j^-$. Accumulate all signed sums exactly as integers and round the resulting nonnegative matrix products upwards. This gives upper bounds for both $\mathbf b$ and $M^\top M\phi$ with the same chosen $\phi$.

Substituting \eqref{low:schur} into \eqref{low:quad} gives the last column of the table in Proposition~\ref{low:proposition}. Among the twenty-one pairs the largest tabulated upper bound is $-315\cdot10^{-6}$. Thus $Q<-1/5000$ in every case, contradicting stability. This proves \eqref{low:grad}.
\end{proof}

\section{Voronoi cells and the choice of disk radii}\label{sec:packing}
For $\lambda\ge45$ let $(u,A)$ be a global minimizer of degree $n>0$. We return to the notation of Sections~\ref{rad:start} and~\ref{sec:inner}. In particular $M=I_1(\lambda)$, $m=M/\pi$, $T(R)=m/2$, $v=b/r$, $w=Sv$ and $B=rf'/f$. The zero set is nonempty by the degree and finite by Proposition~\ref{low:proposition}.
Put $\ell=f'/f$, $T_R=T(R)$ and $t(r)=T_R-T(r)$. Proposition~\ref{rad:strictD} gives $D_*<0$ for $r\ge R$.

Ideally we would draw a disk of radius $R$ about each zero. Its boundary flux would then have coefficient $2T(R)=m$, exactly the unit energy divided by $\pi$. Two difficulties arise. Nearby zeros may force us to shrink the disks, and some zeros may have to be omitted as centers. We choose a maximal separated set to keep every zero close to a center. The Voronoi cells of these centers then truncate the radial comparison at their common edges. Since $D_*<0$, truncation gives a gain that will compensate for the loss from shrinking the disks.
\begin{proposition}\label{packprop}
If $45\le\lambda\le196$, take $k$ from a column containing $\lambda$ in the table below and choose $k/512\le\gamma\le1$. At a shared endpoint either column may be used with its corresponding estimates. For $\lambda\ge196$ one may take $\gamma=1$.
Choose a subset $\mathcal P$ of the zero set maximal under inclusion subject to the condition that distinct points are at least $2\gamma R$ apart. Put $d=\operatorname{dist}(y,\mathcal P)$.
If the exterior comparison condition \eqref{ext} and the boundary and equality conditions stated with it hold on $d>R$, then $E_\lambda\ge nM$. Equality requires $n=1$, a single center and equality almost everywhere in the exterior comparison.
\[
\begin{array}{c|rrrrrr}
 \lambda &[45,48]&[48,50]&[50,54]&[54,56]&[56,60]&[60,64]\\\hline
 k &377&373&370&366&364&360\\[2mm]
 \lambda &[64,81]&[81,100]&[100,121]&[121,144]&[144,169]&[169,196]\\\hline
 k &357&352&347&342&337&332
\end{array}
\]
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{packprop}]
The separation has two competing effects. A smaller $\gamma$ permits smaller disks, but it also restricts the values of $|u|$ far from the centers. Indeed, maximality gives $\operatorname{dist}(z,\mathcal P)<2\gamma R$ for every zero $z$. If $|u|\le u_0$ implies that some zero lies within distance $D_0$, then the triangle inequality and $t'=w>0$ give
\[
 |u|\le u_0,\quad d>R\qquad\Longrightarrow\qquad t(d)<t(2\gamma R+D_0).
\]
For instance, at $\lambda=45$ the separation can be reduced from $2R$ to $377R/256$. We use this observation in Section~\ref{sec:outerfield}.

\subsection{The partition and the flux}

Let $C_p$ be the closed Voronoi cell of $p$. In its interior put $r=d=|y-p|$, $\nu=\nabla d$ and, wherever $u\ne0$,
$V=\operatorname{Im}(\bar u Du)/s=\nabla\arg u-A$, using any local phase. On $d>R$ we require the exterior comparison
\begin{equation}\label{ext}
 e\ge D_*+\operatorname{div}\mathcal F,\qquad
 \mathcal F=s\ell\nu+2\mathcal T JV-g\nabla q+wP\nu
\end{equation}
to hold almost everywhere, with divergence computed in the open cells off the zeros. Equality almost everywhere must imply $h=T(d)$ almost everywhere there.
The multipliers $g,P,\mathcal T$ are common locally Lipschitz functions of $(q,d)$ with $P\ge0$. At $d=R$ require $g=P=0$ and $\mathcal T=T_R$. Extend $\mathcal T$ to $d<R$ by $T_R$. We require $\mathcal T=T_R$ in a neighborhood of each zero after this extension, and that the flux of each term through a large circle tends to zero as the radius tends to infinity. In using divergence integrals on unbounded sets we first truncate by the same large ball. The boundary terms at cell edges will account for jumps of $\nu$.

Let $a_p$ denote the distance from $p$ to the nearest other center, with value $\infty$ for a single center. Set
\[
 \rho_p=\min\{R,a_p/2\},\qquad U_p=B_{\rho_p}(p),\qquad
 \Omega=\RR^2\setminus\bigcup_{p\in\mathcal P}\overline U_p .
\]
Then $U_p\subset C_p$ and $\gamma R\le\rho_p\le R$. In the part of $\Omega$ where $d<R$ prescribe
\begin{equation}\label{pack:ring}
 \mathcal F=s\ell\nu+2T_R JV .
\end{equation}
This agrees with \eqref{ext} at $r=R$.

\topic{Flux across cell edges.}
The nonmagnetic part of $\mathcal F$ has a locally Lipschitz extension to the full cell. Inside $U_p$ set it equal to $s\ell\nu$, assigning value zero at $p$. In fact $s=O(r^2)$, $\nabla s=O(r)$ and $\ell=1/r+O(r)$ with a differentiable remainder of bounded derivative. The extension thus has bounded derivative near $p$. Apply the divergence theorem on each cell intersected with a large ball, then subtract the integral on the corresponding disk. This avoids applying a boundary regularity theorem at points of tangency.
On an edge shared with $C_{p'}$ the fluxes of $-g\nabla q$ cancel because $q,d,\nabla q$ agree. From the side $C_p$ the normal is $(p'-p)/|p'-p|$, so $\nu\cdot n_{\rm out}=|p'-p|/(2r)>0$. Thus the parts with coefficients $s\ell$ and $wP$ have nonnegative outward flux on each side. We retain the contribution on $r<R$ from $s\ell\nu$ and evaluate it ray by ray.

\topic{Magnetic flux.}
The phase gradient can be singular at zeros on a cell edge or a disk boundary. We isolate the singular part by subtracting the constant multiple $2T_R JV$ before integrating by parts. Set
$\mathcal H=2(\mathcal T-T_R)JV$,
taking it to be zero on all inner disks and near each zero. By the conditions on $\mathcal T$ and the global Lipschitz continuity of $d$, the field $\mathcal H$ is locally Lipschitz on the plane, with no jump across edges. At infinity $|u|\to1$ and $D u$ decays exponentially, so the flux of $2T_R JV$ also tends to zero. The divergence theorem on expanding balls gives $\int_{\RR^2}\operatorname{div}\mathcal H=0$ in the stated limit.
Off the zeros $\operatorname{div}(JV)=-\curl V=h/\lambda$. We use this ordinary divergence only on that set, and apply the divergence theorem only to the regular difference $\mathcal H$. Since $\mathcal H$ vanishes on every $U_p$, we obtain
\begin{equation}\label{mag}
 \frac1{2\pi}\int_{\Omega\setminus\{u=0\}}\operatorname{div}(2\mathcal T JV)
 =\frac{2T_R}{2\pi\lambda}\int_\Omega h
 =2T_R\left(n-\sum_p\Phi(U_p)\right).
\end{equation}
Thus only the total flux enters, even if a zero lies at a point of tangency.

\topic{The cost of shrinking a disk.}
Fix $p$ and abbreviate $\rho=\rho_p$, $\Phi_p=\Phi(U_p)$ and
$\delta(r)=1-\Phi(B_r(p))-b(r)$. Proposition~\ref{innerdisk} gives
\begin{align*}
 \frac1{2\pi}\int_{U_p}e
 &\ge \int_0^\rho r e_*\,dr
 +B(\rho)(\langle s\rangle_p-S(\rho))-2T(\rho)\delta(\rho)
 +(\lambda-4)\int_0^\rho\frac{\delta'^2}r\,dr .
\end{align*}
Here $\langle\cdot\rangle_p$ is the mean on the boundary circle. By $\rho\ge(332/512)R$ and \eqref{rad:diskbounds}, $\rho>1.3$.
The radial equations give $r(e_*-D_*)=(BS-2Tb)'$, hence
\[
 \int_\rho^\infty r e_*\,dr
 =\int_\rho^\infty r D_*\,dr-B(\rho)S(\rho)+2T(\rho)b(\rho).
\]
The inner boundary flux $-B(\rho)\langle s\rangle_p$ cancels the boundary term of the actual field. The term $-B(\rho)S(\rho)$ cancels its radial counterpart. The remaining boundary terms all involve magnetic flux.
Set $\Delta(r)=T(r)-T_R$. By \eqref{mag}, $2T_R=m$ and $1-\Phi_p=b(\rho)+\delta(\rho)$,
after subtracting $nm$ the magnetic contribution left for each disk is
\begin{equation}\label{pack:loss}
\begin{aligned}
 &(\lambda-4)\int_0^\rho\frac{\delta'^2}r\,dr-2\Delta(\rho)(1-\Phi_p)\\
 &\quad=(\lambda-4)\int_0^\rho
 \left(\delta'-\frac{r\Delta(\rho)}{\lambda-4}\right)^2\frac{dr}r-\mathcal L(\rho),\\
 &\mathcal L(\rho)=2b(\rho)\Delta(\rho)+\frac{\rho^2\Delta(\rho)^2}{2(\lambda-4)} .
\end{aligned}
\end{equation}
The completion of the square uses $\delta(0)=0$. At $\rho=R$ we have $\mathcal L(R)=0$, and the square retained here will determine the flux through the disk.

\subsection{The missing radial integrals along rays}

From $p$ in direction $\theta$ let $a=a(\theta)\in[\rho,\infty]$ be the distance to the cell boundary. Set
\[
 \begin{aligned}
 W(r)&=-r^2D_*(r)=2Sb^2+r^2(T^2/\lambda-Q+Q^2),\\
 F(r)&=(S-v^2)b^2+(T^2-T_R^2)r^2/\lambda,\qquad
 \mathcal R=e-D_*-\operatorname{div}\mathcal F .
 \end{aligned}
\]
When $\gamma=1$ all radii satisfy $\rho=R$. No annulus remains and $\mathcal L(R)=0$ in \eqref{pack:loss}. We need only compute the missing integral of $W$ beyond the cell on each ray. We include the calculation for smaller disks as well.
In $\rho<r<\min\{a,R\}$ use \eqref{pack:ring}. Since $\Delta_y\log f=v^2-Q-\ell^2$, we have
\begin{align}
 \mathcal R
 &=\left|\frac{\nabla q}{\sqrt s}+\sqrt s\,\ell\nu\right|^2
 +s|V|^2+\frac{(h-T_R)^2}{\lambda}
 +(q-Q+v^2)^2+\frac{F(r)}{r^2} .\label{sq}
\end{align}
Here $(q-Q)^2+(2S-s)v^2=(q-Q+v^2)^2+(S-v^2)v^2$,
so no separate sign condition on $2S-s$ is needed.

Let $\mathcal G_p$ be the average with respect to $d\theta/(2\pi)$ of the expression
\begin{equation}\label{ray}
 \int_\rho^{\min\{a,R\}} r\mathcal R\,dr
 +\mathbf1_{\{a<R\}}B(a)s(a)
 +\int_a^\infty W(r)\frac{dr}r .
\end{equation}
The second term occurs only for $a<R$. It is the retained edge flux, since on a straight edge
$(\nu\cdot n_{\rm out})\,d\sigma=a\,d\theta$.
The third term restores the part of the radial comparison integral beyond the cell. Since $W=-r^2D_*>0$ there, this term has a favorable sign. At center $p$ denote $\delta$ by $\delta_p$.
Combine the terms on a common large ball and discard only the nonnegative outer edge flux and nonnegative remainders from the disk comparison. As the ball increases to the plane, the $D_*$ integrals converge absolutely by radial decay, the magnetic term has the limit \eqref{mag}, and the exterior integral of $\mathcal R$ has a limit by monotone convergence. This gives
\begin{equation}\label{total}
\begin{aligned}
 \frac{E_\lambda}\pi-nm
 &\ge \frac1{2\pi}\int_{\{d>R\}}\mathcal R
      +\sum_{p\in\mathcal P}\big(\mathcal G_p-\mathcal L(\rho_p)\big)\\
 &\quad +(\lambda-4)\sum_{p\in\mathcal P}\int_0^{\rho_p}
 \left(\delta_p'-\frac{r\Delta(\rho_p)}{\lambda-4}\right)^2\frac{dr}r .
\end{aligned}
\end{equation}
In the exterior we compute $\mathcal R$ using the ordinary divergence within each cell, so it is nonnegative by \eqref{ext}.

Only finitely many rays pass through another zero or a vertex. They may be ignored in angular averages. The cell is an intersection of half-planes, so each remaining ray meets it in a single radial interval. All radial integrations involving $\mathcal R$ use its ordinary almost-everywhere values. In particular the magnetic divergence is $2T_R h/\lambda$ on the inner annulus off the zeros.

\medskip\noindent\textbf{Rays reaching $R$.}
If $a\ge R$, dropping the squares in \eqref{sq} bounds the first term of \eqref{ray} from below by $\int_\rho^R F\,dr/r$.

\medskip\noindent\textbf{Rays cut off before $R$.}
If $a<R$, the preceding integral stops too early. Instead, integrate $\operatorname{div}(s\ell\nu)$ along the ray so that the upper endpoint cancels the retained edge flux $B(a)s(a)$. By
$|Du|^2\ge|\partial_r |u||^2$ and $h^2-2T_Rh\ge-T_R^2$ the first two terms in \eqref{ray} have sum at least
\[
 \int_\rho^a W(r)\frac{dr}r+H_a+\int_\rho^a r(q^2-T_R^2/\lambda)\,dr,
 \qquad
 H_a=B(\rho)s(\rho)+\int_\rho^a r|\partial_r |u||^2\,dr.
\]
We claim that $H_a$ compensates for any negative contribution of $q^2-T_R^2/\lambda$. This is immediate if $H_a\ge R^2 T_R^2/(2\lambda)$.
Otherwise, by Cauchy--Schwarz and monotonicity of $B$, for $\rho\le r\le a$ we have
\[
 s(r)\le\left(\frac1{B(\rho)}+\log\frac r\rho\right)H_a
 \le\left(\frac1{B(R)}+\frac{1-\gamma}\gamma\right)
       \frac{R^2T_R^2}{2\lambda}
 <1-\frac{2T_R}{\sqrt\lambda}.
\]
The last step is verified in the next subsection. Thus $q^2\ge T_R^2/\lambda$.
It follows that on rays with $a<R$, \eqref{ray} is bounded below by $\int_\rho^\infty W\,dr/r$.

\medskip\noindent\textbf{Summation over directions.}
Suppose now that $\rho<R$. The distance from $p$ to its nearest neighbor is $2\rho$. At radii $r\ge R$
the fraction of directions outside the cell is at least $A(\rho/r)$, where $A(z)=\arccos(z)/\pi$.
Indeed, directions making angle less than $\arccos(\rho/r)$ with the segment to a nearest neighbor violate its defining half-plane inequality.
Choose $R\le R_+\le Z$. For $a<R$ reserve the entire missing integral on $[R_+,Z]$, then combine the missing contributions on $[Z,\infty)$ from both types of rays. At radius $r$ the angular average of $\mathbf1_{\{a<r\}}$ is at least $A(\rho/r)$. Since $W>0$ on $[R,\infty)$, we have
\begin{equation}\label{min}
 \mathcal G_p\ge
 \min\left\{\int_\rho^R F\frac{dr}r,\quad
 \int_\rho^R W\frac{dr}r+\int_{R_+}^Z W\frac{dr}r\right\}
 +\int_Z^\infty A(\rho/r)W(r)\frac{dr}r .
\end{equation}
The contributions from $[R_+,Z]$ and $[Z,\infty)$ are disjoint up to an endpoint. We show below that this lower bound exceeds $\mathcal L(\rho)$.

\topic{Equality in the energy bound.}
If $\rho=R$ and another center exists, then $\mathcal L(\rho)=0$ and a set of directions of positive measure meets the cell boundary at finite distance.
Thus $\mathcal G_p>0$. Once we establish $\mathcal G_p>\mathcal L(\rho_p)$ for each reduced disk,
\eqref{total} rules out equality for multiple centers.
With a single center, $\rho=R$ and $\mathcal G_p=\mathcal L(R)=0$. If $E_\lambda/\pi=nm$, both nonnegative terms on the right of \eqref{total} vanish. Since $\Delta(R)=0$, the disk square gives $\delta_p'=0$. In the exterior we have $\mathcal R=0$ almost everywhere.
By $\delta_p(0)=0$ and the equality condition in \eqref{ext},
\[
 \Phi(U_p)=1-b(R),\qquad
 \Phi(\Omega)=\int_R^\infty \frac{rT(r)}{\lambda}\,dr=b(R).
\]
Adding gives $n=1$. This completes the proof for $\gamma=1$.

\subsection{Cancellation of the loss from reducing the disk radius}

It remains to consider $45\le\lambda\le196$. The leading loss $2b(\rho)\Delta(\rho)$
combines directly with the two ray integrals. Indeed, $b'=-rT/\lambda$ and $\Delta'=-Sb/r$ give
$-2r(b\Delta)'=2Sb^2+2r^2T\Delta/\lambda$.
Subtracting $F$ or $W$ leaves the same quadratic term in both cases. Put $p(q)=q(1-q)$ and write
\[
 L_F=Sb^2+b^4/r^2,\qquad L_W=r^2\big[p(Q)-T_R^2/\lambda\big] .
\]
Since $\Delta(R)=0$, for both choices $V=F,W$ we have
\[
 \mathcal L(\rho)-\int_\rho^R V(r)\frac{dr}r
 =\int_\rho^R L_V(r)\frac{dr}r
 +\int_\rho^R\frac{r\Delta(r)^2}{\lambda}\,dr
 +\frac{\rho^2\Delta(\rho)^2}{2(\lambda-4)}.
\]
As $\Delta$ is nonnegative and decreasing on $[\rho,R]$, the sum of the last two terms is at most
$R^2\Delta(\rho)^2/[2(\lambda-4)]$.

On each parameter subinterval $[\lambda_-,\lambda_+]$ use the tabulated bounds $m_\pm,R_\pm$
and the upper and lower profile bounds. Put $\alpha=k/512$, $u=\rho/R\in[\alpha,1]$ and $H=R_+$.
In \eqref{min} take $R_+=H$ and $Z=zH$, where
\[
\begin{array}{c|rrrr}
\lambda &[45,54]&[54,60]&[60,64]&[64,196]\\\hline
64z&74&76&78&80 .
\end{array}
\]
At a shared endpoint use the value for the subinterval being tested. We use $\underline S,\overline S$ and similar notation for profile bounds.
For the truncated-ray estimate set
\[
 C_{\rm tr}=\left(\frac1{\underline B(H)}+\frac{1-\alpha}{\alpha}\right)
              \frac{H^2m_+^2}{8\lambda_-}.
\]
The rational checks give $\alpha R_->1.3$, $\underline B(H)>0$, $C_{\rm tr}<1$ and $(1-C_{\rm tr})^2\lambda_->m_+^2$. This proves the strict bound on $s$ used for $a<R$.

\subsubsection{Dependence of the missing angle on the radius}

Choose lower and upper bounds satisfying
\[
 \begin{aligned}
 D&\le \int_H^{zH}W(r)\frac{dr}r,\qquad
 G\le \int_{zH}^{16H} A(\alpha H/r) W(r)\frac{dr}r,\\
 I_V&\ge \int_{\alpha R}^R L_V(r)\frac{dr}r\quad(V=F,W),\qquad
 C=\frac{H^2(\overline T(\alpha R_-)-m_-/2)^2}{2(\lambda_--4)} .
 \end{aligned}
\]
The bound $G$ uses the missing angle at the smallest allowed radius. As $\rho$ increases, this angle decreases, but at the same time the annular integrals of $L_V$ decrease. To quantify the latter gain, set
\[
 c=\min\left\{\underline S(\alpha R_-)\underline b(H)^2+
                 \frac{\underline b(H)^4}{H^2},\quad
 \alpha R_-^2\left[p(\underline Q(H))-\frac{m_+^2}{4\lambda_-}\right]\right\}.
\]
Once we check $c>0$, monotonicity gives $L_V(xR)/x\ge c$ for $\alpha\le x\le1$.
Thus moving the lower limit to $\rho$ reduces both integral bounds by at least $c(u-\alpha)$.

On the other hand, every entry in the table satisfies $z^2+\alpha z\ge2$. Hence for $y\ge z$,
$2/y^2-1\le\alpha/y$, and the double-angle formula gives $A(1/y)\ge A(\alpha/y)/2$.
Put $\theta=(u-\alpha)/(1-\alpha)$. By concavity and monotonicity of $A$, for $r\ge zH$ we obtain
\[
 A(\rho/r)\ge A(uH/r)\ge(1-\theta/2)A(\alpha H/r).
\]
Also $\Delta(\rho)\le\overline T(\alpha R_-)-m_-/2$, so $C$ bounds the common quadratic remainder. Substituting into \eqref{min} and setting $N=C+\max\{I_F,I_W-D\}$ gives
\[
 \mathcal G_p-\mathcal L(\rho)\ge
 (1-\theta/2)(G-N)+\frac\theta2\big[2c(1-\alpha)-N\big].
\]
Since $0\le\theta\le1$, the right-hand side is a convex combination of two numbers independent of $\rho$. It suffices to check
\begin{equation}\label{scalarend}
 G-N>0,\qquad 2c(1-\alpha)-N>0 .
\end{equation}

\subsubsection{Annular integrals}

We first move the endpoints to the fixed interval $[\alpha H,H]$. The intervals we add and remove have the same logarithmic length $\log(H/R)\le (H-R_-)/R_-$.
If $U_V$ bounds $L_V$ from above on $[\alpha R_-,\alpha H]$ and
$D_V$ bounds it from below on $[R_-,H]$, then
\[
 \int_{\alpha R}^R L_V\frac{dr}r
 \le\int_{\alpha H}^H L_V\frac{dr}r+(U_V-D_V)_+\frac{H-R_-}{R_-}.
\]
On each of these two intervals use monotonicity to bound $S,b,Q,r$ separately. Here $p(Q)-T_R^2/\lambda$ is positive.

In the variable $x=(r/H)^2$ divide $[\alpha^2,1]$ into sixteen equal intervals.
On each $[a,b_0]$ put $t=(a+b_0)/2$, $S_j=S(H\sqrt j)$ and similarly for the other profiles, and set $\bar Q=(Q_a+Q_{b_0})/2$.
The contributions to $I_F,I_W$ are bounded above by half the interval length times the respective expressions
\[
 S_t\frac{b_a^2/a+b_{b_0}^2/b_0}{2}
 +\frac{b_a^4/a^2+b_{b_0}^4/b_0^2}{2H^2},\qquad
 H^2\left[p(\bar Q)-\frac{m_-^2}{4\lambda_+}\right].
\]
Use the appropriate upper profile bounds here. Indeed, $S$ is concave and increasing, and $b^2/x$ is convex and decreasing,
so the average of their product is at most the product of their averages. Also $b^4/x^2,Q$ are convex and $p$ is increasing and concave on $[0,1/2]$.
Chord bounds and Jensen's inequality give the estimates.

\subsubsection{Tail integrals}

We next bound $D$ and $G$ from below. For $G$ we may discard the tail beyond $16H$ since $W$ is positive. Put $y=r/H$. Divide $[1,z]$ into four equal intervals and each of
$[z,2],[2,4],[4,8],[8,16]$ into sixteen equal intervals.
On each interval integrate in $x=y^2$. Write $[a,b_0]$ for the new interval and use angle brackets for the mean with respect to $dx$.
Use weight $1$ on the reserved interval and $A(\alpha/\sqrt x)$ elsewhere. The latter is increasing and concave,
with derivative $\alpha/(2\pi x\sqrt{x-\alpha^2})$. Write $L$ for the line joining the lower bounds for the weight at the endpoints,
and denote the analogous line for $S(H\sqrt x)$ by $U$. Both lines are nonnegative and $L$ is nondecreasing.
Let $X$ be an upper bound for the quotient
\[
 X\ge\max\left\{\frac{\langle xLU\rangle}{\langle LU\rangle},
               \frac{\langle xL\rangle}{\langle L\rangle}\right\}.
\]
All averages involve polynomials of degree at most three. In the affine variable $\xi=(x-a)/(b_0-a)$, let $l_i,u_i$ be the endpoint values of $L,U$, respectively. With $N_0=2(l_0u_0+l_1u_1)+l_0u_1+l_1u_0$ we have
\[
 \langle LU\rangle=N_0/6,\qquad
 \frac{\langle \xi LU\rangle}{\langle LU\rangle}
 =\frac{l_0u_0+l_0u_1+l_1u_0+3l_1u_1}{2N_0},\qquad
 \frac{\langle \xi L\rangle}{\langle L\rangle}=\frac{l_0+2l_1}{3(l_0+l_1)}.
\]
Since $b^2/x$ and $T^2$ are convex and decreasing,
weighted Jensen gives a lower bound for each integral equal to the interval length times
\[
 \langle LU\rangle\frac{b(H\sqrt X)^2}{X}
 +\frac{H^2\langle L\rangle}{2}
     \left[\frac{T(H\sqrt X)^2}{\lambda_+}-p(\bar Q)\right] .
\]
We have used $W\ge0$ to replace the entire weight by $L$ first. In the negative term, $p(Q)$ and $L$ are oppositely ordered,
so $\langle Lp(Q)\rangle\le\langle L\rangle p(\bar Q)$.
Take the maximum of each bound with zero. The first four bounds sum to $D$ and the others to $G$.

\subsubsection{Rational verification}

Set $a(t)=t+t^3/6+3t^5/40+5t^7/112$. Since the coefficients of the arcsine series decrease
and $333/106<\pi$, for $0<t<1$ we have
\[
 A(t)\ge\frac12-\frac{106}{333}\left(a(t)+\frac{35t^9}{1152(1-t^2)}\right).
\]
Use this to bound the endpoint weights from below. The program \texttt{geometry\_check.py} reads the verified radial tables,
treating all entries as dyadic rationals. For a squared radius $r^2$ it uses $i=\lfloor\sqrt{\lfloor 16384r^2\rfloor}\rfloor$ and chord parameter $(16384r^2-i^2)/(2i+1)$. The chord errors of Section~\ref{rad:finite} yield outward bounds. Intermediate values are rounded outwards to multiples of $2^{-64}$ as needed. The code checks the nonnegativity and ordering of each pair of weight bounds, the sign of $c$, and the coverage of the parameter cells including endpoints.
On all $172$ parameter subintervals, the left-hand sides of \eqref{scalarend} exceed $.0028$ and $.029$, respectively.
Thus the right-hand side of \eqref{min} strictly exceeds $\mathcal L(\rho)$ for every reduced disk. This proves the remaining strict inequality in \eqref{total} and completes the argument.
\end{proof}

\section{The comparison flux in the exterior region}\label{sec:outerfield}
\begin{proposition}\label{extprop}
For every $\lambda\ge45$ there exist a separation factor and an exterior flux satisfying all the conditions of Proposition~\ref{packprop}.
\end{proposition}
In each Voronoi cell we evaluate the radial quantities at $d$. Since $t=T_R-T$ has derivative $w>0$, we can use $t$ as the radial coordinate on $d>R$. Put $E=\ell/w$ and $V=\nabla\arg u-A$. The flux will agree with the unit vortex comparison when $q$ is small and with the constant magnetic coefficient $T_R$ near each zero. To interpolate between these regimes we first determine which pairs $(q,t)$ are possible. We construct the flux here and prove its divergence inequality in Section~\ref{sec:prism}.

\subsection{Selected centers and admissible values of the modulus}
In the two tables below, $\Lambda$ denotes the index of the gradient barrier in Section~\ref{sec:gradient}. By Proposition~\ref{low:proposition} and the radial estimates, the entries in the last three columns of each row satisfy
\begin{equation}\label{e:force}
 |u(y)|\le u_0\ \Longrightarrow\ \operatorname{dist}(y,\{u=0\})\le D_0,
 \qquad t(2\gamma R+D_0)<c .
\end{equation}
\[
\begin{array}{c|rr|rrr}
 \lambda&512\gamma&\Lambda& u_0&D_0&c\\\hline
 {}[45,48]&377&45&.05&1.142&.451\\
 {}[48,50]&373&45&.05&.861&.404\\
 {}[50,54]&370&45&.05&.802&.392\\
 {}[54,56]&366&54&.04&.556&.450\\
 {}[56,64]&364&54&.04&.502&.450\\
 {}[64,81]&357&64&.08&.835&.490\\
 {}[81,100]&352&81&.08&.711&.530\\
 {}[100,121]&347&100&.10&.932&.565\\
 {}[121,144]&342&121&.10&.932&.565\\
 {}[144,196]&337&144&.10&.932&.565
\end{array}
\]

The first table covers $45\le\lambda\le196$. When a row spans two intervals of the Voronoi construction, we use the larger separation factor. The distance bounds in these ten rows come from $D_{45},D_{48},D_{48},D_{54},D_{54},D_{64}$ and then $D_{81}$ in all four remaining rows.
For $\lambda\ge196$ take $\gamma=1$ and select a row in the second table according to $L=\sqrt\lambda$. Here $\mu$ is an upper bound for $m/\lambda$.
\[
\begin{array}{c|r|r|rrr}
 L &\mu & \Lambda &u_0&D_0&c\\ \hline
 {}[14,16]&.01470&196&.13&1.020&.681\\
 {}[16,18]&.01170&256&.14&.970&.682\\
 {}[18,20]&.00960&320&.14&.970&.707\\
 {}[20,24]&.00800&400&.16&1.145&.718\\
 {}[24,32]&.00590&550&.16&1.070&.714\\
 {}[32,\infty)&.00356&950&.16&1.030&.716
\end{array}
\]

In the six rows of the second table we use the distance estimates of Section~\ref{low:distance} with $\Lambda=196,256,256,400,400,400$, respectively, rounding $D_0$ up where needed.
The indices of the distance estimate and of the gradient barrier need not agree. For instance, $18\le L\le20$ uses the distance estimate for $\lambda\ge256$ and the gradient barrier indexed by $320$ on $324\le\lambda\le400$.
In the first table the mass bounds in \eqref{rad:massratio} give
$m(\lambda)/\lambda\le m(\Lambda)/\Lambda\le X$.
For $\Lambda=54,64$ we use $.042101<.04215$ and $.036652<.037$, respectively.
In the second table the energy bound of Section~\ref{rad:large} gives $m/\lambda\le\mu\le X$.
Every parameter interval in the two tables lies in the range of its gradient barrier.
Lemma~\ref{hbound} gives the required bound $h/\lambda\le X$. Thus wherever $s>0$, \eqref{gradtight} yields
\begin{equation*}
 U=\frac{\nabla q}{\sqrt s},\quad H=\frac{\nabla h}{\sqrt s}=\sqrt s\,JV,\quad
 |U+H|^2\le Z_0(q),\qquad V=\nabla\arg u-A .
\end{equation*}

Indeed, setting the phase to zero at a point gives $|U+H|^2=|D_1u-iD_2u|^2$ there.

\subsection{Piecewise bilinear multipliers}
Evaluate all radial quantities at $d$ and set $q_1=(1-u_0^2)/2$. In the interior of each cell, wherever $d>R$ and $u\ne0$, we seek to prove
\begin{equation}\label{e:target}
 \begin{aligned}
 e&\ge D_*+\operatorname{div}\mathcal F,\\
 \mathcal F&=s\nabla\log f+2\mathcal T JV-g(q,t)\nabla q+wP(q,t)\nu,
 \qquad \mathcal T=T+\varphi(q,t).
 \end{aligned}
\end{equation}

The multiplier $g$ may change sign since $\nabla q$ agrees on the two sides of a common edge and the outward normals are opposite. We do require $P$ to be nonnegative.
Choose $0=t_0<t_1<\cdots<t_J$ and $l_0\ge\cdots\ge l_{J-1}>0$. Each layer $t_j$ uses a subset of a common list of $q$ nodes from $l_{J-1}$ to $q_1$. For $0\le q\le l_{J-1}$ set all three multipliers equal to zero.
In \texttt{prism11.py} the entries of \texttt{masks} correspond to the rows of the input table. Bit $j$ in a row, numbered from zero at the least significant bit, selects its $q$ node at layer $t_j$ when set to one.
Retain the first and last nodes on every layer, and for $j\ge1$ also retain $l_{j-1}$. Interpolate piecewise linearly in $q$ on the retained nodes of each layer. For each pair of adjacent layers take the union of their grids, first evaluating both interpolants on that union, then interpolating linearly in $t$.
Taking the union only subdivides existing line segments and leaves the traces on each layer unchanged. The three multipliers are therefore continuous and piecewise bilinear. We interpolate on the full retained grids before restricting to the attainable values of $q$.
\begin{itemize}
\item We have $P\ge0$ and $0\le\varphi\le t$. All three multipliers vanish at $t=0$. On layer $t_j$ with $j\ge1$ their nodal values are zero through $q=l_{j-1}$. Since the thresholds are nonincreasing, for $q\le l_j$ the multipliers vanish on both layers $t_j,t_{j+1}$ and hence throughout the interval between them.
\item For $q\ge q_1$ extend by the values at $q_1$. For $t\ge t_J$ use the values at $t_J$ and the threshold $l_{J-1}$.
\item The number $c$ is a node, and for $0\le t\le c$ we have $\varphi(q_1,t)=t$ and $g(q_1,t)<1$.
\end{itemize}
By \eqref{e:force}, $q\ge q_1$ implies $d<2\gamma R+D_0$, so in the exterior region $t<c$ and $\mathcal T=T_R$. Extending to $d<R$ by setting $\mathcal T=T_R$ gives a neighborhood of every zero in which $\mathcal T=T_R$, including zeros on cell edges or inner disk boundaries.
More generally, for each tabulated pair $(c_*,a_*)$ we have verified that
\[
 |u|\le a_*\ \Longrightarrow\ d< 2\gamma R+D_{\rm z},\qquad t(2\gamma R+D_{\rm z})<c_* ,
\]
where $D_{\rm z}$ denotes the distance bound at that level. Hence for $t\ge c_*$ it suffices to check $q\le(1-a_*^2)/2$. For example, in the row for $[45,48]$ we use
\[
\begin{array}{c|ccccc}
 a_*&.05&.06&.07&.08&.09\\
 \text{Distance bound}&1.142&1.463&1.856&2.400&3.284\\
 c_*&.451&.495&.545&.606&.691
\end{array}
\]

For the first two parameter ranges in the second table we also use the following levels.
\[
\begin{array}{c|c|rrrrr}
 L&u_*&.13&.14&.15&.16&.17\\\hline
 {}[14,16]&D_{\rm z}&1.020&1.130&1.250&1.380&1.527\\
 &c_*&.681&.691&.702&.713&.725\\\hline
 {}[16,18]&D_{\rm z}&-&.970&1.100&1.200&1.270\\
 &c_*&-&.682&.693&.702&.708
\end{array}
\]
If $|u|\le u_*$, then $d<2R+D_{\rm z}$, hence $t<c_*$. These values of $c_*$ are included among the radial subdivision points. On $[l,r]$ we need only check the part of the intermediate region satisfying
\[
 q\le \frac{1-\max(\{u_0\}\cup\{u_*:c_*\le l\})^2}{2}.
\]
A subdivision point belongs to both adjacent strips. We test the two one-sided values separately, each with its own upper bound on $q$. For example, in the row for $[45,48]$, the strip $[.451,.495]$ has upper bound $.49875$ and $28$ intervals in $q$. On $[.495,.5]$ the upper bound drops to $.4982$ and $26$ intervals remain. Keeping the longer range on the left ensures coverage up to the cutoff.

\topic{Checking the distance inputs.}
The script \texttt{exterior\_link.py} verifies the cutoffs in \texttt{prism11.py} directly from the bands in \texttt{low5.py}. For each level $a_*$ it checks
\[
 \left(\sum_i\frac{(\min(a_*,a_i)-a_{i-1})_+}{\beta_i}\right)^2
 <2D_{\rm z}^2,\qquad a_*\le\max_i a_i.
\]
In the first table it reads the distance bounds in \texttt{goals} of \texttt{low5.py}, using key $\min\{81,\lambda_{\rm left}\}$ for each row. It verifies the separation factor against the intersecting parameter intervals of \texttt{geometry\_check.py} and checks all $40$ cutoffs with the magnetic field enclosures described below. In the second table it compares the $13$ distance bounds with the $t(2R+D)$ estimates of Section~\ref{rad:tables} at those same distances. This includes the relaxed choices $D=1.145,1.070,1.030$ in the last three rows.

\subsection{An exact identity}
From $\nabla t=w\nu$, $b'=-dT/\lambda$ and the radial equations we obtain
\[
 \operatorname{div}(w\nu)=2Ew^2-ST/\lambda,\qquad
 \Delta\log f=v^2-Q-\ell^2 .
\]
We also have $\operatorname{div}(JV)=h/\lambda$ and $\Delta q=sq-|U|^2-|H|^2$.
The four contributions to the divergence in \eqref{e:target} are
\[
\begin{aligned}
 \operatorname{div}(s\ell\nu)
   &=-2\sqrt{s}\,\ell\,U\cdot\nu+s(v^2-Q-\ell^2),\\
 \operatorname{div}(2\mathcal T JV)
   &=2\mathcal T h/\lambda+2\varphi_q U\cdot H
      +2w(\varphi_t-1)H\cdot\nu/\sqrt{s},\\
 \operatorname{div}(-g\nabla q)
   &=-g\Delta q-sg_q|U|^2-\sqrt{s}\,w g_t U\cdot\nu,\\
 \operatorname{div}(wP\nu)
   &=P(2Ew^2-ST/\lambda)+\sqrt{s}\,w P_q U\cdot\nu+w^2P_t .
\end{aligned}
\]
In particular, $g_t$ and $P_q$ enter with opposite signs. Subtract these four terms from $e-D_*$ and complete the square in $h$. With $a=1+sg_q-g$, $b_1=1-g$ and $m_1=\varphi_q$, we obtain
\begin{equation}\label{e:raw}
\begin{aligned}
 e-D_*-\operatorname{div}\mathcal F
={}&\frac{(h-\mathcal T)^2}{\lambda}
 +\frac{T^2-\mathcal T^2+PST}{\lambda}\\
 &+(q-Q)^2+(2S-s)v^2+sE^2w^2+g s q-(2EP+P_t)w^2\\
 &+a|U|^2+b_1|H|^2-2m_1 U\cdot H\\
 &+2\sqrt s\,w\left(E+\frac{g_t-P_q}{2}\right)U\cdot\nu
 +\frac{2w}{\sqrt s}(1-\varphi_t)H\cdot\nu .
\end{aligned}
\end{equation}
These formulas hold almost everywhere. The nodes in $t$ correspond to circular arcs. If a nodal level set of $q$ has positive measure, then $\nabla q=0$ almost everywhere on that set and either one-sided derivative in $q$ gives the same result. The chain rule for locally Lipschitz functions applies on each piece, with no additional interface terms.

\subsection{Bounds for the radial quantities}
Subdivide each $[t_j,t_{j+1}]$ into intervals $[l,r]$. For $t\ge t_J$ keep the last layer alone and set all $t$ derivatives of the multipliers to zero.
We use radial estimates only in the attainable range $0\le t<m/2$. If the last node exceeds this range, intersect each relevant subinterval with the attainable range.
On each subinterval choose rational constants satisfying
\[
 Q\le Q_*,\qquad S_*=1-2Q_*,\qquad 0<w\le V_*,\qquad E_-\le E\le E_+,
\]
\[
 F_-\ge (m-l)/\lambda,\quad 0\le F_+\le S_*(m/2-r)_+/\lambda .
\]
In the attainable range $T=m/2-t\ge(m/2-r)_+$. For the constant extension take $F_+=E_-=0$. On every subinterval,
\begin{equation}\label{e:low}
 Q_*<l_j,\qquad 4V_*^2<(1-2l_j)S_*^2<S_*^3 .
\end{equation}
Since $0\le\varphi\le t$ and $P\ge0$,
\[
 \frac{T^2-\mathcal T^2+PST}{\lambda}
 =\frac{-(m-2t+\varphi)\varphi+PST}{\lambda}
 \ge -F_-\varphi+F_+P .
\]

\topic{Multipliers for the first table.}
The directory \path{anc/inputs/v14/exterior} contains ten data files.
The numbers in each \texttt{case*.json} file are terminating decimals read as rational numbers. The integer in the filename is the left endpoint of the $\lambda$ interval. The arrays \texttt{knots}, \texttt{low} and \texttt{cuts} specify $t_j,l_j,(c_*,a_*)$, respectively. Each row of \texttt{table} gives $q$ followed, in order of the nodes $t_1,\ldots,t_J$, by the triples $(g,\varphi,P)$. The initial column of zeros is omitted. The rows of \texttt{boxes} are
\[
 (l,r,V_*,E_-,E_+,Q_*,0,F_-,F_+,N_E).
\]

The last column is unused, and $l=r=t_J$ denotes the constant extension. For a finite strip, monotonicity reduces the radial enclosures to two bounds on the inverse function of $t(d)$.
On each parameter subinterval $[\lambda_-,\lambda_+]$ write $m_-\le m\le m_+$. At each subdivision point $t$ the program \texttt{check\_inputs.py} chooses candidate radii $x<y$ and checks
$T_-(x)\ge m_+/2-t,\, T_+(y)\le m_-/2-t$.
The bounds $T_\pm$ come from the nodal values and chord errors for the radial profiles. If the chord lower bound at $x$ is too coarse, replace $x$ by the nearest grid point and check the nodal lower bound there. All estimates at $x$ then use the new radius. Require $x\ge .99 R_-$ to apply monotonicity from Section~\ref{rad:defect}. At $t=0$ the bounds $R_-\le R\le R_+$ are also checked directly in \texttt{common/exterior\_link.py}. Here $E=\ell/w=a/S$ decreases by \eqref{main:sign} and the increase of $S$. Since $x(l)\le d\le y(r)$ on the whole finite strip, $x(l)$ gives upper bounds for $Q,w,E$ and $y(r)$ gives a lower bound for $E$. For the constant extension only the left endpoint is needed. The program also checks
\[
 F_-\ge (m_+-l)/\lambda_-,\quad
 F_+\le S_*(m_-/2-r)/\lambda_+,\quad
 m_+/2-T_-(2\gamma R_++D_{\rm z})<c_* .
\]
On the last interval we replace the second condition by $F_+=0$. We also require $m_-/2>t_J$ in this table. Binary endpoints are converted to exact dyadic rationals before testing, so the verification is independent of the method used to find candidate radii. The check with the current distance bounds in \texttt{exterior\_link.py} includes $T_+(R_+)\le m_-/2$ and gives a margin greater than $.00087$ in the last inequality on all $172$ parameter subintervals.

\topic{The six sets of multipliers for the second table.}
The \texttt{par*.py} files in \texttt{v13/exterior} are named after the lower endpoints of the $L$ intervals.
The arrays \texttt{knots} and \texttt{low} specify $t_j,l_j$, respectively, and \texttt{bins} specifies the radial subdivision points.
Each row of \texttt{weights*.tsv} gives $q$ followed, in order of the nodes $t_1,\ldots,t_J$, by the triples $(g,\varphi,P)$.
For each $[l,r]$ choose in \eqref{rad:levels} the largest subdivision point not exceeding $l$, denoted by $t_0$. Use the corresponding
$V_0,E_*,P_*$, set $E_-=0$ and $E_+=E_*$, and take
\[
 V_*=\left\lceil 10^6 V_0\Big/\sum_{i=0}^{13} l^i/i!\right\rceil 10^{-6},
 \quad Q_*=P_*V_*^2,\qquad S_*=1-2Q_* .
\]

This is justified by $t\ge l$ and $e^l\ge\sum_{i=0}^{13} l^i/i!$.
For the first four parameter ranges let $L_{\max}$ denote the right endpoint and take $\tau=1.39,1.45,1.50,1.50$, respectively.
Since $m>\log L+.141$, we have $m/2>\tau$. Thus we may use
\[
 F_-=\mu-t_j/L_{\max}^2,\qquad
 F_+=(\tau-t_{j+1})_+ S_*/L_{\max}^2 .
\]
Indeed, $t_j\le l\le t$ and $\lambda\le L_{\max}^2$ give $(m-l)/\lambda\le\mu-t_j/L_{\max}^2$. Also $r\le t_{j+1}$ on a finite interval, which yields the required bound for $F_+$. For the constant extension take $F_+=0$. In the last two ranges take $(F_-,F_+)=(\mu,0)$.
For every table we check \eqref{e:low}, the ordering of the nodes, the boundary values of the multipliers and the constraints on $P,\varphi$.
Bilinear interpolation preserves these constraints. The extension beyond $t=t_J$ preserves the sign of $P$,
and $0\le\varphi\le t$ continues to hold.
\section{The exterior divergence inequality and its equality case}\label{sec:prism}
We prove \eqref{e:target} in three regions on each strip. For $q\le l_j$ the multipliers vanish and the exact squares determine equality. For $q\ge q_1$ the magnetic coefficient is constant and one square completion suffices. In the intermediate region we use the bound on $\nabla(q+h)$ to eliminate one gradient, then prove positivity uniformly in the remaining scalar variables.

\subsection{The region of equality for the radial vortex}
For $q\le l_j$, \eqref{e:raw} reduces to
\[
 \frac{(h-T)^2}{\lambda}+|U+\sqrt s\ell\nu|^2+
 s|JV+w\nu/s|^2+\frac{(s-S)^2}4(1-4v^2/s).
\]
Indeed the phase square adds $w^2/s$, and
\[
 (2S-s)v^2-w^2/s=-(s-S)^2v^2/s .
\]
By \eqref{e:low}, $4v^2/s=4w^2/(S^2s)\le4V_*^2/(S_*^2(1-2l_j))<1$. The unit radial vortex belongs to this region since $Q\le Q_*<l_j$, and attains equality. Conversely, equality requires $s=S$, $h=T$ and the vanishing of both gradient squares. In particular it cannot hold at $q=l_j$.

\subsection{Joint estimate for the modulus and phase contributions}

For $q\ge l_j$ fix $w$ and substitute $S=1-2Q$. Then
\[
 \frac{\partial}{\partial Q}
 \left((q-Q)^2+\frac{2S-s}{S^2}w^2\right)
 =-2(q-Q)\left(1-\frac{4w^2}{S^3}\right)\le0 .
\]
Indeed, throughout the replacement $Q\le Q_*<l_j\le q$ and $4w^2\le4V_*^2<S_*^3\le S^3$ by \eqref{e:low}. We can therefore replace $Q$ by $Q_*$ in both terms together, preserving the relation between the potential and the phase energy.

\subsection{The region near the zeros}
Denote the endpoints of the radial interval $[E_-,E_+]$ by $E_0,E_1$. For $q\ge q_1$ we necessarily have $t<c$.
Use the constant extension from $q_1$. Then $g_q=P_q=\varphi_q=0$, $\varphi=t$, $\varphi_t=1$ and $g<1$. In particular the term with $H/\sqrt{s}$ vanishes identically. Drop the magnetic square from \eqref{e:raw} and make the substitution above with $Q_*$. For $s>0$ the $H$ term is nonnegative and completing the square in $U$ costs at most $s w^2(E+g_t/2)^2/(1-g)$.
Using $q\in[q_1,1/2]$ and $0\le w^2\le V_*^2$, it suffices at $s=0,u_0^2$ and at the two endpoints in $t$ to check that
\[
 (q_1-Q_*)^2+s\min(gq_1,g/2)-F_-t+F_+P
 +V_*^2\min\left(0,\min_{E_0\le E\le E_1}J(E)\right)>0 ,
\]
\[
 J(E)=\frac{2S_*-s}{S_*^2}+sE^2-2EP-P_t
                 -s\frac{(E+g_t/2)^2}{1-g}.
\]
To justify the endpoint tests, first leave the last term in the form $w^2J(E)$. For fixed $E,w^2$ the resulting bound is affine in $s$ and concave in $t$. The latter follows from the minimum of two affine functions and the concavity of $-1/(1-g)$, since $g_t$ is constant on the strip. Thus we can take both endpoints in $s$ and $t$, then both endpoints in $w^2$. At $s=0$ we use only the continuous extension of this bound, so no phase is evaluated at a zero.

Finally, $J$ is quadratic with leading coefficient $-sg/(1-g)$. The routine \texttt{min2} checks both endpoints in $E$ and also the vertex if $s>0$, $g<0$ and the vertex lies in the interval. Over all sixteen tables the lower bound exceeds $.02611$.

\subsection{Fixing the sum of the two gradients}
It remains to treat $l_j\le q\le q_1$ with the upper endpoint restricted by the modulus levels of Section~\ref{sec:outerfield}. The gradient barrier controls the sum of the two gradients. We keep this sum fixed while minimizing over the remaining freedom.
To distinguish the radial upper bound from the phase gradient $V$ we keep the notation $V_*$. Hereafter $H$ denotes a scalar coefficient and $c$ the coefficient of the mixed term.
Set $\xi=\nabla q,\ \eta=\nabla h,\ y=w/V_*$ and define
\[
 \begin{aligned}
 a&=1-g+s g_q,\quad b_1=1-g,\quad c=-\varphi_q,\quad H=a+b_1-2c,\\
 A_0&=s[(q-Q_*)^2+s gq-F_-\varphi+F_+P],\\
 C(E)&=sV_*^2[(2S_*-s)/S_*^2+s E^2-2EP-P_t],\\
 X(E)&=V_*s\big(E+(g_t-P_q)/2\big),\qquad Y=V_*(1-\varphi_t).
 \end{aligned}
\]
The bound \eqref{gradtight} gives $|\xi+\eta|^2\le z=sZ_0(q)$. Multiply \eqref{e:raw} by $s$, discard the magnetic square and use the joint estimate above. It suffices to show that under this constraint
\[
 A_0+a|\xi|^2+2c\,\xi\cdot\eta+b_1|\eta|^2
       +2y(X\xi+Y\eta)\cdot\nu+C(E)y^2>0 .
\]
The radial enclosures hold on the whole strip, so we can treat $E$ and $y$ as independent parameters. At fixed $q,E,y,\xi,\eta$ the expression is affine in $t$ on the strip. We therefore take the two one-sided endpoint values before minimizing in either gradient. To check $H>0$ we likewise use the endpoints of each $q$ interval, since this coefficient is affine in $q$.
Set $W=\xi+\eta$, substitute $\eta=W-\xi$ and complete the square in $\xi$. For $H>0$ the part involving $\xi$ has minimum
\[
 -\frac{\left|(c-b_1)W+y(X-Y)\nu\right|^2}{H}.
\]
For fixed $|W|$ the resulting expression is affine in $W\cdot\nu$, so the two parallel choices $W=\pm|W|\nu$ suffice. Enlarge the interval of signed lengths to $[-\rho,\rho]$ with $\rho\ge\sqrt z$, and put $W=\rho x\nu$ for $|x|\le1$. Writing $L=(c-b_1)\rho$ and $N=X-Y$, we need to prove
\[
 \Phi=A_0+b_1\rho^2 x^2+2\rho Yxy+C y^2-\frac{(Lx+Ny)^2}H>0 .
\]

\subsection{Chord estimates in the modulus variable}
We need an upper bound for $\sqrt z$ that varies with $q$. A quadratic correction to its chord will give such a bound. We will then estimate how far $\Phi$ can fall below its own chord while $x,y,E$ remain fixed.

Parametrize each $q$ interval affinely by $\theta\in[0,1]$ and write $P_0=P_\Lambda(q)$.
Then $P_0 z=P_0 s Z_0(q)$ is a polynomial of degree at most five.
At each endpoint round $\sqrt z$ strictly upward to a multiple of $10^{-16}$, obtaining $r_0,r_1$. Set
\[
 D=(1-\theta)r_0+\theta r_1,\qquad \rho=D+\delta_0\theta(1-\theta).
\]
Write $[Y]_i$ for the degree-five Bernstein coefficients in $\theta$.
Choose $\delta_0$ to be the smallest multiple of $10^{-16}$ greater than or equal to
\[
 \max\left\{0,\ \max_{1\le i\le4}
 \frac{[P_0(z-D^2)]_i}{[2P_0\theta(1-\theta)D]_i}\right\}.
\]
Since both endpoint values of $q$ are nonnegative, all quadratic Bernstein coefficients of $P_0$ are positive. Thus the four denominators above are positive.
The two endpoint coefficients of the numerator are strictly negative. Nonnegativity of the Bernstein basis gives
\[
 P_0\rho^2\ge P_0\big(D^2+2\delta_0\theta(1-\theta)D\big)\ge P_0z .
\]
Since $P_0>0$ and $\rho>0$, this proves $\rho\ge\sqrt z$.

On this interval or any subinterval, use a new affine parameter $\theta$, let $\bar f$ denote the chord joining the endpoint values, and set
$\Delta f=f(1)-f(0)$ and $R f=(f-\bar f)/[\theta(1-\theta)]$, using continuous extension at the endpoints.
Then $R(fg)=fRg+\bar gRf-\Delta f\Delta g$.
Write $\delta=R\rho$. Each bisection divides this value by four.
In $C$ replace $E,E^2$ by $(E_i+E_j)/2,E_i E_j$, respectively, to obtain $C_{ij}$.
The product formula gives
\[
\begin{aligned}
 RA_0&=-s[(\Delta q)^2+s\Delta g\Delta q+\Delta s\Delta(gq)]-\Delta s\Delta(A_0/s),\\
 R(b_1\rho^2)&=b_1[2\delta\bar\rho-(\Delta\rho)^2]+\delta^2 b_1\theta(1-\theta)-\Delta b_1\Delta(\rho^2),\\
 RC_{ij}&=-\Delta s\Delta(C_{ij}/s),\qquad R(\rho Y)=\delta Y-\Delta\rho\Delta Y,\\
 RL&=(c-b_1)\delta+\Delta b_1\Delta\rho,\qquad RN=-V_*\Delta s\Delta g_t/2.
\end{aligned}
\]
Take the endpoints of each affine factor independently and bound $\theta(1-\theta)$ by its extremal values $0,1/4$, treating all $i,j=0,1$ together.
Let $a_*,b_*,c_*$ be lower bounds for the first three expressions and $d_*,e_*,f_*$ upper bounds for the absolute values of the last three.
Write $D_{\rm err}=e_*+f_*$. Over the endpoint pairs in $q,E$ take $K=\max (|L|+|N|)/H$ and $h_*=\min H$. Then
\[
 \Phi\ge\bar\Phi-\tau,\quad
 4\tau=[-a_*+(-b_*)_++2d_*+(-c_*)_+]_++2KD_{\rm err}+D_{\rm err}^2/(4h_*).
\]
Indeed, writing $E=(1-p)E_0+pE_1$ and $(p_0,p_1)=(1-p,p)$ gives $C(E)=\sum_{i,j}p_ip_j C_{ij}$. The fraction $W_1^2/H$, where $W_1=Lx+Ny$, is convex in $(W_1,H)$ for $H>0$. Since $H$ is affine and $N$ is affine in $E$,
\[
 \frac{\bar W_1^2}{H}\le\overline{\frac{W_1^2}{H}},\qquad
 \frac{|\bar W_1|}{H}\le K,\qquad |RW_1|\le D_{\rm err} .
\]
Substituting $W_1=\bar W_1+\theta(1-\theta)RW_1$ adds at most $\theta(1-\theta)(2KD_{\rm err}+D_{\rm err}^2/(4h_*))$ to the first upper bound. The other four chord remainders give the first term of $4\tau$ since $|x|,y\le1$.

It follows that strict positivity of $\Phi-\tau$ at both endpoints, uniformly for $|x|\le1$, $0\le y\le1$ and $E_0\le E\le E_1$, implies strict positivity of $\Phi$ on the full interval.

In \texttt{prism11.py} let $n$ be $4^8$ times a common denominator of the input data, including the slopes in $q$, the three Bernstein coefficients of $\rho$, $2/S_*$ and $1/S_*^2$. The program checks divisibility at each bisection, so the restrictions to the two halves are exact. It rounds $\tau$ up to a multiple of $1/(4n^6)$ before the endpoint tests.

\subsection{Completion of squares at the endpoints}
At each $q$ endpoint we must still cover the full slope interval. Write $E=(1-p)E_0+pE_1$ with $0\le p\le1$. We treat the endpoint slopes first, then check any interior minimum in $p$. Set
\[
 A=H(A_0-\tau),\quad B=Hb_1\rho^2-L^2,\quad
 U_i=H\rho Y-LN(E_i),\quad G_{ij}=HC_{ij}-N(E_i)N(E_j).
\]
First check $A>0$. For $p=i\in\{0,1\}$ we have $H(\Phi-\tau)=A+Bx^2+2U_i xy+G_{ii}y^2$.
With $G=G_{ii}$ it suffices to prove
\[
 A+B+G>\sqrt{4U_i^2+(|B-G|-A)_+^2}.
\]
Indeed, subtracting $\sigma(1-x^2)+(A-\sigma)(1-y^2)$,
where $\sigma$ is the projection of $(A+G-B)/2$ onto $[0,A]$, leaves the quadratic form with diagonal $B+\sigma,G+A-\sigma$ and off-diagonal $U_i$. Its trace is $A+B+G$ and the absolute difference of its diagonal entries is $(|B-G|-A)_+$. The displayed test gives positive trace and determinant. Thus the form is positive away from the origin, where the original expression has value $A>0$.

Put $k=G_{00}-2G_{01}+G_{11}$. Only when $k>0$ and $y>0$ must we also check an interior minimum in $p$.
Write $r=x/y$ and $d=(U_1-U_0)r+G_{01}-G_{00}$. The terms in $H(\Phi-\tau)/y^2$ that depend on $p$ sum to $kp^2+2dp$.
Since $1/y^2\ge\max(1,r^2)$, it suffices for $-k<d<0$ to verify
\[
 k[A\max(1,r^2)+Br^2+2U_0r+G_{00}]>d^2 .
\]
Indeed, the vertex is $p=-d/k$ and lowers the value at $p=0$ by $d^2/k$ after division by $y^2$. At $d=0,-k$ this vertex reaches an endpoint already tested. If the interval is unbounded then $U_1=U_0$, and the leading coefficient on the outer pieces is $k(A+B)>0$.
We therefore check only $r=\pm1$ when in the interval and the interior minima of the quadratic polynomials on the individual pieces. Explicitly, put $d_1=U_1-U_0$, $d_0=G_{01}-G_{00}$ and
\[
 b'=kB-d_1^2,\quad u'=kU_0-d_1d_0,\quad g'=kG_{00}-d_0^2,\quad a'=kA .
\]
The two polynomials are $b'r^2+2u'r+g'+a'$ for $|r|\le1$ and $(b'+a')r^2+2u'r+g'$ outside. Test the vertex $-u'/b'$ when $b'>|u'|$ and the vertex $-u'/(b'+a')$ when $0<b'+a'<|u'|$, each only if $-k<d<0$. These are the tests in \texttt{positive} of \texttt{prism11.py}.

Across the sixteen tables, pairing the $q$ intervals with the one-sided endpoints of the $t$ subintervals gives $20\,070$ cases. We count the constant extension once, using only the last layer's grid.
Each test covers the full subinterval up to the attainable upper bound on $q$. If it is inconclusive, we bisect the $q$ interval and restrict the same $\rho$ to both halves. Each half uses the new midpoint matrix and its own chord error. The program allows depth eight and the largest depth used is seven. There are $27\,980$ accepted subintervals.
Within an original interval with $m'$ accepted leaves, each bisection creates one new endpoint matrix, giving $m'+1$ matrices in total. The chord error is subtracted separately for each accepted subinterval. Summing gives $48\,050$ endpoint matrices and $55\,960$ endpoint sign checks.

\begin{proof}[Proof of Proposition~\ref{extprop}]
Choose $\gamma$ and the flux according to the two tables in Section~\ref{sec:outerfield}. In every attainable part of the intermediate region and near the zeros,
the preceding criteria give strict inequality. In the region $q\le l_j$, the decomposition into squares shows that equality almost everywhere requires $h=T(d)$.
At $d=R$ we have $t=0$, so $g=P=\varphi=0$. In a neighborhood of each zero, $\mathcal T=T_R$.
Since $q\to0$ at infinity and $l_{J-1}>0$, eventually $g=P=\varphi=0$ and $\mathcal T=T(d)$. Exponential decay of the stationary field and the radial profiles
makes the boundary flux at infinity vanish. This proves \eqref{ext} together with all the boundary and equality conditions.
\end{proof}

\clearpage

\section{Proofs of the main theorems and splitting of vortices}\label{sec:final}
\markright{Proofs of the main theorems and splitting of vortices}
\begin{proof}[Proof of Theorem~\ref{theorem}]
By conjugation it suffices to consider $d=n>0$. Section~\ref{sec:sub} proves \textup{(i)} for $\lambda<1$, and Part~II proves it for $\lambda>1$ and $n=1$. In both cases the radial field attains $I_n=\pi M_n$. Translation and gauge invariance give all the fields in \eqref{orbit}, with uniqueness of the parameters as in Lemma~\ref{recover}. The classical classification in Section~\ref{sec:critical} gives \textup{(ii)}. In particular, $I_1=\pi M_1$ at every coupling.

For \textup{(iii)} let $\lambda>1$ and put $M=I_1$. By Proposition~\ref{reduction} it suffices to prove that a minimizer in any positive degree $p$ has energy at least $pM$, with equality only for $p=1$. Suppose therefore that $I_p$ is attained. In a divergence-free gauge the minimizer is smooth and stationary, has finitely many zeros and satisfies $0\le h<m=M/\pi$ by Section~\ref{sec:prelim} and Lemma~\ref{hbound}. Smooth compactly supported variations preserve the degree, so its second variation is nonnegative.

For $1<\lambda\le45$, Proposition~\ref{fin:comparison} gives the required inequality and its equality case. For $\lambda>45$, Proposition~\ref{extprop} supplies the exterior flux needed in Proposition~\ref{packprop}, which gives the same conclusion. Thus $I_n=nI_1$ and the infimum is not attained for $n\ge2$. Finally, \eqref{rad:slope} and strict increase of $M_s/s$ give $\pi n<\pi nM_1<\pi M_n$ for $n>1$, as claimed in \eqref{strictgap}.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{order}]
Section~\ref{sec:prelim} gives $I_{-d}=I_d$, and Section~\ref{sec:radial} gives the assertions about $M_s/s$. It remains to estimate the increments of $I_d$.
For $0<\lambda<1$ set $M_0=0$. Since $0<M_s<s$, the function $M_s$ is continuous at zero.
By Theorem~\ref{theorem} and the mean value theorem, for every $d\ge1$ there exists $\xi_d\in(d-1,d)$ such that
\[
 I_d-I_{d-1}=\pi(M_d-M_{d-1})=\pi\,\partial_s M_s\big|_{s=\xi_d}>\pi\sqrt\lambda .
\]
For $d\ge2$, monotonicity gives $M_{d-1}\ge(d-1)M_d/d$, and this also holds with equality at $d=1$. Consequently
\[
 M_d-M_{d-1}-\sqrt\lambda\le \frac{M_d}{d}-\sqrt\lambda
 \le \frac{2(1-\sqrt\lambda)}{1+\sqrt{1+4d}},
\]
where the last step uses \eqref{rad:sqrt} with $c=1$. This proves \eqref{increments}.

For $\lambda\ge1$, Theorem~\ref{theorem} gives $I_d=dI_1$ for $d\ge1$, and $I_0=0$.
\end{proof}

\begin{corollary}\label{splitunit}
Let $\lambda>1$, $n=|d|\ge2$ and $\sigma=\operatorname{sgn}d$. For every minimizing sequence $(u_j,A_j)$ of degree $d$,
there are, after passage to a subsequence, $n$ sequences of centers $a_j^\alpha$ and real functions $\chi_j^\alpha\in H^2_{\loc}$ such that
$|a_j^\alpha-a_j^\beta|\to\infty$ for $\alpha\ne\beta$ and, for each $1\le\alpha\le n$,
\[
 \left(e^{-\ii\chi_j^\alpha}u_j(\,\cdot+a_j^\alpha),
 A_j(\,\cdot+a_j^\alpha)-\nabla\chi_j^\alpha\right)
 \longrightarrow (u_\sigma,A_\sigma)
 \quad\text{strongly in }H^1_{\loc}(\R^2).
\]
The centers satisfy \eqref{vanishing:charges}, so the entire energy concentrates on these $n$ unit vortices.
\end{corollary}
\begin{proof}
Assume first that $d=n$. In the decomposition of Corollary~\ref{decomp} the equality argument in Proposition~\ref{reduction} forces each profile to have degree one. There are therefore exactly $n$ profiles. Theorem~\ref{theorem}\textup{(i)} allows us to absorb their fixed translations and gauge transformations into the centers and gauges of that corollary. For a fixed $\chi\in H^2_{\loc}$, multiplication by $e^{-\ii\chi}$ is continuous on $H^1_{\loc}$ by the local $L^4$ bounds on $\nabla\chi$ and the order parameters. Shifting each center by at most $C$ preserves \eqref{vanishing:charges}, since the new disks of radius $R+C$ contain the old disks of radius $R$. Conjugation gives the result for $d=-n$.
Conversely, the construction in Lemma~\ref{glue}, applied to $n$ copies of the unit vortex, realizes this splitting since $I_n=nI_1$.
\end{proof}

\clearpage
\bookmarksetup{startatroot}
\appendix
\markright{Computer-assisted estimates}
\section{Verification of the computer-assisted estimates}\label{sec:verify}
To verify both comparisons in Proposition~\ref{reduction}, unpack the archive in a fresh, writable directory. From the directory containing \texttt{main.tex} and \texttt{anc/}, run
\begin{center}
\verb|python3 anc/prepare.py --verify|
\end{center}
This command prepares the files in \texttt{anc/}, checks their SHA-256 digests, tests the arithmetic and runs both comparisons and nine supplementary checks. It also verifies the printed tables and recorded counts. Success requires \texttt{PASS full verification} and exit status zero.

\paragraph{Environment.}
We used x86-64 Linux, GNU Bash, coreutils, diffutils, awk, \texttt{g++} 14.2 with C++17 and OpenMP, Python 3.12.16, NumPy 2.3.5 and SymPy 1.14.0. Keep Python assertions enabled and use a temporary directory where compiled programs can run. Once these dependencies are installed, the verification runs offline.

For each pair of candidate bounds $a,b$ in the four basic operations, a single SSE2 instruction rounds $-a$ and $b$ upwards. Negating the first result gives $a$ rounded down. Square roots use separate rounding directions. Each operation restores rounding to nearest. Each thread checks for gradual underflow. The script \texttt{finite/bitcheck.py} compares sample endpoints bit for bit with integer calculations.

\paragraph{Bounded range.}
The programs in \texttt{finite/lin11} and \texttt{finite/nonlin11} recompute the radial matching on $[1,14]$ and $[14,45]$, respectively. The endpoint $\lambda=1$ enters only through limiting estimates. The separate run on $[36,45]$ repeats the last group in Section~\ref{fin:verify} without adding boxes to the count.
In \texttt{finite/}, \texttt{high11.py} checks the $22$ positive polynomial coefficients and the auxiliary signs in Section~\ref{ct7:high} on all $117$ parameter intervals. Using the same radial enclosures, \texttt{high\_independent.py} extracts $\binom4i b_{ij}$ as the coefficient of $x^i\nu^j$ in
\[
 (1+x)^4\mathcal D\big(x/(1+x),\nu\big)/k .
\]
This second calculation uses dyadic intervals on $7\,526$ subintervals and the continuous formulas at $k=0$. The scripts \texttt{levels11.py} and \texttt{core11.py} check the transition on all $75$ nonlinear boxes and the core bounds in Section~\ref{fin:verify}, including the thresholds $.011$ and $.23$. The two final estimates in Section~\ref{fin:outer} are checked by expansion in \texttt{final13.py} and by exact finite differences in \texttt{recheck13.py}.

\paragraph{Large coupling.}
The radial checks cover $45\le\lambda\le196$ on $172$ parameter cells and $\sqrt\lambda\ge14$ by Sections~\ref{rad:large} and~\ref{rad:tables}. The ranges meet at $\lambda=196$. From the same endpoint enclosures, \texttt{common/dyadic.py} recomputes mass intervals, nodal bounds and chord errors with integer arithmetic. The script \texttt{common/exterior\_link.py} checks both bounding radii and the $40$ and $13$ cutoffs in the two ranges.

The exterior flux test in \texttt{common/prism11.py} covers $27\,980$ terminal intervals. Using the same radial bounds and subdivision, \texttt{common/prism11\_cross.py} reconstructs the chord remainders by interpolation and checks the endpoint forms on four triangles.

\paragraph{Running individual checks.}
For setup alone, run \texttt{python3 anc/prepare.py} at the project root. Then, in \texttt{anc/}, use \texttt{bash verify.sh finite} or \texttt{bash verify.sh large} for the respective ranges and \texttt{bash review.sh} for the supplementary checks, including all $525\,312$ kernel entries. See \texttt{CHECKS.md} for details. Paths starting with \texttt{v13/}, \texttt{v14/} or \texttt{opt16/} are relative to \texttt{anc/inputs/}.

\clearpage\bookmarksetup{startatroot}
\pdfbookmark[1]{Declaration of AI use}{disclosure}
\section*{Declaration of AI use}
We made extensive use of ChatGPT (OpenAI) throughout this project.
We directed the investigation towards radial comparisons for magnetic vortices, with particular attention to Maxwell's equation and the stationarity of minimizers.
In the course of this investigation, ChatGPT contributed substantially to the development of proof strategies, the derivation of estimates, the construction of multipliers and the implementation of computer-assisted verification.
We also used it to explore alternative arguments, examine potential gaps in the proofs and prepare the manuscript.

\par\bigskip\bookmarksetup{startatroot}\markright{References}\phantomsection\end{document}